\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\title[Limits of diagonal tensors on genus-one curves]{Limits of diagonal tensors on genus-one curves and finite generation}
\author{Axiom Math}
\hypersetup{pdftitle={Limits of diagonal tensors on genus-one curves and finite generation},
 pdfauthor={Axiom Math},
 pdfkeywords={Genus-one curves, diagonal ideals, section rings, finite generation, semidegrees}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\allowdisplaybreaks[2]
\begin{document}
\begin{abstract}
We prove that the limit of a section ring defined by vanishing along the pair diagonals of a power of a genus-one curve need not be finitely generated. For the same polarized generic and special fibres up to isomorphism, some smoothings give limits that are not finitely generated, while others give finitely generated limits requiring generators of arbitrarily high degree. For any projective smoothing we characterize finite generation by a torsion condition on a curve in a regular surface and a condition on the sections that descend from the normalization of the product. We also answer a question of Mondal by constructing, in every positive characteristic, two semidegrees with finitely generated filtered algebras whose maximum has a non-finitely generated filtered algebra.
This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

The addition law on an elliptic curve converts a vanishing condition in many variables into a linear series in one variable. Let $E$ be a smooth geometrically connected projective curve of genus one, and let $L$ be a line bundle of degree $md$, where $m,d\ge1$ are integers. In the ordered tensor power $H^0(E,L^q)^{\otimes m}$ consider the sections that vanish to order at least $qd$ on every pair diagonal of $E^m$. For $q>0$ this space has dimension $qd$, independently of the number of factors. Over $\mathbb C$ one can write a basis as theta functions of the sum of the variables times a common product of theta functions of their differences \cite[Lemmas 3.1--3.3]{bk}.

The spaces in different degrees fit together under multiplication in corresponding tensor factors. Even without a rational origin, their graded algebra is the section ring of a degree-$d$ line bundle on $\operatorname{Pic}^m_{E/K}$, where $K$ is the ground field (Lemma~\ref{marked:1}). We call $\operatorname{Pic}^m_{E/K}$ the curve of sums, since $E^m$ maps to it by the divisor class of the sum of the entries. We study the limit of this algebra when the polarized curve degenerates. In each degree the dimension stays constant by construction. The multiplication can change so much that no finite set of degrees generates the limit.

Let $R$ be a discrete valuation ring with uniformizer $t$, fraction field $K$ and residue field $k$. By a polarized smoothing we mean a flat projective curve $X/R$ with generic fibre $E$ as above and a relatively ample line bundle $L$ of generic degree $md$. Write $V_q\coloneqq H^0(X,L^q)$ and let $J_{q,K}$ denote the generic space just described, formed with $L_K$. We use the ordinary power of each diagonal ideal separately and impose no symmetry condition. Our two algebras are
\begin{equation}\label{eq:intro}
 \mathcal A\coloneqq R\oplus\bigoplus_{q>0}\bigl(V_q^{\otimes_R m}\cap J_{q,K}\bigr),
 \qquad A\coloneqq\mathcal A/t\mathcal A .
\end{equation}
The intersection inside the generic tensor space is the unique direct summand of the tensor lattice with that generic span. Thus $A_q$ comes with an inclusion in $(V_q/tV_q)^{\otimes_k m}$. Imposing the same powers of the diagonal ideals directly on the closed fibre can give a larger space. For instance, take $m=2$, $d=5$ and a closed fibre consisting of two smooth rational curves meeting in two nodes, with degrees $1$ and $9$. In degree one the limit has dimension five, whereas the space defined on the closed fibre has dimension at least nine (Example~\ref{poly:gap}).

\subsection{Main results}
We say that an algebra is generated through degree $n$ if its homogeneous pieces of degrees at most $n$ generate it over its degree-zero ring, and we call the least such $n$ its least generating degree bound. Our first main theorem shows that the polarized fibres of a smoothing do not determine whether its limit is finitely generated.

\begin{theorem}\label{th:introends}
Fix a complex elliptic curve $E_0$ and take $m=2$, $d=3$. There are polarized smoothings over $\mathbb C[[t]]$ with generic curve $E_{0,\mathbb C((t))}$, mutually isomorphic polarized generic fibres and one fixed reduced Gorenstein polarized closed fibre, with the following properties.
\begin{enumerate}
\item For some of the smoothings neither $A$ nor $\mathcal A$ is finitely generated.
\item For every integer $h>1$ there is a smoothing for which the least generating degree bound of both algebras is $5h$.
\end{enumerate}
In all cases $\dim_{\mathbb C}A_q=3q$ for $q>0$.
\end{theorem}

The smoothings come from the lattices spanned by $t^bf$, where $f$ runs over the sections of $\mathcal O_{E_0}(q(2[P_1]+2[P_2]+[P_3]+[P_4]))$ with poles of order at most $b$ at four points $P_1,\ldots,P_4$ of $E_0$ (Theorem~\ref{square:main}). Each point gives one rational component of the closed fibre, and the four components meet in a single point. The integer $h$ is the order of $P_3+P_4-P_1-P_2$, and infinite order gives the non-finitely generated case.

Our second main theorem characterizes finite generation for an arbitrary polarized smoothing. It separates extension of a generic tensor to the normalization of $X^m_R$ from descent to $X^m_R$ itself, two conditions that can differ when $X_k$ is not geometrically reduced. Work over the completion of $R$, and let $\nu:U_X\to X^m_R$ be the normalization. Put $M\coloneqq L^{\boxtimes m}$ and
\[
 B\coloneqq R\oplus\bigoplus_{q>0}\bigl(J_{q,K}\cap H^0(U_X,\nu^*M^q)\bigr),
 \qquad \mathcal C\coloneqq B/tB.
\]
The map $A\to\mathcal C$ need not be injective. Its image consists of reductions of sections that descend before reduction. We use the complete integral closure of a reduced ring, consisting of those elements of its total quotient ring all of whose powers admit a common nonzerodivisor as denominator. On a projective model over $R$, relative nefness means nonnegative degree on every closed-fibre component.

\begin{theorem}\label{intro:criterion}
For every polarized smoothing, $B$ is the complete integral closure of $\mathcal A$ in its fraction field, and $t^cB\subseteq\mathcal A$ for some $c\ge1$. On a regular projective model $Y$ of $\operatorname{Pic}^m_{E/K}$ there is a relatively nef rational extension $P$ of the generic degree-$d$ line bundle, an integral extension plus a vertical correction with rational coefficients, such that
\[
 B_q=H^0(Y,\lfloor qP\rfloor).
\]
Choose $N>0$ clearing denominators and put $\Lambda\coloneqq NP$. There is an effective cycle $Z$ supported precisely on the closed-fibre components of $P$-degree zero with the following properties.
\begin{enumerate}
\item The algebra $B$ is finitely generated if and only if $\Lambda|_Z$ is torsion in $\operatorname{Pic}(Z)$.
\item Finite generation of $A$ and of $\mathcal A$ are equivalent. They hold if and only if the torsion condition in \textup{(i)} holds and, in some positive degree, the image of $A$ has no common zero on $\operatorname{Proj}\mathcal C$.
\end{enumerate}
If $X_k$ is geometrically reduced, then $\mathcal A=B$.
\end{theorem}

In Theorem~\ref{marked:main} and Lemma~\ref{marked:9} we construct $P$ as the greatest relatively nef extension subject to the upper bounds on its vertical coefficients that express extension of tensors to $U_X$. The closed fibre in Theorem~\ref{th:introends} is reduced, so there $\mathcal A=B$ and only the torsion condition in \textup{(i)} decides finite generation.

Our third main theorem applies the mechanism behind Theorem~\ref{th:introends}, a degree-zero line bundle deciding whether the least slope is attained, to a question about affine varieties. A semidegree on an affine domain $C$ over $k$ is an integer-valued function on nonzero elements, zero on $k^\times$, additive on products and bounded on sums by the larger value. Set $\delta(0)\coloneqq-\infty$. For its filtered algebra we use
\[
 C^\delta\coloneqq\bigoplus_{l\ge0}\{f\in C:\delta(f)\le l\}u^l\subset C[u].
\]
The algebra of a maximum is the intersection of the individual algebras. Mondal asked whether finite generation passes to this intersection and singled out positive characteristic \cite[Question 1.10 and Remark-Question 1.13]{projective}.

\begin{theorem}\label{th:introcone}
In every characteristic there are an algebraically closed field and a normal affine surface over it with two semidegrees whose filtered algebras are finitely generated but whose maximum has a non-finitely generated filtered algebra. Each semidegree takes negative values. The same maximum is obtained from two functions that are strictly positive on every nonconstant element. Each of these functions is a finite maximum of semidegrees and has a finitely generated filtered algebra.
\end{theorem}

The surface is the affine cone over a plane cubic $E$ re-embedded by the degree-six line bundle $\mathcal O_E(4[O]+4[Q]+2[3Q]+2[9Q]-6[O])$, where $Q$ has infinite order (Theorem~\ref{cone:1}). There the intersection requires a generator in every positive section degree. A second pair on the same cone comes from splitting the pole bounds at the pair sums of $O,Q,3Q,9Q$, with weights $4,4,2,2$, into two filtrations. In characteristic $p$ we take for $Q$ the generic point of a cubic over $\mathbb F_p$, over an algebraic closure of its function field (Corollary~\ref{cone:8}).

\subsection{Pole filtrations and the source of torsion}
Torsion already decides finite generation for degenerations given by pole orders at finitely many points. On an elliptic curve $(E,O)$ over an algebraically closed field $k$, take $L_0=\mathcal O_E(\sum_i a_i[P_i])$ with distinct marks, $a_i>0$ integral and $\sum_i a_i=md$. Filter the rational functions representing sections of $L_0^q$ by their largest pole order $b$ at the marks. The corresponding lattice over $k[[t]]$ is generated by $t^b f$ for functions of pole order at most $b$ at every mark, with $b\ge0$. On tensors we add the pole weights. In the limit write $l$ for this weight and $q$ for the section degree.

\begin{theorem}\label{intro:poles}
Every such system of lattices is realized by a polarized smoothing whose polarized closed fibre depends only on the $a_i$. The infimum $\lambda$ of $l/q$ for nonzero pieces of $A$ with $q>0$ is rational. Write $\lambda=v/u$ in lowest terms with $u>0$. There is an explicit degree-zero line bundle $B_{\lambda}$ on $E$, a twist of the $u$th power of $L_0(-d(m-1)[O])$ down at sums of $m$ marks with multiplicities given in \eqref{eq:pole:slope}, such that
\[
 A_{ju,jv}\simeq H^0(E,B_{\lambda}^j)\qquad(j\ge1).
\]
The following conditions are equivalent: the infimum is attained, $B_{\lambda}$ is torsion, and either of the algebras in \eqref{eq:intro} is finitely generated. For fixed $m,d$, bounded finite torsion orders give uniform bounds on generator and relation degrees. Conversely, a uniform generator bound forces bounded orders.
\end{theorem}

Theorem~\ref{pole:main} and Lemma~\ref{pole:4} describe every piece of $A$ explicitly as sections vanishing at sums of marks, also when distinct tuples of marks have the same sum. When $B_{\lambda}$ has finite order, the first degree of a nonzero piece of slope $\lambda$ is $u\operatorname{ord}(B_{\lambda})$. Over $\overline{\mathbb F}_p$ every degree-zero line bundle is torsion, so all these algebras are finitely generated over $\overline{\mathbb F}_p$ and $\overline{\mathbb F}_p[[t]]$, respectively (Corollary~\ref{pole:12}).

\subsection{Polygons and continuation in families}
The next three results describe the limit for polygonal closed fibres and show that, in families, finitely many degrees determine it. For a polygonal closed fibre the limit is again a section ring. A polygon is a cycle of rational curves joined at ordinary nodes, including a two-gon with two edges and an irreducible nodal rational curve. The cyclic order of the component degrees matters.

\begin{theorem}\label{intro:polygon}
Suppose the geometric closed fibre of a polarized smoothing is a polygon. After passing to a complete strictly henselian trait and resolving the nodes, choose a smooth origin and number the components cyclically from zero, starting at the origin. Let $N$ be their number. List each index as many times as the degree of the pulled-back polarization on that component, in nondecreasing order. Write the list in $m$ successive rows of length $d$.

The algebra $\mathcal A$ after this extension is the section ring of a line bundle on the regular model of $E$ obtained by resolving the nodes. Its degree on component $w$ is the number of columns whose sum is $w$ modulo $N$. Reduction gives the full section ring on the closed fibre. Contracting the chains of degree zero gives the same ring with an ample line bundle of degree $d$ on a polygon.
\end{theorem}

Theorem~\ref{poly:main} and Corollary~\ref{poly:7} also describe the embedding of this ring in the tensor spaces, given by pulling back along addition and applying the powers of the comparison, the generic isomorphism of the pullback of this line bundle with $M$ twisted down by $d$ times the pair diagonals. For every $w\in\mathbb Z/N\mathbb Z$ the comparison has order zero along some product $C_{i_1}\times\cdots\times C_{i_m}$ of components with $i_1+\cdots+i_m=w$, even when the line bundle of Theorem~\ref{intro:polygon} has degree zero on component $w$.

Over an arbitrary base the first issue is the behaviour of the ordinary kernels on integral fibres. A subbundle will mean a locally direct summand with locally free quotient.

\begin{theorem}\label{intro:integral}
Let $\psi:X\to S$ be a proper flat finitely presented family of geometrically integral curves of arithmetic genus one, and let $L$ be a relatively ample line bundle of degree $md$. For $1\le i<j\le m$, let $I_{ij}$ be the ideal sheaf of the diagonal $x_i=x_j$ in $X^m_S$. For every $q>0$, the simultaneous kernel in $(\psi_*L^q)^{\otimes m}$ of the restrictions modulo the ordinary powers $I_{ij}^{qd}$ is a subbundle of rank $qd$. Its formation commutes with arbitrary base change. For $m=1$ there are no restrictions, so the kernel is $\psi_*L^q$ itself.
\end{theorem}

When $\psi$ has a section $O$ in the smooth locus, the kernels form, multiplicatively and compatibly with base change, the direct images of the powers of $L(-d(m-1)[O])$ twisted by a line bundle from $S$, after a twist of the ambient bundle by a power of the Hodge line bundle $\psi_*\omega_{X/S}$ (Theorem~\ref{cont:A}).

An open immersion $j:U\hookrightarrow S$ is schematically dense if $\mathcal O_S\to j_*\mathcal O_U$ is injective. A continuation in degree $q$ is a subbundle of the ambient tensor bundle restricting to the ordinary kernel over $U$, and a full continuation consists of continuations in all degrees.

\begin{theorem}\label{th:introcont}
Let $\psi:X\to S$ be proper, flat and finitely presented, with geometric fibres integral of arithmetic genus one or polygons. Let $L$ be relatively ample of degree $md$, and suppose the fibres over a schematically dense open $U$ are geometrically integral. Set
\[
\begin{array}{c|cccc} d&1&2&3&\ge4\\ \hline r&3&2&1&1\\ b'&6&4&3&2\end{array} .
\]
Continuations in degrees $1,\ldots,r$ extend uniquely to all degrees. They generate the resulting graded algebra, with relations in degrees at most $b'$. If $j$ is quasi-compact, the schematic closure of the graph of these first $r$ kernels in the product of their Grassmannians represents full continuations on base changes for which the inverse image of $U$ is schematically dense.
\end{theorem}

Theorem~\ref{cont:B} proves this with the Hodge twists. When $j$ is quasi-compact, one projective modification of $S$ carries the full continuation (Corollary~\ref{cont:choice}).

\subsection{Explicit forms of the criterion}
The two tests of Theorem~\ref{intro:criterion} have a joint formulation on the components of positive $P$-degree. Here $N$ and $\Lambda$ are as in that theorem.

\begin{corollary}\label{intro:positive}
Finite generation is equivalent to the existence of $a>0$ such that the sections in $\mathcal A_{aN}$ generate $a\Lambda$ along the union of the positive-degree components. In particular, if $k$ is algebraic over a finite field and $X_k$ is geometrically reduced, both $A$ and $\mathcal A$ are finitely generated.
\end{corollary}
\begin{proof}
The first assertion is Corollary~\ref{marked:12}. For the second, torsion of $\Lambda|_Z$ may be tested on the reduced curve $Z_{\mathrm{red}}$ in positive characteristic, and there it holds because the field is algebraic over a finite field (Proposition~\ref{marked:13}). Since $X_k$ is geometrically reduced, $\mathcal A=B$ by Theorem~\ref{intro:criterion}.
\end{proof}

On a split regular semistable model with an origin, membership in $B$ reduces to finitely many order inequalities. Its fibre consists of a smooth genus-one curve or a polygon, called the core, with rational trees attached. A component in a tree corresponds to a disc on the minimal model, specified by a section and a congruence depth.

\begin{theorem}\label{intro:orders}
After completion and a finite extension of traits, write $R'$ for the resulting discrete valuation ring and $K'$ for its fraction field. Choose a dominating split regular semistable model with an origin and enough smooth rational points on its components. Let $n_+$ be the number of components on which the pullback of $L$ has positive degree. Form $B$ using the normalization of the product after extension to $R'$. For every $q>0$ and every $s\in J_{q,K'}$, membership of $s$ in $B_q$ is determined by at most
\[
 \binom{n_++m-1}{m}\le\binom{md+m-1}{m}
\]
order inequalities on a regular model of the genus-one curve. The same list works in all positive degrees, with bounds proportional to $q$. For a tuple of discs, the corresponding disc on the curve of sums has the sum of their centres as centre and the least of their depths as depth.
\end{theorem}

Theorem~\ref{disc:8} expresses the orders of a diagonal tensor in terms of its section on the curve of sums. These orders are invariant under permutation of the factors, so one inequality per multiset suffices by Corollary~\ref{disc:9}. Theorem~\ref{disc:12} identifies the resulting lattice with $B_q$. The degree-zero part of a split fibre also admits a concrete torsion test.

\begin{theorem}\label{intro:core}
Let $Y$ be obtained from a regular minimal model $Y_0$ with good or split polygonal reduction by blowing up smooth rational points of the special fibre. Assume sufficiently many smooth rational points lift on each component. Let $D$ be an integral line bundle of nonnegative special degrees and positive generic degree. If its core degree is positive, $2D$ is globally generated. Otherwise let $r$ be the least distance from the core to a positive-degree component. With $f:Y\to Y_0$ the contraction, write $D\simeq Q+f^*\Theta$, where $Q$ is a sum of sections through the positive components accounting for their degrees and $\Theta$ has multidegree zero on the minimal fibre $F_0$.

In this second case the section algebra of $D$ is finitely generated exactly when $\Theta|_{rF_0}$ is torsion. For order $h<\infty$, $2hD$ is globally generated. For infinite order the reduction of the section algebra needs a new generator in every positive degree.
\end{theorem}

Theorem~\ref{marked:16} and Corollary~\ref{marked:17} give this statement and the precise lifting rule. When the restriction of $n\Theta$ is trivial, a single residue equation on the attached trees describes the sections of $nD$ on the closed fibre that lift to $Y$.

\subsection{How much information determines the limit?}
The numerical invariants of the limit in finitely many degrees do not detect finite generation, even with the second grading of $A$ induced by the pole filtration.

\begin{corollary}\label{intro:indistinguishable}
For every $n$ there are two smoothings as in Theorem~\ref{th:introends}, one with a finitely generated limit and one without, with identical bigraded dimensions for the pole filtration and identical minimal numbers of generators in each section degree through $n$.
\end{corollary}
\begin{proof}
Choose $h>1$ with $5h>n$ and compare the examples of orders $h$ and $\infty$. Below degree $5h$ the bigraded dimensions of the finite-order case agree with those of the nontorsion case (Theorem~\ref{square:main}\textup{(ii)}). Their minimal numbers of generators in degree $q$ are given by one explicit formula for all $q<5h$ (Corollary~\ref{square:8}), so they agree through degree $n$.
\end{proof}

A finite thickening of the models we construct, of the product, its normalization and the curve of sums, does determine the limit, whereas no finite jet of the polarization on a fixed smoothing does. We retain the identification with the generic section ring, including the isomorphism of line bundles, and call this identification a marking. Agreement of the underlying unmarked polarized curves is a weaker requirement.

\begin{theorem}\label{intro:thickening}
For a fixed marking, the integral lattices are determined up to equality by the pullback of $P$ to a common regular model and their images in $B_q/t^cB_q$ in all degrees, for a common conductor exponent $c$. A single finite thickness of $X^m_R$, its normalization, $Y$ and a model dominating both, with their line bundles and comparison maps, determines the entire embedded algebra $A$.

In contrast, for each $b\ge1$ there are two polarizations on one nodal smoothing over $\mathbb C[[t]]$ that agree modulo $t^b$ and give isomorphic polarized generic curves, but have opposite answers to finite generation for $m=d=2$.
\end{theorem}

The first paragraph is part of Theorem~\ref{marked:main}, and Proposition~\ref{marked:18} gives the nodal example.

For the special algebra on the normalization one can also forget the marking. The resulting invariant uses a conductor in the special algebra, distinct from the power of $t$ used for descent.

\begin{proposition}\label{intro:unmarked}
Suppose $Y$ is a split regular model as in Theorem~\ref{intro:core} and the vertical correction in $P$ has integral coefficient at each component of positive $P$-degree. The complete integral closure $\mathcal C^*$ of $\mathcal C=B/tB$ is of finite type. For its conductor $I\coloneqq\{x\in\mathcal C^*:x\mathcal C^*\subseteq\mathcal C\}$, the graded pieces of $\mathcal C^*/I$ have bounded dimension. The triple
\[
 (\mathcal C^*,I,\mathcal C/I\subseteq\mathcal C^*/I)
\]
determines and is determined by the graded isomorphism class of $\mathcal C$, up to graded isomorphism of triples.
\end{proposition}

Proposition~\ref{marked:19} writes $\mathcal C^*$ as a product of section rings on the normalizations of the positive-degree components.

\subsection{Descent and decidability}
Descent to the original product simplifies in positive residue characteristic.

\begin{proposition}\label{intro:frobenius}
Suppose $\operatorname{char}k=p>0$. There is an integer $a\ge0$, independent of $q$, such that $b\in B_q$ satisfies $b^{p^a}\in\mathcal A_{qp^a}$ if and only if its values agree on each pair of geometric points of $(U_X)_k$ over the same geometric point of $(X^m_R)_k$, in the common fibre of $M^q$.
\end{proposition}

This is Proposition~\ref{marked:20}, which also gives the corresponding common-zero test. The descent condition alone can account for unbounded generator degrees. It can even encode the problem of recognizing roots of unity.

\begin{theorem}\label{intro:scalar}
Over $k[[t]]$ for any field $k$, there is a fixed model with polarizations indexed by $\xi\in k^\times$, with $m=2$, $d=3$ and fixed polarized normalization. The algebra $B$ is fixed and generated in degree one. In every positive degree,
\[
 \mathcal A_q=B_q\quad\text{if }\xi^q=1,\qquad
 \mathcal A_q=tB_q\quad\text{otherwise}.
\]
Finite generation holds exactly for roots of unity. In that case the order of $\xi$ is both the first degree satisfying the common-zero test and the least generating degree bound for each of $A$ and $\mathcal A$.
\end{theorem}

Theorem~\ref{scalar:main} gives the construction. For the cubic $y^2=x^3-x$ in characteristic zero, the models and polarizations have fixed finite charts whose coefficients require only field arithmetic in $\xi$ (Lemma~\ref{scalar:9}). 

\begin{theorem}\label{intro:decision}
For this family in characteristic zero, no always terminating uniform procedure using field arithmetic, equality and first-order queries over algebraically closed fields decides finite generation. In one fixed computable presentation of an algebraically closed field the codes of the scalars $\xi$ giving finite generation form a computably enumerable complete set under many-one reductions. As the computable presentation of the countable algebraically closed field of countably infinite transcendence degree varies, the Turing degrees of these sets are precisely the computably enumerable degrees.
\end{theorem}

The three assertions are Lemma~\ref{scalar:10}, Theorem~\ref{scalar:12} and Corollary~\ref{scalar:14}, respectively. For an algebraic number of degree at most $d_0$, the finite test $\xi^q=1$ for $1\le q\le2d_0^2$ suffices instead (Lemma~\ref{scalar:13}).

\subsection{Method of proof}
The main point of the pole calculation is that separate bounds in the tensor factors impose conditions on every partial tuple of marks. If a coordinate remains free, the sum still varies over the curve, so a nonzero section cannot improve the generic order. This gives a lower bound on the weight. When all coordinates are fixed, the section can vanish at their sum. After accounting for equal coordinates in the diagonal factors, we obtain a divisor of prescribed zeros on the curve of sums. At the smallest possible slope the residual degree is zero. A section at that slope exists exactly when a power of the residual bundle is trivial. In the four-point example the least slope is $13/5$, so this happens first in section degree five times the order, which explains the factor five in Theorem~\ref{th:introends}.

On a polygon the analogous minimum must be attained in every sum class. As a function of the integer lifts $(i_1,\ldots,i_m)$ of the component indices with fixed sum, the order of the comparison along $C_{i_1}\times\cdots\times C_{i_m}$ is a sum of convex piecewise-linear functions up to a constant. Their supporting lines have matching slopes precisely on the intervals between successive columns in Theorem~\ref{intro:polygon}. This gives minimizers for every integral sum.

For continuation over a general base we specialize all proposed generators along a single trait. Their products give the required lower rank bound. Schematic density gives the complementary upper bound by forcing the larger minors to vanish as sections. This distinction matters over nonreduced bases. For example, $\operatorname{diag}(1,\epsilon)$ over $k[\epsilon]/(\epsilon^2)$ has geometric rank one everywhere but nonzero determinant.

For an arbitrary smoothing the orders along the vertical divisors of the normalized product restrict to divisorial orders on the curve of sums. On a regular surface we can replace their upper bounds by the greatest relatively nef extension without changing any section lattice. The components on which this extension has degree zero account for the torsion test. Away from them a uniform cohomology bound supplies enough sections to test generation. The conductor confines the difference between extension and descent to a fixed thickening, but it places no bound on the first degree in which sufficiently many sections descend. The scalar example separates these two kinds of bounds.

\subsection{Relation to previous work}
The smooth comparison over $\mathbb C$ occurs in Burban and Klevtsov's study of the fractional quantum Hall effect on a torus \cite[\S3]{bk}. Their theta-function description concerns the full ordered vanishing space. We use the algebraic see-saw principle \cite[\S5]{av} and the Picard scheme \cite[\S\S4--5]{pic} to retain the line isomorphism and its powers over the ground field. On the singular side, the common point of the four branches in Theorem~\ref{th:introends} is Smyth's elliptic four-fold point \cite[Definition 2.1 and Proposition 2.5]{smyth}. Here we vary the smoothing while keeping its polarized closed fibre fixed.

Anderson's elliptic plane cubic examples \cite[Examples 5.9--5.10]{anderson} illustrate the difference between an attained and a missing boundary slope for the vanishing semigroup at one point. The missing endpoint in all positive degrees corresponds to a nontorsion degree-zero class. In the tensor problem several sums of marks can contribute simultaneously. We determine their multiplicities and the multiplication on the successive quotients, which is needed for the exact generator counts.

The greatest relatively nef divisor below a prescribed bound is a form of relative Zariski decomposition. Moriwaki treats this construction over a discrete valuation ring in \cite[\S6.1]{moriwaki}. For a relatively nef line bundle on a projective scheme over a Noetherian base, Ushiro locates the stable base locus on a closed subscheme supported on the exceptional locus \cite[Theorem 1.2]{ushiro}. In our setting the bounds initially occur on only some components. We identify a cycle on which torsion tests semiampleness and recover the marked section lattices, including the additional information needed for descent.

Stoltenberg-Hansen and Tucker studied the computational complexity of recognizing roots of unity in fields \cite[Theorem 3.4]{st}. Our use of large cyclotomic degrees follows this precedent. The gluing construction realizes the field-theoretic question as finite generation with a fixed normalized algebra. For the intersection question, Mondal proved finite generation on affine surfaces for maxima of projective semidegrees \cite[Corollary 6.9]{projective} and gave counterexamples for more general degree-like functions over $\mathbb C$ \cite[Question 2.1 and the ensuing examples]{intersection}. The distinction is strict positivity of the individual semidegrees. Our signed pair gives a negative answer in positive characteristic, while the strictly positive replacements are maxima rather than semidegrees.

\subsection{Conventions and organization}
We write $[P]$ for the divisor of a point and use additive notation for line bundles in intersection calculations. The section degree is $q$ and, when a filtration is present, its level is $l$.

Sections~\ref{sec:pole} and~\ref{sec:square} treat pole filtrations and prove Theorem~\ref{th:introends}. Sections~\ref{sec:poly} and~\ref{sec:cont} concern polygons and continuation. We compute orders on rational trees in Section~\ref{sec:disc} and prove Theorem~\ref{intro:criterion} in Section~\ref{sec:marked}. Section~\ref{sec:scalar} treats scalar descent, and Section~\ref{sec:cone} proves Theorem~\ref{th:introcone}.

\section{Pole filtrations and their realization}\label{sec:pole}

We compute the limit of the diagonal tensors for a filtration by pole order at finitely many points of an elliptic curve. Two kinds of conditions occur. Fixing some of the tensor coordinates at marked points gives a lower bound on the weight. Fixing all the coordinates gives vanishing conditions at the sums of the marked points. We also realize every such filtration by a polarized smoothing.

Let $k$ be an algebraically closed field of arbitrary characteristic, $R\coloneqq k[[t]]$ and $K\coloneqq k((t))$. Fix a smooth elliptic curve $(E,O)$ over $k$ and integers $m,d\ge1$. Choose distinct points $P_1,\ldots,P_r\in E(k)$ with positive integral capacities $a_1,\ldots,a_r$ such that $\sum_i a_i=md$. Set
\[
D\coloneqq\sum_i a_i[P_i],\qquad L_0\coloneqq\mathcal O_E(D),\qquad
T\coloneqq L_0(-d(m-1)[O]).
\]
In degree $q\ge1$ we regard $V_q^0\coloneqq H^0(E,L_0^q)$ as a space of rational functions. We filter it by the largest pole order at the marks, subject to the individual bounds $qa_i$. Thus for $b\in\mathbb Z$ we put
\[
F_bV_q^0\coloneqq
\begin{cases}
H^0\bigl(E,\mathcal O_E(\sum_i\min\{b,qa_i\}[P_i])\bigr)& b\ge0,\\
0&b<0.
\end{cases}
\]
The corresponding lattices are
\[
\mathcal V_q\coloneqq\sum_{b=0}^{q\max_i a_i}t^b(F_bV_q^0\otimes_k R)
\subset V_q^0\otimes_k K,\qquad \mathcal V_0\coloneqq R.
\]
By subadditivity of pole orders under multiplication, $\mathcal V\coloneqq\bigoplus_{q\ge0}\mathcal V_q$ is a graded $R$-algebra.

In the \emph{ordered} tensor product $(V_q^0\otimes_k K)^{\otimes_K m}$, let $J_{q,K}$ be the space of sections vanishing to order at least $qd$ along each pair diagonal in $E_K^m$. We multiply tensors in corresponding slots and set
\[
\mathcal A_q\coloneqq J_{q,K}\cap\mathcal V_q^{\otimes_R m},\qquad
\mathcal A\coloneqq R\oplus\bigoplus_{q>0}\mathcal A_q,\qquad
A\coloneqq\mathcal A/t\mathcal A.
\]
Thus we first take the saturated lattice with the prescribed generic span and then reduce it. This differs in definition from imposing diagonal conditions afresh on the singular fibre.

For a tuple of marked points, let $\nu_i$ count the occurrences of $P_i$. For each $\nu\in\mathbb Z_{\ge0}^r$ write
\[
|\nu|\coloneqq\sum_i\nu_i,\qquad
c_\nu\coloneqq\sum_i a_i\nu_i-d\sum_i\binom{\nu_i}{2},\qquad
S_\nu\coloneqq\sum_i\nu_iP_i\in E(k).
\]
The correction to the sum of the capacities counts pairs of equal entries. For partial tuples we need only the largest value of $c_\nu$. For full tuples we take the maximum separately at each sum in $\Sigma\coloneqq\{S_\nu:|\nu|=m\}$. Write
\[
c\coloneqq\max_{|\nu|<m}c_\nu,\qquad
b_P\coloneqq\max_{\substack{|\nu|=m\\S_\nu=P}}c_\nu\quad(P\in\Sigma),\qquad
M\coloneqq\max_{P\in\Sigma}b_P.
\]
With $y_+\coloneqq\max\{y,0\}$, define
\begin{equation}\label{eq:pole:slope}
\begin{aligned}
D_{q,l}&\coloneqq\sum_{P\in\Sigma}(qb_P-l)_+[P],&
\delta(x)&\coloneqq d-\sum_{P\in\Sigma}(b_P-x)_+,\\
\lambda&\coloneqq\min\{x\in[c,M]:\delta(x)\ge0\}=v/u,&
B_{\lambda}&\coloneqq T^u(-D_{u,v}),
\end{aligned}
\end{equation}
where $v/u$ is in lowest terms with $u>0$. We prove below that $c<M$ and that $\lambda$ is rational. By construction, $T^q(-D_{q,l})$ has degree $q\delta(l/q)$.

\begin{theorem}\label{pole:main}
The following statements hold for all the above data, allowing distinct multiplicity vectors to have the same sum.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are identifications $J_{q,K}\simeq H^0(E,T^q)\otimes_k K$ compatible with multiplication. Under these identifications, $\mathcal A_q$ consists of the series whose coefficient of $t^l$ belongs to
\begin{equation}\label{pole:eq1}
W_{q,l}\coloneqq\begin{cases}
0&l<qc,\\
H^0(E,T^q(-D_{q,l}))&l\ge qc.
\end{cases}
\end{equation}
For $q>0$ the reduction has the weight decomposition
\[
A_q=\bigoplus_l A_{q,l},\qquad A_{q,l}=W_{q,l}/W_{q,l-1},\qquad
\dim_k A_q=qd.
\]
To multiply classes, multiply their representatives as sections of powers of $T$ and take the class in the sum of their bidegrees. In degree zero there is just $k$ in weight zero.

\item The algebra $A$ is finitely generated over $k$ if and only if $\mathcal A$ is finitely generated over $R$. The criterion is that $\deg B_{\lambda}>0$ or that $B_{\lambda}$ be torsion in $\operatorname{Pic}^0(E)$. In fact $\deg B_{\lambda}=0$ for every choice of the data, so only the torsion alternative occurs. If $h\coloneqq\operatorname{ord}(B_{\lambda})<\infty$, the first nonzero piece of $A$ of slope $l/q=\lambda$ occurs in degree $uh$. Neither algebra can then be generated in degrees less than $uh$. For fixed $m,d$, on any collection of finitely generated examples, the generator degrees are uniformly bounded exactly when the orders of $B_{\lambda}$ are bounded. Bounded orders also give uniform bounds on the degrees of the relations in suitable presentations.

\item There is a flat projective family $X$ over $R$ with a relatively ample line bundle $L$ and generic pair $(E,L_0)_K$ whose section algebra is $\mathcal V$, compatibly with arbitrary base change. The polarized closed fibre depends only on the capacities $a_i$ over $k$. It is reduced and connected of arithmetic genus one, with trivial dualizing line bundle.
\end{enumerate}
For another model the calculation applies provided the identification of the generic section rings carries its section lattices to the specified $\mathcal V_q$.
\end{theorem}

We use the following facts about line bundles on $E$, also after extension of scalars. A nonzero regular differential has a divisor of degree zero and hence no zeros. Riemann--Roch and duality for smooth projective curves (Hartshorne~\cite{hart}, IV, Theorem~1.3 and III, \S7) therefore give
\[
h^0(N)-h^0(N^{-1})=\deg N,\qquad h^1(N)=h^0(N^{-1})
\]
for every line bundle $N$ on $E$. A line bundle of negative degree has no nonzero section, and one of degree zero has a nonzero section precisely when it is trivial. We use the group law for which $P\mapsto\mathcal O_E([P]-[O])$ identifies $E$ with $\operatorname{Pic}^0(E)$. Indeed, after tensoring a degree-zero line bundle with $\mathcal O_E([O])$, we obtain a line bundle of degree one with a unique effective representative. In particular, two divisors of the same degree supported at rational points are linearly equivalent exactly when their sums in the group law agree.

\subsection{The comparison and the filtration}\label{pole:sub1}

We identify the diagonal tensors with sections pulled back under addition. To compute the induced filtration on these sections, we first measure the weight of an arbitrary tensor by its pole orders along products of marked points and free factors.

\begin{lemma}\label{pole:1}
Let $\sigma:E^m\to E$ be addition and let $G\coloneqq\sum_{i<j}\Delta_{ij}$ be the sum of the pair diagonals. There is an isomorphism over $k$
\begin{equation}\label{eq:pole:comparison}
\sigma^*T\simeq L_0^{\boxtimes m}(-dG).
\end{equation}
Fix such an isomorphism. Pullback followed by its $q$th power and the inclusion into $(L_0^q)^{\boxtimes m}$ induces injections
\[
\iota_q:H^0(E,T^q)\hookrightarrow(V_q^0)^{\otimes m}
\]
compatible with products. Their images after extension to $K$ are $J_{q,K}$.
\end{lemma}

\begin{proof}
Vary one coordinate and fix the others at points $Q_j$ with sum $Q$. Up to a constant one-dimensional factor, the right side of \eqref{eq:pole:comparison} restricts to $L_0(-d\sum_j[Q_j])$. Indeed, a diagonal involving two fixed coordinates contributes a constant line even when those coordinates agree, since the map to the corresponding pair of factors is constant. The restricted line bundle has degree $d$ and divisor sum $\sum_i a_iP_i-dQ$. On the left we obtain the pullback of $T$ by translation by $Q$. In a divisor for $T$ each point translates by $-Q$, so the degree and sum are the same as on the right. Hence the ratio of the two line bundles is trivial on every coordinate fibre.

For a proper flat morphism of Noetherian schemes with integral base, the direct image of a vector bundle with constant fibre $h^0$ is locally free and has the prescribed spaces of sections as fibres (Milne~\cite{av}, Theorem~4.2(a),(d) and the proof of Theorem~5.1). Apply this to the projection $E\times E^{m-1}\to E^{m-1}$ and the ratio line bundle. The fibre calculation gives $h^0=1$ over every residue field. In fact we may make the calculation over its algebraic closure, since flat field extension preserves $h^0$, and a degree-zero line bundle with a nonzero section is already trivial over the residue field. The evaluation map from the pullback of the direct image to the ratio is an isomorphism on every fibre, hence an isomorphism of line bundles. The line bundle on the base is the restriction of the ratio at $O$ in the omitted coordinate. It is therefore trivial on the fibres in each remaining coordinate. Repeating the descent to $\operatorname{Spec}k$ proves \eqref{eq:pole:comparison}.

The map $(x_1,\ldots,x_m)\mapsto(\sum_j x_j,x_2,\ldots,x_m)$ is an automorphism. In these coordinates $\sigma$ is a projection, so $\sigma_*\mathcal O_{E^m}=\mathcal O_E$ because $E^{m-1}$ has only constant functions. Thus pullback identifies the sections of $T^q$ with all sections of $\sigma^*T^q$. Global sections of an exterior product are the tensor product of the spaces of sections, as one sees by projecting away one factor at a time. Here sections on a factor commute with extension by a $k$-algebra, since tensoring the equalizer for a finite affine cover over $k$ preserves exactness. This also proves the field base change used above.

At any point the diagonals through it are distinct locally principal prime divisors. Their local equations are pairwise nonassociate prime elements. A function divisible by the $qd$th power of each equation is therefore divisible by the product of those powers. The simultaneous vanishing conditions are exactly the twist by $-qdG$. Taking powers of the single isomorphism \eqref{eq:pole:comparison} now gives the required images and product compatibility in the ordered tensor spaces, without passing to invariants.
\end{proof}

\begin{lemma}\label{pole:2}
For $q>0$ give $(V_q^0)^{\otimes m}$ the tensor product filtration
\[
U_l\coloneqq\sum_{\sum_j b_j\le l}\bigotimes_j F_{b_j}V_q^0.
\]
For any subset $I\subseteq\{1,\ldots,m\}$ let $Z\subseteq E^m$ be the stratum obtained by fixing $x_j=P_{i(j)}$ for $j\in I$ and leaving all other coordinates free. At the generic point of $Z$ denote its ideal by $\mathfrak n$ and use a local parameter $z_j$ at $P_{i(j)}$ in slot $j$. For a nonzero tensor $f$, viewed as a rational function, put
\begin{equation}\label{eq:pole:order}
p_Z(f)\coloneqq\sum_{j\in I}qa_{i(j)}-
\operatorname{ord}_{\mathfrak n}\left(f\prod_{j\in I}z_j^{qa_{i(j)}}\right),
\end{equation}
where the order is the largest exponent of a power of $\mathfrak n$ containing the regular numerator. For $I=\varnothing$ put $p_{E^m}(f)\coloneqq0$. Then
\[
\min\{l:f\in U_l\}=\max_Z p_Z(f).
\]
\end{lemma}

\begin{proof}
Over the generic point of the product of the free factors, the fixed coordinates specify a rational point of a product of smooth curves. The completed local ring there is the power series ring in the $z_j$ over the function field of the free factors. Thus the order in \eqref{eq:pole:order} is the least total degree of a nonzero term and is unchanged by units in the choice of denominators. For a simple tensor of factors in $F_{b_j}V_q^0$, the cleared factor in slot $j\in I$ has order at least $qa_{i(j)}-b_j$. Consequently $p_Z(f)\le l$ for any nonzero $f\in U_l$, since a lower bound on the order of the numerator persists under addition.

For the reverse inequality we must rule out cancellation of all terms that detect the largest weight. Choose splittings over $k$ so that
\[
F_bV_q^0=\bigoplus_{0\le a\le b}\mathcal G_a,\qquad \mathcal G_0=k.
\]
For $b>0$ the map recording the Laurent coefficients of order $-b$ at all marks has kernel $F_{b-1}V_q^0$ on $F_bV_q^0$, so it is injective on $\mathcal G_b$. Choose a nonzero component of $f$ in $\bigotimes_j \mathcal G_{b_j}$ for which the total weight $l_*\coloneqq\sum_j b_j$ is maximal. By the splitting, $l_*$ is the least index with $f\in U_{l_*}$. If $l_*=0$, the empty subset suffices.

For $l_*>0$ fix precisely the slots $j$ with $b_j>0$. The tensor product of the injective coefficient maps in these slots is injective, since the other factors are constants. For some choice of marks, the selected component therefore has a nonzero coefficient of $\prod_{j\in I}z_j^{-b_j}$. Another component indexed by $(b'_j)$ could contribute to this monomial only if $b'_j\ge b_j$ in every fixed slot. The bound $\sum_j b'_j\le l_*$ forces equality in each such slot and zero weights elsewhere. Thus this coefficient is nonzero in $f$ itself. After clearing denominators its term has total degree $\sum_{j\in I}qa_{i(j)}-l_*$, whence $p_Z(f)\ge l_*$.
\end{proof}

\begin{lemma}\label{pole:3}
For $q>0$ one has $\iota_q^{-1}U_l=W_{q,l}$ as in \eqref{pole:eq1}. The series description, associated graded multiplication and dimension formula of Theorem~\ref{pole:main}\textup{(i)} hold.
\end{lemma}

\begin{proof}
Let $0\ne s\in H^0(E,T^q)$ and let $\nu$ count the marks fixed on $Z$. In the regular frames obtained by clearing the denominators in \eqref{eq:pole:order}, the numerator of $\iota_q(s)$ is $\sigma^*s$ times the $qd$th powers of the diagonal equations, up to a unit. At the generic point of $Z$ only pairs fixed at the same mark contribute to the order. Using the same parameter at that mark in both slots, we obtain a nonzero difference of parameters as the initial form of each equation. Their product is nonzero in the polynomial associated graded ring, also in characteristic two.

If a coordinate is free, $\sigma|_Z$ is dominant, so $\sigma^*s$ has order zero at the generic point of $Z$. At a full tuple a parameter at $S_\nu$ pulls back to order one, since varying just one coordinate induces a translation. Orders add in the regular local ring by the same initial-form argument. We obtain
\begin{equation}\label{eq:pole:partial}
p_Z(\iota_q(s))=qc_\nu-
\begin{cases}
0&|\nu|<m,\\
\operatorname{ord}_{S_\nu}(s)&|\nu|=m.
\end{cases}
\end{equation}
By Lemma~\ref{pole:2}, the partial tuples in \eqref{eq:pole:partial} impose $l\ge qc$. The full tuples with sum $P$ require $\operatorname{ord}_P(s)\ge qc_\nu-l$ for each such $\nu$. These are lower bounds on a single order, so we take their maximum, not their sum. This proves \eqref{pole:eq1}. Moreover, for the $i$th coordinate vector $\mathbf e_i$ we have
\[
c_{\nu+\mathbf e_i}-c_\nu=a_i-d\nu_i,\qquad
\sum_i(a_i-d\nu_i)=d(m-|\nu|)>0\quad(|\nu|<m).
\]
Every partial tuple thus admits an extension of strictly larger value. In particular $c$ is attained at size $m-1$ and $M>c$.

Choose a basis of $V_q^0$ adapted to $F_\bullet$. For each basis vector $e$ of weight $b$ the corresponding lattice basis vector is $t^b e$. In the tensor product basis the exponents add, so a Laurent series in the generic tensor space belongs to the tensor lattice precisely when its $t^l$ coefficient lies in $U_l$ for every $l$. Since $\iota_q$ is defined over $k$, the coefficient condition on $\mathcal A_q$ is precisely membership in $W_{q,l}$. For $t\mathcal A_q$ the condition at $l$ is membership in $W_{q,l-1}$. Reduction therefore gives the direct sum in the theorem. It is finite because $W_{q,l}=H^0(E,T^q)$ for $l\ge qM$, and telescoping the dimensions gives $h^0(E,T^q)=qd$.

The quotient $\mathcal V_q^{\otimes_R m}/\mathcal A_q$ embeds in the generic tensor space modulo $J_{q,K}$. It is torsion-free and hence free over the discrete valuation ring $R$. Thus reduction embeds $A_q$ in the reduced tensor lattice. The intersection is also the unique saturated submodule with this generic span, since every element of the intersection has a nonzero multiple in any submodule with that span. Under the embedding on reduction, the class of $t^l s$ maps to the initial class of $\iota_q(s)$ in $U_l/U_{l-1}$. By the adapted basis this last space is the direct sum of tensor products of the individual graded pieces of total weight $l$.

For multiplication, subadditivity of the positive part gives
\[
D_{q,l}+D_{q',l'}\ge D_{q+q',l+l'}.
\]
Equality holds when the two slopes lie in a common closed interval with no $b_P$ in its interior. The lower bounds $qc$ and $q'c$ add as well. Thus multiplication of sections respects the filtration, and decreasing either weight by one puts the product in the preceding filtration space. This proves the quotient rule for multiplication. Even two nonzero classes can have product zero in that quotient.
\end{proof}

\subsection{The least slope and bounds on generation}\label{pole:sub2}

We determine the infimum of the slopes $l/q$ for which $A_{q,l}\ne0$ and $q>0$. At the infimum the residual line bundle in \eqref{pole:eq1} has degree zero. Finite generation depends on whether a positive power of this line bundle has a nonzero section.

\begin{lemma}\label{pole:4}
In the notation of \eqref{eq:pole:slope},
\[
\delta(c)\le0,\qquad c\le\lambda<M,\qquad \delta(\lambda)=0,\qquad u\le|\Sigma|.
\]
If $\lambda=c$, then $B_{\lambda}$ is trivial. In general the infimum of the slopes of nonzero pieces of $A$ in positive degree is $\lambda$. It is attained if and only if $B_{\lambda}$ is torsion, in which case the first degree attaining it is $u\operatorname{ord}(B_{\lambda})$.
\end{lemma}

\begin{proof}
Choose $\nu$ with $|\nu|=m-1$ and $c_\nu=c$, as in the proof of Lemma~\ref{pole:3}. The points $S_\nu+P_i$ are distinct by cancellation in $E(k)$, and extending the tuple by $P_i$ gives $b_{S_\nu+P_i}\ge c+a_i-d\nu_i$. Hence
\[
\sum_{P\in\Sigma}(b_P-c)_+
\ge\sum_i(a_i-d\nu_i)_+
\ge\sum_i(a_i-d\nu_i)=d.
\]
Thus $\delta(c)\le0$. On $[c,M]$ the function $\delta$ is continuous, piecewise linear and strictly increasing, since even a single term with $b_P=M$ contributes a strict increase. As $\delta(M)=d>0$, the minimum in \eqref{eq:pole:slope} is the unique zero of $\delta$ in this interval. For the nonempty set $I_*\coloneqq\{P\in\Sigma:b_P>\lambda\}$ we have
\[
|I_*|\lambda=\sum_{P\in I_*} b_P-d.
\]
In particular $\lambda$ is rational with denominator $u\le|I_*|\le|\Sigma|$, and $\deg B_{\lambda}=u\delta(\lambda)=0$.

If $\lambda=c$, both inequalities in the first display are equalities. Thus every $a_i-d\nu_i$ is nonnegative, the coefficient of $[S_\nu+P_i]$ in $D_{1,c}$ is exactly $a_i-d\nu_i$, and all other coefficients vanish. The sum of this divisor in $E(k)$ is
\[
\sum_i(a_i-d\nu_i)(S_\nu+P_i)
=dS_\nu+\sum_i a_iP_i-dS_\nu=\sum_i a_iP_i.
\]
This is the divisor sum for $T$. Since $u=1$ and both degrees are $d$, the bundle $B_{\lambda}=T(-D_{1,c})$ is trivial.

For $l\ge qc$ the residual degree is $q\delta(l/q)$. Thus $W_{q,l}=0$ below the ray $l=q\lambda$, either by the cutoff in \eqref{pole:eq1} or by negative degree. The positive integral points on the ray are $(ju,jv)$ for $j\ge1$. There $D_{ju,jv}=jD_{u,v}$ and the preceding weight space vanishes, so
\[
A_{ju,jv}=H^0(E,B_{\lambda}^j).
\]
These spaces are nonzero precisely for the powers with $B_{\lambda}^j$ trivial. If $B_{\lambda}$ is nontorsion, put $l_q\coloneqq\lfloor q\lambda\rfloor+1$. Then $l_q\le qM$ and $q\delta(l_q/q)>0$, whereas $W_{q,l_q-1}=0$ even when the preceding weight lies on the ray. Thus $A_{q,l_q}\ne0$ and $l_q/q\to\lambda$, proving the infimum assertion also in this case.
\end{proof}

\begin{lemma}\label{pole:5}
If $B_{\lambda}$ is nontorsion, neither $A$ nor $\mathcal A$ is finitely generated. If $B_{\lambda}$ has finite order $h$, each algebra requires generators of degree at least $uh$ and is generated through degree
\begin{equation}\label{pole:eq2}
3\max\{uh+2,4\}-1.
\end{equation}
Here degree means the section degree $q$, not the weight $l$.
\end{lemma}

\begin{proof}
We may replace a finite generating set of $A$ by the finite set of its bihomogeneous components. The slope of a nonzero monomial of positive degree is the average of the slopes of its positive-degree factors, weighted by their degrees. Thus a finite set of generators must attain the infimum of the slopes. Moreover, a product on the least ray can have only positive-degree factors on that ray, apart from scalars. By Lemma~\ref{pole:4}, this proves necessity and the lower bound for $A$.

Suppose now that $B_{\lambda}$ has order $h$. Subdivide $[\lambda,M]$ at the distinct $b_P$ in its interior, and consider the closed cones in the $(q,l)$-plane corresponding to the resulting intervals of slopes. On each cone every $qb_P-l$ has a fixed weak sign. Hence $D_{q,l}$ is additive there, and for integral points $z=(q,l)$ of the cone the line bundles
\[
N_z\coloneqq T^q(-D_{q,l}),\qquad N_{0,0}\coloneqq\mathcal O_E
\]
have nonnegative degree and satisfy $N_{z+z'}=N_z\otimes N_{z'}$ within the cone.

Choose an integral vector on each bounding ray. On the ray of slope $\lambda$ take $(uh,vh)$, whose line bundle is trivial. Every other ray has integral slope $b$ with $\deg N_{1,b}>0$. Take $(1,b)$ if this degree is at least two and $(2,2b)$ otherwise. Except on the least ray, the chosen vectors therefore have first coordinate at most two and line bundle of degree at least two.

Let $e_1,e_2$ be the chosen vectors for one cone. Subtracting the integer parts of the coefficients in the real expansion of $z$ in this basis gives
\[
z=w+n_1e_1+n_2e_2,\qquad n_1,n_2\in\mathbb Z_{\ge0},\qquad
w\in\bigl([0,1)e_1+[0,1)e_2\bigr)\cap\mathbb Z^2.
\]
If $n_i\ge3$, put $F\coloneqq N_{z-e_i}$. We claim that products of sections of $N_{e_i}$ and $F$ span $H^0(E,N_z)$. If $N_{e_i}$ is trivial, multiplication by any nonzero section of $N_{e_i}$ identifies $H^0(E,F)$ with $H^0(E,N_z)$. Otherwise $\deg N_{e_i}\ge2$, and $\deg F\ge2\deg N_{e_i}$ because at least two copies of $e_i$ remain in $z-e_i$.

In the latter case, $N_{e_i}$ is base point free since $h^0(N_{e_i}(-[P]))=h^0(N_{e_i})-1$ at every point $P$. Take a nonzero section and a second section avoiding all its zeros. Such a choice is possible over the infinite field $k$, since each zero excludes a proper linear subspace. The evaluation map of this pencil has kernel $N_{e_i}^{-1}$ by determinants. Tensoring by $F$ gives
\[
0\longrightarrow FN_{e_i}^{-1}\longrightarrow F^{\oplus2}\longrightarrow FN_{e_i}\longrightarrow0.
\]
Since $\deg(FN_{e_i}^{-1})>0$, the first term has vanishing $H^1$. This proves the claim. In both cases, after projection to $A_z$ the multiplication map factors through $A_{e_i}\otimes_k A_{z-e_i}$ by Lemma~\ref{pole:3}. The induced products therefore span $A_z$ even if some products vanish in the quotient.

Induction on $q$ reduces generation to points with $n_1,n_2\le2$. Their first coordinates are strictly less than three times the sum of the first coordinates of $e_1,e_2$. This sum is at most $uh+2$ for the cone adjoining the least ray and at most four for every other cone. This proves \eqref{pole:eq2}, since there are no nonzero pieces below slope $\lambda$ or above slope $M$.

Generation over $R$ implies generation after reduction. Conversely, lift a finite homogeneous generating set of $A$ to homogeneous elements of $\mathcal A$. In each degree the quotient of $\mathcal A_q$ by the $R$-span of monomials in the lifts is finite over $R$ and zero modulo $t$, hence zero by Nakayama's lemma. This transfers both bounds and the finite generation criterion to $\mathcal A$.
\end{proof}

\begin{lemma}\label{pole:6}
Fix $m,d$. On any collection of the above data with $h\le h_{\max}<\infty$, both algebras admit presentations over their respective base rings with uniformly bounded generator and relation degrees, independently of the characteristic. Unbounded finite orders preclude a uniform bound on generator degrees.
\end{lemma}

\begin{proof}
There are only finitely many lists of capacities and partitions of the full multiplicity vectors according to equality of their sums. More explicitly,
\[
r\le md,\qquad u\le|\Sigma|\le\binom{md+m-1}{m}.
\]
Thus \eqref{pole:eq2} gives a common generator bound $g$, while the lower bound $uh\ge h$ proves the assertion for unbounded orders. Present $A$ by a polynomial ring with one variable of degree $j$ for each member of a basis of $A_j$, for $1\le j\le g$. There are $jd$ variables of degree $j$, and the Hilbert function of the quotient is $1,d,2d,3d,\ldots$.

We bound the relation degrees using only these numerical data. Fix a monomial order refining the positive weighted degree. In each degree, row reduction of the homogeneous relations shows that the monomials outside the initial ideal are as numerous as the dimension of the quotient in that degree. Indeed, a multiple of a leading monomial is itself the leading monomial of the corresponding multiple of the relation.

Only finitely many monomial ideals have these counts. Otherwise choose a sequence of distinct such ideals. There are finitely many monomials in each degree, so by successive extraction and passage to a diagonal subsequence we may assume that membership stabilizes in every fixed degree. Eventual membership defines a monomial ideal with the same counts, since membership is preserved by multiplication by any fixed monomial. This ideal has finitely many minimal monomial generators. In fact, from an infinite sequence of distinct minimal exponent vectors one could extract an infinite coordinatewise nondecreasing subsequence by taking a nondecreasing subsequence of natural numbers in each coordinate in turn. Two vectors in that subsequence would contradict minimality. Every monomial in the ideal is divisible by a minimal one, so all sufficiently late ideals contain the limiting ideal. Equality of the counts then forces equality of the ideals, a contradiction. The argument also applies if the limiting ideal is zero.

Take the largest degree of a minimal monomial generator over this finite list, using zero for the empty generating set. Each minimal generator of the initial ideal is the leading monomial of some homogeneous relation. These relations generate the kernel, since successive subtraction of monomial multiples cancels the leading term and strictly decreases it within a finite set in each degree.

Over $R$ use lifts of the same bases. The resulting presentation is surjective by Lemma~\ref{pole:5}. Each $\mathcal A_j$ is free, so reduction of the kernel in each degree is exactly the kernel of the reduced presentation. Lift the bounded relations to homogeneous elements of the kernel over $R$. In each degree Nakayama's lemma applied to the quotient of the kernel by their ideal proves that they generate.
\end{proof}

\subsection{Realization of every pole filtration}\label{pole:sub3}

We construct the smoothing as the relative Proj of $\mathcal V$. Its closed fibre is a union of rational branches with a common point. The gluing at that point comes from the single linear relation among the simple-pole coefficients on $E$.

\begin{lemma}\label{pole:7}
For every choice of the data in Theorem~\ref{pole:main}, the reduction $C\coloneqq\mathcal V/t\mathcal V$ has componentwise multiplication and graded pieces
\begin{equation}\label{pole:eq3}
C_q=\left\{(p_i(u_i))_{i=1}^r:\quad
\begin{gathered}
p_i\in k[u_i],\quad \deg p_i\le qa_i,\\
p_i(0)\text{ all equal},\quad \sum_i p_i'(0)=0
\end{gathered}\right\}\qquad(q\ge0).
\end{equation}
If $r\ge3$, both $C$ and $\mathcal V$ are generated in degree one. For every $r$ they are generated through degree four, and their third and fourth Veronese rings are generated in their respective first degrees.
\end{lemma}

\begin{proof}
The adapted bases in Lemma~\ref{pole:3} identify $C_q$ for $q>0$ with $\bigoplus_b F_bV_q^0/F_{b-1}V_q^0$. Weight zero consists of the common constants. At weight one, Riemann--Roch gives a hyperplane of dimension $r-1$ in the space of leading coefficients at the $r$ marks. This hyperplane contains no coordinate axis, since a function with just one possible simple pole at $P_i$ belongs to $H^0(E,\mathcal O_E([P_i]))=k$. Every coefficient of a defining linear form is therefore nonzero. By rescaling the local parameters we may make this form the sum of the coordinates. The same parameters work for all $q>0$, since the divisor at weight one is independent of $q$.

For $b\ge2$ the divisor at weight $b-1$ has positive degree. The dimension increase at $b$ is then exactly the number of indices with $qa_i\ge b$, so the injective map recording the coefficients of order $-b$ is onto those coordinates. Sending each coefficient in slot $i$ to the corresponding multiple of $u_i^b$ gives \eqref{pole:eq3}, with $C_0=k$ diagonally. Indeed, the coefficient at the sum of two pole bounds is the product of the two leading coefficients, with a missing coefficient interpreted as zero. The weight is the total polynomial degree on the normalized branches.

Let $p\in C_1$ be the tuple with value $1$ on every branch. Multiplication by $p$ raises the section degree by one without changing the polynomials. Thus the constant and linear terms in every positive degree come from degree one. It remains to produce tuples supported on a single branch $i$ with value $u_i^b$, where $2\le b\le qa_i$. We call these the isolated monomials on branch $i$.

Suppose $r\ge3$ and choose distinct branches $j,k$ different from $i$. The linear tuple with entries $u_i,-u_j$ on $i,j$ and zero elsewhere belongs to $C_1$, as does the analogous tuple on $i,k$. Their product is the isolated square on $i$ in degree two. If $a_i=1$, repeated multiplication by the first linear tuple gives every isolated exponent $b$ in degree $b$. If $a_i\ge2$, the isolated exponents $2,\ldots,a_i$ already occur in degree one. For $b>a_i$ write $b=na_i+s$ with $0\le s<a_i$. Multiply $n$ copies of the isolated top power $u_i^{a_i}$ and, if $s\ge2$, one isolated power $u_i^s$. For $s=1$ use instead the linear tuple on $i,j$ as the extra factor. The resulting degree is $\lceil b/a_i\rceil\le q$, and powers of $p$ raise it to $q$.

For any number of branches, consider an isolated monomial in degree $q\ge5$. If $b\le(q-1)a_i$ it comes from degree $q-1$ by multiplication by $p$. Otherwise split off the isolated factor $u_i^{3a_i}$ in degree three. The remaining exponent satisfies
\[
2\le(q-4)a_i+1\le b-3a_i\le(q-3)a_i,
\]
so the remaining factor occurs in degree $q-3$. This proves generation through degree four without using linear tuples supported on two branches.

For the Veronese of index $e=3$ or $4$ put $\alpha_i\coloneqq ea_i\ge3$. Every $2\le b\le j\alpha_i$ is a sum of at most $j$ integers in $[2,\alpha_i]$. Indeed, take as many summands $\alpha_i$ as possible and the remainder, replacing $\alpha_i+1$ by $(\alpha_i-1)+2$ if the remainder is one. Each summand gives an isolated factor of degree $e$. Multiplication by powers of $p^e$ supplies any missing degree, also for the constant and linear terms. All generation assertions lift from $C$ to $\mathcal V$ by degreewise Nakayama as in Lemma~\ref{pole:5}.
\end{proof}

\begin{lemma}\label{pole:8}
For the algebra of Lemma~\ref{pole:7}, the scheme $X\coloneqq\operatorname{Proj}_R\mathcal V$ is projective and flat over $R$. The sheaf $L\coloneqq\mathcal O_X(1)$ is invertible and relatively ample. The generic pair is $(E,L_0)_K$, compatibly with the natural section maps.
\end{lemma}

\begin{proof}
For either $e=3$ or $e=4$, the opens $D_+(s)$ for $s\in\mathcal V_e$ cover $X$. Indeed, a homogeneous prime containing $\mathcal V_e$ contains $\mathcal V_{ne}$ for every $n\ge1$ by Lemma~\ref{pole:7}, hence every positive-degree element by taking powers. The degree-zero localization on each such open agrees with that of the Veronese, since the numerator of a degree-zero fraction with denominator $s^n$ has degree $ne$. These identifications glue, so $X$ is also the Proj of either Veronese and is projective by its presentation in degree one.

At any point choose sections of degrees three and four that are both nonvanishing there. On their common open the quotient of the latter by the former is a homogeneous unit of degree one in the graded localization. Its powers trivialize all the twists compatibly, so $L$ is invertible and $L^j\simeq\mathcal O_X(j)$. In particular $L^3$ is relatively very ample. On every chart the coordinate ring is torsion-free over $R$, since localization preserves injectivity of multiplication by $t$ on $\mathcal V$ and the degree-zero part is a submodule. This proves flatness over the discrete valuation ring. Localization and passage to the degree-zero part commute with passage to either fibre.

After inverting $t$, the algebra is the full section ring of $L_0$ over $K$. The bundle $L_0^3$ has degree at least three and is very ample. Indeed, on $E/k$ every subscheme of length two is a divisor, and it imposes two independent conditions because the residual degree is positive. Thus the complete system separates points and tangent directions, the closed immersion criterion of Hartshorne~\cite{hart}, II, Proposition~7.3, for a projective variety over an algebraically closed field. The immersion persists over $K$ (equivalently one may check it over an algebraic closure of $K$ and descend). Since the third Veronese is generated in its first degree, it is the homogeneous coordinate ring of this embedding. The polynomial map from the symmetric algebra of the degree-three sections is onto and its kernel consists exactly of the equations vanishing on the curve. The local quotients of degree-four by degree-three sections used above are frames of $L_0$ wherever both sections are nonzero. They identify the twist with $L_0$ and the section maps with the natural ones in every degree.
\end{proof}

\begin{lemma}\label{pole:9}
Let $Y\coloneqq\operatorname{Proj}C$ for the ring in \eqref{pole:eq3} and let $L_Y\coloneqq L|_Y$. The normalization and the pullback of the polarization are
\[
\pi:\coprod_i\mathbb P^1_i\longrightarrow Y,\qquad
\pi^*L_Y|_{\mathbb P^1_i}\simeq\mathcal O_{\mathbb P^1_i}(a_i).
\]
The only gluing is at the origins, by the two jet conditions in \eqref{pole:eq3}. The curve $Y$ is reduced and connected of arithmetic genus one. The natural maps $C_q\to H^0(Y,L_Y^q)$ are isomorphisms for $q\ge0$, and $H^1(Y,L_Y^q)=0$ for $q>0$.
\end{lemma}

\begin{proof}
Homogenize the polynomial on the $i$th branch to degree $qa_i$ on $\mathbb P^1_i$. This embeds $C$ in the product $\widetilde C$ of the full section rings of the $\mathcal O_{\mathbb P^1_i}(a_i)$, with $\widetilde C_0=k^r$. In each degree the quotient $\widetilde C/C$ is measured by the differences of the constants and the sum of the first derivatives. In positive degrees all these discrepancies can be prescribed. Multiplication by the constant tuple $p\in C_1$ identifies the discrepancy spaces in successive positive degrees, so $\widetilde C/C$ is finite over $k[p]$. In particular $\widetilde C$ is finite over $C$.

For each $i$ let $h_i\in C_3$ be the isolated top power $u_i^{3a_i}$. The opens defined by $p,h_1,\ldots,h_r$ cover $Y$. In $\widetilde C$ the radical of their ideal contains every positive-degree element, since on each line a power of any positive-degree homogeneous monomial is divisible by the homogenized constant section or by the top power. Any prime of $C$ containing this ideal has a prime above it in the finite integral extension and hence contains $C_+$.

On $D_+(p)$ the inclusion of chart rings is
\[
U\coloneqq\left\{(f_i)\in\prod_i k[u_i]:
f_i(0)\text{ all equal},\quad\sum_i f_i'(0)=0\right\}
\ \subset\ \prod_i k[u_i].
\]
Indeed, any such tuple satisfies the degree bounds for some sufficiently large $q$. The extension is finite since its quotient has finite dimension over $k$. On $D_+(h_i)$ both rings are $k[1/u_i]$. Localization kills the other branches, only nonpositive powers of $u_i$ occur, and the isolated power of exponent $3a_i-1\ge2$ divided by $h_i$ gives $1/u_i$. On the overlap with $D_+(p)$ we invert $1/u_i$. The isolated top power of degree four divided by $h_i$ is a frame of $L_Y$ on $D_+(h_i)$, including the point at infinity. Its ratio to the frame $p$ on the overlap is $u_i^{a_i}$, giving the asserted pullback of $L_Y$.

These charts define a finite map from the disjoint projective lines, which is an isomorphism off the origins. To see the gluing on the affine chart, the isolated squares in $U$ separate the punctured branches. Their common zero locus is a single point. Indeed, the ideal of tuples with zero constant has square contained in the ideal of tuples vanishing to order at least two on every branch. The latter ideal lies in the radical of the ideal of isolated squares, since a sufficiently high power of each isolated monomial of exponent at least two is divisible in $U$ by its branch square. The common constant identifies the residue field at this point with $k$. The chart rings are reduced and the map is birational on each component with normal source, so it is the normalization. All branches meet at the common point, proving connectedness.

For $r=1$ the affine ring is $k[u^2,u^3]$. For $r=2$ reverse the sign of the second parameter, so the two polynomials agree modulo $u^2$. Then
\[
U\simeq k[x,y]/(y(y-x^2)),\qquad x=(u,u),\qquad y=(0,u^2),
\]
since every pair has a unique expression $f(x)+yg(x)$. This description holds also in characteristic two.

The quotient of $\pi_*\mathcal O_{\coprod_i\mathbb P^1_i}$ by $\mathcal O_Y$ has length $r$ at the common point, accounting for $r-1$ differences of constants and one sum of derivatives. Thus $\chi(\mathcal O_Y)=r-r=0$, so $Y$ has arithmetic genus one. Tensor the normalization sequence by $L_Y^q$. In the frame $p^q$ the map to the quotient is given by exactly the same discrepancies. Its kernel on global sections is therefore \eqref{pole:eq3}, including for $q=0$. For $q>0$ we can prescribe the constant and linear coefficients independently on each line since $qa_i\ge1$, so the discrepancy map is onto. The vanishing $H^1(\mathbb P^1,\mathcal O(qa_i))=0$, also immediate from the two affine charts, now gives $H^1(Y,L_Y^q)=0$.
\end{proof}

\begin{lemma}\label{pole:10}
The curve $Y$ of Lemma~\ref{pole:9} is Gorenstein with $\omega_Y\simeq\mathcal O_Y$.
\end{lemma}

\begin{proof}
We compute duality through a finite map to $\mathbb P^1$, in every characteristic and for any number of branches. On the affine chart of Lemma~\ref{pole:9} put $z=u_i^2$ on branch $i$. The tuple of squares lies in $U$, and at infinity we have $w=z^{-1}=v_i^2$ with $v_i\coloneqq1/u_i$. The formulas agree on the overlaps and define $f:Y\to\mathbb P^1$.

Over the $z$-chart the algebra $U$ consists of tuples $a_i(z)+u_i b_i(z)$ with
\[
a(0)\in k\mathbf 1,\qquad b(0)\in\mathbf 1^\perp,
\qquad \mathbf 1\coloneqq(1,\ldots,1)\in k^r,
\]
where orthogonality refers to the usual dot product. Over the $w$-chart the algebra is $\prod_i k[v_i]$, with independent even and odd parts. Define functionals linear over the respective base rings by
\[
\rho_0(a+ub)\coloneqq z^{-1}\sum_i b_i(z),\qquad
\rho_\infty(c+ve)\coloneqq\sum_i e_i(w).
\]
The condition on $b(0)$ makes $\rho_0$ regular. Applying either functional to products gives a perfect pairing. At infinity, the even and odd bases pair by the identity matrix, and like parities pair to zero. At zero, choose a basis $s_1=\mathbf 1,s_2,\ldots,s_r$ and its dot-dual basis $s_1^*,\ldots,s_r^*$. The even module and the module of odd coefficients have respective bases
\[
s_1,zs_2,\ldots,zs_r\qquad\text{and}\qquad zs_1^*,s_2^*,\ldots,s_r^*.
\]
Their dot product divided by $z$ gives the identity pairing, and again like parities pair to zero. These bases also prove that $f$ is finite and locally free.

On the overlap $u_i=zv_i$, so $\rho_\infty=z^2\rho_0$. Since $dw=-z^{-2}\,dz$, the forms $\rho_0\,dz$ and $-\rho_\infty\,dw$ agree there. The product pairings therefore give an isomorphism of $f_*\mathcal O_Y$-modules
\[
f_*\mathcal O_Y\simeq
\mathcal Hom_{\mathbb P^1}(f_*\mathcal O_Y,\omega_{\mathbb P^1}).
\]
For any coherent sheaf $\mathcal F$ on $Y$, finiteness gives $H^1(Y,\mathcal F)=H^1(\mathbb P^1,f_*\mathcal F)$ by the affine covers. By projective-space duality for coherent sheaves on $\mathbb P^1_k$ (Hartshorne~\cite{hart}, III, Theorem~7.1), the dual of this space is
\[
\operatorname{Hom}_{\mathbb P^1}(f_*\mathcal F,\omega_{\mathbb P^1})
\simeq\operatorname{Hom}_Y(\mathcal F,\mathcal O_Y).
\]
For the last identification use the module isomorphism just proved. Locally a base-linear functional $\phi$ corresponds to the module map $x\mapsto(a\mapsto\phi(ax))$, with inverse evaluation at $1$. This identification is natural in $\mathcal F$, so $\mathcal O_Y$ is dualizing. At every closed point a local parameter from the base is a nonzerodivisor by local freeness. Thus $Y$ is Cohen--Macaulay, and its invertible dualizing sheaf makes it Gorenstein.
\end{proof}

\begin{lemma}\label{pole:11}
For $X,L$ as in Lemma~\ref{pole:8}, the canonical graded map
\[
\mathcal V\longrightarrow\bigoplus_{q\ge0}H^0(X,L^q)
\]
is an isomorphism, and its components commute with arbitrary base change.
\end{lemma}

\begin{proof}
For $q>0$ the fibre $H^1$ vanishes on the closed fibre by Lemma~\ref{pole:9} and on the generic elliptic curve by positive degree. For a proper flat morphism of Noetherian schemes and a vector bundle with vanishing fibre $H^1$, the direct image is locally free and commutes with base change (Milne~\cite{av}, Theorem~4.2(e)). Lemma~\ref{pole:8} verifies the remaining hypotheses for $L^q$. The natural section map thus reduces to the isomorphism of Lemma~\ref{pole:9}, so it is surjective by Nakayama's lemma. It is generically the identification of Lemma~\ref{pole:8}, so its kernel vanishes by torsion-freeness of $\mathcal V_q$.

In degree zero the two fibres have $h^0=1$. Theorem~4.2(d) of the same reference gives local freeness and the fibre comparison, so the same argument identifies $H^0(X,\mathcal O_X)$ with $R$. For arbitrary base change in degree zero, we first show that for every $n\ge1$ the constant sections induce an isomorphism
\[
R/t^nR\simeq H^0(X,\mathcal O_X/t^n\mathcal O_X).
\]
Indeed, the case $n=1$ is the calculation on $Y$. At each subsequent step the kernel sheaf $t^{n-1}\mathcal O_X/t^n\mathcal O_X$ is isomorphic to $\mathcal O_Y$ by flatness. Every section modulo $t^{n-1}$ lifts as a constant by induction, and the sections of the kernel are exactly the constant multiples of $t^{n-1}$ modulo $t^n$.

By the structure theorem for finite modules over a discrete valuation ring, the natural map $N\to H^0(X,\mathcal O_X\otimes_R N)$ is therefore an isomorphism for every finite $R$-module $N$. This extends to arbitrary modules by filtered colimits, since sections are computed by the equalizer for a finite affine cover of the separated scheme $X$. Applying the isomorphism to base algebras and their localizations gives arbitrary base change. All the maps come from the same homogeneous sections and hence preserve products.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pole:main}]
Lemmas~\ref{pole:1}--\ref{pole:3} give the comparison and the coefficient formula. By Lemma~\ref{pole:4} the residual line bundle $B_{\lambda}$ always has degree zero, so the finite generation criterion and the uniform bounds follow from Lemmas~\ref{pole:5} and~\ref{pole:6}. Lemmas~\ref{pole:7}--\ref{pole:11} realize the prescribed lattices as the full section algebra with base change. In particular, \eqref{pole:eq3} determines the polarized closed fibre from the capacities alone. The use of the third and fourth Veronese rings in Lemma~\ref{pole:8} requires only ampleness of the polarization, even for one or two branches. Finally, the definition by intersection depends only on the generic comparison and the specified lattices, so the calculation holds for every model with those lattices.
\end{proof}

\subsection{Consequences and examples at the least slope}\label{pole:sub4}

We first record three specializations of the formula. The examples that follow illustrate how coincident sums affect the least slope and why we must take successive quotients of the spaces in \eqref{pole:eq1} when multiplying classes in $A$.

\begin{corollary}\label{pole:12}
For $m=1$ the diagonal construction gives back the original filtered algebra. For one mark and arbitrary $m,d$, one has $M-c=d$, the line bundle $B_{\lambda}$ is trivial and the least slope first occurs in degree one. Over $k=\overline{\mathbb F}_p$ both algebras of Theorem~\ref{pole:main} are finitely generated for every choice of the data.
\end{corollary}

\begin{proof}
For $m=1$ there are no diagonals, $T=L_0$, $c=0$ and $b_{P_i}=a_i$. Subtracting $D_{q,l}$ from $qD$ in \eqref{pole:eq1} gives precisely the divisor defining $F_lV_q^0$ for $l\ge0$, and both filtrations vanish for $l<0$. For one mark the final increment is $md-d(m-1)=d$, so $M-c=d$ and $\delta(c)=0$. Lemma~\ref{pole:4} now gives $\lambda=c$, $u=1$ and $B_{\lambda}$ trivial. Over $\overline{\mathbb F}_p$ the curve, origin and finitely many marks descend together to a finite field, since only finitely many defining coefficients are needed. The point representing $B_{\lambda}$ is a sum of integral multiples of these rational points. It has finite order in the finite group of rational points, so the criterion applies.
\end{proof}

\begin{example}\label{pole:13}
Take $m=d=2$ and four capacities equal to one. Then $c=1$. A repeated pair has value $2-2=0$, whereas every pair of distinct marks has value two. If all pair sums are distinct, the six mixed sums give $\lambda=2-2/6=5/3$. The point representing $B_{\lambda}$ is
\[
3\sum_iP_i-\sum_{i<j}(P_i+P_j)=0,
\]
so the first degree of slope $\lambda$ is three.

Now take the marks $O,Q,2Q,3Q$ with $Q$ of order four. Each of the four group elements in $\langle Q\rangle$ occurs as a mixed sum, so all four values $b_P$ equal two. Thus $\lambda=2-2/4=3/2$. The class of $B_{\lambda}$ is $2(6Q)-6Q=2Q$ in the group law, of order two. The first degree of slope $\lambda$ is therefore four.
\end{example}

\begin{example}\label{pole:14}
Take $m=2$, $d=3$ and capacities $(2,2,1,1)$. Suppose all unordered pair sums, including doubles, are distinct. Write $P\coloneqq P_1+P_2$ and let $C'$ be the divisor consisting of the four sums with one mark from each capacity group. Then $c=2$, and the only values of $b_P$ above the cutoff are four at $P$ and three at the points of $C'$.

In bidegree $(4,11)$ we have $D_{4,11}=5[P]+C'$ and residual degree three. Choose a nonzero section $s$ that vanishes once more at $P$, which is possible since the remaining degree is two. Its class is nonzero because the residual degree at $(4,10)$ is $-2$. In bidegree $(1,4)$ choose a section $s'$ of $T$ nonvanishing at $P$, possible since $\deg T=3$. This section also has nonzero class, since $D_{1,3}=[P]$.

The product $ss'$ vanishes along $6[P]+C'=D_{5,14}$, so its class in $A_{5,15}$ is zero. In contrast, $(s')^2$ does not vanish at $P$ and has nonzero class in $A_{2,8}$ because $D_{2,7}=[P]$. Thus multiplication of sections must be followed by passage to the quotient by the preceding weight.
\end{example}

\section{Sharpness with both polarized fibres fixed}\label{sec:square}
We determine the minimal generator degrees for the ordered square in
Example~\ref{pole:14}. The four pole bounds determine the polarized special
fibre, whereas a difference of two pair sums on the elliptic curve determines
whether the limit algebra is finitely generated. We can vary this difference
while keeping even the polarized generic fibre fixed up to isomorphism.

Take $k=\mathbb C$, $R=k[[t]]$ and $K=k((t))$. We work with $m=2$, $d=3$
and a polarization of degree six. For a proper flat polarized curve $(X,L)/R$
with smooth genus-one generic fibre, suppose that the modules
$V_q\coloneqq H^0(X,L^q)$ are free and commute with base change. Let
$J_{q,K}\subset (V_q\otimes_R K)^{\otimes_K 2}$ be the space of sections on
the ordered generic square vanishing to order at least $3q$ along the
diagonal. We multiply in corresponding tensor factors and put
\[
 \mathcal A_q\coloneqq J_{q,K}\cap V_q^{\otimes_R 2},\qquad
 \mathcal A\coloneqq R\oplus\bigoplus_{q>0}\mathcal A_q,\qquad
 A\coloneqq\mathcal A/t\mathcal A.
\]
Thus we specialize the saturated lattice rather than impose diagonal
vanishing on the singular fibre. By clearing denominators we see
that $\mathcal A_q$ spans $J_{q,K}$. The quotient of $V_q^{\otimes_R 2}$ by
$\mathcal A_q$ embeds in the corresponding generic quotient, so it is
torsion-free and hence free over the discrete valuation ring $R$. In
particular $\mathcal A_q$ is a direct summand. Any other direct summand with
the same generic span lies in $\mathcal A_q$ with torsion quotient, which
must vanish by torsion-freeness of the ambient module modulo that summand.

Fix a complex elliptic curve $(E,O)$. We use four points $P_1,\ldots,P_4$
of $E(k)$ for which the ten sums
\[
 S_{ij}\coloneqq P_i+P_j\qquad(1\le i\le j\le4)
\]
are distinct. We set $S_{ji}=S_{ij}$ for $i<j$. In particular the points
are distinct and
$Q\coloneqq S_{34}-S_{12}\ne O$. We assign pole bounds $(2,2,1,1)$ to the
points in this order. Degrees of generators refer to the section degree $q$.
Generation through degree $n$ means generation by the pieces of section
degrees at most $n$, with no homogeneity requirement in the auxiliary
weight $l$, the total pole order of the two tensor factors (Lemma~\ref{square:4}).

\begin{theorem}\label{square:main}
For every such $(E,O)$ the construction of Section~\ref{square:sub1}, which scales by $t^b$ the sections with pole order at most $b$ at every $P_i$, gives smoothings with generic
curve $E_K$ and a single polarized special fibre $(Y,L_Y)$. The curve $Y$ is
reduced, connected and Gorenstein of arithmetic genus one, with
$\omega_Y\simeq\mathcal O_Y$, and $L_Y$ is very ample of degree six. The
unmarked polarized generic fibres are mutually isomorphic. Every $Q\ne O$
occurs, including points of each finite order $h>1$ and points of infinite
order.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $Q$ is nontorsion, neither $A$ nor $\mathcal A$ is finitely
generated. If $Q$ has order $h>1$, the least generating degree bound for
each algebra is $5h$. For fixed $h$, presentations of either algebra by bases of the pieces
in section degrees $1$ through $5h$ have defining ideals generated in
degrees, weighted by section degree, bounded independently of the configuration
\textup{(}Lemma~\ref{square:7}\textup{)}.
\item The Hilbert function of $A$ is $1$ in degree zero and $3q$ in every
degree $q>0$. For each cutoff $N$, the dimensions of the pieces $A_{q,l}$ in section
degrees $q\le N$ agree in the nontorsion case and in every finite-order
case with $5h>N$.
\item Both algebras require a new generator in each positive degree
$q\equiv3\pmod 5$ if $Q$ is nontorsion, and in each such degree $q<5h$
if $Q$ has order $h$.
\end{enumerate}
\end{theorem}

We prove the theorem in Lemmas~\ref{square:1}--\ref{square:7} and compute
all the minimal generator multiplicities in Corollary~\ref{square:8}.
The decisive distinction is between a slope approached by nonzero pieces
of the bigrading and one attained by such a piece. The least slope $l/q$ is
$13/5$, and in bidegree $(5,13)$ the relevant line bundle has
degree zero and class $Q$ in
$\operatorname{Pic}^0(E)\simeq E$.

We recall the elliptic curve facts used in the proof. On a smooth
projective genus-one curve over an algebraically closed field, the canonical
bundle has degree zero and a nonzero section, so it is trivial. A nonzero
section of a line bundle has an effective divisor of the degree of the
bundle. Thus a bundle of negative degree has no sections, and one of degree
zero has a section other than zero precisely when it is trivial, in which
case $h^0=1$. In positive degree $r$ we have $h^0=r$ by Riemann--Roch
\cite[II.5.4--5.5]{silver}. On a pointed elliptic curve two divisors are
linearly equivalent precisely when their degrees and their sums in the
group law agree \cite[III.3.4--3.5]{silver}. In characteristic zero,
multiplication by $n>0$ has degree $n^2$ and geometric kernel
$(\mathbb Z/n)^2$ \cite[III.6.4]{silver}. It is surjective, and each
geometric fibre is a translate of the kernel, with $n^2$ distinct points.
We use these facts over $k$ and over algebraically closed extensions of $k$.
Global sections commute with field extension because flat tensor product
preserves the equalizer for a finite affine cover with affine intersections.

\subsection{The polarized smoothing}\label{square:sub1}
We construct the smoothing from the pole filtration at the four points.
The existence of configurations with any prescribed $Q\ne O$ will follow
in Lemma~\ref{square:5}. Write
\[
 (a_1,a_2,a_3,a_4)\coloneqq(2,2,1,1),\qquad
 D\coloneqq\sum_i a_i[P_i],\qquad L_0\coloneqq\mathcal O_E(D),\qquad
 V_q^0\coloneqq H^0(E,L_0^q).
\]
For $q>0$ we regard sections as rational functions. We set $F_bV_q^0=0$
for $b<0$ and define
\[
 \begin{aligned}
 F_bV_q^0&\coloneqq H^0\left(E,\mathcal O_E\left(
     \sum_i\min(b,qa_i)[P_i]\right)\right)\qquad (b\ge0),\\
 \mathcal V_q&\coloneqq\sum_{b=0}^{2q}t^b(F_bV_q^0\otimes_k R),
 \qquad \mathcal V_0\coloneqq R.
 \end{aligned}
\]
Both the individual pole orders and their maximum are subadditive under
multiplication, so these lattices form a graded $R$-algebra $\mathcal V$.

\begin{lemma}\label{square:1}
Each $\mathcal V_q$ is free over $R$, and $\mathcal V$ is generated in
degree one. Its reduction $U\coloneqq\mathcal V/t\mathcal V$ has $U_0=k$
and, for $q>0$,
\begin{equation}\label{square:eq1}
 U_q=\left\{(p_i(u_i))_{i=1}^4:\ \deg p_i\le qa_i,\quad
 p_i(0)\text{ all equal},\quad \sum_i p_i'(0)=0\right\},
\end{equation}
with coordinatewise multiplication.
\end{lemma}
\begin{proof}
Choose a basis of $V_q^0$ adapted to the filtration $F$. If a basis
vector first occurs at index $b$, multiply it by $t^b$. The resulting
vectors form an $R$-basis of $\mathcal V_q$. In a product of two such
vectors the terms of filtration index strictly less than the sum of the
indices are divisible by $t$ in the target lattice. We therefore obtain
the associated graded algebra of $F$ upon reduction.

Choose a nowhere vanishing differential on $E$ and normalize the local
parameters at all four points so that its leading coefficient is one.
For $b>0$ the coefficients of exponent $-b$ give an injection
\[
 F_bV_q^0/F_{b-1}V_q^0\lhook\joinrel\longrightarrow
 \bigoplus_{i:\,qa_i\ge b} k.
\]
For $b=1$ these coefficients are the residues of the function times the
chosen differential. Their sum is zero, since the integrals around small
circles about the poles are $2\pi\sqrt{-1}$ times the residues and sum to
zero by Stokes' theorem on the complement of the discs. The source has
dimension $4-1=3$, so the image is the whole hyperplane of sum zero.
For $b\ge2$ the divisor at index $b-1$ already has positive degree.
By Riemann--Roch the increase in dimension is the number of indices $i$
with $qa_i\ge b$, so the map is surjective. At index zero we have just
the common constant. Recording the coefficients at index $b$ as the
coefficients of $u_i^b$, with zeros in the ineligible coordinates, gives
\eqref{square:eq1}. The product rule follows because the coefficient at
the sum of two indices is the product of the corresponding coefficients.

Let $e\in U_1$ be the tuple with every entry equal to $1$. For $i\ne j$
the tuple with entries $u_i,-u_j$ at $i,j$ and zeros elsewhere also lies
in $U_1$. Multiplying two such differences whose supports meet only at
$i$ gives the isolated monomial $u_i^2$ in degree two. If $a_i=2$, this
monomial already belongs to $U_1$. For any $r\ge2$ we can thus form an
isolated $u_i^r$ by multiplying copies of $u_i^2$ and, for odd $r$, one
linear difference. The resulting section degree is $r$ for $a_i=1$ and
$\lceil r/2\rceil$ for $a_i=2$. Multiplication by powers of $e$ raises
this degree to any $q$ with $r\le qa_i$. These monomials, together with
the constants and linear differences multiplied by powers of $e$, span
\eqref{square:eq1}. For every $q$ the cokernel of
$\operatorname{Sym}^q_R\mathcal V_1\to\mathcal V_q$ is therefore finite
over $R$ and zero modulo $t$. It vanishes by Nakayama's lemma.
\end{proof}

\begin{lemma}\label{square:2}
The pair $X\coloneqq\operatorname{Proj}_R\mathcal V$, $L\coloneqq\mathcal O_X(1)$
is a projective flat smoothing with generic pair $(E,L_0)_K$. Its special
pair is independent of the points and has the properties stated in
Theorem~\ref{square:main}. For $q>0$ the natural map
$\mathcal V_q\to V_q=H^0(X,L^q)$ is an isomorphism and commutes with
arbitrary base change.
\end{lemma}
\begin{proof}
By Lemma~\ref{square:1} and the equality $h^0(E,L_0)=6$, we obtain a
closed immersion $X\hookrightarrow\mathbb P_R^5$ with hyperplane bundle
$L$. The rings of the homogeneous charts are torsion-free over $R$, since
we obtain them by localization and passage to degree zero. They are flat
because every torsion-free module over a discrete valuation ring is a
filtered union of finite free submodules.

After inverting $t$ we have the full section ring of $(E,L_0)_K$. By the
divisor criterion and surjectivity of $[6]$, the bundle $L_0$ is a
translate of $\mathcal O_E(6[O])$. The functions $1,x,y$ of pole orders
$0,2,3$ at $O$ give the nonsingular plane Weierstrass model by
$\mathcal O_E(3[O])$ \cite[III.3.1]{silver}. Their quadratic products
already give an embedding by the quadratic Veronese map, so the square
of this bundle, and hence $L_0$, is very ample. By degree-one generation
the defining ideal of the generic ring consists exactly of the homogeneous
polynomials vanishing on the image of the complete linear system. This
identifies the generic pair.

The special pair is $(Y,L_Y)\coloneqq(\operatorname{Proj}U,\mathcal O_Y(1))$.
To describe its normalization, enlarge $U$ to the product $\widetilde U$
of the four section rings of $\mathcal O_{\mathbb P^1}(a_i)$, allowing
arbitrary tuples also in degree zero. The homogeneous ideal of
$\widetilde U$ consisting of tuples vanishing to order at least two at
each origin lies in $U$. Modulo this ideal only the constant and linear
coefficients remain, and from degree one on multiplication by $e$ identifies
successive degrees. Lifting bases in degrees zero and one and adjoining
the unit therefore gives a finite set of $U$-module generators of
$\widetilde U$.

Each factor of $\widetilde U$ is the $a_i$-th Veronese subring of a
polynomial ring in two variables. We obtain a finite surjection
\[
 \pi\colon\coprod_{i=1}^4\mathbb P^1_i\longrightarrow Y,\qquad
 \pi^*L_Y|_{\mathbb P^1_i}\simeq\mathcal O_{\mathbb P^1_i}(a_i).
\]
Indeed, the charts of degree-one elements of $U$ cover the source because
$\widetilde U/U_+\widetilde U$ is finite-dimensional. On such a chart we
divide each homogeneous module generator by the matching power of the
chart section to obtain a finite extension of degree-zero rings. The
extension is injective and integral, hence surjective on spectra. The
same chart sections trivialize the indicated bundles on the source.
Inverting a homogeneous element of the ideal just described makes the two
rings equal, since its product with $\widetilde U$ lies in $U$. On branch
$i$ the isolated monomial $u_i^{2a_i}$ of section degree two is such an
element and is nonvanishing everywhere except at the origin, including
at infinity.

On $D_+(e)$ the coordinate ring consists of the polynomial tuples in
\eqref{square:eq1} without the degree bounds. Their common value identifies
the four origins to a single point. The three linear differences with
the fourth branch generate the ring, since their linear combinations include
all differences and we obtain the isolated powers as in
Lemma~\ref{square:1}. In the resulting coordinates $x,y,z$ the branches
are the three coordinate axes and the line of direction $(1,1,1)$.
Their defining equations are
\[
 xy-xz=xy-yz=0.
\]
Indeed, modulo these equations $xy=xz=yz$, and multiplication of this
common product by any of $x,y,z$ gives $xyz$. Thus all mixed monomials of
any fixed total degree at least two coincide. Together with the pure
powers they span a space of dimension at most four. Restriction to the
four directions gives four independent values in each such degree, and
there are no relations in degrees zero and one. This proves the asserted
presentation of the chart.

It follows that $Y$ is reduced and connected. The finite map $\pi$ is
the normalization, since its source is normal and it is an isomorphism
away from the origins. The quotient $\pi_*\mathcal O_{\coprod_i\mathbb P^1_i}/
\mathcal O_Y$ has length four, one for each of the three value differences
and one for the derivative sum. Hence $\chi(\mathcal O_Y)=4-4=0$ and $Y$
has arithmetic genus one. The conductor on each branch is $(u_i^2)$.
Indeed, multiplication by arbitrary isolated constants and linear terms
forces the value and first derivative to vanish on that branch, and these
conditions suffice. The equations above describe the elliptic four-fold
point of \cite[Definition 2.1]{smyth}, which is Gorenstein by
\cite[Proposition 2.5]{smyth}. The rest of $Y$ is smooth. By
\cite[Lemma 3.3]{smyth}, a complete connected reduced Gorenstein curve of
arithmetic genus one without disconnecting nodes has trivial dualizing
bundle. Here the sole singularity has four branches and is not a node, so
$\omega_Y\simeq\mathcal O_Y$.

The very ample bundle $L_Y$ has degree $\sum_i a_i=6$. In the local frame
$e^q$ at the singularity, a section on the normalization descends exactly
when its values and derivatives satisfy \eqref{square:eq1}. Thus
$U_q\to H^0(Y,L_Y^q)$ is an isomorphism. For $q>0$ we can prescribe both
coefficients on each branch independently because $qa_i\ge1$. The map
on sections to the length-four quotient in the normalization sequence
twisted by $L_Y^q$ is therefore surjective. The branch bundles have vanishing
$H^1$, as one sees on the two standard affine charts of $\mathbb P^1$, so
$H^1(Y,L_Y^q)=0$ as well.

We now identify the section modules over $R$. Flatness gives injectivity
of restriction to the generic fibre, where the natural map from
$\mathcal V_q$ becomes the identity on $\mathcal V_q[1/t]$. For a section
$v\in H^0(X,L^q)$ choose the least $n\ge0$ such that $t^nv\in\mathcal V_q$.
If $n>0$, this multiple restricts to zero on $Y$. The special-fibre
isomorphism just proved implies $t^nv\in t\mathcal V_q$, so we can cancel
$t$ and contradict minimality. Hence $\mathcal V_q=V_q$.

For an $R$-module $N$ consider the natural map
\[
 \mathcal V_q\otimes_R N\longrightarrow H^0(X,L^q\otimes_R N).
\]
We have proved that it is an isomorphism for $N=R$ and $N=k$. For $n\ge2$
apply both functors to the exact sequence
\[
 0\longrightarrow k\longrightarrow R/(t^n)\longrightarrow
 R/(t^{n-1})\longrightarrow0.
\]
The left functor is exact and the right one is left exact by $R$-flatness
of $L^q$. Isomorphisms on the two outer terms give injectivity in the
middle. For surjectivity, lift the image in the last term using exactness
on the left side of the comparison, then correct the difference using the
first term. Induction proves the assertion for every $R/(t^n)$ and hence
for every finite module by the structure theorem over a discrete valuation
ring. Sections commute with filtered colimits by the finite affine cover
equalizer, so the assertion holds for all $N$. Taking $N$ to be an
$R$-algebra proves affine base change, and the general case follows
locally on the base.
\end{proof}

\subsection{Addition and the weight filtration}\label{square:sub2}
We identify the diagonal vanishing space on the smooth square with a
space of sections on $E$. In this description the pole conditions at pairs
of marked points become vanishing conditions at their sums.

\begin{lemma}\label{square:3}
Let $T\coloneqq L_0(-3[O])$ and let $\sigma\colon E^2\to E$ be addition.
There is an isomorphism
\[
 (L_0\boxtimes L_0)(-3\Delta)\simeq\sigma^*T.
\]
Choosing one such isomorphism gives product-compatible injections
\[
 \iota_q\colon H^0(E,T^q)\hookrightarrow (V_q^0)^{\otimes 2}
\]
whose scalar extensions to $K$ have images $J_{q,K}$. In particular,
$\operatorname{rank}_R\mathcal A_q=\dim_k A_q=3q$ for $q>0$.
\end{lemma}
\begin{proof}
In coordinates $(x,z)=(x,x+y)$ the addition map is projection to $z$.
On any geometric fibre, including the geometric generic fibre, the two
pullbacks of $D$ have total degree twelve and sum in the group law
\[
 \sum_i a_i(P_i+z-P_i)=6z.
\]
The diagonal cuts out $[2]^{-1}(z)$. For $2w=z$ its four distinct points
form the coset $w+E[2]$ and have sum $4w=2z$, since the sum of the points
of $E[2]$ is zero. Subtracting $3\Delta$ thus leaves degree and sum both
zero. By the divisor criterion the resulting line bundle is trivial on
the geometric generic fibre. It is already trivial on the generic fibre,
since field extension preserves $H^0$ and any nonzero section of a
degree-zero bundle trivializes it.

Regard this trivialization as a rational section on the smooth surface.
Its divisor has no horizontal component, and every fibre is integral and
reduced. The divisor is therefore a sum of whole fibres, hence the pullback
of a divisor on the base. To identify the bundle on the base, restrict to
the section $x\mapsto(x,O)$ in the original coordinates. The diagonal
meets this section simply at $O$, so the restriction is $L_0(-3[O])$
up to the constant one-dimensional factor $L_0|_O$.

Every section of a bundle pulled back by the projection comes from the
base, since the other factor has only constant global functions. More
generally, global sections of an external product on $E^2$ form the tensor
product of the two spaces of sections. On an affine open of the first
factor trivializing its bundle, this follows from the affine-cover
equalizer on the second factor and flatness over $k$. Gluing over the
first factor gives the assertion. We now pull back sections of $T^q$,
use the $q$-th power of the chosen isomorphism and multiply by the
canonical section of $3q\Delta$. The image consists exactly of the
sections with the prescribed vanishing. These maps respect products and
commute with scalar extension. Since $\deg T=3$ and $\mathcal A_q$ is a
full free lattice in $J_{q,K}$, the rank and dimension follow.
\end{proof}

\begin{lemma}\label{square:4}
For the maps in Lemma~\ref{square:3} put
\[
 G_l\coloneqq\sum_{b+c\le l}F_bV_q^0\otimes_k F_cV_q^0,\qquad
 W_{q,l}\coloneqq\iota_q^{-1}(G_l).
\]
Writing $x_+\coloneqq\max(x,0)$, we have for every $q>0$
\begin{equation}\label{square:eq2}
 W_{q,l}=\begin{cases}
 0,&l<2q,\\
 H^0\left(E,T^q\left(-\displaystyle\sum_{i<j}
 (q(a_i+a_j)-l)_+[S_{ij}]\right)\right),&l\ge2q.
 \end{cases}
\end{equation}
The algebra $A$ is bigraded, with $A_0=k$ in weight zero and
$A_{q,l}=W_{q,l}/W_{q,l-1}$ for $q>0$. Multiplication is induced by
multiplication of sections.
\end{lemma}
\begin{proof}
We first characterize the least $l$ for which a nonzero tensor
$f\in(V_q^0)^{\otimes 2}$ belongs to $G_l$. View $f$ as a rational
function on the square. In local parameters $x,y$ at an ordered pair
$(P_i,P_j)$ put
\[
 v_{ij}(f)\coloneqq
 \operatorname{ord}_{(x,y)}(x^{qa_i}y^{qa_j}f)-q(a_i+a_j),
\]
where the order of the regular numerator is the least total degree of a
nonzero term. The least $l$ is the maximum of zero, the generic pole orders
along the marked coordinate divisors and all the numbers $-v_{ij}(f)$.

Indeed, on $F_bV_q^0\otimes F_cV_q^0$ all these quantities are at most
$b+c$, and the bounds persist under addition. For the converse, choose
complements to the successive filtration steps and decompose $f$ in the
resulting direct sum of tensor products. Choose a nonzero component of
maximal total index $b+c$. Its coefficients at $x^{-b}y^{-c}$, taken over
all ordered marked pairs, form a nonzero array. The map to this array is
the tensor product of the two injective leading-coefficient maps of
Lemma~\ref{square:1}, using the diagonal vector of constants at index zero.
Another component of indices $b',c'$ could contribute to that array only
if $b'\ge b$ and $c'\ge c$. Since $b'+c'\le b+c$, both inequalities must
be equalities. Thus some pair has a nonzero coefficient at $x^{-b}y^{-c}$
in $f$ itself, so $-v_{ij}(f)\ge b+c$ there. This proves the formula for
the least index, including the possibility of cancellation in a tensor sum.

Now let $f=\iota_q(s)\ne0$. Along either coordinate divisor marked by
$P_i$ its generic pole order is exactly $qa_i$, because addition restricts
to a translation and the diagonal section is generically nonvanishing on
that divisor. Thus $l\ge2q$. At $(P_i,P_j)$ the regular numerator in the
definition of $v_{ij}$ has order
\[
 \operatorname{ord}_{S_{ij}}(s)+3q\mathbf 1_{i=j}.
\]
In fact, up to a unit this numerator represents the pulled-back section
times the diagonal section in regular frames. A parameter pulls back
under addition to order one, since addition is a projection in smooth
coordinates. The diagonal is smooth, and orders add because the associated
graded ring of the local ring is a polynomial ring. When $i=j$ the
resulting lower bound on $l$ is at most $2qa_i-3q\le q$. When $i\ne j$
the two orders of the pair give the same condition. Since the unordered
sums are distinct, we obtain exactly \eqref{square:eq2}.

In the adapted tensor basis the ambient lattice has basis vectors scaled
by $t^{b+c}$. As $\iota_q$ is defined over $k$, a Laurent series
$\sum_l t^l s_l$ of sections belongs under $\iota_q$ to $\mathcal A_q$
precisely when $s_l\in W_{q,l}$ for every $l$. For membership in
$t\mathcal A_q$ the condition is $s_l\in W_{q,l-1}$. Reduction therefore
gives the stated direct sum, which is finite in each section degree since
$W_{q,l}=H^0(E,T^q)$ for $l\ge4q$. The tensor filtration gives
\[
 W_{q,l}W_{q',l'}\subseteq W_{q+q',l+l'}.
\]
Lowering either weight by one thus gives zero after passage to the target
quotient. Convolution of the series coefficients now gives the asserted
product on the bigrading.
\end{proof}

\subsection{The boundary slope and the sharp degree bound}\label{square:sub3}
We compute the infimum of the slopes $l/q$ of the nonzero pieces
$A_{q,l}$ with $q>0$. In the range $2q\le l\le3q$, which contains this infimum, the degree
of the line bundle in \eqref{square:eq2} is $5l-13q$. We call this integer
the \emph{defect} of $(q,l)$ and write $\delta\coloneqq5l-13q$ for all
bidegrees. The defect is additive under multiplication of bihomogeneous
elements.

\begin{lemma}\label{square:5}
For every configuration the infimum of the slopes is $13/5$. A nonzero
piece has this slope if and only if $Q$ is torsion and its bidegree is
a positive multiple of $(5h,13h)$, where $h$ is the order of $Q$.
The assertions of Theorem~\ref{square:main} about the polarized fibres,
the possible $Q$, the bigraded dimensions, non-finite generation and the
lower bounds on generator degrees all hold.
\end{lemma}
\begin{proof}
Write $C'\coloneqq\sum_{i\le2<j}[S_{ij}]$ as in Example~\ref{pole:14}.
For $l\ge2q$ the pair $\{3,4\}$ contributes nothing to the divisor in
\eqref{square:eq2}. The coefficient at $S_{12}$ is $(4q-l)_+$ and the
coefficient at each of the four points of $C'$ is $(3q-l)_+$. Thus
$W_{q,l}=H^0(E,M_{q,l})$ in the following two ranges, where $M_{q,l}$
denotes the line bundle remaining after the prescribed vanishing:
\begin{equation}\label{square:eq3}
 \begin{array}{c|c|c}
 &M_{q,l}&\deg M_{q,l}\\ \hline
 2q\le l\le3q&T^q(-(4q-l)[S_{12}]-(3q-l)C')&5l-13q\\
 3q\le l\le4q&T^q(-(4q-l)[S_{12}])&l-q.
 \end{array}
\end{equation}
The two formulas agree at $l=3q$, and for $l\ge4q$ the space is all of
$H^0(E,T^q)$.

Below slope $13/5$ the space is zero. At equality we have
$(q,l)=(5j,13j)$ for an integer $j>0$, and $M_{q,l}=\eta^j$ with
\[
 \eta\coloneqq T^5(-7[S_{12}]-2C')\in\operatorname{Pic}^0(E).
\]
The sum in the group law of the points of $C'$ is $2S_{12}+2S_{34}$.
Consequently the class of $\eta$ corresponds to
\[
 5(2S_{12}+S_{34})-7S_{12}-2(2S_{12}+2S_{34})
 =S_{34}-S_{12}=Q.
\]
This point is nonzero by distinctness of the sums. Since $W_{q,l-1}=0$
on the boundary, the boundary piece has dimension one if $Q$ has finite
order $h$ dividing $j$, and dimension zero otherwise. For every $q$ the
first integer $l$ strictly larger than $13q/5$ is at most $3q$ and gives
positive degree in \eqref{square:eq3}. In the nontorsion case the preceding
space is zero, so we obtain nonzero pieces with slopes tending to $13/5$
from above. In the torsion case the first boundary piece itself attains
the infimum in section degree $5h$.

For the dimension comparison put $w(q,l)\coloneqq\dim_k W_{q,l}$.
This number is zero below $2q$ and equals $3q$ above $4q$. In the two
ranges of \eqref{square:eq3} it equals $(\deg M_{q,l})_+$, with one added
exactly when $M_{q,l}$ is trivial of degree zero as just described. Since
\[
 \dim_k A_{q,l}=w(q,l)-w(q,l-1),
\]
all these dimensions for $q\le N$ agree with the nontorsion dimensions
whenever $5h>N$. This comparison concerns dimensions, not the products in the truncated algebras.

To test generation of $A$, we may replace any finite generating set by
its bihomogeneous components and discard constants. The slope of a nonzero
product is the average of the factor slopes weighted by their section
degrees. In the nontorsion case a finite list of slopes would have a
minimum strictly larger than $13/5$, whereas nonzero pieces occur
arbitrarily close to $13/5$. In the finite-order case every piece of
smaller positive section degree than $5h$ has slope strictly larger than
$13/5$, so products from those degrees cannot supply the first boundary
piece.

The same argument with the additive defect gives further necessary
degrees. For $q\equiv3\pmod 5$ take $l=(13q+1)/5$. This is in the first
range of \eqref{square:eq3}, with $\dim_k W_{q,l}=1$ and $W_{q,l-1}=0$.
If $Q$ is nontorsion, or if $q<5h$ in the finite-order case, every
nonzero piece of smaller positive section degree has strictly positive
integral defect. A product of at least two such pieces cannot have defect
one. Since the bigrading is a direct sum, linear combinations of terms of
other weights cannot supply the missing piece either. Any generators over
$R$ reduce to generators over $k$, so all these lower bounds and the
non-finite-generation assertion hold also for $\mathcal A$.

It remains to realize the choices of $Q$ with the same polarized fibres.
For any prescribed $Q\ne O$, take
\[
 (P_1,P_2,P_3,P_4)=(O,P,3P,-2P+Q),
\]
where $P$ satisfies $nP\ne bQ$ for all $n,b\in\mathbb Z$ with $n\ne0$.
These conditions exclude only countably many points, since each nonzero
multiplication map has finite fibres and $E(k)$ is uncountable. In
lexicographic order on $(i,j)$ the coefficients of $P$ in the ten sums are
\[
 0,\ 1,\ 3,\ -2,\ 2,\ 4,\ -1,\ 6,\ 1,\ -4.
\]
The two sums with coefficient $1$ have coefficients of $Q$ equal to zero
and one respectively. Hence the ten sums are distinct and
$S_{34}-S_{12}=Q$. The kernel of $[h]$ contains points of exact order $h$
for every $h>1$, and the union of all torsion subgroups is countable, so
the nontorsion case occurs as well.

Pullback by translation by $x$ changes the group-law sum of a degree-six
divisor by $-6x$. Surjectivity of $[6]$ and the divisor criterion therefore
identify all the unmarked polarized curves already over $k$, hence also
over $K$. The polarized special fibre is independent of the configuration
by Lemma~\ref{square:2}.
\end{proof}

To prove the matching upper bound we use multiplication of sections in
each of the two ranges of \eqref{square:eq3}. In the lower range, a
translation of the bidegree by the first boundary bidegree preserves the
degree of the residual bundle. In the upper range we need only factors of
section degree one.

\begin{lemma}\label{square:6}
If $Q$ has finite order $h>1$, both $A$ and $\mathcal A$ are generated
through degree $5h$.
\end{lemma}
\begin{proof}
We first give the pencil calculation used for both ranges. Let $M,N$ be
line bundles on $E$ with $2\le r=\deg M\le n=\deg N$. Choose a nonzero
section $v_1$ of $M$ and a second section $v_2$ nonvanishing at all zeros
of $v_1$. Such a choice is possible because $h^0(M(-[p]))=r-1$ for each
point $p$ and finitely many proper subspaces cannot cover a vector space
over $k$. As the two sections have no common zero, we have an exact sequence
\[
 0\longrightarrow NM^{-1}
 \xrightarrow{\,(-v_2,v_1)\,} N^{\oplus2}
 \xrightarrow{\,(v_1,v_2)\,} MN\longrightarrow0,
\]
as one checks wherever either section is a unit. If $n>r$, the image on
global sections has dimension $2n-(n-r)=n+r=h^0(MN)$. If $n=r$ and
$N\not\simeq M$, then $H^0(E,NM^{-1})=0$ and the image again has
dimension $n+r$. In both cases multiplication of the full spaces of
sections is surjective. When $r=n=2$ and $N\simeq M$, the two sections
span $H^0(E,M)$, so full multiplication has rank $4-1=3$.

Suppose the two summands of a bidegree lie in the same closed range of
\eqref{square:eq3}. The imposed divisors then add, so multiplication of
the residual sections agrees with multiplication inside the spaces of
sections of powers of $T$. By Lemma~\ref{square:4} a product with either
factor in the preceding filtration step vanishes in the target graded
quotient. Hence surjectivity for the full spaces of residual sections
implies surjectivity for the corresponding bigraded pieces.

Fix $q>5h$. By Lemma~\ref{square:5} and the stabilization of the
filtration, we need only consider $13q/5\le l\le4q$. In the range
$l\le3q$ put $s\coloneqq3q-l$, so that
\[
 s\ge0,\qquad \delta=2q-5s\ge0.
\]
If $s\ge2h$, subtract $(5h,13h)$ from $(q,l)$. The remaining section
degree is positive, the new value of $s$ is $s-2h\ge0$ and the defect is
unchanged. Thus the remainder belongs to the same range. The removed
factor has residual bundle $\eta^h\simeq\mathcal O_E$, so multiplication
by a nonzero section of this bundle is an isomorphism on residual spaces.

If $s<2h$, integrality gives
\[
 \delta\ge2(5h+1)-5(2h-1)=7.
\]
Subtracting $(1,3)$ leaves $s$ unchanged and the defect at least five,
so again the remainder is in the same range. The removed factor has
bundle $T(-[S_{12}])$ of degree two. The other bundle has degree at least
five, and the pencil calculation gives surjectivity.

In the range $3q\le l\le4q$ we have the decomposition
\[
 (q,l)=(4q-l)(1,3)+(l-3q)(1,4).
\]
Both coefficients are nonnegative and their sum is $q$. Removing one
summand of either available type gives a bundle of degree two or three
and leaves a bundle of degree at least $2(q-1)>3$. The pencil calculation
again applies. In every case the target is spanned by products of smaller
positive section degrees, so induction proves generation over $k$.

Lift homogeneous generators to $\mathcal A$ in their section degrees. In
each degree the quotient of the finite free target by the span of the
lifted monomials is finite over $R$ and reduces to zero. Nakayama's lemma
gives generation over $R$, and the lower bound in Lemma~\ref{square:5}
proves sharpness.
\end{proof}

\begin{lemma}\label{square:7}
Fix the order $h>1$ of $Q$. Present $A$ using $k$-bases of its pieces in
section degrees $1$ through $5h$, or present $\mathcal A$ using $R$-bases
in the same degrees. There is a number $b(h)$ such that each defining
ideal is generated in weighted section degrees at most $b(h)$, independently
of the configuration and the choice of bases.
\end{lemma}
\begin{proof}
By Lemmas~\ref{square:3} and \ref{square:6} the presenting polynomial
ring over either base has $3q$ variables of weight $q$ for every
$1\le q\le5h$. All the quotients over $k$ have Hilbert function
$1,3,6,9,\ldots$. Order the monomials first by weighted degree and then
lexicographically. The monomials outside the initial ideal form a basis
of the quotient in each degree. Indeed, subtraction of multiples of
homogeneous relations reduces the leading monomial whenever it belongs
to the initial ideal, and a nonzero dependence among the remaining
monomials would have leading monomial in that ideal.

Only finitely many monomial ideals can have this quotient Hilbert function.
Otherwise, starting with infinitely many distinct such ideals, choose
nested infinite subsequences agreeing through each successive degree.
This is possible since each degree contains only finitely many monomials.
The stabilized memberships define a monomial ideal with the same quotient
Hilbert function. To check closure under multiplication by a
monomial it suffices to take a truncation containing the product.

This limiting ideal has finitely many minimal monomials under divisibility.
In an infinite list of distinct minimal exponent vectors, one could pass
successively to infinite subsequences nondecreasing in each coordinate.
For a single coordinate this is possible because an infinite sequence of
nonnegative integers either repeats some value infinitely often or has a
strictly increasing subsequence. After the finitely many coordinates, two
distinct vectors would be comparable, contrary to minimality. Every
monomial in the ideal is divisible by a minimal one by descent. Once the
truncation includes all their degrees, every ideal in the corresponding
subsequence contains the limiting ideal. Equality of Hilbert functions
forces equality of ideals, a contradiction.

Take $b(h)$ to bound the weighted degrees of the minimal generators of
all these possible initial ideals. For each minimal generator of the
actual initial ideal, choose a homogeneous relation with that leading
monomial. Leading-term reduction now expresses every field
relation in the ideal generated by the chosen ones.

Over $R$ the presentation in each degree is a surjection onto a free
module, so it splits as a map of modules. Its kernel therefore reduces
to the kernel of the presentation over $k$. Lift the bounded field
relations homogeneously to this kernel. In each degree the quotient of
the relation module by the corresponding part of the ideal of lifts is
finite over $R$ and zero modulo $t$, hence zero by Nakayama's lemma.
This gives an existence bound for relation degrees.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{square:main}]
Lemmas~\ref{square:1} and \ref{square:2} give the polarized smoothing.
Lemmas~\ref{square:3} and \ref{square:4} identify its Hilbert function
and weight filtration. Lemma~\ref{square:5} gives the comparison of
fibres and dimensions, realizes every $Q\ne O$ and proves the necessary
generator degrees, including non-finite generation for nontorsion $Q$.
For finite order, Lemma~\ref{square:6} gives the matching upper bound and
Lemma~\ref{square:7} gives the uniform relation bound.
\end{proof}

This proves Theorem~\ref{th:introends}. Even for fixed $m,d$ and fixed
Hilbert functions, the isomorphism classes of the two polarized fibres
determine neither finite generation nor a uniform degree bound in the
finitely generated cases. Nevertheless, the single formula
\eqref{square:eq2} describes the filtration in every degree.

\subsection{The full list of generator degrees}\label{square:sub4}
We compute the dimension of the space of generators modulo products in
each section degree. Apart from the first boundary piece, only defects
one through four can contribute new generators in degrees greater than one.

\begin{corollary}\label{square:8}
Let $I\coloneqq A_+$ and $g_q\coloneqq\dim_k(I/I^2)_q$. For nontorsion
$Q$ we have
\begin{equation}\label{eq:square:counts}
 g_1=3,\qquad
 g_q=\begin{cases}
 1,&q\equiv3\pmod5\ \text{or}\ q\in\{2,4,6,11\},\\
 0,&\text{otherwise}
 \end{cases}\qquad(q>1).
\end{equation}
If $Q$ has order $h>1$, the same formula holds for $q<5h$, while
$g_{5h}=1$ and $g_q=0$ for $q>5h$. In both cases $g_q$ is also the
minimal number of homogeneous algebra generators of $\mathcal A$ over
$R$ in degree $q$.
\end{corollary}
\begin{proof}
In each bidegree we compute the codimension of the span of products of
two elements of positive section degree. We have $g_1=3$ by
Lemma~\ref{square:3}. We may now assume $q>1$ and, in the finite-order
case, $q\le5h$ by Lemma~\ref{square:6}. Every nonzero piece of smaller
positive section degree then has strictly positive defect. By
Lemma~\ref{square:5} the only contribution of defect zero is the first
boundary generator in the finite-order case.

For $3q<l\le4q$ the preceding bundle in \eqref{square:eq3} is
$M_{q,l}(-[S_{12}])$. Hence the quotient records the value of a residual
section at $S_{12}$ and has dimension one. In the decomposition into
$(1,3)$ and $(1,4)$ of Lemma~\ref{square:6}, choose for each summand a
residual section nonzero at $S_{12}$. This is possible by the pencil
argument, since the bundles have degrees two and three. The product has
nonzero value at $S_{12}$, so it spans the quotient. As $q>1$, it lies
in $I^2$.

In the lower range put
\[
 s\coloneqq3q-l\ge0,\qquad M\coloneqq T(-[S_{12}]),\qquad
 N\coloneqq\mathcal O_E(-[S_{12}]-C').
\]
Then
\[
 M_{q,l}=M^qN^s,\qquad \delta=2q-5s,\qquad M^5N^2=\eta.
\]
If $\delta\ge5$, subtracting $(1,3)$ leaves $s$ unchanged and a residual
degree $\delta-2\ge3$. Multiplication by sections of the degree-two
bundle $M$ is surjective by the pencil calculation, so these pieces also
lie in $I^2$.

For $1\le\delta\le4$ the preceding space $W_{q,l-1}$ is zero, since
either $l-1<2q$ or the preceding defect $\delta-5$ is negative. Every
contributing factor also lies in the lower range, since $l'>3q'$ implies
$5l'-13q'\ge2q'+5\ge7$. Both factors have positive defect, so they too
have zero preceding space. Thus in these four cases we are computing
ordinary products of complete spaces of residual sections, with both
$s$ and $\delta$ additive.

For $\delta=1$ we have $s=2j+1$ and $q=5j+3$ with $j\ge0$. The bundle
is $M^3N\eta^j$, of degree one. Its section contributes one generator
by Lemma~\ref{square:5}. Denote the unique zero of a nonzero section by
$Z_j$. Distinct indices under consideration give distinct points, since
the corresponding bundles differ by powers of $\eta$ and in the
finite-order case $0\le j<h$.

For $\delta=2$ we have $s=2j$ and $q=5j+1$, with $j\ge1$ since $q>1$.
The target has dimension two. Both factors must have defect one, so the
divisors of their products are
\[
 [Z_a]+[Z_b],\qquad a,b\ge0,\quad a+b=j-1.
\]
Conversely every such pair occurs, since the corresponding values of $s$
sum to $2j$ and the section degrees to $5j+1$. For $j=1,2$ there is only
one unordered pair, so the product span has codimension one. For $j\ge3$
the pairs $(0,j-1)$ and $(1,j-2)$ give different divisors and hence
independent sections. We obtain one generator in degrees $6$ and $11$
whenever they lie in the range under consideration.

For $\delta=3$ we have $s=2j+1$ and $q=5j+4$. The only splitting of
the defect is $1+2$, up to order. For each $0\le a\le j$ the factor of
defect one has zero $Z_a$, while the other factor has $s'=2(j-a)$ and
bundle $M_{q,l}(-[Z_a])$ of degree two. The products for this $a$ fill
the hyperplane of sections vanishing at $Z_a$. When $j=0$ there is just
one hyperplane, leaving codimension one in section degree $4$. For
$j\ge1$ the hyperplanes at $Z_0$ and $Z_1$ have intersection of dimension
one by Riemann--Roch applied to $M_{q,l}(-[Z_0]-[Z_1])$. They are
therefore distinct and span the three-dimensional target.

For $\delta=4$ we have $s=2j$ and $q=5j+2$. Removing $(1,3)$ gives the
two degree-two bundles $M$ and $M\eta^j$. For $j>0$ they are distinct,
since $j<h$ in the finite-order range, and multiplication is surjective
by the calculation in Lemma~\ref{square:6}. For $j=0$ both values of $s$
in a decomposition must be zero. As $q=2$, the only factors then have
bidegree $(1,3)$. Multiplication for the two equal bundles has rank three
in a four-dimensional target, giving one generator in degree $2$.

These codimensions give \eqref{eq:square:counts} and its finite-order
modification. A homogeneous generating set must span $I/I^2$, and lifts
of a homogeneous basis generate by induction on section degree. Over $R$
the quotient by products in each positive degree is a finite module.
By right exactness its reduction is the corresponding quotient over $k$,
since the multiplication maps reduce to those of $A$. Nakayama's lemma
and the same induction on degree give exactly the same minimal counts
over $R$.
\end{proof}

\section{The embedded limit on a polygon}\label{sec:poly}
We compute the limit of the diagonal tensors when a smooth genus-one curve specializes to a polygon. The multidegree of the limiting line bundle has a simple description in terms of a sorted list. To recover the inclusion in the given tensor spaces, we also compute the orders of the generic comparison along products of components.

Let $R$ be a discrete valuation ring with uniformizer $\pi$, fraction field $K$, and residue field $k$. Let $\psi\colon X\to\operatorname{Spec}R$ be a proper flat finitely presented curve with smooth geometrically connected generic fibre $E$ of genus one. Assume that the geometric closed fibre is a polygon, that is, a cycle of rational curves joined at ordinary nodes. We include the two-gon with two parallel edges and the one-gon consisting of an irreducible nodal rational curve. Let $L$ be relatively ample of degree $n=md$, where $m,d\ge1$.

For $q>0$ put $V_q\coloneqq H^0(X,L^q)$ and $W_q\coloneqq V_q^{\otimes m}$, suppressing line factors from the base. In
\[
 W_{q,K}=H^0\bigl(E^m,(L_K^q)^{\boxtimes m}\bigr)
\]
let $J_{q,K}$ consist of the sections belonging simultaneously to the ordinary powers $I_{ij}^{qd}$ of the ideals of the pair diagonals. We consider the graded algebra $\mathcal A$ with slotwise multiplication and pieces
\[
 W_0=\mathcal A_0\coloneqq R,\qquad
 \mathcal A_q\coloneqq W_q\cap J_{q,K}\quad(q>0).
\]
To retain the Hodge line $\mathbb E\coloneqq \psi_*\omega_{X/R}$, tensor $W_q$ with $\mathbb E^{-qd\binom m2}$ and $J_{q,K}$ with its generic fibre. A single frame of $\mathbb E$ removes these twists compatibly in all weights.

Pass to a complete strictly henselian trait and resolve the nodes to obtain a regular model $Y$. We keep the notation for the base and write $L$ for the pullback. Choose a section $O$ in the smooth locus and number the components $C_v$, $v\in\mathbb Z/N\mathbb Z$, cyclically with $O$ on $C_0$. Form a nondecreasing list $h_1,\ldots,h_n$ in $[0,N)$ in which $v$ occurs $p_v\coloneqq\deg_{C_v}L$ times. Write the list in $m$ successive rows of length $d$. We use the column sums and their multiplicities modulo $N$:
\begin{equation}\label{eq:poly:sort}
 z_r\coloneqq\sum_{j=0}^{m-1} h_{r+jd}\quad(1\le r\le d),\qquad
 p'_w\coloneqq\#\{r:1\le r\le d,\ z_r\equiv w\pmod N\}.
\end{equation}

\begin{theorem}\label{poly:main}
The following assertions hold for the model just described. They also hold starting with any projective split regular polygon model with a smooth origin and a line bundle $L$ of nonnegative multidegree and total degree $md$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Up to line factors from the base, $L_K(-d(m-1)[O])$ extends to a line bundle $T$ on $Y$ of multidegree $p'$. The powers of a single generic comparison induce the graded algebra isomorphisms and inclusion
\begin{equation}\label{eq:poly:inclusion}
\begin{aligned}
 \bigoplus_{q\ge0}H^0(Y,T^q)&\simeq\mathcal A,\\
 \bigoplus_{q\ge0}H^0(Y_k,T_k^q)&\simeq\mathcal A/\pi\mathcal A
 \lhook\joinrel\longrightarrow\bigoplus_{q\ge0}W_q/\pi W_q.
\end{aligned}
\end{equation}
The inclusion is the reduction of the prescribed saturated inclusion. For each $w$, the minimum of the comparison orders over products $\prod_j C_{i_j}$ with $\sum_j i_j=w$ in $\mathbb Z/N\mathbb Z$ is zero, even if $p'_w=0$.
\item Contracting the chains of degree zero for $T_k$ gives a polygon with an ample line bundle of degree $d$ and the same graded section ring.
\item The maximal weights required for algebra generators and for generators of the ideal of relations are $r$ and $b$, respectively, where
\[
\begin{array}{c|rrrr}
 d&1&2&3&\ge4\\ \hline
 r&3&2&1&1\\
 b&6&4&3&2
\end{array}
\]
These bounds hold for the trait algebra and the special algebra, also when all spaces through weight $r$ are used as generators. They descend to the original trait. The same bounds hold for the section ring of an ample line bundle of degree $d$ on a geometrically integral projective curve of arithmetic genus one over a field.
\end{enumerate}
\end{theorem}

\subsection{Models and the generic map}\label{poly:sub1}
We first justify the changes of model and identify the generic diagonal tensors with sections on $E$. By the extension criterion on the product, the integral comparison then reduces to orders along its special components.

\begin{lemma}\label{poly:1}
Formation of $\mathcal A_q$ commutes with flat local extensions of traits. Resolving a split node of thickness $a$ inserts $a-1$ vertices of degree zero and leaves $V_q$ unchanged. The fibre product $Y_R^m$ is normal, and
\[
 H^0\bigl(Y_R^m,(L^q)^{\boxtimes m}\bigr)=H^0(Y,L^q)^{\otimes m}.
\]
\end{lemma}
\begin{proof}
The intersection defining $\mathcal A_q$ is the kernel of $W_q\to W_{q,K}/J_{q,K}$. Global sections commute with flat base change, as one sees from the equalizer for a finite affine cover of a separated scheme. The same holds for the kernels of the generic restriction maps defining $J_{q,K}$. Inverting $\pi$ in the new discrete valuation ring gives its fraction field, so flat base change preserves the kernel defining $\mathcal A_q$ as well.

The original family is projective by properness and relative ampleness, and the blowups used below are projective. We use finiteness of coherent cohomology on projective schemes over Noetherian rings \cite[III, Theorem 5.2]{hart}. The section modules are finite and, by flatness, torsion free, hence free. The quotient $W_q/\mathcal A_q$ is torsion free as a submodule of a $K$-vector space, so $\mathcal A_q$ is a direct summand. The Hodge line is free as well. Indeed, the relative dualizing sheaf of these flat local complete intersection curves is invertible, locally the relative canonical bundle of a smooth ambient scheme tensored with the inverse conormal determinant. Its sections are torsion free of generic rank one.

Strict henselization and completion are faithfully flat. The singular subscheme of the nodal fibre is finite and geometrically reduced, and the branch pairs are separable. Thus the nodes and their branches split over the strictly henselian trait. The rational normalizations split because they have rational branch points. Smooth residue points lift to sections by henselian smooth lifting.

At a split node the completed local equation is $xy=u\pi^a$ for a unit $u$ and an integer $a\ge1$, the thickness. To see this, lift the two special parameters. Completeness gives a surjection from $R[[x,y]]$ onto the completed local ring. By flatness the kernel reduces modulo $\pi$ to $(xy)$, so a lift of $xy$ generates it. At stage $j\ge1$ write the nonconstant part of the error modulo $\pi^{j+1}$ as $\pi^j(xf+yg)$. Replacing $y,x$ by $y+\pi^jf,x+\pi^jg$ absorbs this part into the product. The changes converge and leave only a constant besides $xy$. If the constant were zero, $x=y=0$ would define a section in the relative singular locus, since the completed relative Jacobian ideal would be $(x,y)$. This contradicts generic smoothness. We absorb the unit into one parameter.

The surface is regular for $a=1$. For $a\ge2$ blow up the closed point. In the $x$-chart, substitution of $\pi=xu$ and $y=xv$ gives $v=x^{a-2}u^a$ and $xu=\pi$, so this end chart is regular. The $y$-chart is symmetric. In the middle chart the equation is
\[
 (x/\pi)(y/\pi)=\pi^{a-2}.
\]
For $a=2$ the exceptional conic is a single smooth rational curve. For $a>2$ the two exceptional lines meet in the middle chart, where the thickness is now $a-2$. Induction gives $2+(a-3)=a-1$ inserted components for $a\ge3$. The calculation also applies when the branches lie on the same original component. The pulled-back line bundle has degree zero on each exceptional curve.

Both the original surface and $Y_R^m$ are integral. Their generic fibres are smooth and geometrically integral, and flatness embeds each affine coordinate ring into its generic localization. Both schemes are locally complete intersections by the smooth and nodal charts, using separate variables over $R$ for the equations of the product. In particular they are Cohen--Macaulay. They are regular in codimension one, since the vertical points of codimension one are the generic points of reduced components in the relative smooth locus.

We recall the extension criterion in this situation. If a local fraction $a/b$ with $b\ne0$ is not regular, the class of $a$ generates a nonzero submodule of $\mathcal O/(b)$. An associated prime of this submodule has height one, since it is associated to $\mathcal O/(b)$ and $b$ is regular in the Cohen--Macaulay local ring \cite[\S\S16--17, 21]{mat}. The fraction therefore fails to be regular in a height-one discrete valuation ring. This proves normality and gives the same criterion for rational sections in local frames. Resolution is an isomorphism at every codimension-one point of the original surface, so sections upstairs extend downstairs by this criterion. Conversely, every section downstairs pulls back.

Finally, project $Y_R^m$ onto the product of all but one factor. By flat base change along that product, the pushforward of the line bundle from the omitted factor is the constant module of its sections. Tensoring in local frames with the line bundle from the remaining factors and iterating gives the asserted tensor formula. The argument works over fields as well.
\end{proof}

\begin{lemma}\label{poly:2}
Let $(E,O)/K$ be a pointed smooth projective geometrically connected curve of genus one and $L_K$ a line bundle of degree $md$. Write $\sigma\colon E^m\to E$ for addition, $G\coloneqq\sum_{i<j}\Delta_{ij}$, and, in base frames, $T_K\coloneqq L_K(-d(m-1)[O])$. There is an isomorphism
\[
 \sigma^*T_K\simeq L_K^{\boxtimes m}(-dG).
\]
Let $\theta$ be its composite with the inclusion into $L_K^{\boxtimes m}$. For each $q>0$ the map $s\mapsto \theta^{\otimes q}(\sigma^*s)$ identifies $H^0(E,T_K^q)$ with $J_{q,K}$, compatibly with multiplication.
\end{lemma}
\begin{proof}
For a line bundle of degree $e$ on $E$, its parameter is its class minus $e[O]$ in $\operatorname{Pic}^0(E)$, identified with $E$ by $P\mapsto[P]-[O]$. Pullback by translation by $t$ subtracts $et$ from this parameter. This is the degree-zero divisor criterion for a pointed elliptic curve \cite[III, Proposition 3.4 and Corollary 3.5]{silver}. Equivalently, one represents each degree-one class by its unique effective point and adds point classes.

Fix all but one coordinate at the generic point of the product of the other factors, writing $P_j$ for their values. In the moving coordinate both line bundles have degree $d$ and parameter that of $L_K$ minus $d\sum_jP_j$. Their ratio is therefore trivial on this generic fibre. A rational trivialization there has vertical divisor on the product. By dimension and geometric integrality of the fibres, each vertical prime is the entire inverse image of a prime divisor on the base of the projection. The base is smooth, so these divisors are Cartier. Thus the ratio is pulled back from the other factors. Restricting the removed coordinate to $O$ identifies this pullback factor. Repeating the argument on the remaining coordinates gives the isomorphism up to a constant line.

If we retain the Hodge twist, evaluation at $(O,\ldots,O)$ gives the additional factor
\[
 (O^*L_K)^{m-1}\mathbb E_K^{-d(m-1)}
\]
on $T_K$. Indeed, the conormal identification and evaluation of invariant differentials identify each $\mathcal O(-\Delta_{ij})$ there with the cotangent line $\mathbb E_K$, just as for $\mathcal O(-[O])$ at $O$.

The diagonals are distinct prime Cartier divisors. By the height-one criterion of Lemma~\ref{poly:1}, local division by the equation of $qdG$ is regular precisely when the section belongs to each of the indicated ordinary powers. The change of coordinates $(P_1,\ldots,P_m)\mapsto(\sum_j P_j,P_2,\ldots,P_m)$ identifies $\sigma$ with a projection. Its fibres are proper geometrically connected products with only constant functions, so all sections of $\sigma^*T_K^q$ are pullbacks. Using the powers of the same $\theta$ gives compatibility also for products of unequal weights.
\end{proof}

\subsection{The comparison on a regular core}\label{poly:sub2}
We compute the order of $\theta$ along a product of components by varying one coordinate at a time. Over the local ring at the generic point of the other components, addition in the moving coordinate is a translation. We therefore need the action of translations on the regular model, but no addition map at pairs of nodes.

\begin{lemma}\label{poly:3}
Let $Y/R$ be a split regular polygon model as in Theorem~\ref{poly:main}, with a smooth origin. For $N\ge2$ define
\[
 \partial f(v)\coloneqq f(v-1)+f(v+1)-2f(v).
\]
The image of $\partial$ on integral vectors consists of the vectors $b$ satisfying
\[
 \sum_v b_v=0,\qquad \sum_v v b_v\equiv0\pmod N.
\]
The line bundle $T_K$ of Lemma~\ref{poly:2} extends to $Y$ with multidegree $p'$. Translation by a $K$-rational point extends to an automorphism of $Y$ that shifts the vertices by the specialization index of the point. These assertions also hold after localizing the product of the other factors at the generic point of a product of special components.
\end{lemma}
\begin{proof}
For $N\ge2$ the intersection matrix of the components is $\partial$. Each edge contributes one intersection, including both edges of a two-gon, and the full fibre $\operatorname{div}(\pi)$ has intersection zero with every component. To solve $\partial f=b$, put $g_v\coloneqq f(v)-f(v-1)$. The recurrence $g_{v+1}-g_v=b_v$ gives a periodic $g$ exactly when $\sum_v b_v=0$. In that case
\[
 \sum_{v=0}^{N-1}g_v
 =Ng_0+\sum_{j=0}^{N-1}(N-1-j)b_j
 =Ng_0-\sum_{j=0}^{N-1}j b_j.
\]
We can choose an integral $g_0$ making this sum zero exactly under the stated congruence. Then $g$ integrates to a periodic integral $f$. In particular the kernel of $\partial$ consists of constants.

The initial extension $L(-d(m-1)[O])$ has multidegree $(p_v)_v-d(m-1)\mathbf e_0$, where $\mathbf e_0$ is the unit vector at the origin. Its total degree is $d$, and its first moment agrees modulo $N$ with that of $p'$ because
\[
 \sum_{r=1}^d z_r=\sum_{i=1}^n h_i
\]
as integers. We can therefore twist by $\mathcal O_Y(\sum_v f_v C_v)$ to obtain the desired extension $T$. For $N=1$ the initial extension already has the required degree. The moment congruence establishes existence for the proposed $p'$. The minimum comparison orders computed below show that this multidegree gives the saturated lattice.

Every $K$-rational point extends by properness to a section. It meets the smooth locus, since at a node $xy=\pi$ two positive integral valuations cannot sum to one. The index of the component it meets is its specialization index. For $P,Q\in E(K)$ the divisor $[P]+[Q]-[P+Q]-[O]$ is principal. Its closure differs from a principal divisor by a vertical divisor, so the first moment of its component degrees is zero modulo $N$. As each section meets its component with multiplicity one, specialization indices are additive. For $N=1$ this is automatic.

We next show that $Y$ is the minimal proper regular model. We use the minimal model theorem in \cite[opening of \S4, immediately before Theorem 4.1]{lt}. Over a Dedekind scheme a proper regular connected generic curve of positive arithmetic genus has a unique minimal proper regular model if the base is excellent or the curve is smooth. Here the base is a discrete valuation ring and the generic curve is smooth of genus one. Minimality is relative to the generic identification, in the sense that every proper regular model with that identification dominates the minimal one.

Consider a proper birational morphism from $Y$ to a regular model inducing the given generic identification. It is surjective and hence cannot contract the entire special fibre. If it contracts any components, take a maximal consecutive chain of them, numbered locally as $C_1,\ldots,C_s$. No such proper nonempty chain exists in a one-gon. Choose a section through a smooth point of $C_1$. Such sections exist on every component over the split henselian base and persist under base change. For a split model without these lifts we may test the contraction after strict henselization, which preserves regularity.

The image section is Cartier on the regular target. Its pullback is the original section plus a vertical divisor supported on contracted components, since every noncontracted component maps onto a vertical curve. The pullback has degree zero on each contracted component. Its vertical coefficients along our chain must thus satisfy
\[
 2a_i-a_{i-1}-a_{i+1}=\mathbf1_{i=1},\qquad a_0=a_{s+1}=0.
\]
The solution is $a_i=(s+1-i)/(s+1)$ for $1\le i\le s$, contradicting integrality of $a_s=1/(s+1)$. Hence the morphism has finite fibres. A proper quasi-finite morphism locally of finite presentation is finite \cite[IV.3, 8.11.1]{ega4b}, and here finite type over a Noetherian target gives local finite presentation. A finite birational morphism from an integral scheme to a normal integral scheme is an isomorphism by integral closedness. Applying this to the map to the minimal model proves the claim.

Uniqueness of the minimal model, with the generic identification changed by translation, now extends each translation to an automorphism of the whole model. Testing on sections through each component and using additivity of specialization indices gives the asserted shift.

Finally, the product of the other factors is smooth over $R$ at the generic point of the chosen product of special components. Its local ring there is a discrete valuation ring with parameter $\pi$. When there are no other factors we take $R$ itself. The base-changed surface remains regular by the equation $xy=\pi$ at the nodes and smoothness elsewhere. The fibre is the same split polygon after residue extension, so the preceding argument applies.
\end{proof}

\begin{lemma}\label{poly:4}
Use the extension $T$ of Lemma~\ref{poly:3}. For $\mathbf i=(i_1,\ldots,i_m)$ put $w\coloneqq\sum_j i_j\pmod N$ and write $\theta_q(s)\coloneqq \theta^{\otimes q}(\sigma^*s)$. There are integers $c(\mathbf i)$ such that for every $q>0$ and every nonzero rational section $s$ of $T_K^q$,
\begin{equation}\label{poly:eq1}
 \operatorname{ord}_{\prod_j C_{i_j}}\theta_q(s)
 =\operatorname{ord}_{C_w,T^q}s+q c(\mathbf i).
\end{equation}
For $N\ge2$, writing $\partial_j$ for $\partial$ in the $j$th coordinate, we have
\begin{equation}\label{poly:eq2}
 \partial_j c(\mathbf i)=p_{i_j}-p'_w-d\sum_{k\ne j}\mathbf1_{i_j=i_k}.
\end{equation}
\end{lemma}
\begin{proof}
Localize the other factors as in Lemma~\ref{poly:3}. Addition in the moving coordinate $j$ is translation by the sum of the other tautological points. The extended automorphism sends $C_{i_j}$ onto the residue extension of $C_w$. The order of $s$ along $C_w$ is unchanged by this extension, since $\pi$ remains a parameter and a nonzero residue stays nonzero at the extended generic point. On the product side the local ring at the generic point of $\prod_j C_{i_j}$ is unchanged by the localization. Denote the vertical order of the rational line map $\theta$ from the translated $T$ to the external line there by $c(\mathbf i)$. Its $q$th power has order $q c(\mathbf i)$, proving \eqref{poly:eq1}. Applying this identity to one nonzero rational section in weight one shows that the order is independent of the choice of moving coordinate.

On this localized surface the horizontal divisor of $\theta$ is $d$ times the sum of the other sections. Indeed, the diagonals involving the moving coordinate give precisely these sections, while the fixed entries are generically distinct. All external line factors other than the moving one come from the local base and have degree zero on $C_{i_j}$. Thus the line bundle of the map has degree $p_{i_j}-p'_w$ on $C_{i_j}$. The horizontal divisor contributes $d\sum_{k\ne j}\mathbf1_{i_j=i_k}$ to this degree and the vertical divisor contributes $\partial_j c(\mathbf i)$. Equating the two expressions gives \eqref{poly:eq2}.
\end{proof}

\subsection{The minimum in each sum class}\label{poly:sub3}
We solve the difference equations by a piecewise-linear function on configurations of points on a circle. The column sums in \eqref{eq:poly:sort} determine intervals on which the minimum is attained. The essential point for saturation is that the minimizing configurations include an integral tuple above every residue class of the sum.

\begin{lemma}\label{poly:5}
Extend the list $h$ to all integral indices by $h_{i+n}=h_i+N$, and define $z_r$ for all $r\in\mathbb Z$ by the unreduced sum in \eqref{eq:poly:sort}. Let $F$ and $F_{\mathrm{out}}$ be continuous piecewise-linear functions with integral values at zero and with slopes $i$ and $r$ on the nonempty intervals $(h_i,h_{i+1})$ and $(z_r,z_{r+1})$, respectively. For ordered lifts $x_1\le\cdots\le x_m\le x_1+N$ put
\begin{equation}\label{eq:poly:potential}
 D(x)\coloneqq\sum_{j=1}^m\bigl(F(x_j)-d(j-1)x_j\bigr)
 -F_{\mathrm{out}}\left(\sum_j x_j\right).
\end{equation}
Then $D$ defines a symmetric function of the points on $\mathbb R/N\mathbb Z$. On integral tuples $c-D$ is constant. For every residue class modulo $N$ there is an integral tuple with sum in that class at which $D$ attains its global minimum.
\end{lemma}
\begin{proof}
Replacing $r$ by $r+d$ in the column sum removes $h_r$ and adds $h_{r+n}$, so $z_{r+d}=z_r+N$. Both lists are nondecreasing, with each repeated breakpoint contributing its full multiplicity to the jump in slope. For either list, denoted by $b_1,\ldots,b_s$ with $b_{s+1}=b_1+N$, let $U$ denote the corresponding function. At $b_1$ its increment over one period is
\[
 U(b_1+N)-U(b_1)=\sum_{i=1}^s i(b_{i+1}-b_i)
 =s(b_1+N)-\sum_{i=1}^s b_i.
\]
The slopes at points a period apart differ by $s$ away from breakpoints. By continuity the increment is therefore $U(t+N)-U(t)=s(t+N)-\sum_{i=1}^s b_i$ for every $t$.

Write $z\coloneqq\sum_j x_j$. Moving $x_1$ to the end of the list as $x_1+N$ changes $\sum_j(j-1)x_j$ by $mx_1-z+(m-1)N$. The corresponding change in $D$ is
\[
 n(x_1+N)-\sum_{i=1}^n h_i-d\bigl(mx_1-z+(m-1)N\bigr)
 -d(z+N)+\sum_{r=1}^d z_r=0.
\]
Such rotations and their inverses account for all changes of cut, including a tie split across the endpoints and a translation of all lifts by a period. Sorting the entries thus gives a well-defined symmetric function.

Choose a local cut away from all entries. In these coordinates the ordering term in \eqref{eq:poly:potential} is $-d\sum_{i<j}\max(x_i,x_j)$. As one coordinate varies, the jump in slope at a value $v$ of that coordinate is $p_v$, less $d$ for each collision and less $p'_w$, where $w$ is the residue of the sum $z$ modulo $N$. When the fixed entries are integral, every breakpoint is integral. The jump in slope at an integer then equals the second difference of the values there. Consequently $D$ satisfies \eqref{poly:eq2}, with both neighbours counted even for $N=2$. By Lemma~\ref{poly:3}, $c-D$ is constant in each coordinate and hence constant on integral tuples. For $N=1$ there is just one integral configuration modulo the period.

To locate the minimum, set $u_j(r)\coloneqq h_{r+(j-1)d}$ and $u(r)\coloneqq(u_1(r),\ldots,u_m(r))$. Consider the boxes
\[
 \mathcal B_r\coloneqq\prod_{j=1}^m [u_j(r),u_j(r+1)].
\]
Every point of $\mathcal B_r$ is an ordered lift because $u_j(r+1)\le u_{j+1}(r)$ for $j<m$ and $u_m(r+1)\le h_{r+n}=u_1(r)+N$. The sums range over $[z_r,z_{r+1}]$. On each nondegenerate coordinate interval, $F(x_j)-d(j-1)x_j$ has slope $r$, the slope of $F_{\mathrm{out}}$ on the sum interval when it is nondegenerate. Thus $D$ is constant on each box. Consecutive boxes share the corner $u(r+1)$, so these constants have a common value $D_{\min}$.

For arbitrary ordered lifts choose $r$ with $z_r\le z\le z_{r+1}$. The function $F$ is convex. At $u_j(r)$ it has a supporting line of slope $r+(j-1)d$, even when the breakpoint is repeated. Summing the supporting inequalities gives
\[
 D(x)-D(u(r))\ge r\sum_j\bigl(x_j-u_j(r)\bigr)-\bigl(F_{\mathrm{out}}(z)-F_{\mathrm{out}}(z_r)\bigr)=0.
\]
Equality requires contact with every supporting line. For the supporting line in coordinate $j$ the contact interval is exactly $[u_j(r),u_j(r+1)]$, a singleton when the slope is skipped. Thus the boxes describe all minimizers.

For an integer $z\in[z_r,z_{r+1}]$, start at $u(r)$ and distribute $z-z_r$ integral increments among the coordinates. One can fill each coordinate up to its capacity $u_j(r+1)-u_j(r)$ or until no increment remains, since the capacities sum to $z_{r+1}-z_r$. The resulting integral point of $\mathcal B_r$ has sum $z$. One period of these intervals covers all residue classes.
\end{proof}

\begin{lemma}\label{poly:6}
Normalize $\theta$ by multiplying it by $\pi^{-\min c}$. With $D_{\min}$ the minimum in Lemma~\ref{poly:5}, the new orders satisfy $c=D-D_{\min}$ on integral tuples. For every $q>0$ the normalized $\theta_q$ identifies $H^0(Y,T^q)$ with $\mathcal A_q$. Specialization gives the full section ring with its multiplication and embedding as in \eqref{eq:poly:inclusion}.
\end{lemma}
\begin{proof}
Scaling $\theta$ by a power of $\pi$ shifts every comparison order by the same integer in weight one and by $q$ times that integer in weight $q$. Since $c-D$ is constant on integral tuples and $D$ attains its minimum there, the single normalization gives $c=D-D_{\min}$. In particular $c\ge0$, and by Lemma~\ref{poly:5} every sum class contains a tuple with $c=0$.

For a nonzero regular generic section $s$ of $T_K^q$, all horizontal orders of $s$ and $\theta_q(s)$ are nonnegative. Applying Lemma~\ref{poly:1} and \eqref{poly:eq1} to the vertical orders gives, with $w=\sum_j i_j\pmod N$,
\begin{equation}\label{eq:poly:orders}
\begin{aligned}
 \theta_q(s)\in W_q
 &\iff \operatorname{ord}_{C_w}s+q c(\mathbf i)\ge0
       \quad\text{for every }\mathbf i\\
 &\iff \operatorname{ord}_{C_w}s\ge0\quad\text{for every }w.
\end{aligned}
\end{equation}
For the second equivalence, one may test the first family of inequalities on a minimizing tuple over each $w$. Conversely, nonnegative component orders suffice because $c\ge0$. The last condition is precisely regularity on $Y$. Lemma~\ref{poly:2} identifies the entire generic kernel, so the equality of lattices holds inside the given tensor space. In weight zero a generic constant extends exactly when it belongs to $R$. All identifications respect products.

We next check that sections reduce onto the full special section spaces. Let $M_0$ be a line bundle of nonnegative multidegree and positive total degree on a split polygon. In the normalization sequence for $M_0$, the cokernel of the inclusion into the sum of the pushforwards from the normalized components is one fibre at each node. The quotient map takes differences of endpoint values using the prescribed gluing, since regular functions on the two branches have equal constant terms at the node.

The map on sections to the node differences is surjective. Starting after a positive-degree component, prescribe an outgoing value and propagate the required differences along the intervening degree-zero chain, using constant sections on its components. Do this for each chain, including empty chains. On each positive-degree normalization one can interpolate the two prescribed endpoint values independently, even if both ends correspond to the same node. On $\mathbb P^1$ a line bundle of degree $e\ge0$ has vanishing $H^1$ and a space of sections of dimension $e+1$. The normalization sequence therefore gives
\[
 H^1(M_0)=0,\qquad h^0(M_0)=\deg M_0,
\]
since the numbers of components and nodes agree.

Apply this calculation to $T_k^q$ and $L_k^q$ on $Y_k$ and to $L^q|_{X_k}$ on the original polygon, after splitting if necessary. The exact sequence for multiplication by $\pi$ shows that multiplication by $\pi$ is surjective on the corresponding finite $H^1$ modules over $R$. They vanish by Nakayama's lemma, so sections reduce onto all special sections. In weight zero the only functions on a connected reduced split polygon are constants. Finally, saturation gives an injection $\mathcal A_q/\pi\mathcal A_q\to W_q/\pi W_q$. Thus the special section ring has the claimed multiplication in the actual special tensor spaces.
\end{proof}

\begin{corollary}\label{poly:7}
For a special section of positive weight, its tensor restricts nontrivially to $\prod_j C_{i_j}$ if and only if $c(\mathbf i)=0$ and the section restricts nontrivially to $C_{\sum_j i_j}$. Contracting the degree-zero chains of $T_k$ with the induced gluing preserves the entire section algebra.
\end{corollary}
\begin{proof}
Lift the section by Lemma~\ref{poly:6}. On a reduced component a regular lift has nonzero restriction precisely when its order there is zero. Both terms on the right of \eqref{poly:eq1} are nonnegative, so their sum vanishes exactly under the two stated conditions, independently of the lift.

Retain the normalizations of the positive-degree components and identify the two ends across each maximal degree-zero chain. On each deleted component the line bundle is trivial, so evaluation at either end identifies its space of sections with the corresponding fibre. Composing these identifications with the node gluing maps along the chain gives the gluing at the new node, also when the two ends lie on the same retained component. For the $q$th power the identification is the $q$th tensor power of this map. Sections on the new polygon therefore extend uniquely across the deleted chains, compatibly with multiplication.

The descended line bundle is ample. Indeed, its seventh power has degree at least seven on each normalization, enough to prescribe first jets at both branch ends and at up to two additional smooth points, at most eight scalar conditions. By the local equation of a node, a first jet there consists of a common value and the two branch derivatives. Interpolating with compatible endpoint data thus gives global generation and separation of all length-two subschemes. The point and tangent criterion gives an embedding \cite[II, \S7, Proposition 7.3, after passage to an algebraic closure]{hart}.
\end{proof}

The extension and the normalized comparison are determined up to the following choices. For a fixed generic identification and multidegree, two extensions differ by a vertical divisor in the kernel of $\partial$, hence by a multiple of the full fibre. For a fixed extension two normalized comparisons differ by a unit of $R$, acting in weight $q$ by its $q$th power. The multidegree $p'$ alone does not determine the gluing. Once component models of the given degrees are fixed, rescaling a component isomorphism changes the adjacent gluing scalars by inverse factors. Their oriented product around the cycle is unchanged. Here this scalar comes from the actual extension. The labels also depend on the origin. With $P$ as origin, the sum in the old coordinates is $\sum_i P_i-(m-1)P$.

\begin{example}\label{poly:gap}
The ordinary diagonal kernel on the special fibre can be larger than the reduction of the saturated lattice. Take $m=2$ and degrees $(1,2d-1)$ on a two-gon, with $d\ge3$. Suppose the original components have indices $0,b$ on the subdivision, where $0<b<N$. In \eqref{eq:poly:sort} the first column has sum $b$ and the other $d-1$ columns have sum $2b$. These residues are distinct, even when $2b$ modulo $N$ is an inserted vertex. The selected space in weight one has dimension $d$.

In contrast, the ordinary kernel in weight one on the original fibre has dimension at least $(d-2)^2$. On the square of the high-degree normalization, take the $d$th power of the diagonal equation and multiply in each factor by a section cutting out the two attaching points. Multiplication by arbitrary forms of bidegree $(d-3,d-3)$ now gives sections of bidegree $(2d-1,2d-1)$. The endpoint factors allow extension by zero to the other products.

At a diagonal node choose branch parameters $x,y$ with the high-degree branch given by $y=0$. In local frames on the completed product the section has the form
\[
 x_1x_2(x_1-x_2)^d f(x_1,x_2)
\]
for a power series $f$. This expression belongs to the ordinary $d$th diagonal power and vanishes on every other branch product. Elsewhere membership follows from the diagonal factor on the smooth diagonal and is automatic off the diagonal. Restriction to the high-degree product proves independence for a basis of the forms. For $d=5$ we obtain at least $9$ dimensions in the ordinary kernel, compared with $5$ in the embedded limit.
\end{example}

\subsection{Presentations in every weight}\label{poly:sub4}
We compute the defining relations of the section ring as well as the weights of its generators. Work first over an algebraically closed field $k$. Let $C$ be the contracted polygon or any integral projective curve of arithmetic genus one. For an ample line bundle $M$ of degree $d$ on $C$ put
\[
 S_q\coloneqq H^0(C,M^q),\qquad S\coloneqq\bigoplus_{q\ge0} S_q.
\]

\begin{lemma}\label{poly:8}
We have $S_0=k$ and, for $q>0$, $H^1(M^q)=0$ and $\dim S_q=qd$. At every smooth point $P$ we have $h^0(\mathcal O_C(P))=1$. The line bundle $M$ is generated by sections for $d\ge2$. For $d\ge3$ it has a regular section whose zero divisor consists of $d$ distinct smooth points.
\end{lemma}
\begin{proof}
For a polygon the numerical assertions follow from the normalization calculation in Lemma~\ref{poly:6}, applied also to $\mathcal O_C(P)$. On a reducible contracted polygon each component has positive degree. In compatible frames we can prescribe all node values and interpolate on the components. In fact, restriction to any one component is surjective, since we can first prescribe its entire section and then interpolate elsewhere. This gives global generation. Avoiding zeros at the nodes and having only simple zeros on each component are finitely many open conditions. Each is nonempty by surjectivity of restriction and the existence of products of distinct linear factors on $\mathbb P^1$. Their intersection is nonempty because the space of sections is irreducible. A section in this intersection is nonzero on every component, hence regular on the reduced curve.

For an integral curve we prove a vanishing assertion that applies even at singular test subschemes. Let $\mathcal F$ be a torsion-free coherent sheaf of rank one with $\chi(\mathcal F)>0$. There is a nonzero section, which gives an exact sequence
\[
 0\longrightarrow\mathcal O_C\longrightarrow \mathcal F\longrightarrow Q\longrightarrow0
\]
with $Q$ of finite length $\chi(\mathcal F)$, since $\chi(\mathcal O_C)=0$. Suppose $H^1(\mathcal F)\ne0$. The surjection $H^1(\mathcal O_C)\to H^1(\mathcal F)$ is then an isomorphism because its source has dimension one. Hence every section of $Q$ lifts to $\mathcal F$.

Choose a nonzero element in a simple submodule of $Q$ supported at a point $P$. Dividing a lift by the initial section gives a rational function $f$ regular off $P$ but not at $P$. Its class is annihilated by $\mathfrak m_P$, so $f\mathfrak m_P\subset\mathcal O_{C,P}$. If $f\mathfrak m_P\subset\mathfrak m_P$, multiplication by $f$ is a global endomorphism of the ideal sheaf $I_P$. The algebra $H^0(C,\mathcal{E}\!nd(I_P))$ is finite dimensional by \cite[III, Theorem 5.2]{hart}. Evaluation at the generic point would make $f$ algebraic over the algebraically closed field $k$, hence constant, a contradiction.

Otherwise $fa$ is a unit for some $a\in\mathfrak m_P$. For every $b\in\mathfrak m_P$ the quotient $b/a=fb/(fa)$ is regular, so $\mathfrak m_P=(a)$. Thus $P$ is smooth and $f$ has a single simple pole. The resulting nonconstant morphism $C\to\mathbb P^1$ is finite by properness and finiteness of its fibres over the Noetherian target, as in Lemma~\ref{poly:3}. Over the discrete valuation ring at infinity the direct image of $\mathcal O_C$ is finite torsion free. Its reduction has length one because the pole is simple, so its rank is one. The map is birational and hence an isomorphism by normality of $\mathbb P^1$, contradicting the arithmetic genus of $C$. This proves $H^1(\mathcal F)=0$.

For every line bundle $\mathcal D$ on the integral curve, $\chi(\mathcal D)=\deg \mathcal D$. Indeed, adding an effective Cartier divisor changes Euler characteristic by its length, and twisting by a sufficiently high very ample power expresses any line bundle as a difference of effective Cartier divisors \cite[II, Theorem 5.17]{hart}. The vanishing just proved yields the numerical assertions, with $S_0=k$ by properness and integrality. If $Z$ has length $l<d$, then $M I_Z$ is torsion free of rank one and $\chi(M I_Z)=d-l>0$. Thus evaluation on $Z$ is surjective. Taking $l=1$ gives generation when $d\ge2$.

For $d\ge3$ take $Z$ to be the double point at a smooth point. Vanishing on $Z$ imposes two independent linear conditions, varying algebraically with the point through first jets. The incidence of a smooth point and a section with a double zero there has dimension $1+(d-2)<d$, so its image cannot fill $S_1$. Excluding also the proper evaluation hyperplanes at the finitely many singular points leaves a nonzero section with the required divisor.
\end{proof}

\begin{lemma}\label{poly:9}
In the setting of Lemma~\ref{poly:8}, for $d=1$ a minimal presentation has generators of weights $(1,2,3)$ and one sextic relation. For $d=2$ it has generators of weights $(1,1,2)$ and one quartic relation.
\end{lemma}
\begin{proof}
Suppose first that $d=1$. The curve is integral because every component has positive degree. The unique nonzero section $u$ up to scalar cuts out a single smooth point $P$. Indeed, its zero scheme has length one, so the maximal ideal there is principal. Dividing by $u^q$ identifies $S_q$ with the functions whose poles are bounded by $qP$. By Lemma~\ref{poly:8} the functions with poles bounded by $aP$ form a space of dimension $\max(a,1)$ for $0\le a\le q$. Thus this filtration has one basis element of each exact pole order $0,2,3,\ldots,q$ and none of order one. Choose functions $x,y$ of exact pole orders $2,3$ and put $X\coloneqq xu^2$, $Y\coloneqq yu^3$. The monomials
\[
 u^{q-2a-3e}X^aY^e,\qquad a\ge0,\quad e\in\{0,1\},\quad 2a+3e\le q,
\]
realize these orders without repetition, since every even order uses $e=0$ and every odd order at least three uses $e=1$. Thus they form a basis in each weight. Expanding $Y^2$ in the basis of weight six gives a monic relation in $Y$. The coefficient of $X^3$ on the other side is nonzero because it is the only basis monomial of pole order six. Division by this relation leaves only the independent basis monomials, so it generates the relation ideal. The new pole orders two and three each require a generator.

For $d=2$ choose a basis $u,v$ of the base-point-free pencil $S_1$. The resulting map $C\to\mathbb P^1$ is nonconstant on every component, since $M$ is the pullback of $\mathcal O(1)$ and has positive component degrees. Its image is all of $\mathbb P^1$, so the polynomial algebra $P_*\coloneqq k[u,v]$ injects into $S$. Since $\dim S_2=4$, choose $Y\in S_2$ complementary to the three quadrics in $u,v$.

The pencil sequence
\[
 0\longrightarrow M^{q-2}\xrightarrow{(-v,u)}(M^{q-1})^2
 \xrightarrow{(u,v)} M^q\longrightarrow0
\]
is exact in local frames because $u,v$ have no common zero. For $q\ge3$, Lemma~\ref{poly:8} gives $H^1(M^{q-2})=0$, so $uS_{q-1}+vS_{q-1}=S_q$. In weight two the vanishing does not hold, and the extra generator $Y$ is necessary. Induction gives a surjection of graded $P_*$-modules
\[
 P_*\oplus P_*(-2)Y\longrightarrow S,
\]
where the second summand has basis element of weight two. In weight $q\ge2$ the source has dimension $(q+1)+(q-1)=2q$, and equality of dimensions is immediate in weights zero and one. We thus have a free module basis $1,Y$. Expanding $Y^2$ in this basis gives a monic quartic relation. Division leaves a unique linear combination of $1,Y$, so there are no further relations. Both presentations work in every characteristic.
\end{proof}

\begin{lemma}\label{poly:10}
In the setting of Lemma~\ref{poly:8}, suppose $d\ge3$. Then $S$ is generated by $S_1$. Its defining ideal in $\operatorname{Sym} S_1$ is generated by a cubic if $d=3$ and by quadrics if $d\ge4$.
\end{lemma}
\begin{proof}
Choose a regular section $u$ as in Lemma~\ref{poly:8}, with zero divisor $Z=\{P_1,\ldots,P_d\}$. Choose frames of the fibres at the $P_i$ and use their powers for all evaluations. Restriction embeds $S/(u)$ in the graded ring of evaluations on $Z$, since in weight $q>0$ the sheaf kernel of restriction is $uM^{q-1}$. The image in weight zero consists of constants. For $q\ge2$ it is all of $k^d$ by the vanishing of $H^1(M^{q-1})$.

The weight-one image is a hyperplane $V\subset k^d$ because the kernel is spanned by $u$. It contains no coordinate vector. Indeed, the sections vanishing on $Z-P_i$ form the space
\[
 H^0(M(-Z+P_i))\simeq H^0(\mathcal O_C(P_i)),
\]
which has dimension one and is already spanned by $u$ on the left. Projection onto any $d-1$ coordinates is therefore an isomorphism on $V$. Put $t\coloneqq d-1$. The first $t$ evaluations form a basis of $V^*$, and every coefficient of the last in this basis is nonzero. After rescaling, the $d$ points of $\mathbb P(V^*)$ are the $t$ coordinate points and the all-ones point.

For $t=2$ the homogeneous vanishing ideal of these points is generated by $X_1X_2(X_1-X_2)$, since a vanishing form is divisible by each of the three distinct linear factors. For $t\ge3$ all differences of square-free quadratic monomials vanish on the points. Write $Q$ for the common class of these monomials modulo their differences. For $i\ne j$ choose $l$ distinct from both. Then
\[
 X_iQ=X_iX_jX_l=X_jQ.
\]
Every mixed monomial of degree $q\ge2$ contains a square-free quadratic factor, so it is congruent to $X_1^{q-2}Q$. For both $t=2$ and $t\ge3$ the $t$ pure powers and one mixed monomial of degree $q\ge2$ have independent evaluations, as one sees by testing first at the coordinate points and then at the last point. Thus the indicated quadrics generate the full vanishing ideal when $t\ge3$, and polynomial evaluation is surjective in every weight $q\ge2$ for all $t$.

It follows that each section of $S_q$ agrees modulo $uS_{q-1}$ with a polynomial in $S_1$. Induction on $q$ gives generation. Put $P\coloneqq\operatorname{Sym} S_1$ and let $U$ be the linear variable corresponding to $u$, so $P/(U)=\operatorname{Sym} V$. Each indicated generator of the vanishing ideal in $P/(U)$ lifts to a relation in $P$. In fact, a polynomial lift of weight $a$ maps to $us$ for some $s\in S_{a-1}$. Subtracting $U$ times a polynomial preimage of $s$ gives the required relation.

Every homogeneous relation reduces modulo $U$ to a combination of those generators. Subtracting the corresponding combination of their lifts leaves a multiple of $U$. Its quotient by $U$ is again a relation because $u$ is a nonzerodivisor. Induction on weight proves generation of the entire ideal. For $d=3$ there are no earlier relations and a cubic is necessary. For $d\ge4$ the quadratic kernel has dimension
\[
 \frac{d(d+1)}2-2d=\frac{d(d-3)}2>0,
\]
so the quadratic bound is sharp as well.
\end{proof}

\begin{lemma}\label{poly:11}
The bounds $(r,b)$ of Theorem~\ref{poly:main} hold for the polynomial presentation on all the weighted spaces $S_1,\ldots,S_r$ and for the corresponding presentation on $\mathcal A_1,\ldots,\mathcal A_r$ over the original trait. In each presentation the relations through weight $b$ generate the kernel in every weight.
\end{lemma}
\begin{proof}
Over the algebraically closed field extend the minimal lists of generators to bases of the spaces through weight $r$. Each added variable can be eliminated by a relation expressing its value in the minimal generators, of the same weight as the variable and hence of weight at most $r\le b$. After substitution, Lemmas~\ref{poly:9}--\ref{poly:10} give the assertion for all the retained variables.

In each weight we can test surjectivity and equality of the kernel with the ideal generated through weight $b$ after a faithfully flat field extension. The bounds therefore hold over the original field. This applies in particular to the closed algebra of the original trait, because by Lemma~\ref{poly:1} saturation commutes with passage to the split complete trait, and reduction there amounts to scalar extension on the closed fibre.

Let $P_R$ be the weighted symmetric algebra on the retained free modules. In each weight $q$ the map from the finite free module $(P_R)_q$ to $\mathcal A_q$ is surjective by the special-fibre calculation and Nakayama's lemma. Its kernel $I_q$ reduces to the special kernel because $\mathcal A_q$ is free. Thus the multiplication map
\[
 \bigoplus_{1\le a\le\min(q,b)}(P_R)_{q-a}\otimes_R I_a
 \longrightarrow I_q
\]
is surjective modulo $\pi$. Applying Nakayama's lemma separately in every weight proves surjectivity over $R$.

The same argument works for lifts of a minimal list over the residue field. In each weight choose representatives of a basis of the quotient by products of lower weights. The dimensions of these quotients are unchanged by field extension. Over the geometric field two such choices differ by invertible linear changes in each weight and additions of polynomials of the same weight in lower-weight generators. These changes preserve the bounds. By Lemmas~\ref{poly:9}--\ref{poly:10}, relations of weight $b$ are indispensable in a minimal field presentation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{poly:main}]
Lemma~\ref{poly:3} gives the extension with multidegree \eqref{eq:poly:sort}. Lemmas~\ref{poly:4}--\ref{poly:6} give the comparison with minimum zero in every sum class and the embedded isomorphisms \eqref{eq:poly:inclusion}. Corollary~\ref{poly:7} gives the ample line bundle on the contracted polygon without changing the section ring. The presentation bounds and their descent now follow from Lemmas~\ref{poly:8}--\ref{poly:11}.
\end{proof}

The tensor subspaces through weight $r$ determine the weight-$q$ space of a polygon limit as the image of the weight-$q$ polynomial products in the ambient $W_q$. For $d=2$, for instance, the quartic relations must still be tested in $W_4$ even though we retain only the spaces in weights one and two.

On a general test scheme we know the rank only at the geometric points where we compute it. Suppose a map of vector bundles has split rank $e$ on a schematically dense open. All $(e+1)$-minors vanish there as sections, hence vanish everywhere by injectivity of restriction on functions in local frames. A rank-$e$ witness at a geometric point then gives an invertible $e$-minor in a neighbourhood. By block elimination the image and kernel are direct summands there. Section~\ref{sec:cont} constructs the required witnesses. Schematic density is essential to this argument, since a nilpotent minor can vanish on a topologically dense open without vanishing identically.

\section{Ordinary diagonal powers and finite continuation}\label{sec:cont}
We prove that the simultaneous kernels for ordinary powers of the diagonal ideals commute with arbitrary base change on families of integral curves. When polygonal fibres occur, we show that a continuation of the first few kernels determines the entire graded algebra, including a bounded presentation.

Let $\psi:X\to S$ be a proper flat finitely presented family of curves, and let $L$ be a relatively ample line bundle of degree $n=md$, where $m,d\ge1$. We assume that every geometric fibre is either integral of arithmetic genus one or a polygon. By a polygon we mean a cycle of smooth rational curves joined at ordinary nodes, including the cycle with two edges. We also count an irreducible nodal rational curve as a polygon. Write
\[
 \mathbb E\coloneqq \psi_*\omega_{X/S},\qquad V_q\coloneqq \psi_*L^q,\qquad
 W_q\coloneqq V_q^{\otimes m}\otimes \mathbb E^{-qd\binom m2}\quad(q>0),
 \qquad W_0\coloneqq\mathcal O_S.
\]
We multiply tensors by multiplying sections in corresponding slots. Throughout this section a subbundle is a locally direct summand with locally free quotient.

On a base over which all geometric fibres are integral, set $J_0\coloneqq W_0$. For $q>0$ put $e\coloneqq qd$ and write $I_{ij}$ for the ideal of the diagonal $\Delta_{ij}$ in $X^m_S$. Define $J_q\subset W_q$ by requiring the external section to restrict to zero on each $V(I_{ij}^e)$, for $i<j$, with the indicated twist from the base. Thus we take the kernel of the direct sum of the restriction maps, using the ordinary power of each ideal separately.

\begin{theorem}\label{cont:A}
Suppose that all geometric fibres are integral. For every $q>0$, the kernel $J_q$ is a subbundle of rank $qd$, and its formation commutes with every base change. Given a section $O$ in the smooth locus, there is a multiplicative isomorphism compatible with base change
\begin{equation}\label{eq:cont:line}
\begin{aligned}
 J_\bullet&\simeq\bigoplus_{q\ge0}\psi_*T^q,\\
 T&\coloneqq L(-d(m-1)[O])\otimes
 \psi^*\bigl((O^*L)^{m-1}\otimes \mathbb E^{-d(m-1)}\bigr).
\end{aligned}
\end{equation}
\end{theorem}

Now let $j:U\hookrightarrow S$ be an open immersion such that $X_U$ has geometrically integral fibres. We assume that $U$ is schematically dense, that is, $\mathcal O_S\to j_*\mathcal O_U$ is injective. A \emph{continuation} in weight $q$ is a subbundle $K_q\subset W_q$ whose restriction to $U$ equals $J_q$. A full continuation consists of such subbundles in all weights. We impose no multiplication condition in this definition.

\begin{theorem}\label{cont:B}
For $j:U\hookrightarrow S$ as above, define $r$ and $b'$ by
\begin{equation}\label{eq:cont:bounds}
\begin{array}{c|cccc}
 d&1&2&3&\ge4\\\hline
 r&3&2&1&1\\
 b'&6&4&3&2
\end{array}.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Given continuations $K_i$ for every $1\le i\le r$, there is a unique full continuation extending them. It is a graded subalgebra generated by the $K_i$, with defining relations of weights at most $b'$. Its homogeneous components and homogeneous relation bundles commute with arbitrary pullback.
\item For every $S'\to S$ such that $U'\coloneqq S'\times_S U$ is schematically dense in $S'$, the same conclusion holds for initial subbundles chosen on $S'$.
\item If $j$ is quasi-compact, the schematic closure of the graph of the first $r$ kernels in the product of their Grassmannians represents the functor of full continuations on these tests.
\end{enumerate}
\end{theorem}

There are two rank arguments in the proof. For the ordinary kernels we work on a smooth parameter scheme and bound the dimension of the kernel at a node or a cusp. For continuation we specialize all the proposed generators along a single trait. We use the polygon calculation only in Lemma~\ref{cont:7}, to identify their products on a reducible fibre. Schematic density then gives the vanishing of the larger multiplication minors even on a nonreduced base.

\subsection{Cohomology and Weierstrass charts}\label{cont:sub1}
We first establish the base-change properties of the ambient bundles and the presentation bounds for the section algebras on geometric fibres.

\begin{lemma}\label{cont:1}
We have $\psi_*\mathcal O_X=\mathcal O_S$, the sheaf $\mathbb E$ is a line bundle, and $V_q$ is locally free of rank $nq$ for $q>0$. These identifications and direct images commute with arbitrary base change. The assertion for $V_q$ holds also for a line bundle of positive total degree and nonnegative degree on each component of each geometric fibre, with $n$ replaced by its degree. In positive degrees the external product identifies tensor products of section bundles with the section bundles of the external products.

The conormal line of a section $O$ in the smooth locus is canonically $\mathbb E$. If all geometric fibres are integral, each line bundle $M$ of degree one determines a unique section $P$ in the smooth locus and a canonical isomorphism
\[
 M\simeq\mathcal O_X([P])\otimes \psi^*\psi_*M.
\]
\end{lemma}
\begin{proof}
Let $C$ be a geometric fibre. It is reduced, connected and pure of dimension one, hence Cohen--Macaulay, and has only constant global functions. On a polygon the normalization sequence subtracts one from the Euler characteristic for each node, so $\chi(\mathcal O_C)=0$ in both cases. By projective Cohen--Macaulay duality (Hartshorne~\cite{hart}, III, \S7), the dualizing sheaf $\omega_C$ is Cohen--Macaulay and satisfies
\[
 \operatorname{Hom}(F,\omega_C)=H^1(C,F)^\vee,\qquad
 h^1(\omega_C)=h^0(\mathcal O_C)
\]
for coherent $F$. It has generic rank one on each component by duality on the smooth locus. In particular $h^0(\omega_C)=h^1(\omega_C)=1$.

A nonzero section of $\omega_C$ is nonzero at the generic point of every component. For an integral curve this follows from torsion-freeness. On a reducible polygon, if the section vanished on one component, multiplication by the ideal of the complementary chain would give a subsheaf of $\omega_C$ with finite support, necessarily zero. The section would therefore factor through the structure sheaf of the chain. Successive matching at the nodes gives $H^1(\mathcal O_{\mathrm{chain}})=0$, contradicting duality. Thus the section defines an injection $\mathcal O_C\to\omega_C$ with finite cokernel. The two Euler characteristics agree, so the cokernel has length zero. In particular $C$ is Gorenstein with trivial dualizing sheaf.

For a line bundle $M$ of positive total degree and nonnegative component degrees, a section of $M^{-1}$ vanishes on every component where $M$ has positive degree. On each adjacent component of degree zero it vanishes at the attaching point and hence everywhere. By connectedness $H^0(M^{-1})=0$. Duality gives $H^1(M)=0$, and the degree formula $\chi(M)=\deg M+\chi(\mathcal O_C)$ gives $h^0(M)=\deg M$.

We recall why these calculations apply over an arbitrary base. For a flat finitely presented projective morphism and a line bundle, the derived direct image is locally represented by a bounded complex of finite free modules that computes cohomology after every base change. Here projectivity holds locally on the base by relative ampleness. On an affine open write the base ring as a filtered union of finitely generated $\mathbb Z$-algebras. The closed immersion into projective space, its finite presentation and the line bundle descend to one of these rings by taking the finite equations and local trivializations. After enlarging the ring, the morphism is flat by EGA IV$_3$~\cite{ega4b}, 11.2.6(ii), applied to the limit with affine transition maps.

At this Noetherian stage we use the projective cohomology complex of Hartshorne~\cite{hart}, III, \S12, Theorem 12.11 and its proof. The standard finite affine cover gives a bounded \v{C}ech complex of flat modules with finite cohomology by III, Theorem 5.2. Over a Noetherian ring it admits a bounded-above resolution by finite free modules. One constructs it successively by choosing finitely many cycles representing generators of the highest remaining cohomology, mapping in a free module and passing to the cone. Truncate far enough to the left, taking the cokernel of the incoming differential as the leftmost term. Its first Tor with any module is zero by dimension shifting, since the original flat complex has no negative cohomology after tensoring. This finite flat term is locally free. Tensoring first to the given base and then to any test computes the corresponding \v{C}ech complexes, since the schemes and line bundles are flat over the base and the affine terms commute with base change.

At a point of the base, split off the two-term identity summands corresponding to unit entries in the differentials. After shrinking, the remaining finite free complex has zero differentials over the residue field at that point. If the fibre cohomology is concentrated in degree zero, only a bundle in degree zero remains, universally. For $\mathcal O_X$ apply the same argument to the cone of the unit $\mathcal O_S\to R\psi_*\mathcal O_X$. Its fibre cohomology consists of a single line in degree one. Thus the unit induces an isomorphism in degree zero and $R^1\psi_*\mathcal O_X$ is a line bundle, both universally.

Relative duality identifies $\mathbb E$ with $(R^1\psi_*\mathcal O_X)^\vee$. Indeed, for a flat finitely presented morphism, locally projective over the base, with Gorenstein geometric fibres of pure dimension one, the relative dualizing sheaf is invertible, commutes with base change and has direct image dual to the first cohomology of the structure sheaf (Kleiman~\cite{dual}, Propositions (2), (9) and Theorem (21)). Equivalently, we may use this dual and the connecting homomorphism below throughout. For external products, project away one factor at a time and apply the positive-degree base-change statement, locally trivializing the line bundles from the remaining factors.

For a smooth section $O$, the canonical section generates $\psi_*\mathcal O_X([O])$ by the fibre calculation. The connecting homomorphism for the divisor $[O]$ therefore identifies its normal line $O^*\mathcal O_X([O])$ with $R^1\psi_*\mathcal O_X$. Dualizing gives the conormal assertion.

Finally, suppose the fibres are geometrically integral and $\deg M=1$. Evaluation gives a section of $M\otimes \psi^*(\psi_*M)^{-1}$ whose zero on every geometric fibre is a Cartier divisor of length one. At this point the maximal ideal of the one-dimensional local ring is principal, so the point is smooth. A local equation of the zero has differential generating the relative cotangent line there. By the smooth-coordinate criterion the corresponding map to the relative affine line is \'etale near the zero. Hence the zero scheme is a relative Cartier divisor \'etale over $S$. It is proper with finite fibres, thus finite by the proper quasi-finite theorem (EGA IV$_3$~\cite{ega4b}, 8.11.1). Its finite \'etale algebra has rank one and is identified with the base by the unit. We obtain the section $P$ and the claimed isomorphism. Uniqueness follows because the zero scheme is determined by evaluation.
\end{proof}

\begin{lemma}\label{cont:2}
Let $A$ be an ample line bundle of degree $d$ on a geometric fibre $C$ of either type. The complete section algebra of $A$ is generated in weights at most $r$ with relations in weights at most $b'$, as in Theorem~\ref{cont:B}. The same bounds hold when we use all sections in weights $1$ through $r$ as generators. For $d\ge3$ the complete linear system embeds $C$.
\end{lemma}
\begin{proof}
Write $S_q(A)\coloneqq H^0(C,A^q)$ and let $k$ be the ground field. When $d=1$, ampleness excludes a reducible polygon. By Lemma~\ref{cont:1} we can write $A=\mathcal O_C([P])$ for a smooth point $P$. In weight $q\ge1$ the possible pole orders at $P$ of functions regular away from $P$ and with pole order at most $q$ are $0,2,3,\ldots,q$. Indeed the dimension is $q$, and the first space consists of constants. Choose functions $x,y$ of orders two and three, respectively, and let $w$ be the canonical weight-one section. The monomials
\[
 w^{q-2a-3b}x^ay^b,\qquad a\ge0,\quad b\in\{0,1\},\quad 2a+3b\le q,
\]
realize each possible order exactly once and hence form a basis. Expanding $y^2$ in this basis in weight six gives a monic relation in $y$. Every monomial reduces by this relation to the displayed basis, whose independence excludes any further relations.

For $d\ge2$ the line bundle $A$ is generated by its sections. On an integral curve, let $Z$ be any finite subscheme of length less than $d$. The rank-one torsion-free sheaf $A\otimes I_Z$ has positive Euler characteristic. A nonzero map to $\mathcal O_C$ would be injective with finite cokernel, contradicting $\chi(\mathcal O_C)=0$. By duality $H^1(A\otimes I_Z)=0$, so restriction to $Z$ is surjective. On a reducible polygon we can prescribe values at all nodes in matched frames and interpolate at the two ends of each component, since all component degrees are positive. In fact any section on one component extends by prescribing its endpoint values and interpolating on the other components. This proves generation also at smooth points of the polygon.

When $d=2$, choose a basis $u,v$ of the basepoint-free pencil $S_1(A)$. The polynomial ring $k[u,v]$ injects into the section algebra because the induced morphism to $\mathbb P^1$ is nonconstant on a component of positive degree. Choose $z$ spanning a complement to its quadrics in the four-dimensional space $S_2(A)$. The pencil sequence
\[
 0\longrightarrow A^{q-2}\longrightarrow (A^{q-1})^{\oplus2}
 \xrightarrow{(u,v)} A^q\longrightarrow0
\]
gives surjectivity on sections on the right for $q\ge3$ by Lemma~\ref{cont:1}. Thus $k[u,v]_q$ and $z k[u,v]_{q-2}$ span $S_q(A)$ for $q\ge2$. Their proposed basis has $(q+1)+(q-1)=2q$ elements and is therefore independent. Expressing $z^2$ in this basis gives a monic quartic relation, which suffices by reduction to the same basis.

For $d\ge3$ we choose a section $s$ with $d$ distinct smooth zeros. On an integral curve we can avoid the singular points by generation. At each smooth point the condition of a double zero has codimension two by the length-two restriction just proved. The first jets form a rank-two bundle on the smooth locus, so the incidence variety of sections with a double zero at a varying smooth point has dimension at most $1+(d-2)<d$ in the product with the affine section space. On a reducible polygon restriction to each component is surjective. The conditions of having distinct roots there and avoiding the nodes thus give finitely many nonempty open subsets of the section space, with nonempty intersection. In either case $s$ is a nonzerodivisor.

Let $Z$ be the zero divisor of $s$. After choosing frames at its points, evaluation $S_1(A)\to k^d$ has kernel $ks$ and hyperplane image. This image contains no coordinate vector. Indeed, sections vanishing on $Z$ away from a specified $P\in Z$ form $H^0(\mathcal O_C([P]))$, which by Lemma~\ref{cont:1} is one-dimensional and thus spanned by $s$ under this identification. Consequently any $d-1$ of the evaluation forms on $S_1(A)/ks$ are independent, and the remaining form has all coefficients nonzero in that basis. The $d$ points form a projective frame in $\mathbb P^{d-2}$. After rescaling we may take them to be the coordinate points and the all-ones point.

In the $d-1$ coordinates $x_i$ of this frame, the pure powers and one mixed monomial give independent evaluations spanning $k^d$ in every degree $q\ge2$. For $d=3$ the ideal of the frame in $\mathbb P^1$ is generated by the product of the three linear point equations. For $d\ge4$ it is generated by the differences of the square-free mixed quadrics. To see this, let $Q$ be the common class of the $x_ix_j$ with $i\ne j$ modulo these differences. For a third index $k$ we have
\[
 Qx_i=x_jx_kx_i=Qx_j.
\]
Thus every mixed monomial of degree $q\ge2$ has the same class in that degree. The resulting upper bound of $d$ on the dimension of the quotient agrees with the evaluation rank, proving the assertion about the ideal.

The section algebra modulo $s$ is the homogeneous coordinate algebra of this frame. In each positive weight the kernel of restriction to $Z$ is $sS_{q-1}(A)$, and restriction is onto $k^d$ for $q\ge2$ because $H^1(A^{q-1})=0$. Lift the linear generators of the frame and adjoin $s$. Subtracting a polynomial with the prescribed restriction leaves a multiple of $s$, so induction on the weight proves generation. For each frame relation of weight $a$, its lift evaluates to $s$ times a section of weight $a-1$. Subtract $s$ times a polynomial representing that section to obtain a relation in the section algebra. Modulo the relations so obtained, every relation is divisible by the variable representing $s$. We may cancel $s$ in the section algebra, so induction on the weight proves that these lifted relations suffice.

For an ample line bundle the canonical map to the Proj of its complete section algebra is a dense open immersion by the affine charts of ampleness (EGA II~\cite{ega2}, \S4.5). It is surjective here by properness, so generation in weight one gives the claimed embedding for $d\ge3$. In every case we can extend the chosen generators to bases of all spaces through weight $r$. For each extra variable we need only the relation expressing it in the original generators, of weight at most $r\le b'$.
\end{proof}

We next give a parameter scheme, smooth over $\mathbb Z$, on which to study the ordinary restrictions. Its smooth-curve locus is dense even in fixed characteristic.

\begin{lemma}\label{cont:3}
Suppose all geometric fibres are integral. With a smooth origin $O$ chosen, the family and its line bundle are locally pulled back, after trivializing a line bundle from the base, from the long Weierstrass cubic with an additional smooth point $P$ and line bundle $\mathcal O((n-1)[O]+[P])$. The parameter scheme is smooth over $\mathbb Z$ with dense smooth-curve locus, also in each characteristic.
\end{lemma}
\begin{proof}
We may choose an origin locally in the smooth topology by pulling back to the relative smooth locus, which meets every geometric fibre, or \'etale locally by smooth local sections. Apply Lemma~\ref{cont:1} to $M\coloneqq L(-(n-1)[O])$ and trivialize $\psi_*M$ locally. This gives $P$ and the required expression for $L$.

For $a\ge2$, vanishing of the first cohomology in degree $a-1$ identifies the successive quotient of $\psi_*\mathcal O_X(a[O])$ by $\psi_*\mathcal O_X((a-1)[O])$ with $O^*\mathcal O_X(a[O])$. Choose a frame of the normal line and lift its square and cube to functions $x,y$ with poles along $[O]$. The monomials of Lemma~\ref{cont:2} give local bases by their leading terms in these quotients. The terms of order six in $y^2$ and $x^3$ agree, so expansion of their difference gives
\[
 y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6.
\]
The map $[1:x:y]$ defined by $3[O]$ embeds each geometric fibre by Lemma~\ref{cont:2} and factors through this homogenized cubic.

Every geometric cubic of this form is integral. A factorization on the affine chart would give two polynomial roots in $y$ whose sum has degree at most one in $x$ and whose product has degree three. The degrees of the two roots would be unequal, with the larger at least two, which contradicts the bound on their sum. The homogenization has no component at infinity. Each embedded fibre therefore equals the cubic. The map to the cubic is proper with finite fibres, hence finite by EGA IV$_3$~\cite{ega4b}, 8.11.1. Surjectivity on the finite direct image of the structure sheaf follows from the fibrewise assertion by Nakayama, so the map is a closed immersion. Its ideal is of finite type since the map is finitely presented, both schemes being finitely presented over the base with separated target of finite presentation. Flatness of $X$ preserves left exactness of the ideal sequence after tensoring with residue fields. Thus the ideal has zero fibres and vanishes by Nakayama. At infinity the coefficient of the homogenizing coordinate in the linear part on the chart $y=1$ is a unit, so the point there is smooth.

The coefficient space is $\mathbb A^5_{\mathbb Z}$. The universal cubic is flat, by the monic equation on the affine chart and smoothness at infinity, and finitely presented. The point $P$ is parametrized by its relative smooth locus, an open subscheme smooth over $\mathbb A^5_{\mathbb Z}$. As a composite of smooth morphisms, this open is smooth over $\mathbb Z$. The invertible parameters of the frames of the normal line and of $\psi_*M$ chosen above multiply it by a split torus over $\mathbb Z$, so the parameter scheme is smooth over $\mathbb Z$. Smooth morphisms are flat and finitely presented, hence open, so the inverse image of the dense open of smooth cubics is dense. This argument works in each characteristic, since the partial derivatives give smooth cubics $y^2=x^3-x$ outside characteristic two and $y^2+y=x^3$ in characteristic two.
\end{proof}

\subsection{The ordinary restriction kernel}\label{cont:sub2}
We express the simultaneous restrictions by a single matrix on the Weierstrass chart. To control its rank we compute the kernel on a smooth curve and bound its dimension on the normalization of a singular curve. The ordinary powers impose additional conditions above the singular point, beyond divisibility along the smooth diagonals.

\begin{lemma}\label{cont:4}
Fix $q>0$. Locally around every point of the chart of Lemma~\ref{cont:3}, there is a map of finite vector bundles with source $W_q$ whose kernel is the simultaneous ordinary restriction kernel. The same description holds after every base change.
\end{lemma}
\begin{proof}
We first prove flatness of each diagonal thickening over the parameter scheme. Work over an affine parameter ring $R$ and take the same affine plane chart in the two slots in question. Write $A$ for the first curve ring, with equation $f(x,y)=0$. In the difference coordinates $u,v$ the thickening has ring
\begin{equation}\label{eq:cont:matrix}
 A[u,v]/((u,v)^e,g),\qquad g\coloneqq f(x+u,y+v)-f(x,y).
\end{equation}
As an $A$-module it is the cokernel of truncated multiplication by $g$,
\[
 A[u,v]_{\le e-2}\longrightarrow A[u,v]_{\le e-1},
 \qquad h\longmapsto gh\bmod (u,v)^e,
\]
where the bounds refer to total degree and the source is zero for $e=1$. Higher terms of a multiplier contribute nothing because $g$ has zero constant term.

On every nonempty geometric parameter fibre the curve chart is integral and generically smooth. In particular $f_xu+f_yv$ is a nonzero polynomial over a domain. If the lowest nonzero homogeneous part of $h$ has degree $a\le e-2$, its product with this linear form is the nonzero part of degree $a+1$ of the image. Thus the map is injective on geometric fibres, with nothing to check on an empty chart. It is also injective over $R$. Indeed, the parameter scheme is smooth over the regular ring $\mathbb Z$ by Lemma~\ref{cont:3}, so its local rings are regular by Matsumura~\cite{mat}, Theorem~23.7(ii), since the fibres of a smooth morphism are regular. In particular they are domains. Being locally Noetherian, it is the disjoint union of its connected components, which are integral. On each of them injectivity follows from the generic fibre and flatness of the source over $R$.

Both terms are $R$-flat. At a prime of $A$ over a prime of $R$, the localized resolution and fibrewise injectivity give vanishing of the first Tor of the cokernel with the residue field of the lower ring. The local rings are Noetherian and the cokernel is finite over the upper ring, so the local criterion of flatness (Matsumura~\cite{mat}, Theorem 22.3) gives flatness over the parameter base. The common charts cover the support of the diagonal thickening, and taking products with the other slots preserves this flatness. We need flatness over the parameter scheme rather than over the first, possibly singular, curve.

For each pair take the derived direct image to the parameter scheme of the restricted external line bundle, including the base twist. Each thickening is flat, projective and finitely presented, so we can use the complexes of Lemma~\ref{cont:1}. Locally their finite direct sum has a finite free representative $C^\bullet$ in degrees $\ge0$, by cancelling unit entries as in that lemma and using the vanishing of negative cohomology on geometric fibres. On an affine neighbourhood the restriction morphism from $W_q$ in degree zero is represented by a map $W_q\to C^0$ landing in the cycles, since its source is finite projective.

After pullback to any affine test the complex still starts in degree zero, so its zeroth cohomology injects into its degree-zero term. By functorial derived base change the map on zeroth cohomology is the actual restriction map. Indeed, the product and the thickenings, together with their line bundles, are flat over the base, and the pulled-back equations still define the ordinary powers. Hence the kernel of the single matrix $W_q\to C^0$ gives the required kernel universally, without any assumption of base change for the ordinary direct images on the thickenings.
\end{proof}

\begin{lemma}\label{cont:5}
For $e=qd>0$, the dimension of $J_q$ on a smooth geometric fibre is $e$. On a singular integral geometric fibre it is at most $e$.
\end{lemma}
\begin{proof}
For $m=1$ both assertions follow from Lemma~\ref{cont:1}. Suppose $m\ge2$ and suppress the one-dimensional factors from the base. On a smooth pointed genus-one curve $(E,O)$ put $A\coloneqq L(-d(m-1)[O])$, let $G\coloneqq\sum_{i<j}\Delta_{ij}$ and denote addition by $\sigma$. We first prove the comparison
\begin{equation}\label{cont:eq1}
 \sigma^*A\simeq L^{\boxtimes m}(-dG).
\end{equation}

The argument works over any field with a rational origin. Over an algebraic closure every degree-one line bundle has a unique zero divisor, so $P\mapsto\mathcal O_E([P]-[O])$ identifies points with degree-zero classes. Addition and inverse are morphisms by the relative degree-one construction of Lemma~\ref{cont:1} applied to $\mathcal O([P]+[Q]-[O])$ and $\mathcal O(2[O]-[P])$ for the universal points. The group identities hold on geometric points, hence on the reduced products. Parametrize a degree-$a$ line bundle by its class after subtracting $a[O]$. Pullback by translation by $t$ subtracts $at$ from this parameter, as one sees by translating the points of a divisor. In any one moving slot the two sides of \eqref{cont:eq1} have degree $d$ and parameter equal to that of $L$ minus $d$ times the sum of the fixed points.

Their ratio is therefore trivial on every geometric fibre of each one-slot projection $E\times B\to B$, where $B$ is a product of copies of $E$. Such a line bundle is pulled back from $B$. Indeed, its two-term cohomology complex has constant fibre ranks, and the larger minors vanish on the reduced base $B$. Splitting the matrix locally shows that its direct image is a line bundle commuting with base change. Evaluation is then an isomorphism on fibres, hence everywhere. Restricting at $O$ in the slot just removed and repeating for the other slots proves \eqref{cont:eq1} up to a line over the field, which we trivialize.

The diagonals are distinct prime divisors on the regular product. Since divisibility is detected in codimension one, simultaneous vanishing to order $e$ imposes their sum with multiplicity $e$. Keeping the other $m-1$ coordinates identifies addition with a projection after a change of coordinates. Its structure sheaf thus pushes forward to $\mathcal O_E$ by Lemma~\ref{cont:1}. Taking the $q$th power of \eqref{cont:eq1} identifies the kernel with $H^0(E,A^q)$, of dimension $e$, compatibly with multiplication.

Now let $C$ be a singular integral geometric fibre over $k$ and let $\nu:\widetilde C\to C$ be the normalization. It is finite by excellence for schemes of finite type over a field (EGA IV$_2$~\cite{ega4a}, \S7.8). The normalization sequence gives
\[
 1=g(\widetilde C)+\operatorname{length}(\nu_*\mathcal O_{\widetilde C}/\mathcal O_C).
\]
The length is positive and hence equals one. Thus $C$ has a unique singular point and $\widetilde C\simeq\mathbb P^1$, since a point on the smooth genus-zero normalization gives a degree-one map to the line by Riemann--Roch.

The completed local ring at the singular point has codimension one in the product of the completed branch rings. All branch constants must agree, so there are at most two branches. With two branches equality of the constants is the only condition. With one branch the ring is $k+a^2k[[a]]$ in a uniformizer $a$. Indeed, an element with nonzero linear term would, after subtraction of its constant, generate the whole power series ring topologically. The absence of a linear term already accounts for codimension one. These are the node and cusp descriptions in every characteristic.

Choose a coordinate $t$ with the points above the singularity at $0,\infty$ for the node and at $\infty$ for the cusp. Pullback of sections is injective by density of the smooth product in the reduced product. In polynomial frames for $\nu^*L^q\simeq\mathcal O_{\mathbb P^1}(me)$ the pullback of a kernel section has the form
\begin{equation}\label{cont:eq2}
 \prod_{i<j}(t_i-t_j)^e\,W(t_1,\ldots,t_m),\qquad \deg_{t_i}W\le e.
\end{equation}
The differences are distinct primes whose generic diagonal points lie over the smooth locus, and division removes $(m-1)e$ degrees in each variable. We now examine a pair of variables $t_i,t_j$, keeping the others generic.

At opposite branches of a node set $t_i=a$ and $t_j=1/b$. In local frames \eqref{cont:eq2} becomes a unit times $b^e W(a,1/b)$, with the other variables suppressed. Indeed, the frame change contributes $b^{me}$ and the $m-1$ differences involving $j$ account for a denominator $b^{(m-1)e}$. The extended diagonal ideal lies in $(a,b)$, so the expression must belong to $(a,b)^e$. A nonzero term $t_i^rt_j^s$ of $W$ therefore satisfies $r+e-s\ge e$, since distinct terms give distinct monomials after reversal. Exchanging the branches gives $s\ge r$, so $r=s$. Applying this to every pair gives
\[
 W=P\Bigl(\prod_i t_i\Bigr),\qquad \deg P\le e.
\]

At a cusp set $t_i=1/a$ and $t_j=1/b$. The square and cube topologically generate the cusp ring, so the extended completed diagonal ideal is
\[
 (a^2-b^2,a^3-b^3)=(a-b)(a+b,a^2+ab+b^2).
\]
After changing both frames, the pair difference in \eqref{cont:eq2} contributes $(a-b)^e$ up to sign and the other differences contribute units after clearing denominators. Cancelling $(a-b)^e$ in the power series domain gives
\[
 a^eb^e W(1/a,1/b)\in (a+b,a^2+ab+b^2)^e.
\]
The homogeneous part of pair degree $l$ in $W$ has reversed degree $2e-l$. It must vanish for $l>e$, since the ideal on the right has order $e$. Otherwise a product of $e$ generators with $j$ quadratic factors has degree $e+j$, so only $j\le e-l$ can contribute. At least $l$ factors are then linear, and the reversed part is divisible by $(a+b)^l$. Its degree in each variable was at most $e$, so the quotient has degree at most $e-l$ in each variable and total degree $2(e-l)$. It is a scalar multiple of $a^{e-l}b^{e-l}$. Reversing again, the original part is a scalar multiple of $(t_i+t_j)^l$. Thus replacing $(t_i,t_j)$ by $(t_i+t_j,0)$ preserves $W$ as a polynomial identity. Repetition gives
\[
 W=P\Bigl(\sum_i t_i\Bigr),\qquad \deg P\le e,
\]
without division by factorials.

In each case descent of the line bundle in the first variable imposes at least one nonzero linear equation on the $e+1$ coefficients $P_j\coloneqq[z^j]P(z)$. At a node, the constant and degree-$me$ coefficients in $t_1$ of \eqref{cont:eq2} must agree up to a fixed nonzero gluing factor. For generic other variables they are nonzero multiples of $P_0$ and $P_e$, respectively. At a cusp, the descending frame differs from the polynomial frame at infinity by a power series unit. The zero linear coefficient in the descending frame therefore requires the degree-$(me-1)$ coefficient to be a fixed multiple of the degree-$me$ coefficient. The former contains $P_{e-1}$ with nonzero multiplier, whereas the latter involves only $P_e$. Even an equation over the function field of the other variables cuts the dimension of the space of constant coefficient vectors by at least one if it is nonzero. The necessary conditions on the normalization thus give the desired upper bound, without requiring their sufficiency.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cont:A}]
On the smooth, hence reduced, chart of Lemma~\ref{cont:3}, the matrix of Lemma~\ref{cont:4} has rank $\operatorname{rk}W_q-e$ on the dense smooth-curve locus by Lemma~\ref{cont:5}. All larger minors vanish identically. At every remaining point the dimension bound of Lemma~\ref{cont:5} gives a minor of this size that is locally a unit. Row and column operations on this minor split the matrix into an identity block and a zero block. The kernel is therefore a subbundle of rank $e$ and remains the kernel after arbitrary, even nonflat, pullback. These assertions descend to the original family because vanishing of sections and the subbundle property are faithfully flat local, and the chart calculation applies after any pullback. Multiplication preserves the kernels since $I_{ij}^{qd}I_{ij}^{ld}=I_{ij}^{(q+l)d}$.

To construct \eqref{eq:cont:line}, work on $X\times_S(X^{\mathrm{sm}})^{m-1}$. All pair diagonals there are Cartier. A kernel section divides uniquely by the product of their equations to order $e$. In fact, on any one diagonal the equation of a distinct pair restricts to a nonzerodivisor. After identifying the two equal slots the second coincidence is either empty or another diagonal with at least one smooth slot, locally a section of a smooth curve projection near coincidence. Regularity modulo the first equation extends to regularity modulo every power by filtering by successive powers of the Cartier ideal. Division by one pair equation to order $e$ therefore preserves the required divisibility for each remaining pair. This argument works over every base.

Restrict the divided section to the slice $(x,O,\ldots,O)$. Each pair involving the first slot contributes $\mathcal O_X(-e[O])$. For a pair of fixed slots the restricted diagonal ideal is the conormal line $\mathbb E$, with the differences ordered by their indices, so the contribution is $\mathbb E^e$. The $m-1$ fixed section factors contribute $(O^*L)^{q(m-1)}$. Including the original twist, the exponent of $\mathbb E$ is
\[
 e\binom{m-1}{2}-e\binom m2=-e(m-1).
\]
We obtain a map $J_q\to \psi_*T^q$ for the line bundle in \eqref{eq:cont:line}. Both division and restriction respect products and commute with pullback.

On a smooth fibre the map is an isomorphism by \eqref{cont:eq1}, since addition on the slice is the identity. On a singular fibre, division in \eqref{cont:eq2} removes the difference factors before restriction. Generically in $x$, the result is a nonzero rational factor times
\[
 P\bigl(t(x)t(O)^{m-1}\bigr)\quad\text{at a node},\qquad
 P\bigl(t(x)+(m-1)t(O)\bigr)\quad\text{at a cusp}.
\]
At a node $t(O)$ is neither zero nor infinity. In each case the argument of $P$ is a nonconstant coordinate, so the map is injective. Both bundles have rank $e$ by the first part of the proof and Lemma~\ref{cont:1}, since $\deg T=d$. Thus the map is an isomorphism everywhere. For $m=1$ the product of equations is empty and the map is the identity.
\end{proof}

\subsection{Simultaneous specialization of the generator spaces}\label{cont:sub3}
We realize the prescribed generator spaces at a geometric point as limits along a single trait. The trait will lie in a parameter scheme for embedded curves and subspaces. The given base therefore need not be Noetherian.

\begin{lemma}\label{cont:6}
Assume the hypotheses of Theorem~\ref{cont:B} and suppose the subbundles $K_i$ have been given for $1\le i\le r$. At every geometric point, after a common residue field extension if necessary, their fibres are simultaneous specializations of the first $r$ ordinary kernels on a smooth genus-one generic fibre over a DVR. The polarized special curve and the ambient multiplications agree with the given ones after extension.
\end{lemma}
\begin{proof}
Tensoring by a line from the base identifies the corresponding Grassmannians, so we may omit the Hodge twists. One frame of $\mathbb E$ restores the twists compatibly with all products. Choose local frames of $V_3$ and $V_4$ and embed the family by both complete linear systems. Indeed, evaluation is surjective by Nakayama and the fibre maps are embeddings by Lemma~\ref{cont:2}. Each proper map with finite fibres is finite by EGA IV$_3$~\cite{ega4b}, 8.11.1, and fibrewise surjectivity onto the finite direct image of the structure sheaf gives a closed immersion. On the product of the two projective spaces we recover the original polarization by
\[
 \mathcal O(-1,1)|_X\simeq (L^3)^{-1}\otimes L^4=L.
\]

Use the Hilbert scheme of this ambient product over $\mathbb Z$ with its Segre embedding and the fixed Hilbert polynomial \cite[\S3]{hilbert}. We only need the classifying property for locally Noetherian tests. In fact, on an affine neighbourhood in $S$, the finitely presented closed subscheme with its embedding descends to a finitely generated $\mathbb Z$-subalgebra. As in Lemma~\ref{cont:1}, enlarge the subalgebra to obtain flatness by \cite[11.2.6(ii)]{ega4b}. There we restrict to the open and closed locus of the required Hilbert polynomial. The original neighbourhood maps into that locus since the polynomial is invariant under field extension. Pulling back the classifying map gives the desired map from the neighbourhood. We retain $U$ and its density hypothesis on the original base. We may work on finite-type \'etale scheme charts of the parameter space, since their pullbacks to the given base form an open covering family of maps and the inverse image of $U$ remains topologically dense.

On the universal family write $M\coloneqq\mathcal O(-1,1)|_X$. Restrict the parameter space to the locus where $\chi(\mathcal O)=0$ and $R\psi_*M^i$ is a bundle of rank $in$ in degree zero for $1\le i\le r$. This is open by the finite complex argument of Lemma~\ref{cont:1} and contains all the points in question. Within it the smooth geometrically integral curves of dimension one form an open locus. Indeed, by properness we may remove the image of the complement of the smooth relative dimension-one locus. We then require nonempty fibres and $h^0(\mathcal O)=1$, using openness of a smooth map and upper semicontinuity from the finite complex. For a nonempty smooth proper curve the last condition is geometric connectedness, hence geometric integrality. These curves have genus one and $\deg M=n$ by the Euler characteristics.

Over this smooth locus form the graph of the first $r$ bundles of Theorem~\ref{cont:A} in the product of the relative Grassmannians, and take its topological closure. The given $K_i$ define a map to the same product from the pullback of our base to the chart. We claim that every point over $U$ maps into the closure, including those where the integral curve is singular.

To prove the claim, work over an algebraically closed residue field. Choose a smooth origin and present the curve and its line bundle on the chart of Lemma~\ref{cont:3}. Vary the coefficients along a line from this equation to a smooth one and take the complete trait at the initial point. The generic cubic is smooth. Lift $P$ in the relative smooth locus by successive infinitesimal lifting in an affine neighbourhood over the complete ring. By Lemma~\ref{cont:1} the two bases defining the given embeddings lift as well. This gives a trait in the Hilbert scheme with the specified embedded special fibre. It lifts through the chosen \'etale chart at the specified geometric point by the same lifting argument. Theorem~\ref{cont:A} identifies the special kernel spaces with the prescribed ones, proving the claim. The inverse image of the closure is closed and contains the dense inverse image of $U$, so it is the whole test chart topologically.

Let $z$ be the Grassmannian point obtained from the geometric point in the statement. Some irreducible component of the closure through $z$ meets the smooth graph densely, since the graph is locally closed and the chart is locally Noetherian. Give this component its reduced structure. We realize the specialization from its generic point to $z$ by a DVR, allowing an extension of residue fields. If the specialization is strict, localize the component at $z$ and blow up the maximal ideal. The exceptional fibre is nonempty by properness and is Cartier by construction. Normalize the blowup. The normalization is finite by excellence, since the component is of finite type over $\mathbb Z$ (EGA IV$_2$~\cite{ega4a}, \S7.8). At a generic point of the inverse image of the exceptional fibre the local ring is a DVR by the principal ideal theorem and normality. Its generic point maps to the generic point of the component and its closed point maps to $z$. For a trivial specialization take a constant trait.

Pull the universal curve, $M$ and the tautological bundles back to this trait. Write $R$ for its DVR and $K$ for the fraction field. The tautological bundles are precisely $W_i\cap J_{i,K}$, since a direct summand over a DVR is saturated and hence equals the intersection with its generic span. Both the original geometric fibre and the new residue fibre come from the same chart point. We may therefore compare them over a common overfield of the two residue fields. The two embedding line bundles recover $L$ and hence all ambient multiplications functorially.
\end{proof}

\begin{lemma}\label{cont:7}
Let $R$ be a DVR as in Lemma~\ref{cont:6}, with fraction field $K$ and reducible polygonal special fibre. Put
\[
 \Lambda_q\coloneqq W_q\cap J_{q,K}\quad(q>0),\qquad \Lambda_0\coloneqq R.
\]
After a faithfully flat extension of traits, the reductions of the $\Lambda_q$, with the multiplication induced by their inclusions in the reduced ambient algebra, form the complete section algebra of an ample degree-$d$ line bundle on a polygon, possibly irreducible.
\end{lemma}
\begin{proof}
We apply Theorem~\ref{poly:main} and Lemmas~\ref{poly:1}--\ref{poly:6} to the polarized family on the trait of Lemma~\ref{cont:6}. The generic curve is smooth and geometrically integral, and the polarization has positive degree on every component of the special fibre. The generic kernel is the ordinary kernel of Theorem~\ref{cont:A}.

On the split resolution we choose lifts anew through smooth residue points of every component, including those inserted in the resolution, before localizing at the component generic points. Over the completed strict henselization the inserted lines are split, their smooth opens have rational points over the infinite separably closed residue field, and smooth lifting applies. The comparison in Section~\ref{sec:poly} then identifies all powers simultaneously, with the specified subspaces as their images. Sections on the chains of degree zero match by constants, so contracting these chains gives the asserted ample line bundle and preserves the section algebra. A single Hodge frame preserves all of these products.
\end{proof}

\subsection{Continuation and the representing graph}\label{cont:sub4}
We pass from the fibrewise presentations to a presentation over $S$ by splitting the multiplication maps locally. The minors of these maps are controlled by two different hypotheses. Geometric ranks give invertible minors of the required size, while schematic density gives vanishing of all larger minors as sections.

\begin{lemma}\label{cont:8}
Let $W$ be a graded commutative algebra of vector bundles on $S$ with $W_0=\mathcal O_S$. On a schematically dense open $U$ suppose we are given a graded subalgebra of subbundles of ranks $h(q)$, generated through weight $r$. Let $K_i\subset W_i$ extend its first $r$ positive terms as subbundles. Assume that on every geometric fibre the algebra generated by these subspaces inside the ambient algebra has dimensions $h(q)$ and relations generated through weight $b'$ in the indicated generators. Then the subalgebra on $U$ has a unique continuation by subbundles. It is generated through weight $r$ with relations through weight $b'$, and its image and relation bundles commute with arbitrary base change.
\end{lemma}
\begin{proof}
Form the weighted symmetric algebra and its multiplication maps
\[
 P\coloneqq\operatorname{Sym}\Bigl(\bigoplus_{i=1}^r K_i\Bigr),\qquad
 \mu_q:P_q\longrightarrow W_q,
\]
where $K_i$ has weight $i$. On $U$ the map $\mu_q$ factors through and surjects onto the prescribed subbundle. Hence its minors of size $h(q)+1$ vanish as sections on $U$. The injection $\mathcal O_S\to j_*\mathcal O_U$ implies that they vanish on $S$. At each point a minor of size $h(q)$ is a unit locally by the geometric hypothesis. Inverting this minor and performing row and column operations gives an identity block of size $h(q)$ and a zero block. In particular the image and kernel are locally split and commute with arbitrary pullback.

The images form an algebra. In weights $1\le i\le r$ they contain $K_i$ and have the same rank as $K_i$, since the ranks agree on the dense open. The inclusion remains injective on fibres because $K_i$ is a subbundle of $W_i$, so it is an isomorphism. Any competing continuation has the same ranks by density. It is closed under multiplication because every product followed by projection to the corresponding locally free quotient vanishes on $U$, hence on $S$. Its first $r$ terms agree with the $K_i$ by the same argument applied to the maps from $K_i$ to these quotients and by equality of ranks. Thus it contains the multiplication images and equals them in all weights, again by fibrewise injectivity and equality of ranks.

Finally, for $q>0$ the map
\[
 \bigoplus_{j=1}^{\min(q,b')}P_{q-j}\otimes\ker\mu_j
 \longrightarrow\ker\mu_q
\]
is surjective on geometric fibres by the relation hypothesis, since the kernels commute with base change. It is therefore surjective by Nakayama. This proves the bound on relations and its compatibility with arbitrary pullback.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cont:B}, parts \textup{(i)} and \textup{(ii)}]
On $U$ we may choose a smooth origin on each geometric fibre. By Theorem~\ref{cont:A} the kernel algebra there is the section algebra of a degree-$d$ line bundle. Lemma~\ref{cont:2} gives generation through weight $r$ on the fibres, hence surjectivity of the corresponding multiplication maps onto the kernel bundles on $U$ by Nakayama.

At an integral geometric fibre of $X\to S$, take the trait of Lemma~\ref{cont:6}. Both geometric fibres of the trait are integral, so by Theorem~\ref{cont:A} the ordinary kernels on it are subbundles. They must be the saturated intersections with their generic spans. The given special subspaces are therefore the ordinary kernels, and Theorem~\ref{cont:A} and Lemma~\ref{cont:2} give the required fibrewise presentation.

At a reducible geometric fibre, Lemmas~\ref{cont:6} and~\ref{cont:7} give, after field extension, a graded algebra embedded in the ambient algebra whose first $r$ terms are the prescribed ones. By Lemmas~\ref{cont:1} and~\ref{cont:2} it has dimension $qd$ in each positive weight $q$ and is generated by those terms with relations through weight $b'$. It therefore equals the subalgebra they generate in the ambient algebra. Field extension reflects dimensions and surjectivity of the maps generating the relations. We can now apply Lemma~\ref{cont:8} with $h(0)=1$ and $h(q)=qd$ for $q>0$. For example, when $d=2$ we compute the quartic relation by multiplication in $W_4$ from the first two subbundles, without any further data.

The same proof applies to choices made on a test $S'\to S$ for which $U'$ is schematically dense. Pullback of a presentation already constructed requires no density hypothesis, since the multiplication maps are locally split.
\end{proof}

We now describe the representing scheme using only the first $r$ weights. The distinction between pulling back an image and taking the image after pullback matters for the quotient description of this scheme.

\begin{lemma}\label{cont:9}
Under the hypotheses of Theorem~\ref{cont:B}, suppose $j$ is quasi-compact. Let
\begin{equation}\label{eq:cont:graph}
 G\coloneqq\prod_{i=1}^r\operatorname{Gr}_S(i d,W_i),
\end{equation}
where $i d=i\cdot d$ and the Grassmannians parametrize subbundles. Let $\Gamma$ be the schematic closure in $G$ of the section over $U$ defined by the kernels. For each $S'\to S$ with $U'$ schematically dense, $\operatorname{Hom}_S(S',\Gamma)$ classifies full continuations on $S'$. Equivalently, a full continuation exists on $S'$ precisely when the image of $\bigotimes_i\bigwedge^{id}W_i^\vee$ in the direct image from $U'$ of $\bigotimes_i\det(J_i^\vee)$ is invertible.
\end{lemma}
\begin{proof}
Write $a:U\to G$ for the given section followed by the inclusion $G_U\hookrightarrow G$. The section is closed in $G_U$ by separatedness, and the inclusion is quasi-compact by the hypothesis on $j$. Thus $a$ is quasi-compact and quasi-separated. In particular
\[
 \mathcal I\coloneqq\ker(\mathcal O_G\longrightarrow a_*\mathcal O_U)
\]
is quasi-coherent. Indeed, over each affine chart a finite affine cover of its inverse image, with quasi-compact overlaps, computes sections by an equalizer commuting with localization. This ideal defines $\Gamma$ and restricts over $U$ to the ideal of the section.

A map $S'\to G$ extending the prescribed section on $U'$ annihilates the pullback of $\mathcal I$ by schematic density. Conversely, a map $S'\to\Gamma$ over $S$ restricts to the prescribed section and supplies the first $r$ subbundles. Two extensions agree because their equalizer is closed by separatedness and contains the schematically dense open $U'$. The extension assertions of Theorem~\ref{cont:B} just proved identify these maps with full continuations, naturally under morphisms of the indicated tests.

For the quotient description set
\[
 E\coloneqq\bigotimes_{i=1}^r\bigwedge^{id}W_i^\vee,\qquad
 E|_U\twoheadrightarrow D\coloneqq\bigotimes_{i=1}^r\det(J_i^\vee).
\]
The corresponding universal quotient on $G$ defines the Segre--Pl\"ucker closed immersion into the projective bundle of line quotients of $E$. On the chart where a chosen minor in each factor is invertible, we normalize the corresponding matrix block to the identity. The remaining entries are signed ratios of minors obtained by replacing one column, and every other minor ratio is the corresponding determinant. For the product, the coordinates are products of the factor ratios, with the individual ratios recovered by holding the other chosen minors fixed. These chart equations recover $G$ scheme-theoretically.

In this projective bundle the closure is
\[
 \Gamma=\operatorname{Proj}_S\operatorname{im}\left(
 \operatorname{Sym} E\longrightarrow\bigoplus_{a\ge0}j_*D^a\right).
\]
To check the equality, work over an affine open on which $E$ is free and invert a projective coordinate $x$. For a homogeneous numerator $F$, the function $F/x^{\deg F}$ vanishes on the graph over $U$ in this chart precisely when $x^N F$ evaluates to zero on $U$ over the affine open for some $N$. Indeed, by quasi-compactness we can trivialize $D$ on finitely many principal opens covering this part of $U$. Localization gives a sufficient power of $x$ on each, and we take the maximum. Thus the degree-zero localized ideal is exactly the schematic-closure ideal on each chart. The same finite covers and their intersections compute the direct images by finite equalizers. By exactness under flat pullback the graded image consequently commutes with flat base change.

On a test as in the statement, write $j':U'\hookrightarrow S'$ and form the image of the pulled-back quotient on this test,
\[
 B'\coloneqq\operatorname{im}\bigl(E_{S'}\longrightarrow j'_*D_{U'}\bigr).
\]
If $B'$ is invertible, the quotient onto it gives a projective section extending the one on $U'$. All closed equations of $\Gamma$ hold by schematic density. Conversely, any extending quotient line injects into the pushforward of its restriction to $U'$ by schematic density. Since it is generated by $E_{S'}$, its image there is exactly $B'$. This proves the criterion and completes Theorem~\ref{cont:B}.
\end{proof}

The product \eqref{eq:cont:graph} has finitely many factors, but the projection $\Gamma\to S$ need not be finite, and the flat base-change statement for the closure is distinct from arbitrary pullback of a split presentation. A continuation on $S$ requires the initial subbundles to exist there. At a point with reducible geometric fibre $C$, the fibres of a continuation need not equal the ordinary kernels of $C$. These are the subspaces of $H^0(C^m,(L_C^q)^{\boxtimes m})$, the fibre of $W_q$ up to the Hodge twist by Lemma~\ref{cont:1}, consisting of the sections that restrict to zero on every $V(I_{ij}^{qd})$. Example~\ref{poly:gap} shows that these kernels can have dimension larger than the rank $qd$ of a continuation.

\begin{corollary}\label{cont:choice}
Under the hypotheses of Lemma~\ref{cont:9}, the graph $\Gamma$ carries the full continuation and its bounded presentation, even if there is no continuation on $S$. Thus a single projective morphism, an isomorphism over $U$, suffices for all weights. The multiplication images and relation bundles on $\Gamma$ remain locally split after every pullback.
\end{corollary}
\begin{proof}
By the defining kernel ideal, the graph over $U$ is schematically dense in $\Gamma$. The tautological subbundles on the product of Grassmannians restrict to the required initial subbundles on $\Gamma$. Apply Theorem~\ref{cont:B} on this base.
\end{proof}

\section{Orders on a genus-one core with rational trees}\label{sec:disc}
We compute the diagonal tensor lattice on a split regular semistable model by means of orders on a second model of the same genus-one curve. Each rational tree on the split model records congruences between sections of the minimal regular model. Under addition, the centres of the corresponding discs add, but their depths combine by taking the minimum. The common initial paths in the trees determine the contribution of the diagonals. For a prescribed smoothing, these orders test which generic diagonal tensors extend to the normalization of the product. We also describe the descent to the product itself.

Let $R$ be a discrete valuation ring with fraction field $K$ and residue field $k$. Fix integers $m,d\ge 1$. Let $W/R$ be a proper flat curve with smooth geometrically connected genus-one generic fibre $E$, and let $\mathcal L$ be a line bundle of generic degree $md$. Write
\[
V_q(W)\coloneqq H^0(W,\mathcal L^q),\qquad M_W\coloneqq \mathcal L^{\boxtimes m}\quad\text{on }W^m_R.
\]
For $q>0$, let $J_{q,K}\subset H^0(E^m,M_{W,K}^q)$ be the simultaneous kernel of restriction modulo the ordinary powers $I_{\Delta_{jk}}^{qd}$ for all $j<k$. We consider the graded algebra with slotwise multiplication and pieces
\[
\mathcal A_0(W)\coloneqq R,\qquad
\mathcal A_q(W)\coloneqq V_q(W)^{\otimes_R m}\cap J_{q,K}\quad(q>0).
\]
The quotient of the tensor lattice by this intersection embeds in a $K$-vector space, so the intersection is saturated. Thus the special algebra
$A(W)\coloneqq\mathcal A(W)\otimes_R k$ comes with an inclusion into the reduced tensor lattice. We retain this inclusion throughout, rather than imposing the diagonal conditions anew on the closed fibre.

We first assume that $R$ is complete, with uniformizer $\pi$, and that $E$ has an origin $O\in E(K)$. Let $Y$ be a proper split regular semistable model of $E$ with line bundle $L$. Diagonal tensors are tested on products of copies of $Y$, which model the source of addition $E^m\to E$. We therefore call $Y$ the \emph{input model}, its components the \emph{input vertices} and the orders along them the \emph{input orders}. The special fibre of $Y$ is connected, reduced and nodal, with geometrically integral components $C_v$ and split nodes and branches. We assume that the components have enough smooth $k$-points to choose sections and that
\begin{equation}\label{eq:disc:degrees}
l_v\coloneqq\deg(L|_{C_v})\ge 0,\qquad \sum_v l_v=md.
\end{equation}
We justify the reduction to this setting in Section~\ref{disc:sub4}. Such models are projective, since a sum of sections through smooth points meeting every component is Cartier and has positive degree on every component of the closed fibre. It is ample there by the degree criterion for curves, hence relatively ample over the local base by the fibre criterion for ampleness (EGA III$_1$~\cite{ega3}, 4.7.1).

\subsection{Extension of tensors and the generic comparison}\label{disc:sub1}
We express the two conditions defining $\mathcal A_q$ in terms of sections. Membership in the tensor lattice is an extension condition on the product, whereas membership in the generic kernel is a pullback condition under addition.

\begin{lemma}\label{disc:1}
For $W,\mathcal L$ as above, the external product induces an isomorphism
\[
V_q(W)^{\otimes_R m}\xrightarrow{\sim} H^0(W^m_R,M_W^q).
\]
If $W_k$ is geometrically reduced, then $W^m_R$ is normal. A regular section on its generic fibre extends if and only if it has nonnegative order along every component of the special fibre. For $Y$, these prime divisors are the ordered products $\prod_j C_{v_j}$, each with $\pi$ of order one.
\end{lemma}
\begin{proof}
The module $V_q(W)$ is finite by properness and torsion-free by flatness, hence free over $R$. For every flat $R$-algebra $D$ we have
\[
H^0(W_D,\mathcal L_D^q)=V_q(W)\otimes_R D.
\]
Indeed, tensoring with $D$ preserves the equalizer that computes sections on a finite affine cover with affine pairwise intersections. Apply this identity on affine opens in the product of the last $m-1$ factors, which is flat over $R$. Under projection to that product, the direct image of the line from the first factor is the constant bundle with module $V_q(W)$. Tensoring with the line from the remaining factors, locally trivializing it and taking sections gives the asserted isomorphism by induction. The same argument works over a field.

The product is flat over $R$ and has integral generic fibre. On every nonempty affine open its coordinate ring injects into its generic localization, a domain. Thus the generic fibre is dense and the product is integral. If $W_k$ is geometrically reduced, then so is its $m$-fold product. To see this over an algebraic closure, evaluations at rational points separate functions on each reduced affine factor. On any finite-dimensional subspace they therefore span the dual, so products of evaluations separate finite sums of pure tensors.

At a generic point of the reduced special fibre, the maximal ideal of the total local ring is generated by $\pi$, so this ring is a discrete valuation ring. At every other special point the local ring modulo $\pi$ is reduced of positive dimension. Its maximal ideal contains an element outside the finitely many minimal primes, hence a nonzerodivisor. Since $\pi$ is itself a nonzerodivisor, the total local ring has depth at least two. Together with smoothness of the generic fibre, these facts give $R_1$ and $S_2$, hence normality by Serre's criterion (Matsumura~\cite{mat}, Thm.~23.8).

A Noetherian normal domain is the intersection of its height-one localizations in its fraction field. Equivalently, for a fraction $a/b$ one can test divisibility of $a$ by $b$ at the associated primes of the quotient by $(b)$, all of which have height one by $S_2$. Applying this criterion in local frames leaves only the vertical primes to check, since the section is regular on the generic fibre. In the split case the indicated products are irreducible and cover the fibre, and no one of them contains another.
\end{proof}

\begin{lemma}\label{disc:2}
Let $\sigma:E^m\to E$ be addition with origin $O\in E(K)$, and set
\[
G\coloneqq\sum_{j<k}\Delta_{jk},\qquad T_K\coloneqq L_K(-d(m-1)[O]).
\]
There is a comparison
\[
\theta:\sigma^*T_K\xrightarrow{\sim} L_K^{\boxtimes m}(-dG)\hookrightarrow L_K^{\boxtimes m},
\]
unique up to $K^\times$ with the indicated image. Its powers identify $H^0(E,T_K^q)$ with $J_{q,K}$ compatibly with multiplication.
\end{lemma}
\begin{proof}
We use the identification of the group law on $E$ with addition of degree-zero divisor classes via $P\mapsto [P]-[O]$ (Silverman~\cite{silver}, III, Prop.~3.4). The parameter of a degree-$e$ line bundle is its class after subtraction of $e[O]$. Pullback by translation by $Q$ subtracts $eQ$ from this parameter, since it translates each point of a representing divisor by $-Q$. We may compute over an algebraic closure. A line bundle trivial there is already trivial over the field, by flat base change for sections and faithful flatness of the extension.

Fix all variables but one, and let $Q$ be their sum. In the free variable the left side of the isomorphism is the translate of $T_K$ by $Q$ under pullback. On the right we subtract $d$ times each of the fixed points from $L_K$, up to constant lines. Thus both lines have degree $d$ and parameter equal to that of $L_K$ minus $dQ$. This calculation applies over any extension field, in particular over the field of the generic point of the other factors.

The ratio of the two lines is therefore trivial on the generic fibre of the projection forgetting one variable. A trivialization there gives a rational section whose divisor is vertical for this projection. Each vertical prime maps onto a divisor by the dimension formula, since the fibres have dimension one. It is the full inverse image of that divisor because the fibres are geometrically integral and the projection is a product projection. The base is smooth, so these divisors are Cartier and the ratio line is pulled back from the base. Restricting the forgotten variable to $O$ recovers the line on the base, for which the same calculation holds in every remaining variable. By induction the ratio comes from a line over $K$. Choosing a frame gives the isomorphism, unique up to scalar because global units on the proper geometrically integral product are constants.

The diagonals are distinct prime Cartier divisors. By the codimension-one criterion, simultaneous vanishing to order $qd$ on them is vanishing along $qdG$. Moreover, $(\sigma,x_2,\ldots,x_m)$ identifies $E^m$ with $E\times E^{m-1}$, with inverse given by subtraction in the first coordinate. The last $m-1$ factors contribute only constants to the sections of $\sigma^*T_K^q$. Taking powers of the same $\theta$ now gives the multiplicative identification, including when $m=1$.
\end{proof}

\subsection{The core, the input orders and the degree-one comparison}\label{disc:sub2}
We call the smooth genus-one component or the unique cycle in the special fibre the \emph{core}. After contraction of the rational trees outside the core, the order along each contracted component is given by a section and a depth. We first describe these orders and then compute the change of line bundle under contraction.

\begin{lemma}\label{disc:3}
There is a contraction $f:Y\to Y_0$ to the minimal regular model. Its special fibre is either a smooth genus-one curve or a rational polygon, including the irreducible nodal curve and the two-edge polygon. In the reverse direction, the contracted trees arise by blowups at smooth points of the successive special fibres.

Regard each core vertex as the root of its attached tree. Write $i(v)$ for the root of $v$ and $r_v$ for the distance from $i(v)$ to $v$. Choose a section meeting $C_v$ in the smooth locus of the fibre, and denote its image on $Y_0$ by $P_v$. Then $P_v$ is a section of the smooth group scheme $U\coloneqq Y_0^{\mathrm{sm}}$. For $r_v>0$ the order along $C_v$ on $K(E)$ is the disc order of centre $P_v$ and depth $r_v$. In a completed smooth chart $R[[z]]$ with $z(P_v)=0$, it is given by
\begin{equation}\label{disc:eq1}
\operatorname{ord}_{C_v}\left(\sum_{j\ge0}g_jz^j\right)
=\min_j\bigl(\operatorname{ord}_\pi g_j+jr_v\bigr),\qquad g_j\in R.
\end{equation}
At depth zero we use the order along the root itself.

The length $a(v,w)$ of the common initial path from the root is zero for different roots or if either vertex is a root. For positive depths it is the largest $j\le\min(r_v,r_w)$ such that $P_v\equiv P_w\pmod{\pi^j}$, with $j=0$ always allowed.
\end{lemma}
\begin{proof}
The arithmetic genus is constant by flatness and projectivity (Hartshorne~\cite{hart}, III, Thm.~9.9). In the normalization sequence for the split nodal fibre, each node subtracts one from the sum of the Euler characteristics of the normalized components. Hence the sum of their genera plus the first Betti number of the connected dual graph is one, with loops and multiple edges counted. Either the graph is a tree with one vertex of genus one, or it has a unique cycle and all components are rational. In either case each rational leaf is $\mathbb P^1_k$ because its point of attachment is rational. Intersecting the leaf with the principal reduced fibre gives self-intersection $-1$.

We contract the rational leaves by the regular-surface Castelnuovo criterion (Bernasconi, Fanelli, Schneider and Zimmermann~\cite{regular}, Notation~2.10, Lemma~2.13 and Prop.~2.14; see also Liu~\cite{liu}, \S9.3). Over our excellent discrete valuation ring the surface is regular and projective, and each such split line has normal bundle $\mathcal O_{\mathbb P^1}(-1)$. It therefore contracts to a regular point, with inverse operation the blowup of that point. The point is rational, and the order of $\pi$ in its maximal ideal is the coefficient of the exceptional line in the blowup, namely one. Thus the fibre at the contracted point is regular and, since the point is rational, smooth over $k$.

After all leaves have been contracted, no exceptional line remains. Each smooth rational component of a polygon has two incident edges and self-intersection $-2$, while a sole nodal component is not smooth. For a smooth projective generic curve of positive genus, the relatively minimal regular proper model is minimal and unique with its generic identification (Liu~\cite{liu}, Thm.~9.3.21; see also the beginning of \S4 of Liu--Tong~\cite{lt}). By Liu and Tong~\cite{lt}, Thm.~4.1, the smooth locus of the minimal proper regular model of a smooth proper connected curve of positive genus over the fraction field of a Dedekind base is its N\'eron model. This applies to $E$ over $R$. The group maps extend to $U$ by the mapping property, and the group identities hold by generic density. In particular $O$ extends to $U$. The required sections on $Y$ exist by smooth lifting over the complete ring $R$, and their images on $Y_0$ avoid the nodes by the description of the contractions.

The section chosen for $v$ passes through each blowup centre on the path to $v$. Starting with a parameter $z$ vanishing on $P_v$, the successive affine charts along the section have parameters
\[
z/\pi,\ z/\pi^2,\ \ldots,\ z/\pi^{r_v}.
\]
On each new line the point at infinity is the intersection with the preceding component, so every later smooth centre on that line lies in the affine chart. At the generic point of $C_v$ the residue of $z/\pi^{r_v}$ is transcendental over $k$. For a nonzero series in \eqref{disc:eq1}, only finitely many terms attain the minimum because $r_v>0$. After division by the corresponding power of $\pi$, its residue is a nonzero polynomial in this transcendental element. This proves the formula in the completed valuation ring, and taking differences of orders gives it for fractions. Further blowups leave the generic point unchanged.

Two sections have the same first centre precisely when their reductions agree. In each subsequent chart we divide the difference of their parameters by $\pi$, so agreement through $j$ centres is precisely congruence modulo $\pi^j$. This proves the formula for $a(v,w)$ even for coincident centres. In particular, all choices of section through $C_v$ determine the same disc of depth $r_v$.
\end{proof}

\begin{lemma}\label{disc:4}
Push a divisor representing $L$ forward to the regular model $Y_0$, and let $L_0$ be its associated line bundle. Write $F_w$ for the reduced subtree rooted at $w$, including $w$ itself, and $[i(v),v]$ for the path from the root to $v$. With the induced generic identification we have
\begin{equation}\label{disc:eq2}
\begin{aligned}
L&=f^*L_0\Big(-\sum_v\alpha_v C_v\Big),&
 p_i&\coloneqq\deg_i L_0=\sum_{i(v)=i}l_v,\\
\alpha_v&=\sum_{\substack{w\in[i(v),v]\\r_w>0}}\ \sum_{C_u\subseteq F_w} l_u.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
The original divisor and the pullback of its pushforward agree at all nonexceptional primes. Write their difference as $-\sum_v\alpha_v C_v$, so $\alpha_i=0$ at each root. For a nonroot $w$, let $w^-$ be its parent. Since $C_v\cdot Y_k=0$ for every $v$, the intersection of the difference with $F_w$ is a sum of contributions from edges leaving $F_w$. Indeed, each internal edge contributes opposite differences of the two coefficients at its ends. The only edge leaving $F_w$ joins $w$ to $w^-$, and $f^*L_0$ has degree zero on $F_w$. Consequently
\[
\sum_{C_u\subseteq F_w}l_u
=\Big(-\sum_v\alpha_v C_v\Big)\cdot F_w
=\alpha_w-\alpha_{w^-}.
\]
Summing along the path gives the formula for $\alpha_v$ in \eqref{disc:eq2}. For a whole tree $F_i$ including its root, every edge leaving the tree joins two roots of coefficient zero. The root maps isomorphically to the corresponding component on $Y_0$, so the pullback has degree $p_i$ on $F_i$. This proves the assertion about $p_i$.
\end{proof}

We next compute the divisor of the comparison on the smooth locus of the core. Its horizontal part is prescribed by the diagonals. For the vertical part we use the cyclic order of the components, allowing some of the degrees $p_i$ to vanish.

\begin{lemma}\label{disc:5}
Let $T_0$ be any extension of $T_K$ to $Y_0$. Denote addition on $U^m_R$ again by $\sigma$, and write $U_i$ for the smooth part of the $i$th special component. As a rational homomorphism from $\sigma^*T_0$ to $L_0^{\boxtimes m}$ on $U^m_R$, the comparison of Lemma~\ref{disc:2} has divisor
\begin{equation}\label{disc:eq3}
d\sum_{j<k}\Delta_{jk,U}+\sum_{\mathbf i}c(\mathbf i)\prod_j U_{i_j}.
\end{equation}
The integers $c(\mathbf i)$ are symmetric in the indices. A single scalar normalizes them by $\min_{\mathbf i}c(\mathbf i)=0$, so they all vanish on a one-component core.

For a smooth or irreducible nodal core take $T_0=L_0(-d(m-1)[O])$. For a polygon with $N\ge2$ components, label the roots cyclically by $\mathbb Z/N$ with $O$ on component zero. Form the list $0\le h_1\le\cdots\le h_{md}<N$ with multiplicities $p_i$ from \eqref{disc:eq2}, and set
\[
p'_i\coloneqq\#\Bigl\{1\le j\le d:\ \sum_{k=0}^{m-1}h_{j+kd}\equiv i\pmod N\Bigr\}.
\]
There is a vertical twist of $L_0(-d(m-1)[O])$ of multidegree $p'$. For this choice of $T_0$, the normalized constants are determined by
\begin{equation}\label{disc:eq4}
\partial_j c(\mathbf i)=p_{i_j}-p'_{\sum_k i_k}-d\sum_{k\ne j}\mathbf1_{i_j=i_k},
\end{equation}
where $\partial_j$ is the cyclic second difference in the $j$th variable, with both edges counted for $N=2$.
\end{lemma}
\begin{proof}
The product $U^m_R$ is smooth over $R$, hence regular. The relative diagonals are flat prime Cartier divisors with the prescribed generic orders. The only remaining primes in the divisor are vertical, namely the products in \eqref{disc:eq3}, each of multiplicity one in the fibre. Locally, after division by the indicated powers of their equations and the diagonal equations, the comparison is a unit. Indeed, the quotient and its inverse are regular in codimension one, hence regular by normality.

By Lemma~\ref{disc:2}, a permutation of the factors changes the generic comparison by a scalar. It therefore shifts all vertical orders by the valuation of that scalar. A permutation of the finite list of orders preserves its minimum, so the shift is zero. This proves symmetry, and multiplication by $\pi^{-\min c}$ normalizes the whole list at once.

Suppose now that $N\ge2$. Twisting by a vertical divisor of coefficients $f_i$ changes the multidegree by
\[
(\partial f)_i=f_{i+1}+f_{i-1}-2f_i.
\]
The integral image of $\partial$ consists of the vectors $b$ with $\sum_i b_i=0$ and $\sum_i i b_i\equiv0\pmod N$. Indeed, the equations $s_{i+1}-s_i=b_i$ have a periodic solution precisely when the sum of $b$ is zero. In that case
\[
\sum_{i=0}^{N-1}s_i=Ns_0+\sum_{j=0}^{N-1}(N-1-j)b_j.
\]
We can choose an integer $s_0$ making this sum zero precisely under the stated moment congruence. Vanishing of the sum is in turn equivalent to the existence of a periodic integral $f$ with $s_i=f_i-f_{i-1}$.

The component indices add under the group law on $U$. In fact, for sections $P,Q$ of $U$ the generic divisor $[P]+[Q]-[P+Q]-[O]$ is principal. The divisor of the same function on $Y_0$ differs from the sum of the closures with these signs by a vertical divisor. Intersecting with the components and applying the moment congruence gives the addition rule for the indices of the sections. Each product of smooth special components is connected and contains such section points, so the rule holds on the entire product.

The multidegree of $L_0(-d(m-1)[O])$ has total $d$ and moment $\sum_i i p_i$ modulo $N$. The vector $p'$ has the same total and moment because every $h_j$ occurs once in the $d$ sums. The image calculation therefore gives the required vertical twist. In particular, we have extended the given generic line bundle with its identification, not just prescribed its degree.

To calculate $\partial_j c$, leave the $j$th variable free and fix all other variables at sections on the specified roots with pairwise distinct reductions. We may make a finite unramified extension for this calculation. Each smooth open has arbitrarily many points over a separable closure by \'etale coordinates, and these points lift by smoothness. The split vertical orders in \eqref{disc:eq3} are unchanged because $\pi$ remains a uniformizer. The core remains regular and relatively minimal by the same description of its fibre.

Translation by the sum of the fixed sections extends to an automorphism of the entire minimal regular model by uniqueness with the generic identification. On $U$ it agrees with group translation. The specialized comparison is thus a rational homomorphism on $Y_0$ with source the translated pullback of $T_0$. Its divisor is determined on $U$, whose complement has codimension two. The diagonals between fixed variables contribute nothing, since the sections are disjoint. Each remaining diagonal restricts to the corresponding fixed section in the free variable. On component $i_j$ the target has degree $p_{i_j}$ and the translated source has degree $p'_{\sum_k i_k}$. Subtracting the intersections with the horizontal sections leaves precisely the vertical intersection $\partial_j c(\mathbf i)$ of \eqref{disc:eq4}. The difference of any two solutions is constant in each variable, since a periodic sequence with zero second difference is constant. Thus the single normalization determines \eqref{disc:eq3}, without a separate minimum condition for each sum of indices.
\end{proof}

\subsection{The output model and the orders of tuples}\label{disc:sub3}
We construct a model $Z$ of $E$, the \emph{output model}, on which the orders obtained by addition are component orders. More generally, \emph{output} refers to the target of addition: the components of $Z_k$ are the output components, and points, parameters and discs on the target are output points, parameters and discs. For an ordered tuple $\mathbf v=(v_1,\ldots,v_m)$ of input vertices, with repetitions allowed, put
\[
r\coloneqq\min_j r_{v_j},\qquad P\coloneqq\sum_j P_{v_j}\in U(R).
\]
If $r=0$, let $u(\mathbf v)$ be the root containing the reduction of $P$. If $r>0$, let $u(\mathbf v)$ be the disc of depth $r$ centred at $P$. At a given positive depth, two centres specify the same disc precisely when they are congruent modulo the corresponding power of $\pi$.

\begin{lemma}\label{disc:6}
The set of all $u(\mathbf v)$, counting identical discs once, is independent of the chosen sections. It contains every root and every ancestor of each of its discs. It is the component set of a regular semistable model $g:Z\to Y_0$ obtained by blowing up smooth points of the successive special fibres.
\end{lemma}
\begin{proof}
For $r>0$, Lemma~\ref{disc:3} determines every centre $P_{v_j}$ modulo $\pi^r$, and reduction modulo $\pi^r$ respects addition in $U$. For $r=0$ the output index is the sum of the root indices, with the trivial index group in the one-component case. Every root occurs by taking it in one position and the identity root in the others. If $0<h<r$, replacing each vertex by its ancestor at depth $h$ preserves the sum of the centres modulo $\pi^h$. The resulting tuple therefore gives the ancestor at depth $h$.

We realize these discs by blowing up in increasing order of depth. For each distinct depth-one disc we blow up the common reduction of its centres. For a disc of depth $h>1$, choose a centre $P_*$ for its depth-$(h-1)$ ancestor and a parameter $z$ vanishing on $P_*$. On the affine chart of that ancestor the next centre has coordinate
\[
\frac{z(P)}{\pi^{h-1}}\bmod\pi.
\]
Two such points coincide exactly when the centres agree modulo $\pi^h$. Distinct centres of blowup at a given step are disjoint, and these affine points avoid the intersection with the preceding component at infinity. The two charts of the blowup of $(\pi,z)$ at a smooth point give one new component of multiplicity one meeting the old component transversally. Thus no other components occur, and \eqref{disc:eq1} identifies their valuations.
\end{proof}

Write $D_u$ for the components of $Z_k$ and set $T\coloneqq g^*T_0$. For each tuple we record the order of the comparison, including the change from $f^*L_0$ to $L$ in every factor. For each output component we take the smallest of these orders:
\begin{equation}\label{disc:eq5}
\begin{split}
\gamma(\mathbf v)&\coloneqq c(i(v_1),\ldots,i(v_m))
+d\sum_{j<k}a(v_j,v_k)-\sum_j\alpha_{v_j},\\
b_u&\coloneqq\min_{\mathbf v:\,u(\mathbf v)=u}\gamma(\mathbf v).
\end{split}
\end{equation}

\begin{lemma}\label{disc:7}
Let $q>0$ and $0\ne s\in H^0(E,T_K^q)$. Using the normalized comparison of Lemma~\ref{disc:5}, write $w_{\mathbf v}(s)$ for the order of $\theta^q(\sigma^*s)$ in a regular frame of $M_Y^q$ at $\prod_j C_{v_j}$. Then
\begin{equation}\label{disc:eq6}
w_{\mathbf v}(s)=\operatorname{ord}_{D_{u(\mathbf v)},T^q}(s)+q\gamma(\mathbf v).
\end{equation}
\end{lemma}
\begin{proof}
At the generic point of the product component, every factor maps to $U$ under $f$. By Lemma~\ref{disc:1} the local ring there is a discrete valuation ring with parameter $\pi$. We may compute orders in its completion. Put $\tau_j\coloneqq r_{v_j}$. For $\tau_j>0$, a coordinate centred at $P_{v_j}$ divided by $\pi^{\tau_j}$ has residue a rational coordinate on the exceptional line. Such residues in different factors are algebraically independent over $k$. Even if two labels coincide, the corresponding factors are distinct copies of the line.

We first compute the order of each relative diagonal in \eqref{disc:eq3}. If one factor is a root, its generic reduction varies independently of the other factor, so the order is zero. The order is also zero whenever the reductions are distinct. In the remaining case both depths are positive and the centres have a common smooth reduction. Choose a relative coordinate $z$ there. In the completed chart the diagonal is defined by the difference of the two coordinates, which on the product has the form
\[
z(P_{v_j})-z(P_{v_k})+\pi^{\tau_j}X_j-\pi^{\tau_k}X_k.
\]
The residues of $X_j$ and $X_k$ are algebraically independent, so the order is
\[
\min\bigl\{\operatorname{ord}_\pi\bigl(z(P_{v_j})-z(P_{v_k})\bigr),\tau_j,\tau_k\bigr\}.
\]
Indeed, if either variable contributes at this minimum, the residual linear polynomial is nonzero even in characteristic two. By Lemma~\ref{disc:3} the minimum is $a(v_j,v_k)$, also when the constant difference is zero.

We next evaluate under addition the coefficient of $s$ in a local frame of $T_0^q$. When $r=0$, the special map to the output root is dominant. After fixing the other variables over their generic field, a root variable ranges over its smooth component, and translation maps this component isomorphically to the translated component over that field. Thus the map of local rings at the generic points sends units to units and $\pi$ to $\pi$. The order is the order along the output root, which subsequent blowups leave unchanged.

Suppose $r>0$. Translate the $j$th factor by $-P_{v_j}$ and the target by $-P$. In a formal parameter $z$ at the identity of $U$, the addition series has zero constant term and linear part $\sum_j z_j$, since its restriction to each coordinate axis is the identity. Write $z_j=\pi^{\tau_j}X'_j$. A change of centred smooth parameter multiplies its leading term by a unit, so the residues of the $X'_j$ remain algebraically independent. All terms of degree at least two in the variables have order at least $2r$. After division by $\pi^r$, the output parameter therefore has residue
\[
\sum_{j:\tau_j=r}\overline{X'_j}.
\]
This sum is transcendental over $k$ because it involves independent variables, even when some input vertices coincide. The argument of \eqref{disc:eq1} now applies to the pullback of every regular local coefficient at the output point and, by taking quotients, to rational coefficients. Thus the pullback order equals the output disc order with multiplier one in every characteristic.

It remains to express the comparison in the frames of $L$ in the factors. The special components of $U^m_R$ are disjoint, so at the image of the tuple the vertical part of \eqref{disc:eq3} contributes $c(\mathbf i)$ in degree one, where $\mathbf i=(i(v_1),\ldots,i(v_m))$. Here $\pi$ has order one, and the local unit in \eqref{disc:eq3} remains a unit even at multiple diagonal intersections. By \eqref{disc:eq2}, a frame of $L$ in factor $j$ has order $\alpha_{v_j}$ relative to a frame of $f^*L_0$. Expressing the tensor in the frame of $L^q$ thus subtracts $q\alpha_{v_j}$ from its order. Combining the vertical, diagonal and frame contributions gives \eqref{disc:eq6}.
\end{proof}

\begin{theorem}\label{disc:8}
Under the identification of Lemma~\ref{disc:2} with the single normalization of Lemma~\ref{disc:5}, for every $q>0$ we have
\begin{equation}\label{disc:eq7}
\begin{aligned}
\mathcal A_q(Y)&=\{s\in H^0(E,T_K^q):
\operatorname{ord}_{D_u,T^q}(s)+qb_u\ge 0\text{ for all }u\}\\
&=H^0\!\left(Z,T^q\Big(q\sum_u b_uD_u\Big)\right).
\end{aligned}
\end{equation}
These are equalities of lattices with their generic identifications. Multiplication on the right is ordinary section multiplication.
\end{theorem}
\begin{proof}
The generic tensor is regular, so by Lemma~\ref{disc:1} it extends exactly when \eqref{disc:eq6} is nonnegative for every ordered tuple. Among tuples with a common output component, the smallest $\gamma(\mathbf v)$ gives the strongest inequality because $q>0$. Every output component occurs by Lemma~\ref{disc:6}. On the regular model $Z$ the horizontal conditions already hold for $s\in H^0(E,T_K^q)$, so the remaining inequalities are precisely those for extension in the displayed twist. We include the zero section throughout.

The identifications are multiplicative because we use powers of one comparison and the twists add. In degree zero the lattice is $R$, since a generic constant extends exactly when its valuation is nonnegative. Replacing the generic comparison by $\lambda\theta$ for $\lambda\in K^\times$ multiplies the coordinates of the marked lattice in degree $q$ by $\lambda^{-q}$.
\end{proof}

For a tensor in the generic diagonal kernel, the number of orders needed to test extension is bounded in terms of $m$ and the number of positive-degree components, even when the trees contain long chains of degree-zero components.

\begin{corollary}\label{disc:9}
Put $n_+\coloneqq\#\{v:l_v>0\}$. For each nonzero $s$ as in Lemma~\ref{disc:7}, the minimum in \eqref{disc:eq6} over all tuples equals the minimum over multisets of $m$ positive-degree vertices, using each tuple's own $\gamma(\mathbf v)$. The resulting list of tests from \eqref{disc:eq6} suffices for membership and has size
\[
\binom{n_++m-1}{m}\le\binom{md+m-1}{m}.
\]
\end{corollary}
\begin{proof}
The exact sequence for multiplication by $\pi$ on $L^q$ gives an injection
\[
V_q(Y)/\pi V_q(Y)\hookrightarrow H^0(Y_k,L_k^q).
\]
Restriction to the direct sum of the spaces of sections on the positive-degree components is still injective. Indeed, a section vanishing on these components vanishes at every point where they meet adjacent components. On the normalization of a degree-zero component, a nonzero section of the pulled-back line would have an effective zero divisor of degree zero and hence would vanish nowhere. Vanishing therefore propagates across the connected graph, starting from the nonempty set of positive-degree vertices. The fibre is reduced, so the section is zero.

Tensor this injection $m$ times over $k$. By the field case of the external product argument in Lemma~\ref{disc:1}, every nonzero reduced tensor restricts nontrivially to some ordered product of positive-degree components. That product is integral, so the restriction is nonzero already at its generic point.

For a nonzero generic tensor there is a unique integer $e$ such that multiplication by $\pi^e$ puts it in the free tensor lattice but not in its $\pi$-multiple. In a basis, $-e$ is the least valuation of its coordinates. The rescaled tensor has nonnegative orders everywhere and order zero at some positive-degree tuple by the preceding injection. Thus the original minimum is $-e$ both over all tuples and over the positive-degree tuples. For tensors from Lemma~\ref{disc:2}, the orders in \eqref{disc:eq6} are invariant under permutation by \eqref{disc:eq5} and the symmetry of $c$. We may therefore count multisets, without dividing tensors by $m!$. The bound follows from $n_+\le\sum_v l_v=md$.
\end{proof}

The corollary bounds the number of inequalities, not the depths of the trees of $Y$ or the degree of generation. In particular, the restricted list need not give the coefficients $b_u$ at components not reached by positive-degree tuples. For example, take $m=2$ and a single chain of depth $h$ attached to a smooth core. Give the leaf degree $\ell$, the root degree $2d-\ell$ and each intervening vertex degree zero. At depth $a$, formula \eqref{disc:eq2} gives $\alpha_a=\ell a$. For depths $a,b$, the common path has length $\min(a,b)$, so \eqref{disc:eq5} gives
\[
\gamma(a,b)=d\min(a,b)-\ell(a+b).
\]
At fixed output depth $r=\min(a,b)$, the other depth can be $h$, whence $b_r=(d-\ell)r-\ell h$. For $\ell=2d$ it suffices to test the pair $(h,h)$, although all these coefficients occur in \eqref{disc:eq7}.

\subsection{From a prescribed smoothing to the split model}\label{disc:sub4}
We relate the order calculation to a given flat projective curve $X/R$ with generic fibre $E$ as above and relatively ample line bundle $\mathcal L$ of degree $md$. The discrete valuation ring $R$ need not be complete. We write $t$ for its uniformizer and impose no reducedness or cohomology hypothesis on $X_k$.

\begin{lemma}\label{disc:10}
Let $R\to R'$ be a local injective extension of discrete valuation rings. Write $K',k'$ for the fraction and residue fields of $R'$, $\pi$ for its uniformizer and $X'\coloneqq X_{R'}$. There are natural identifications
\begin{equation}\label{disc:eq8}
\mathcal A(X')=\mathcal A(X)\otimes_R R',\qquad
A(X')=A(X)\otimes_k k'
\end{equation}
compatible with the tensor markings. In particular, these identifications hold for completion, with unchanged residue field.
\end{lemma}
\begin{proof}
The extension is flat by torsion-freeness and faithfully flat by locality. Sections commute with flat base change by the argument of Lemma~\ref{disc:1}. The generic kernels also commute with field extension. Indeed, the diagonal ideals and their powers base change, and the same affine-cover argument applies to sections on the product and on each thickened diagonal. For $q>0$, write $\mathcal A_q(X)$ as the kernel of
\[
V_q(X)^{\otimes_R m}\longrightarrow V_q(X_K)^{\otimes_K m}/J_{q,K}.
\]
Tensoring with $R'$ preserves this kernel, and $R'[1/t]=K'$. This gives the first equality compatibly with products. For the second equality we tensor with $R'/(\pi)$, rather than $R'/(t)$, since $t$ may have order greater than one in $R'$. Saturation gives the inclusions into the reduced tensor lattices.

Equality of two lattices in a common marked space descends by faithful flatness, applied to the quotients of their sum by each lattice. Generation through a specified degree also descends. In each degree it amounts to surjectivity of the direct sum of multiplication maps from all words in the proposed degrees. The same arguments apply over the residue fields.
\end{proof}

\begin{lemma}\label{disc:11}
After completion of $R$ and a finite extension of complete discrete valuation rings, the generic fibre has a point and there is a projective morphism $h:Y\to X'$ inducing the given generic identification, where $Y$ is a split regular semistable model as in Lemma~\ref{disc:3}. The line bundle $L\coloneqq h^*\mathcal L_{R'}$ satisfies the degree conditions \eqref{eq:disc:degrees}. Moreover, it has degree zero on every component contracted by $h$.
\end{lemma}
\begin{proof}
After completion, choose a finite extension of the fraction field over which the generic curve has a point, for instance the residue field of a closed point of that curve. At each finite field extension we take the extending valuation ring, which is again a complete discrete valuation ring and is finite over the preceding one. Here we use henselianity and the excellence theorems of EGA IV$_2$~\cite{ega4a}, \S\S7.6--7.8. A complete Noetherian local ring is excellent, and finite type algebras over it are universally catenary and Nagata. In particular, integral schemes of finite type over it have finite normalization.

The base-changed curve is flat, finitely presented and projective with geometrically integral smooth generic fibre. It is integral by the generic-localization argument of Lemma~\ref{disc:1}. Each minimal prime over the special fibre has height one by flatness and the principal ideal theorem. At such a prime the dimension formula for finite type domains over a universally catenary base (EGA IV$_2$~\cite{ega4a}, 5.6.5) gives residue transcendence degree $1+1-1=1$, since the generic transcendence degree and the height of the closed base point are both one. Thus the underlying spaces of the fibres have pure dimension one. This argument leaves any embedded structure in place.

We apply Temkin~\cite{temkin}, \S1.2, Thms.~1.5 and~1.1. Over an integral quasi-compact quasi-separated base, a flat finitely presented relative curve of pure relative dimension one with semistable generic fibre and empty marking admits a stable modification after a generically \'etale alteration. The modification is projective over the base-changed curve, has semistable source and is an isomorphism over the generic point. Our trait has the required base properties, and the smooth generic fibre is semistable. Stability here is stability of the morphism, not stability of an unmarked genus-one curve. Choose a generic point of the alteration dominating the trait. Its field is a finite extension, and properness of the alteration extends this point to a morphism from the spectrum of the extending valuation ring. Pulling the modification back along this morphism preserves projectivity, flatness of the source over the trait, geometric nodality of the fibres and the generic isomorphism.

A further finite extension splits the geometric components, nodes and branches. There are only finitely many of them, and each is defined over a finite residue extension by finite presentation. To realize such an extension, successively lift the monic irreducible polynomials of a set of field generators and adjoin roots. Reduction of each root embeds the required simple extension in the new residue field. For separable extensions we may take unramified lifts by the simple-root criterion, in particular when adding smooth points as in Lemma~\ref{disc:5}. We make all ramified changes before resolving the nodes.

The proper flat model has connected special fibre. Its global functions inject into the generic constants and are finite over the integrally closed base ring, so they equal the base ring. Connectedness follows from proper Stein factorization (EGA III$_1$~\cite{ega3}, 4.3.1, 4.3.3). The same reasoning applies after resolution.

At a split node the completed local ring has the form
\[
R'[[x,y]]/(xy-\pi^a),\qquad a\ge1.
\]
To prove this, lift the two formal coordinates of the special fibre. By completeness they give a surjection from $R'[[x,y]]$ onto the completed local ring. Flatness identifies the kernel modulo $\pi$ with $(xy)$, so Nakayama's lemma gives a single relation lifting $xy$. Starting with $n=1$, write the remaining error modulo $\pi^{n+1}$ as $\pi^n(c+xB+yA)$, with $c\in R'$. The nonconstant terms are absorbed into $(x+\pi^n A)(y+\pi^n B)$ modulo $\pi^{n+1}$, and the constant term changes the smoothing parameter. The changes converge to an invertible coordinate change equal to the identity modulo $\pi$, giving a relation $xy-\delta$ with $\delta\in\pi R'$.

If $\delta=0$, the first Fitting ideal of the relative differentials in the completion is $(x,y)$, which contains no power of $\pi$. Indeed, completing a finite polynomial presentation and its Jacobian relations identifies the completed module with the continuous differentials used in this formal calculation. Before completion the Fitting ideal contains a power of $\pi$, since after inverting $\pi$ the differentials are locally free of rank one by generic smoothness. This contradiction proves $\delta\ne0$, and absorbing a unit gives the asserted equation.

For $a=1$ the total space is regular. For $a\ge2$ we blow up the closed singular point, so we need no global choice of branch. We may calculate after completion at the centre, since blowup commutes with flat base change by the Rees algebra description and we can check regularity at closed points over the centre on completed local rings. In the $x$-chart write $\pi=xv$ and $y=xw$. Cancelling the exceptional factor gives
\[
w=x^{a-2}v^a,\qquad xv=\pi.
\]
This chart is regular with reduced crossing fibre, as is the symmetric $y$-chart. In the $\pi$-chart, substitution of $x=\pi x_1$ and $y=\pi y_1$ gives $x_1y_1=\pi^{a-2}$. In each chart the equations after cancellation have no torsion with respect to the exceptional parameter, so they define the blowup charts themselves.

For $a=2$ the exceptional conic $xy=\pi^2$ in projective tangent coordinates is a split smooth rational curve meeting the old branches at two distinct points. For $a>2$ the exceptional locus consists of two split lines meeting at the origin in the $\pi$-chart, with the old branches meeting their other ends. This chart is regular for $a=3$. For $a>3$ we repeat the construction at its origin, now with exponent $a-2$. Induction gives exactly $a-1$ inserted components, even when the two old branches belong to the same component. The fibre remains reduced throughout, and the original morphism was smooth away from the nodes. All these blowups are projective and generically trivial. Further unramified extension to obtain smooth points preserves regularity, and Hensel's lemma lifts the smooth residue points to sections.

Finally, $L$ is trivial on every component that $h$ maps to a point. On each other component the map to the reduced image is a nonconstant proper morphism of integral curves, hence finite. Pullback multiplies the positive degree of the ample line on the image by the function field degree. To compute the total degree, flatness and the Hilbert polynomial theorem give constancy of the difference of Euler characteristics for $L$ and $\mathcal O_Y$. In the normalization sequence of the reduced nodal fibre the same node terms occur for both lines, so their difference is the sum of the component degrees. It is therefore $md$, as required.
\end{proof}

The lattice computed by the orders differs in general from the lattice of tensors on the prescribed product. The two coincide for a geometrically reduced special fibre. In general the quotient of the normalization sheaf by the structure sheaf measures the additional descent condition.

\begin{theorem}\label{disc:12}
Choose the extended trait and the morphism $h$ of Lemma~\ref{disc:11}. Put $S\coloneqq(X')^m_{R'}$ and $M\coloneqq \mathcal L_{R'}^{\boxtimes m}$, and let $\nu:\bar S\to S$ be the finite normalization. Inside the generic tensor space set
\begin{equation}\label{eq:disc:normalized}
B_q\coloneqq J_{q,K'}\cap H^0(\bar S,\nu^*M^q)\quad(q>0),\qquad B_0\coloneqq R'.
\end{equation}
For every $q>0$ we have $B_q=\mathcal A_q(Y)$ with the generic markings. Thus formula \eqref{disc:eq7} for $(Y,L)$ computes $B$, and membership of a tensor of $J_{q,K'}$ in $B_q$ is decided by the tests of Corollary~\ref{disc:9}. If $X_k$ is geometrically reduced, then $B=\mathcal A(X)\otimes_R R'$. In general, for $Q\coloneqq\nu_*\mathcal O_{\bar S}/\mathcal O_S$ there is a single integer $c\ge0$ such that in every degree
\begin{equation}\label{disc:eq9}
\mathcal A_q(X')=\ker\!\left(B_q\longrightarrow H^0(S,Q\otimes M^q)\right),
\qquad \pi^cB_q\subseteq\mathcal A_q(X')\subseteq B_q.
\end{equation}
\end{theorem}
\begin{proof}
The map $Y^m_{R'}\to S$ is projective and an isomorphism on the generic fibre, hence proper and birational. The target is integral and the source is normal by Lemma~\ref{disc:1}. The map factors through $\bar S$, since the pullback of any integral element of the common function field is integral over the corresponding normal local ring of the source and hence lies in it. The induced map $\rho:Y^m_{R'}\to\bar S$ is birational and proper. Indeed, its graph over $S$ is closed because $\bar S/S$ is separated, and projection from the fibre product to $\bar S$ is proper.

We have $\rho_*\mathcal O_{Y^m_{R'}}=\mathcal O_{\bar S}$. To see this, regard a function on the inverse image of an affine open of $\bar S$ as a rational function on that open. At each height-one point, properness extends the generic inverse over the corresponding discrete valuation ring, so the function belongs to that ring. Normality gives regularity on the whole open. Locally trivializing the line bundle and using Lemma~\ref{disc:1}, we obtain
\[
H^0(\bar S,\nu^*M^q)=H^0(Y^m_{R'},M_Y^q)=V_q(Y)^{\otimes_{R'}m}
\]
with identical generic sections. Intersection with $J_{q,K'}$ gives $B_q=\mathcal A_q(Y)$. By Lemma~\ref{disc:11}, Theorem~\ref{disc:8} and Corollary~\ref{disc:9} apply to $(Y,L)$ over $R'$, which gives the remaining assertions about $B$. If $X_k$ is geometrically reduced, the same holds after extension, so $S=\bar S$ by Lemma~\ref{disc:1}. The claimed equality then follows from \eqref{disc:eq8}.

In general $Q$ is coherent and vanishes on the smooth generic product. Its generators on a finite affine cover are killed by powers of $\pi$, so one exponent $c\ge0$ kills $Q$ independently of $q$. Tensor the exact sequence
\[
0\longrightarrow\mathcal O_S\longrightarrow\nu_*\mathcal O_{\bar S}\longrightarrow Q\longrightarrow0
\]
with $M^q$ and take sections. By left exactness the kernel on sections consists precisely of sections on $S$. Intersecting with the generic kernel and applying Lemma~\ref{disc:1} gives \eqref{disc:eq9}, including the lower inclusion because $\pi^c Q=0$.
\end{proof}

The original tensor inclusion uses the descended sections on $S$. In particular, to obtain $A(X)\otimes_k k'$ we reduce the kernel lattice in \eqref{disc:eq9} by its own $\pi$-multiple. Its image in $B/\pi B$ need not give this reduction, since the map $\mathcal A(X')\to B/\pi B$ has kernel $\mathcal A(X')\cap\pi B$, which can be larger than $\pi\mathcal A(X')$. We take the normalization and the descent quotient after extending the trait. Only \eqref{disc:eq8} is needed for base change, with no commutation assumption on normalization or conductors under ramification.

For each prescribed smoothing, the data from the polygon calculation are the actual extension of the generic line and the degree-one comparison in \eqref{disc:eq3}--\eqref{disc:eq4}. The divisor in \eqref{disc:eq7} specifies order bounds on the split output model. Finding the greatest relatively nef extension subject to those bounds and deciding finite generation are separate questions. The count in Corollary~\ref{disc:9} bounds neither the descent exponent nor a truncation depth or a degree of generation.

\begin{example}\label{disc:13}
Over $R=\mathbb C[[t]]$ take $m=1$, $d=3$ and the plane curve
\[
X:\quad w^3=t^3(x^3+y^3),\qquad L=\mathcal O_X(1).
\]
The equation is primitive, so the coordinate ring has no $t$-torsion and the hypersurface is flat. Its generic fibre is a smooth plane cubic. The normalization is the constant smooth cubic $u^3=x^3+y^3$ mapping to $X$ by $w=t u$. Indeed, the charts $x\ne0$ and $y\ne0$ cover both curves, and the monic equation makes the map finite on each chart. It is an isomorphism on the generic fibre.

The degree-one section lattices on $X$ and its normalization have bases $x,y,w$ and $x,y,u$, respectively, by the plane hypersurface sequence and the vanishing of $H^0$ and $H^1$ of $\mathcal O(-2)$. There is no diagonal restriction for $m=1$. Thus $w$ represents a nonzero class in the reduction of the descended lattice, but its image $t u$ vanishes upon reduction on the normalization.
\end{example}

\section{Marked extensions and descent}\label{sec:marked}

We classify the integral lattices with their generic identification and characterize finite generation by two geometric conditions. The first concerns extension to the normalization of the product. The second concerns descent from the normalization to the product itself.

Let $R$ be a discrete valuation ring with uniformizer $t$, fraction field $K$ and residue field $k$. Let $X$ be flat and projective over $R$ with smooth geometrically connected genus-one generic curve $E$. Fix a relatively ample line bundle $L$ of generic degree $md$, where $m,d\ge1$, and put
\[
S\coloneqq X^m_R,\qquad M\coloneqq L^{\boxtimes m},\qquad V_q\coloneqq H^0(X,L^q).
\]
For $q>0$, let $J_{q,K}\subset H^0(E^m,M_K^q)$ be the intersection, over all pairs $i<j$, of the kernels of restriction to the subschemes defined by $\mathcal I_{\Delta_{ij}}^{qd}$. We use slotwise multiplication in
\[
\mathcal A_0\coloneqq R,\qquad
\mathcal A_q\coloneqq V_q^{\otimes_R m}\cap J_{q,K}\quad(q>0),\qquad
A\coloneqq\mathcal A/t\mathcal A.
\]
Thus we impose the diagonal conditions on the generic fibre and reduce the resulting lattices, without imposing the conditions anew on the special fibre.

The generic marking identifies the graded algebra of the $J_{q,K}$ with the section ring of a polarized curve $(C,T_K)$. Here $C\coloneqq\operatorname{Pic}^m_{E/K}$ and $T_K$ is the degree-$d$ line bundle on $C$ whose pullback under the divisor-class map $\sigma:E^m\to C$ is $M_K(-d\sum_{i<j}\Delta_{ij})$, the identification being given by evaluation (Lemma~\ref{marked:1}). We retain the line isomorphism in this identification. On surfaces we write line bundles additively. A rational extension of $T_K$ consists of an integral extension with its generic identification and a rational vertical correction. We order the corrections coefficientwise relative to a common integral extension. An extension is relatively nef if it has nonnegative degree on every component of the closed fibre.

\begin{theorem}\label{marked:main}
Work over the completion of $R$. Let $C$ and $T_K$ be as above. On a regular projective model $Y$ of $C$ there is a greatest relatively nef rational extension $P$ of $T_K$ subject to finitely many upper bounds on its vertical coefficients, namely those expressing extension of tensors to the normalization of $S$ by orders along closed-fibre components (Lemma~\ref{marked:3}). Put
\[
D_q\coloneqq\lfloor qP\rfloor,\qquad B_q\coloneqq H^0(Y,D_q),\qquad
B\coloneqq\bigoplus_{q\ge0} B_q,\qquad \mathcal C\coloneqq B/tB.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{item:closure} The complete integral closure of $\mathcal A$ in its fraction field is $B$. For some $c\ge1$ we have $t^cB\subset\mathcal A\subset B$. If $S$ is normal, in particular if $X_k$ is geometrically reduced, then $B=\mathcal A$.
\item For a fixed identification of the generic polarized pairs, including the line isomorphism, two integral graded lattices agree precisely when their extensions $P$ agree after pullback and their images in $B_q/t^cB_q$ agree for every $q$ (Lemma~\ref{marked:8}). These are $R/(t^c)$-modules, not necessarily $k$-vector spaces.
\item A single finite thickness of the diagram formed by $S$, its normalization $U$, $Y$ and the normalized graph of $\sigma$ in $U\times_RY$, with the maps on that graph from the pullbacks of $\mathcal O_Y(D_q)$ to $M^q$ extending the generic evaluation \textup{(}Lemmas~\ref{marked:5}--\ref{marked:7}\textup{)}, determines the entire algebra $A$ and its inclusion in $\bigoplus_q(V_q/tV_q)^{\otimes_k m}$, whether or not $A$ is finitely generated.
\item Fix an integer $N>0$ clearing the denominators of $P$, put $\Lambda\coloneqq NP$, and let $Z$ be the effective cycle of Lemma~\ref{marked:4}, which is supported exactly on the closed-fibre components of $P$-degree zero and makes $D_q-Z$ globally generated for large $q$. The algebra $A$ is finitely generated over $k$ if and only if $\mathcal A$ is finitely generated over $R$. These equivalent properties hold precisely when $\Lambda|_Z$ is torsion in $\operatorname{Pic}(Z)$ and the images of $A_+$ have no common zero on $\operatorname{Proj}\mathcal C$.

Independently of the torsion condition, the common-zero condition is equivalent to the existence of a single positive degree in which the images have no common zero. It holds automatically when $S$ is normal.
\end{enumerate}
\end{theorem}

We prove the theorem without choosing a rational point or passing to a semistable modification. The residue characteristic is arbitrary.

\subsection{The generic marking and the normalization}\label{marked:sub1}

We first identify the generic algebra by evaluation. Evaluation fixes the scale in every degree, so sections on different models can be compared.

\begin{lemma}\label{marked:1}
The intersections $\mathcal A_q$ are the unique saturated continuations of the $J_{q,K}$. They commute with flat local extensions of traits and reduce injectively into $(V_q/tV_q)^{\otimes_k m}$. For the divisor-class map $\sigma:E^m\to C=\operatorname{Pic}^m_{E/K}$ there is a degree-$d$ line bundle $T_K$ with evaluation map
\begin{equation}\label{eq:marked:comparison}
\theta:\sigma^*T_K\simeq M_K(-d\textstyle\sum_{i<j}\Delta_{ij})\hookrightarrow M_K.
\end{equation}
Its powers identify $H^0(C,T_K^q)$ with $J_{q,K}$ compatibly with multiplication. In particular $\dim_k A_q=qd$ for $q>0$.
\end{lemma}
\begin{proof}
The generic fibre of a flat model over $R$ is schematically dense. In particular $S$ is integral because its generic fibre is integral. On $S$ and on $X$ the global sections of a line bundle form a finite $R$-module by projectivity, torsion-free by flatness and hence free. The global functions form a finite $R$-algebra contained in $K$ by properness and geometric integrality of the generic fibre, so they equal $R$. Projection away from one factor, flat base change by the remaining flat product and the projection formula give, by induction,
\[
H^0(S,M^q)=V_q^{\otimes_R m}.
\]
For sections, flat base change follows also by tensoring the equalizer for a finite affine cover.

The kernel of the map from this free module to $H^0(E^m,M_K^q)/J_{q,K}$ has torsion-free quotient. Every submodule with generic span $J_{q,K}$ lies in the kernel and has torsion quotient in it, so only the kernel has flat quotient in the ambient module. This proves the assertion about Grassmannian continuation and the injectivity after reduction. The multiplication-by-$t$ sequence embeds $V_q/tV_q$ in $H^0(X_k,L_k^q)$, possibly as a proper subspace. By the product formula over $k$, the reduction map for $S$ is the tensor product of these injections.

Flat local extension preserves both the generic restriction kernels and the intersection kernel, since it commutes with formation of the diagonal ideal powers and with sections. In particular completion is faithfully flat and leaves $k$ unchanged. We can test equality of marked submodules after completion, as well as generation through any prescribed degree, by testing the cokernels of the product maps degree by degree. We henceforth work over the completion.

The degree-one Abel map identifies $E$ with $\operatorname{Pic}^1_{E/K}$. Indeed, the Picard scheme exists for the projective geometrically integral curve $E$, and the Abel map is a closed immersion by Kleiman~\cite{pic}, Theorem~4.8(1), Exercise and Answer~4.13. Over an algebraic closure every degree-one class has a unique effective representative by Riemann--Roch. At the identity the Picard scheme has dimension at most $h^1(\mathcal O_E)=1$, with equality characterizing smoothness (ibid., Corollary~5.13). Translating the Abel immersion gives the reverse inequality. Thus the degree-one component is smooth and the immersion onto it is an isomorphism, also over $K$ by descent.

Keeping the last $m-1$ entries gives an isomorphism $E^m\simeq C\times E^{m-1}$ over $C$. To recover the first entry, subtract the divisor classes of the retained entries and invert the degree-one Abel map. Hence $\sigma_*\mathcal O_{E^m}=\mathcal O_C$. The curve $C$ is smooth and projective of genus one, as one sees by identifying it with $E$ after a finite separable splitting extension. An ample divisor descends by summing conjugates.

Put $W\coloneqq M_K(-d\sum_{i<j}\Delta_{ij})$. Over an algebraic closure choose an origin $O$ and identify $C$ with $E$ by subtracting $m[O]$. In these coordinates put $T^*\coloneqq L_K(-d(m-1)[O])$. Fix all but one entry of $E^m$ and let $u$ be the sum of the fixed points. The restriction of $\sigma^*T^*$ to the varying slot has degree $d$, and its degree-$d$ parameter is that of $T^*$ shifted by $-du$, since translation back by $u$ subtracts $du$ from the sum of a degree-$d$ divisor. The restriction of $W$ has the same parameter. Indeed, we subtract $d$ times each fixed point from $L_K$, and the factors involving only fixed entries are constant lines.

The ratio of the two line bundles is therefore trivial on each such fibre, also after further field extension. For projection away from one slot, a fibrewise trivial line is the pullback of its direct image. The fibre dimensions $h^0$ are all one, so the direct image is a line bundle and evaluation is an isomorphism on fibres by cohomology and base change (Hartshorne~\cite{hart}, III.12.9, for the projective projection to an integral Noetherian base and a flat sheaf). Restricting at $O$ in this slot and repeating in the remaining slots proves that the ratio is constant. Flat field extension and faithful descent now give a degree-$d$ line $T_K\coloneqq\sigma_*W$ over $K$ and an evaluation isomorphism $\sigma^*T_K\simeq W$. Composing with the inclusion into $M_K$ gives the specified map~\eqref{eq:marked:comparison}.

The pair diagonals are distinct prime Cartier divisors on the smooth product. Each ordinary power condition is an order inequality along the corresponding prime. By the codimension-one criterion on a normal scheme, imposing all these inequalities amounts to subtracting the sum with the indicated multiplicities. Thus $J_{q,K}=H^0(E^m,W^q)$ inside the tensors. Evaluation and the projection formula, with $\sigma_*\mathcal O_{E^m}=\mathcal O_C$, give the multiplicative identification. Riemann--Roch and duality on the smooth genus-one curve give $h^0(C,T_K^q)=qd$ and $h^1(C,T_K^q)=0$ for $q>0$. For $m=1$ the diagonal sum is empty and the same argument applies.
\end{proof}

\begin{lemma}\label{marked:2}
Let $\nu:U\to S$ be the normalization and denote the pullbacks of $M$ also by $M$. For now let $B_q$ consist of the generic sections whose tensors extend to $H^0(U,M^q)$, with $B_0=R$. Then part~\ref{item:closure} of Theorem~\ref{marked:main} holds for this algebra $B$.
\end{lemma}
\begin{proof}
The normalization is finite. Indeed, complete Noetherian local rings are excellent, as are schemes of finite type over them, and reduced excellent schemes have finite normalization (EGA IV$_2$~\cite{ega4a}, \S7.8, in particular 7.8.3 and 7.8.6). The coherent sheaf
\[
Q\coloneqq\nu_*\mathcal O_U/\mathcal O_S
\]
is supported over the closed point because the generic product is smooth. On a finite affine cover we can choose a common $c\ge1$ with $t^cQ=0$. Tensoring the inclusion $t^c\nu_*\mathcal O_U\subset\mathcal O_S$ by $M^q$ gives $t^cB\subset\mathcal A\subset B$, so the fraction fields agree.

If $X_k$ is geometrically reduced, then $S_k$ is reduced. At a generic point of $S_k$ the nonzerodivisor $t$ generates the maximal ideal. At every other point of $S_k$ the positive-dimensional reduced local ring modulo $t$ has depth at least one by prime avoidance applied to its minimal primes. Together with regularity of the generic fibre these observations give $R_1$ and $S_2$ for the total space $S$, which is therefore normal by Serre's criterion (EGA IV$_2$~\cite{ega4a}, 5.8.6). For normal $S$ the two algebras agree by definition.

The nonnegative section ring of a line bundle on a normal integral Noetherian scheme is completely integrally closed. In a rational frame it is the intersection, in the function field with one grading variable, of the polynomial rings given by local frames on normal affine trivializations. For any such Noetherian normal polynomial ring $R'$, suppose $0\ne a\in R'$ satisfies $ax^n\in R'$ for all $n\ge0$. The $R'$-module spanned by the powers is contained in $a^{-1}R'$ and hence finite. Thus $x$ is integral and belongs to $R'$.

Apply this argument to the section rings of $(U,M)$ and $(C,T_K)$. Under the embedding of the latter by pullback and multiplication by the powers of $\theta$, their intersection is $B$. An element of $\operatorname{Frac}(\mathcal A)$ almost integral over $\mathcal A$ lies in both fraction fields, with the same nonzero element clearing its powers in both rings. It therefore belongs to $B$. Conversely $t^c$ clears every power of each element of $B$. This proves complete integral closure without any assumption of module finiteness over $\mathcal A$.
\end{proof}

\subsection{The greatest extension and uniform cohomology}\label{marked:sub2}

We express extension to $U$ by finitely many orders on a regular surface. The intersection matrix of the closed fibre then gives a single relatively nef extension for all degrees.

\begin{lemma}\label{marked:3}
There is a regular projective integral model $Y/R$ of $C$ with $F=\operatorname{div}_Y(t)=\sum_i e_i C_i$, a line bundle $T$ extending $T_K$, and rational bounds $b_i$ on a nonempty subset of the component indices such that
\begin{equation}\label{eq:marked:bounds}
B_q=\{s\in H^0(C,T_K^q):v_i(s)+qb_i\ge0\text{ at all bounded indices}\}.
\end{equation}
Here $v_i$ denotes order along $C_i$ in a regular frame of $qT$. Among the vectors satisfying $\kappa_i\le b_i$ at the bounded indices and making $P=T+\sum_i \kappa_iC_i$ relatively nef there is a greatest vector $\kappa$. It is rational, and
\[
B_q=H^0(Y,D_q),\qquad D_q=qT+\sum_i\lfloor q\kappa_i\rfloor C_i.
\]
In~\eqref{eq:marked:bounds} it suffices to impose the bounds $\kappa_i$ on the components of positive $P$-degree.
\end{lemma}
\begin{proof}
Let $w$ be the discrete order of a vertical prime of $U$. Its residue field has transcendence degree $m$ over $k$. Indeed, for the dominant finite-type map to our universally catenary trait, the local dimension at a point above the closed point plus the residue transcendence degree is $1$ plus the generic relative dimension (EGA IV$_2$~\cite{ega4a}, 5.6.5). Here the local dimension is one. The restriction of $w$ to $K(C)$ is nontrivial since $w(t)>0$.

The residue field of this restriction has transcendence degree one over $k$. To see this, in any extension of valued fields lift a set of residues algebraically independent over the smaller residue field. A polynomial relation over the smaller valued field would give a nonzero relation among the residues after division by a coefficient of minimum value and reduction. Thus the residue transcendence degree is at most the field transcendence degree. Applied over $K(C)$, the bound $m-1$ leaves at least one transcendence degree for the restricted residue field over $k$. Applied to $K(C)/K$, the bound is one.

For each of the finitely many restrictions choose a valuation unit with transcendental residue. These rational functions define morphisms from the smooth projective curve $C$ to projective lines. Take the closure of their joint graph in the product of a projective model of $C$ with the corresponding projective lines over $R$. Resolve the resulting integral excellent surface by projective blowups supported in the singular locus, using Cossart, Jannsen and Saito~\cite{resolve}, Theorem~0.1, for reduced excellent schemes of dimension at most two. The resulting model $Y$ is flat by integrality and dominance. Properness gives a centre on $Y$ for each restricted valuation. By transcendence it maps to the generic point of the corresponding special projective line and hence is the generic point of a component $C_i$. Its discrete valuation ring is dominated by the restricted valuation ring in the same field. Consequently
\[
w|_{K(C)}=a_w\operatorname{ord}_{C_i}\qquad(a_w\in\mathbb Z_{>0}).
\]

Extend a divisor representing $T_K$ by closure. It is Cartier by regularity and defines $T$. For a nonzero rational frame $\tau$ of $T$ put
\begin{equation}\label{eq:marked:ceilings}
\gamma_w\coloneqq w(\theta(\sigma^*\tau))-a_w v_i(\tau),\qquad
b_i\coloneqq\min_{w\text{ over }i}\gamma_w/a_w.
\end{equation}
The changes in the two orders cancel under a change of frame. The tensor associated to $s$ has order $a_w v_i(s)+q\gamma_w$ at $w$ and has no horizontal poles. The codimension-one criterion on the normal scheme $U$ proves~\eqref{eq:marked:bounds}, omitting indices with no $w$ above them. At least one vertical prime exists by properness, dominance and the principal ideal theorem.

Write $\mathsf{Q}_{ij}\coloneqq C_i\cdot C_j$, $u_i\coloneqq\deg_k(T|_{C_i})$ and $e\coloneqq(e_i)_i$. The matrix $\mathsf{Q}$ is symmetric with nonnegative off-diagonal entries by the local intersection lengths on a regular surface. Principality of $F$ gives $\mathsf{Q}e=0$. We also have $e^tu=d$ by constancy of Euler characteristics for $T$ and $\mathcal O_Y$ in the flat projective family (Hartshorne~\cite{hart}, III.9.9 and the Hilbert polynomial). Indeed, filter $F$ by adding its components with multiplicities. Adding $C_i$ to a partial sum $G$ contributes the difference of the Euler characteristics of $T-G$ and $-G$ on $C_i$, namely $u_i$. On an integral projective curve we take degree to be the Euler characteristic difference from the trivial line. Additivity follows by writing a line bundle as a difference of effective Cartier divisors and using their lengths.

The fibre graph is connected by Stein factorization (EGA III$_1$~\cite{ega3}, \S4.3), since the map is proper over a Noetherian base with pushforward of functions $R$ as in Lemma~\ref{marked:1}. Thus the quadratic form
\begin{equation}\label{eq:marked:energy}
-x^t\mathsf{Q}x=\sum_{i<j}\mathsf{Q}_{ij}e_i e_j(x_i/e_i-x_j/e_j)^2
\end{equation}
has kernel $\mathbb R e$. Call $x$ feasible if $u+\mathsf{Q}x\ge0$ and $x_i\le b_i$ at every bounded index. To find a rational feasible vector, choose a positive rational vector $y$ with $e^ty=d$, solve $\mathsf{Q}x=y-u$ over the rationals and subtract a sufficiently large multiple of $e$. Conversely, for feasible $x$ the vector $u+\mathsf{Q}x$ lies in the compact simplex of nonnegative vectors of weighted sum $d$. It follows that $x$ is bounded modulo $\mathbb R e$, so any one upper bound bounds all coordinates from above.

The coordinatewise maximum of two feasible vectors is feasible. In each row use the inequality for the vector attaining the maximum at the diagonal coordinate, since the off-diagonal entries are nonnegative. We may therefore impose lower bounds given by one rational feasible vector without changing any coordinate supremum. The resulting compact rational polytope has a rational vertex maximizing each coordinate. The maximum of these vertices is the desired greatest vector $\kappa$. Whenever $(u+\mathsf{Q}\kappa)_i>0$, a small increase of $\kappa_i$ would preserve all degree inequalities. Thus $i$ must be bounded and $\kappa_i=b_i$.

For $0\ne s\in B_q$, $q>0$, write its divisor in $qT$ as $Z_s^{\mathrm{hor}}+\sum_i v_i(s)C_i$ with $Z_s^{\mathrm{hor}}$ effective and horizontal. The vector $(-v_i(s)/q)_i$ satisfies the bounds, and the associated extension is rationally equivalent to $Z_s^{\mathrm{hor}}/q$, hence nef on every component. Maximality of $\kappa$ gives $v_i(s)+q\kappa_i\ge0$ everywhere. Since the orders are integral, this is precisely the condition for $s$ to be a section of $D_q$. The reverse inclusion follows from $\kappa_i\le b_i$ at bounded indices. Degree zero is $R$. Multiplication uses the canonical inclusions for $D_q+D_l\le D_{q+l}$, including the extra integral coefficients from rounding.

Finally retain only the bounds at the positive-degree components. Suppose $x$ satisfies these bounds and the degree inequalities and that $\max_i(x_i-\kappa_i)/e_i>0$. At every maximizing index the $P$-degree is zero, so
\[
0\le(\mathsf{Q}(x-\kappa))_i=\sum_{j\ne i}\mathsf{Q}_{ij}e_j
\left(\frac{x_j-\kappa_j}{e_j}-\frac{x_i-\kappa_i}{e_i}\right)\le0.
\]
Equality forces every neighbour to attain the same maximum. By connectedness this includes a positive-degree component, which exists since $d>0$, contrary to the retained bounds. Thus $\kappa$ remains greatest, and the argument with $Z_s^{\mathrm{hor}}$ proves the last assertion.
\end{proof}

\begin{lemma}\label{marked:4}
Fix $N$ as in the theorem. Put $I\coloneqq\{i:P\cdot C_i=0\}$ and let $D\coloneqq\sum_{i\notin I}C_i$ be reduced. There is an effective integral cycle $Z$ supported exactly on the components indexed by $I$, zero if $I$ is empty, such that for all sufficiently large $q$,
\begin{equation}\label{eq:marked:vanishing}
H^1(Y,D_q-Z)=H^1(Y,D_q-Z-D)=0,\qquad D_q-Z\text{ is globally generated}.
\end{equation}
There is a single $b\ge0$ with $t^bH^1(Y,D_q)=0$ for all $q>0$.
\end{lemma}
\begin{proof}
Since $I$ is proper, the principal submatrix $\mathsf{Q}_I$ is negative definite by~\eqref{eq:marked:energy}. For $I\ne\varnothing$, solve $-\mathsf{Q}_I z=\mathbf1$ and extend $z$ by zero outside $I$. If the minimum of $z_i/e_i$ on $I$ were nonpositive, at a minimizing index we would have $(\mathsf{Q}z)_i\ge0$ by the row formula in the preceding proof. This contradicts $(\mathsf{Q}z)_i=-1$. Clearing denominators gives an effective cycle $Z$ with $-Z\cdot C_i>0$ on $I$. We may still multiply $Z$ by a positive integer.

Fix a relatively very ample line $\mathcal P$ and consider the three twists $W=0,-D,-\mathcal P$. In a filtration of $F$ by its components with multiplicities, the kernel of restriction from $G+C_i$ to $G$ is $\mathcal O_{C_i}(-G)$. Thus for $q=aN+r$, $0\le r<N$, the successive pieces for $D_q-Z+W$ are
\[
(a\Lambda+D_r-Z+W-G)|_{C_i}.
\]
On each integral projective $C_i$ every line bundle of sufficiently large degree has vanishing first cohomology. Indeed, choose a high very ample power $J$ with $H^1(J)=0$ by Serre vanishing. For a line bundle $V$ of degree greater than $\deg J-\chi(\mathcal O_{C_i})$, we have $\chi(V-J)>0$. A nonzero section gives an injection $J\hookrightarrow V$ with finite-support quotient, so $H^1(V)=0$.

There are only finitely many choices of $r,G,W$. First scale $Z$ to exceed every degree threshold on $I$, then increase $a$ to exceed the thresholds off $I$. The filtration gives vanishing on $F$ for all three twists. The multiplication-by-$t$ sequence and Nakayama's lemma for finite cohomology give the same vanishing on $Y$.

The vanishing for $W=-\mathcal P$ implies generation of $(D_q-Z)|_F$. Over an algebraic closure, choose through each closed point a hyperplane containing no component. The fibre is Cohen--Macaulay as a Cartier divisor on a regular surface and remains so under this flat field extension, whose local fibres are zero-dimensional and Cohen--Macaulay. The hyperplane therefore cuts a finite Cartier scheme. Sections on this finite scheme generate there and lift to $F$ by the vanishing for $-\mathcal P$. Generation descends by faithful flatness. The untwisted vanishing on $Y$ permits us to lift the sections on $F$ to $Y$. The support of the evaluation cokernel misses $F$ and must be empty by properness over the local base.

For large $q$ the restriction sequence injects $H^1(Y,D_q)$ into $H^1(Z,D_q|_Z)$, which is killed by $t^b$ as soon as $bF\ge Z$. For the remaining positive $q$, the first cohomology is finite torsion by flat generic base change and Lemma~\ref{marked:1}. Enlarging $b$ for these finitely many degrees proves the uniform assertion without assuming finite generation.
\end{proof}

\subsection{Descent on a fixed thickening}\label{marked:sub3}

We recover the special algebra by comparing sections on finite thickenings of the closed fibres. For a model $W$ write $W[j]\coloneqq W\times_R R/(t^j)$ and denote restricted line bundles by the same letters. Normalizing the closure of the graph of $\sigma$ in $U\times_R Y$ gives a diagram
\begin{equation}\label{eq:marked:diagram}
S\xleftarrow{\nu}U\xleftarrow{g}G\xrightarrow{f}Y.
\end{equation}
The normalization is finite by excellence. The graph model $G$ is integral and flat, $f$ is dominant and $g$ is proper birational. We have $g_*\mathcal O_G=\mathcal O_U$. Indeed, over an affine open of $U$ the functions upstairs form a finite module by proper coherent finiteness and lie in the common function field, so equality follows from normality. We continue to denote every pullback of $M$ by $M$.

\begin{lemma}\label{marked:5}
In every degree the generic evaluation extends on $G$ to a regular map
\begin{equation}\label{eq:marked:beta}
\beta_q:f^*\mathcal O_Y(D_q)\longrightarrow M^q.
\end{equation}
These maps respect multiplication with rounding and are determined by those in degree $N$ and in degrees $0\le r<N$.
\end{lemma}
\begin{proof}
Write $V\coloneqq\sum_i \kappa_i C_i$. Before the correction by $V$, the rational comparison is a section $\alpha$ of $M\otimes f^*T^{-1}$. For every sufficiently large $a$, global sections of $a\Lambda-Z$ generate its pullback to $G$ by Lemma~\ref{marked:4}. Viewed in $H^0(Y,a\Lambda)=B_{aN}$, each section gives a regular tensor on $U$ and hence on $G$. These tensors agree with the rational images of the generating sections on the dense generic fibre.

At each codimension-one point of $G$, choose a generating section nonzero in the residue line. Regularity of its image gives the divisor inequality
\[
a\bigl(N\operatorname{div}(\alpha)-f^*(NV)\bigr)+f^*Z\ge0,
\]
also at primes exceptional for $g$. Dividing by $a$ and letting $a$ grow gives $\operatorname{div}(\alpha)-f^*V\ge0$. In degree $q$ the rational homomorphism has divisor
\[
q\bigl(\operatorname{div}(\alpha)-f^*V\bigr)+f^*(qV-\lfloor qV\rfloor)\ge0,
\]
since pullback by the dominant map $f$ preserves effectivity of rational Cartier divisors. Normality gives regularity. The product identities hold generically, hence everywhere by integrality. Since $D_{q+N}=D_q+\Lambda$, we have $\beta_{aN+r}=\beta_N^{\otimes a}\otimes\beta_r$. For the products it suffices to retain the finitely many inclusions, in additive line notation,
\[
D_r+D_s\longrightarrow D_{(r+s)\bmod N}+\lfloor(r+s)/N\rfloor\Lambda,
\qquad 0\le r,s<N.
\]
\end{proof}

\begin{lemma}\label{marked:6}
Choose $c\ge1$ as in Lemma~\ref{marked:2} and $b$ as in Lemma~\ref{marked:4}. Define the graded algebra $E^*$ with degree zero $R/(t^{c+1})$ and positive pieces
\begin{equation}\label{eq:marked:image}
E^*_q\coloneqq\operatorname{im}\left[H^0(Y[b+c+1],D_q)\longrightarrow H^0(G[c+1],M^q)\right],
\end{equation}
where the arrow is restriction followed by pullback and $\beta_q$. Let $E'\subset E^*$ consist of the elements whose restrictions to $G[c]$ come from $H^0(S[c],M^q)$, retaining the same scalars in degree zero. Then canonically
\begin{equation}\label{eq:marked:reduction}
E^*=B/t^{c+1}B,\qquad E'=\mathcal A/t^{c+1}B,\qquad A=E'/tE'.
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal N$ be a line bundle on a flat model. Compare the exact sequences for multiplication by $t^{j+b}$ and by $t^j$ on $\mathcal N$. The vertical maps are multiplication by $t^b$ on the left copies of $\mathcal N$, the identity on the middle copies and restriction on the quotients. The connecting homomorphisms therefore satisfy
\[
\partial_j(s|_{[j]})=t^b\partial_{j+b}(s)\quad\text{in } H^1(\mathcal N).
\]
For $\mathcal N=\mathcal O_Y(D_q)$ and $q>0$ the right side vanishes. Thus the sections obtained at level $j$ from level $j+b$ are exactly those obtained from $Y$.

Take $j=c+1$. The image on the graph in~\eqref{eq:marked:image} now consists of images of sections in $B_q$. Such a tensor vanishes on $G[j]$ precisely when it is divisible by $t^j$ in $H^0(G,M^q)$, by the multiplication sequence. By the projection formula and $g_*\mathcal O_G=\mathcal O_U$, this is divisibility on $U$. The quotient still belongs generically to the $K$-subspace $J_{q,K}$ and hence lies in $B_q$. This proves the first equality in~\eqref{eq:marked:reduction}, with its products by Lemma~\ref{marked:5}.

For each $j\ge1$ we have an injection of sheaves
\[
\mathcal O_U/t^j\mathcal O_U\hookrightarrow g_*\mathcal O_{G[j]}.
\]
Indeed, push forward the multiplication-by-$t^j$ sequence on $G$ and use left exactness and the equality of direct images before reduction. Only injectivity is needed, not commutation of pushforward with nonflat base change. The same injection holds after twisting by $M^q$.

Suppose the tensor of $s\in B_q$ agrees on $G[c]$ with the pullback of a section on $S[c]$. By the injection just proved, the two agree already on $U[c]$. On each affine open trivializing $M$ on $S$, lift the matching section locally to $S$. Since $\nu$ is finite, the difference from the tensor of $s$ in this frame lies in $t^c\nu_*\mathcal O_U\subset\mathcal O_S$. Thus the tensor descends locally. The local descents are unique by injectivity of $\mathcal O_S\to\nu_*\mathcal O_U$ and therefore glue. Conversely every descended tensor gives a match. This proves the second equality, and the third follows from $t^{c+1}B\subset t\mathcal A$.
\end{proof}

\begin{lemma}\label{marked:7}
The finite diagram determines the prescribed injection of $A$ into the special tensors. In contrast, the map $A\to\mathcal C$ has kernel $(\mathcal A\cap tB)/t\mathcal A$, whose $(c+1)$st power is zero.
\end{lemma}
\begin{proof}
For $e\in E'_q$, choose a section on $S[c+1]$ matching $e$ on $G[c+1]$ and restrict it to $S[1]$. Such a section exists by the descent proved in Lemma~\ref{marked:6}. The difference of two choices pulls back to zero on $U[c+1]$ by the sheaf injection. A local lift of this difference in a line frame belongs to $t^{c+1}\nu_*\mathcal O_U\subset t\mathcal O_S$, so the restriction to $S[1]$ is unique.

Using a lift from $\mathcal A_q$ shows that the resulting section lies in $(V_q/tV_q)^{\otimes_k m}$. The construction respects products and kills $tE'$, and the induced map on the quotient is injective by Lemma~\ref{marked:1}. Thus level $c$ on $S$ suffices for membership, whereas level $c+1$ retains the tensor after reduction. The kernel of $A\to\mathcal C$ has the stated form by reduction, and any product of $c+1$ lifts of kernel elements lies in $t^{c+1}B\subset t\mathcal A$.
\end{proof}

The ambient spaces $V_q/tV_q$ themselves can be recovered from a fixed thickening of $X$. Serre vanishing for the relatively ample $L$ over the affine Noetherian base gives $H^1(X,L^q)=0$ for large $q$. In the finitely many remaining positive degrees this group is finite torsion by the generic degree and genus. Choose a common annihilator $t^{b_X}$ and apply the connecting-map argument with $j=1$. Thus the common level
\[
\max\{b+c+1,b_X+1\}
\]
suffices for the diagram with its restrictions and the finite lists of lines, comparison maps and multiplication maps of Lemma~\ref{marked:5}. For $B/tB$ alone it suffices to take the image from $Y[b+1]$ on $F=Y[1]$, since the same argument with $j=1$ gives kernel $tB_q$ on the lattice. When $S$ is normal this computes $A$ as a ring. Degree zero is prescribed separately throughout. The thickness refers to the constructed diagram with its conductor and cohomology bounds, not to jets of the original polarized curve.

\subsection{Equality of marked lattices}\label{marked:sub4}

We recover the vertical coefficients of $P$ from asymptotic orders of sections of $B$. The remaining information needed to recover $\mathcal A$ consists of descent conditions modulo the conductor.

\begin{lemma}\label{marked:8}
Consider two polarized curves $(X,L)$ as above over the same trait, with their generic polarized pairs identified with $(C,T_K)$ and their evaluation markings transported by this identification. The integral graded subalgebras agree if and only if their rational extensions agree after pullback to a common regular refinement and, in the resulting common $B_q/t^cB_q$, their kernels
\begin{equation}\label{eq:marked:kernel}
K_q\coloneqq\ker\left[B_q/t^cB_q\longrightarrow H^0(S,Q\otimes M^q)\right]\qquad(q>0)
\end{equation}
agree for any common conductor bound $c$. Each arrow takes the extending tensor on the normalization to its class in the indicated quotient on the corresponding model.
\end{lemma}
\begin{proof}
We compare extensions as lines with fixed generic identification and rational vertical corrections, rather than as numerical classes. On a common model choose an integral reference extension $T$. Replacing it by $T+\sum_i h_i C_i$ increases the measured orders in degree $q$ by $qh_i$ and decreases the correction coefficients by $h_i$. A common regular refinement exists by resolving the closure of the graph of the generic identification as in Lemma~\ref{marked:3}.

For a proper birational morphism $\rho:Y'\to Y$ between regular models, membership of a nonzero section $s$ in $B_q$ is effectivity of $\operatorname{div}_{qT}(s)+qV$, where $V=\sum_i \kappa_i C_i$. Pullback preserves effectivity and pushforward reflects it back to $Y$. Thus on $Y'$ we use $\rho^*P$ and take the integral part \emph{after} pullback. At every vertical prime $W$ of $Y'$ we have
\begin{equation}\label{eq:marked:recovery}
\operatorname{coeff}_W(\rho^*V)=\sup_{q>0,\,0\ne s\in B_q}\frac{-v_W(s)}{q},
\end{equation}
with orders measured in $q\rho^*T$. Effectivity gives the upper bound for the ratios. For all sufficiently large $a$, a section of $a\Lambda-Z$ generating at the centre of $W$ pulls back to a generator at its generic point. Viewed in degree $q=aN$, its ratio is
\[
\operatorname{coeff}_W(\rho^*V)-\frac{\operatorname{coeff}_W(\rho^*Z)}{aN}.
\]
Letting $a$ grow proves~\eqref{eq:marked:recovery}, including for exceptional components.

If the two algebras $\mathcal A$ agree, then their complete integral closures $B$ agree by Lemma~\ref{marked:2}, and hence their pulled-back extensions agree. Conversely equal extensions give equal $B$ by effectivity. In each degree, tensoring the conductor sequence with $M^q$ shows that the arrow in~\eqref{eq:marked:kernel} factors modulo $t^cB_q$ and that the inverse image of $K_q$ in $B_q$ is precisely $\mathcal A_q$. This proves both directions. Enlarging $c$ replaces the kernels by their inverse images under the natural projections. Lemma~\ref{marked:6} describes them geometrically by reduction from the extra layer.
\end{proof}

The marking fixes the scale of the integral lattices. Multiplying the comparison by $u\in K^\times$ scales the lattice in degree $q$ by $u^{-q}$. For a fixed marking, the extension $P$ determines $B$, and the kernels in~\eqref{eq:marked:kernel} determine the subalgebra $\mathcal A\subseteq B$ by inverse image. The comparison diagram also specifies the map to the ambient tensor spaces, and the finite geometric data of Lemma~\ref{marked:6} specify the kernels in every degree. Thus Lemma~\ref{marked:8} compares the marked integral lattices attached to the given smoothings.

\begin{example}\label{ex:pullback}
Pullback and taking integral parts in Lemma~\ref{marked:8} need not commute, even for the greatest nef correction. Start with a constant elliptic curve over $\mathbb C[[t]]$ and blow up two distinct points of the closed fibre. Continue blowing up smooth points of the newest exceptional components away from the nodes to obtain arms of lengths two and three. Number the components along the path $C_1,\ldots,C_6$, with the elliptic component third. All multiplicities are one. Adjacent components meet transversely once, and the full fibre has intersection zero with every component, so $\mathsf{Q}$ is the negative path Laplacian.

Pull back a degree-one line from the elliptic curve and impose coefficient bounds zero at both ends. The degree vector is $a=(0,0,1,0,0,0)$. The vector
\[
\kappa=(0,3,6,4,2,0)/5,\qquad a+\mathsf{Q}\kappa=(3,0,0,0,0,2)/5
\]
meets both bounds. For a feasible $x$, a positive maximum of $x-\kappa$ would occur at an interior vertex. There $\mathsf{Q}(x-\kappa)$ is nonnegative by feasibility and nonpositive by maximality. Equality forces both neighbours to attain the maximum, and repetition leads to an endpoint, a contradiction. Hence $\kappa$ is greatest.

Let $g$ be the blowup of the node of $C_4$ and $C_5$. Each of these two components has exceptional coefficient one in its pullback, as is seen in transverse regular parameters. For $V=\sum_i \kappa_iC_i$ the exceptional coefficient of $\lfloor g^*V\rfloor$ is $\lfloor4/5+2/5\rfloor=1$, whereas that of $g^*\lfloor V\rfloor$ is zero.
\end{example}

\subsection{Finite generation and the common-zero test}\label{marked:sub5}

We first characterize finite generation of $B$ by the restriction of $\Lambda$ to the cycle $Z$. We then determine when sufficiently many sections of $B$ descend to give finite generation of $\mathcal A$.

\begin{lemma}\label{marked:9}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The algebra $\mathcal C$ is of finite type over $k$.
\item The algebra $B$ is of finite type over $R$.
\item The line bundle $\Lambda$ is semiample over $R$.
\item The restriction $\Lambda|_Z$ is torsion in the Picard group of the full scheme $Z$.
\end{enumerate}
The last condition is vacuous for $Z=0$.
\end{lemma}
\begin{proof}
For either $B$ or $\mathcal A$, finite generation is equivalent to finite generation modulo $t$. Indeed, lift a finite homogeneous generating set from the reduction. In each degree the span of the products surjects after reduction, so its finite cokernel vanishes by Nakayama's lemma. The converse follows by taking the quotient.

Suppose $B$ is of finite type. Its $N$th Veronese is generated by the $N$th powers of homogeneous generators together with the monomials of degree divisible by $N$ in which each exponent is less than $N$. This Veronese is the ordinary section ring of $\Lambda$. Let $g$ bound the degrees of its positive generators in the Veronese grading. If all these generators vanished at a closed point $x\in F$, each section of $a\Lambda$ in a local frame would lie in $\mathfrak m_x^{\lceil a/g\rceil}$, since every monomial of degree $a$ has at least that many factors. For every large $a$, however, Lemma~\ref{marked:4} gives a section of $a\Lambda-Z$ generating at $x$. Its image is a unit times a fixed nonzero local equation of $Z$. This contradicts Krull intersection in the Noetherian local domain. Raising the generators to one common degree now gives sections generating on $F$ and hence everywhere by properness. Thus $\Lambda$ is semiample.

Suppose $a\Lambda$ is globally generated. The associated morphism to projective space contracts each component of $Z$, since a nonconstant morphism on an integral projective curve has positive degree against a hyperplane. The scheme-theoretic image of $Z$ has finite support over the closed point and is Noetherian of dimension zero, hence Artinian. Every line bundle on it is trivial. Pulling back the hyperplane bundle gives $a\Lambda|_Z\simeq\mathcal O_Z$. Conversely, if $\Lambda|_Z$ is torsion, choose $a$ sufficiently large and divisible by its order. A trivializing section lifts by $H^1(Y,a\Lambda-Z)=0$, and the sections of $a\Lambda-Z$ generate away from $Z$ by~\eqref{eq:marked:vanishing}. This gives semiampleness, including when $Z=0$.

Finally let $h:Y\to\mathbb P^s_R$ be the morphism defined by finitely many sections generating $a\Lambda$. For $0\le r<aN$ the projection formula gives
\[
B_{naN+r}=H^0\bigl(\mathbb P^s_R,(h_*\mathcal O_Y(D_r))(n)\bigr),\qquad n\ge0.
\]
The direct image is coherent by projectivity. For a coherent sheaf on projective space over a Noetherian ring, the sum of these spaces over $n\ge0$ is finite over the polynomial ring. Indeed, generation after a high twist gives a surjection from a finite sum of negative twists. Serre vanishing for its kernel gives surjectivity on sections in high degrees, and the remaining terms are finite over the base (Hartshorne~\cite{hart}, II.5.17, III.5.2). Summing over $r$ proves that $B$ is module-finite over the algebra of the chosen sections.
\end{proof}

\begin{lemma}\label{marked:10}
Put $\mathfrak a\coloneqq\operatorname{im}(A_+\to\mathcal C)\mathcal C$. The algebra $A$ is of finite type if and only if $\Lambda|_Z$ is torsion and $V_+(\mathfrak a)=\varnothing$ in $\operatorname{Proj}\mathcal C$.
\end{lemma}
\begin{proof}
If $A$ is of finite type, so is $\mathcal A$ by the lifting argument of Lemma~\ref{marked:9}. Multiplication by $t^c$ identifies $B$ as an $\mathcal A$-module with an ideal of the Noetherian ring $\mathcal A$. Thus $B$ is module-finite and in particular of finite type, giving the torsion condition. Moreover $\mathcal C$ is finite over $A$, so $\mathcal C/\mathfrak a$ is finite-dimensional over $k=A/A_+$. Its positive ideal is nilpotent by grading. Hence no point of $\operatorname{Proj}\mathcal C$ contains $\mathfrak a$.

Conversely, the torsion condition makes $\mathcal C$ and $B$ of finite type. Emptiness of $V_+(\mathfrak a)$ implies $\mathcal C_+\subset\sqrt{\mathfrak a}$. Otherwise there would be a prime containing $\mathfrak a$ and avoiding all powers of some positive homogeneous element outside the radical. Its largest homogeneous subideal would still be prime and avoid this element, since primality on homogeneous elements implies primality by considering highest-degree terms. This would give a point of $V_+(\mathfrak a)$. The finitely many positive algebra generators of $\mathcal C$ are therefore nilpotent modulo $\mathfrak a$, so $\mathcal C/\mathfrak a$ is finite-dimensional.

Lift a homogeneous basis of this quotient to $\mathcal C$. In any degree, after subtracting a linear combination of basis lifts, the remainder is a sum of products of images of $A_+$ with elements of strictly smaller degree. Induction shows that the lifts generate $\mathcal C$ as an $A$-module. Lift these generators once more to $B$. Nakayama's lemma applied to the finite cokernel in each degree proves that $B$ is module-finite over $\mathcal A$.

To deduce finite generation of $\mathcal A$ without assuming it Noetherian, choose finite module generators of $B$ including $1$ and a finite set of $R$-algebra generators of $B$. Express each algebra generator and each pairwise product of module generators in the module generators. Let $R_0\subset\mathcal A$ be the $R$-subalgebra generated by the coefficients in these expressions. The $R_0$-span of the module generators is an algebra containing the algebra generators of $B$, hence equals $B$. Since $R_0$ is Noetherian, its submodule $\mathcal A\subset B$ is finite over $R_0$, as required. When $S$ is normal the image of $A$ is all of $\mathcal C$, so the common-zero condition is automatic.
\end{proof}

\begin{lemma}\label{marked:11}
The topological space $\operatorname{Proj}\mathcal C$ is Noetherian even when $B$ is not of finite type. Consequently $V_+(\mathfrak a)=\varnothing$ if and only if the descended images in one positive degree have no common zero on this space.
\end{lemma}
\begin{proof}
Passing to the $N$th Veronese preserves $\operatorname{Proj}$. Indeed, taking powers gives a cover by standard opens for elements of degrees divisible by $N$, and the corresponding degree-zero localizations are unchanged. Restrict this Veronese to the reduced union $D$ of the positive-degree components and put
\[
R_D\coloneqq\bigoplus_{a\ge0}H^0(D,a\Lambda|_D),\qquad
\mathcal S\coloneqq\operatorname{im}(\mathcal C^{(N)}\to R_D).
\]
The kernel is nil. A lift in $B_{aN}$ of a homogeneous element vanishing on $D$ has order at least one on each positive component in the integral frames of $a\Lambda$. For $l\ge\max_i e_i$, division of its $l$th power by $t$ preserves nonnegative orders there. By Lemma~\ref{marked:3} these tests suffice for membership in $B_{laN}$. The map in degree zero is injective because $D\ne\varnothing$. Since each element of a homogeneous ideal is a finite sum of homogeneous elements, nilpotence of the homogeneous elements gives a nil ideal. Passing to $\mathcal S$ therefore preserves the underlying space of $\operatorname{Proj}$.

The ring $R_D$ is Noetherian. Every component of $D$ has positive $\Lambda$-degree, so the filtration by integral components of Lemma~\ref{marked:4} gives vanishing of $H^1$ for $(a\Lambda-\mathcal P)|_D$ for large $a$, without subtracting $Z$. The same hyperplane argument gives generation of $a\Lambda|_D$. The projective-space argument of Lemma~\ref{marked:9} now applies over $k$.

The closed subscheme $Z_D\coloneqq D\cap Z$ is finite, possibly empty. Indeed, $D$ and $Z$ have no common component, so an equation of $Z$ restricts to a nonzerodivisor on reduced $D$. For $a_0\ge1$ sufficiently large, the homogeneous ideal
\[
\mathfrak a_D\coloneqq\bigoplus_{a\ge a_0}H^0(D,(a\Lambda-Z)|_D)\subset R_D
\]
is contained in $\mathcal S$. By Lemma~\ref{marked:4}, $H^1(Y,a\Lambda-Z-D)=0$ in these degrees. Thus sections lift to $a\Lambda-Z$ on $Y$ and then map to $a\Lambda$. For each homogeneous $j\in \mathfrak a_D$, the inclusion $jR_D\subset \mathcal S$ gives $\mathcal S[j^{-1}]=R_D[j^{-1}]$. The corresponding standard opens of $\operatorname{Proj}R_D$ therefore identify their union with the complement of $V_+(\mathfrak a_D)$ in $\operatorname{Proj}\mathcal S$. This open is Noetherian.

If $Z_D$ is empty, every positive homogeneous element has a power in $\mathfrak a_D$, so the closed complement is empty. Otherwise choose a frame of $\Lambda$ at each point of $(Z_D)_\mathrm{red}$ and restrict to obtain a graded map
\[
\mathcal S\longrightarrow\prod_{x\in (Z_D)_\mathrm{red}} k(x)[z].
\]
Its kernel contains $\mathfrak a_D$ and is nil modulo $\mathfrak a_D$. Indeed, a nonzero homogeneous element in the kernel has positive degree. A sufficiently high power has degree at least $a_0$ and vanishes on all of $Z_D$ by nilpotence of the nilradical. The Cartier restriction sequence on $D$ places this power in $\mathfrak a_D$. The closed complement is therefore topologically the $\operatorname{Proj}$ of the image.

This last space is finite. The kernels of the finitely many coordinate projections of the image have zero product, so every prime contains one of them. Each coordinate image $\mathcal S(x)\subset k(x)[z]$ has at most one point of $\operatorname{Proj}$. For nonzero homogeneous $u,v$ of positive degrees $r,s$, respectively, the ratio $v^r/u^s\in k(x)$ is algebraic over $k$. Clearing denominators in a monic equation gives $v^{rn}\in(u)$ in $\mathcal S(x)$ for some $n>0$. Thus a homogeneous prime containing one nonzero positive element contains all of them. Only the zero prime can occur on $\operatorname{Proj}$, and it contributes no point if there are no positive elements.

An ascending chain of opens stabilizes on the Noetherian open and on its finite closed complement, hence on the whole space. If $V_+(\mathfrak a)$ is empty, the opens $D_+(s)$ for descended homogeneous positive elements $s$ thus have a finite subcover. Taking powers in $A$ to reach one common degree leaves these opens unchanged. For empty $\operatorname{Proj}$ any positive degree works. The reverse implication follows directly from the definition of $\mathfrak a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{marked:main}]
Lemmas~\ref{marked:1}--\ref{marked:11} give the assertions. In particular, Lemma~\ref{marked:3} identifies the algebra on the normalization with the section algebra of the rounded multiples of $P$. Lemmas~\ref{marked:9} and~\ref{marked:10} separate the torsion and descent conditions, and Lemma~\ref{marked:11} gives the single-degree form of the second condition independently of the first.
\end{proof}

\subsection{A single geometric test and the thickness bound}\label{marked:sub6}

We combine the two finite-generation conditions into one test of descended sections on the positive-degree components of the surface model.

\begin{corollary}\label{marked:12}
The two conditions together are equivalent to the existence of $a>0$ such that the sections from $\mathcal A_{aN}\subset B_{aN}$ have no common zero on $D$ as sections of $a\Lambda|_D$. Equivalently, the nonvanishing loci of the descended sections in positive multiples of $N$ cover $D$.
\end{corollary}
\begin{proof}
Suppose $A$ is of finite type. Lemma~\ref{marked:9} gives a globally generated power of $\Lambda$, and Lemma~\ref{marked:10} gives finiteness of $\mathcal C$ over $A$. Reducing exponents of finitely many generators modulo $N$ shows that $A$ is finite over $A^{(N)}$. Taking the direct summand in degrees divisible by $N$ shows that $\mathcal C^{(N)}$ is finite over $A^{(N)}$. By the finite-dimensional quotient argument, the positive ideal of $\mathcal C^{(N)}$ lies in the radical of the ideal generated by the descended positive elements of this Veronese.

At each closed point of $D$ choose a section of the generated power nonzero there. Some power of its reduction is a sum of products of descended positive elements with elements of the Veronese. Evaluation in integral line frames shows that some descended positive section is nonzero at the point. These opens cover $D$, since any nonempty closed complement would contain a closed point. Quasi-compactness gives a finite subcover, and taking powers gives one degree.

Conversely suppose the indicated sections of $a\Lambda$ generate on $D$. Every connected component of the union of the degree-zero components meets $D$ by connectedness of $F$. A descended section nonzero at a meeting point is nowhere zero on the adjacent integral degree-zero component, since a nonzero section of a degree-zero line has zero scheme of length zero. Repeating across intersections gives generation on the whole connected component. Thus the sections generate at every point of $F$ and hence on $Y$ by properness. Finitely many suffice. The projective-space argument of Lemma~\ref{marked:9} makes $B$ finite over the $R$-algebra of these finitely many descended sections. Its submodule $\mathcal A$ is finite over the same Noetherian algebra.
\end{proof}

For a constant smooth polarized curve over $k[[t]]$, we may take the line and comparison constant. The product is normal. Every section in a constant basis extends, and the constant comparison is injective on special sections, so saturation gives the constant lattice. The constant model of $C$ has a single component, of positive degree, and $b=0$ by constant cohomology. Under any further extension of traits the original saturated intersection commutes with extension. To apply the construction on the new trait we form the normalized comparison and conductor there, without requiring normalization to commute with ramified extension.

Two algebraic examples distinguish the thickness bound from bounds on nilpotence and on the first degree witnessing the common-zero condition. These examples need not arise from smoothings. In $B=R[x]$, with $\deg x=1$, take $\mathcal A=R[x^n]+tB$ for $n>1$. Then $\mathcal A_q=t^{[n\nmid q]}Rx^q$. More generally, in a rank-one lattice $t^{u_q}Rx^q$, division by the target basis shows that the product of two reduced basis elements is nonzero precisely when $u_i+u_j=u_{i+j}$. Here the comparison kernel is nonzero and square-zero. The first degree witnessing the common-zero condition on $\operatorname{Proj}k[x]$ is $n$ despite $c=1$, whereas $R+tB$ has the same bound and no such degree.

For $\mathcal A=R[tx,x^{c+1}]$ the exponent in degree $q$ is $q\bmod(c+1)$, the least possible number of $tx$ factors. Thus $t^cB\subset\mathcal A\subset B$ and $[tx]^c\ne0$ but $[tx]^{c+1}=0$. This proves sharpness of the kernel estimate for such conductor inclusions. The fixed thickness gives neither a uniform degree witnessing the common-zero condition nor a bound on generator degrees.

\subsection{Two consequences of the surface criterion}\label{marked:sub7}

The numerical criterion applies over any discrete valuation ring once we are given a regular projective flat model of the smooth genus-one curve and upper bounds on a nonempty subset of the components. We used completion and excellence to construct the normalization and the model. The numerical, vanishing and restriction arguments of Lemmas~\ref{marked:3}--\ref{marked:4} and~\ref{marked:9} on the given surface require neither.

For the finitely many small degrees in the vanishing argument we can detect an annihilating power of $t$ by lengths. Fix $q>0$ and put
\begin{equation}\label{eq:marked:precision}
\ell_q(j)\coloneqq\operatorname{length}_R H^0(jF,D_q|_{jF})-jqd\qquad(j\ge1).
\end{equation}
If $m_i$ are the elementary exponents of the finite torsion module $H^1(Y,D_q)$, then $\ell_q(j)=\sum_i\min(j,m_i)$. Indeed, multiplication by $t^j$ gives the exact sequence
\[
0\longrightarrow B_q/t^jB_q\longrightarrow H^0(jF,D_q|_{jF})
\longrightarrow H^1(Y,D_q)[t^j]\longrightarrow0.
\]
The left term has length $jqd$ by generic Riemann--Roch. Each summand $R/(t^{m_i})$ of $H^1(Y,D_q)$ contributes $\min(j,m_i)$ to the length of the right term. Consequently
\[
\ell_q(j+1)-\ell_q(j)=\#\{i:m_i>j\}.
\]
The first $j\ge1$ for which $\ell_q(j+1)=\ell_q(j)$ is therefore the least positive $j$ with $t^jH^1(Y,D_q)=0$. This is a bound on the thickness needed for lifting sections, distinct from the order of a line bundle in the Picard group and from a bound on generator degrees.

\begin{proposition}\label{marked:13}
If the residue characteristic is $p>0$, torsion of $\Lambda|_Z$ is equivalent to torsion of its restriction to $Z_\mathrm{red}$. If $k$ is algebraic over a finite field, the torsion condition for finite generation of $B$ always holds. The conductor condition for descent remains separate.
\end{proposition}
\begin{proof}
For $Z\ne0$ choose $e$ with $Z\le eF$. Since $p\in(t)$, the integer $p^e$ kills $\mathcal O_Z$ even in mixed characteristic. Let $D_0\coloneqq Z_\mathrm{red}$ and write $I$ for its ideal on $Z$, with $I^s=0$. The kernel of the surjection of unit sheaves has a filtration by $1+I^i$. For $1\le i<s$ the successive quotients are the additive sheaves $I^i/I^{i+1}$, killed by $p^e$. The cohomology exact sequences show that the kernel of $\operatorname{Pic}(Z)\to\operatorname{Pic}(D_0)$ is killed by $p^{e(s-1)}$. Thus torsion can be tested on the reduction, although the orders need not agree. For $Z=0$ the assertion is immediate.

Choose a very ample line $\mathcal P$ on the surface. For one sufficiently large integer $b$, all the lines $(n\Lambda+b\mathcal P)|_{D_0}$, $n\ge0$, are globally generated. Indeed, filter $D_0$ by its components as in Lemma~\ref{marked:4}. After subtracting the preceding components and one $\mathcal P$, require on each component degree greater than the degree of its dualizing line. These finitely many inequalities are independent of $n$ because $\Lambda$ has degree zero there. The resulting vanishing of first cohomology for the twists by $-\mathcal P$ gives generation by regularity. Before this last twist the degrees all equal $b\deg(\mathcal P|_{D_0})$.

Suppose now that $k$ is algebraic over a finite field. Put $U_0\coloneqq\Lambda|_{D_0}$ and $V_0\coloneqq \mathcal P|_{D_0}$. Descend $D_0,U_0,V_0$ to a finite subfield $k_0$ by retaining the finitely many coefficients of projective equations, local frames, transition functions and their defining identities. The descended curve is reduced by faithful flatness and remains reduced over finite extensions because these are separable. For each $n$, global generation descends to $k_0$ by flat base change on sections and faithful flatness applied to evaluation. Degrees are unchanged under extension by the Euler characteristic formula.

Take a finite extension $k_1/k_0$ of cardinality greater than the number of geometric components. For each $n$, the sections over $k_1$ vanishing identically on a given component over $k_1$ form a proper linear subspace, hence account for at most a fraction $1/|k_1|$ of the sections. The union of these subspaces cannot exhaust the space. A section nonzero on every component is a nonzerodivisor on the reduced curve, as one sees in the product of the generic fields. It therefore cuts an effective Cartier divisor of the fixed degree.

There are only finitely many such subschemes over $k_1$. Their support consists of points of bounded residue degree, of which there are finitely many over a finite field. Each local ideal contains the power of the maximal ideal given by the length bound, leaving a finite quotient ring. Consequently two distinct $n$ give isomorphic lines $nU_0+bV_0$ over $k_1$, so a positive power of $U_0$ is trivial there. Push this trivialization forward along the finite free projection to the $k_0$-curve and take determinants. By the projection formula the same power raised to $[k_1:k_0]$ is trivial over $k_0$. Extension to $k$ proves the assertion.
\end{proof}

Rounding a nef rational extension need not preserve nefness. We can restore it in each degree without changing the lattice of sections.

\begin{proposition}\label{marked:14}
Put $P_0=0$. For $q>0$ let $P_q$ be the greatest componentwise integral nef correction below $D_q=qT+\sum_i\lfloor q\kappa_i\rfloor C_i$, with the same horizontal part. This correction exists and satisfies
\[
H^0(Y,P_q)=B_q,\qquad P_q+P_l\le P_{q+l}.
\]
In each residue class modulo $N$ we have $P_{q+N}=P_q+\Lambda$ for all sufficiently large $q$, with a threshold computable from the intersection matrix and the degrees.
\end{proposition}
\begin{proof}
By positive degree and genus one there is a nonzero generic section. Clear denominators to place it in $B_q$. The negatives of its vertical orders give a feasible integral correction, since its horizontal zero divisor has nonnegative intersection with each component. This holds for every nonzero section of $B_q$.

Start at the rounded vector. Whenever a component has negative degree, decrease its coordinate by one. Any feasible vector below the current vector must be strictly smaller in that coordinate, since decreasing the other coordinates can only decrease the degree in this row by the off-diagonal signs. Thus no feasible vector is lost. The initial feasible lower bound ensures termination, and the final vector dominates all feasible vectors. In particular the procedure loses no section. Adding feasible vectors gives the superadditivity assertion, since $D_q+D_l\le D_{q+l}$.

For $q=aN+s$, $0\le s<N$, the extension $a\Lambda+P_s$ is feasible. Hence the effective deficit $D_q-P_q$ lies in the finite box $0\le\delta\le D_s-P_s$. Within this box the degree inequalities for $a\Lambda+D_s-\delta$ on the degree-zero components of $\Lambda$ are independent of $a$. On each positive component $C_i$ they all hold as soon as
\[
a\ge\max_{0\le\delta\le D_s-P_s}
\left\lceil\frac{(\delta-D_s)\cdot C_i}{\Lambda\cdot C_i}\right\rceil.
\]
The feasible deficits and hence their least element are then constant, proving the formula. On reduction we multiply sections in the ordinary way and then restrict the inclusion $P_q+P_l\to P_{q+l}$. This computes the products because the kernel of restriction from each complete lattice is its own uniformizer multiple.
\end{proof}

\subsection{The split core and the residue equation}\label{marked:sub8}

On a split regular semistable model of $C$ we can replace the general cycle test by one on a specified thickening of the minimal fibre. Suppose $f:Y\to Y_0$ is obtained by blowing up smooth rational points of the special fibre of a regular minimal model $Y_0$ with good or split polygonal reduction. Write $F_0=(Y_0)_k$, let $F_{\mathrm{core}}$ be the strict transform of $F_0$ (the core), and let $F$ be the full reduced fibre. Assume that sufficiently many smooth rational points lift on every component, as over a complete trait with separably closed residue field.

Let $D$ be any integral line bundle of nonnegative special degrees and positive generic degree, for instance $\Lambda$ or $P_q$. A vertex is positive if its component has positive $D$-degree. Its depth is its distance from the core. For $n\ge1$ put
\[
E_n\coloneqq\operatorname{im}\bigl[H^0(Y,nD)\longrightarrow H^0(F,nD)\bigr].
\]
By freeness, generic Riemann--Roch and the restriction sequence, $\dim_k E_n=n\deg D_K$.

\begin{lemma}\label{marked:15}
If $D$ has positive total degree on the core, then $E_n=H^0(F,nD)$ for every $n\ge1$.

Otherwise let $V$ be the connected degree-zero subcurve containing the core, maximal with this property. Let $W$ consist of the remaining trees, including their attaching points $\partial$ on $V$, and let $r$ be the least depth of a positive vertex. For each vertex $v$ off the core let $s_v$ be the distance to the nearest positive descendant, counting $v$ itself and taking $s_v=\infty$ if there is none. Define
\[
z_v\coloneqq
\begin{cases}
r & v\text{ on the core},\\
\min(z_\mathrm{parent},s_v) & v\text{ off the core},
\end{cases}
\qquad Z'\coloneqq\sum_v z_v C_v.
\]
Then $Z'_\mathrm{red}=V$. Sections of $nD$ on $Y$ surject onto sections on $Z'$, and sections of $nD-Z'$ on $Y$ surject onto sections on $F$. Moreover $f_*\mathcal O_{Z'}=\mathcal O_{rF_0}$.
\end{lemma}
\begin{proof}
For a line bundle $A'$ on a nodal curve, nonvanishing of $H^1(A')$ implies that some connected union $S'$ of components satisfies
\[
\deg_{S'} A'\le 2p_a(S')-2.
\]
Indeed, take a connected part of the support of a nonzero dual section. At nodes joining $S'$ to its complement the section must vanish, cancelling the exterior boundary twist in the restriction of the dualizing line. This follows from the local nodal generator $dx/x=-dy/y$. We obtain a section of $\omega_{S'}\otimes(A'|_{S'})^{-1}$ generically nonzero on every component of $S'$, which proves the inequality. In our fibre a connected union has genus one precisely when it contains $F_{\mathrm{core}}$. Every other connected union has genus zero. If the core degree is positive, the inequality is impossible for $nD$. Thus $H^1(F,nD)=0$, and the dimension of $E_n$ gives the first assertion.

Suppose now that the core degree is zero. The recursion gives $z_v>0$ precisely on $V$. Along an edge directed away from $F_{\mathrm{core}}$ the drop from parent to child is zero or one, since the parent value is at most $1+s_v$. An incoming drop at a vertex of $V$ forces a further drop on a shortest path to a positive descendant. There is also an outgoing drop on the core, along a shortest path to a positive vertex of depth $r$. Since $F$ is principal and reduced, the degree of $-Z'$ at a vertex is the sum of its outgoing drops minus its incoming drop, with no incoming drop on the core. A first positive vertex has $nD$-degree at least one, enough to offset a possible loss of one. Thus $nD-Z'$ has nonnegative component degrees and positive total core degree. The preceding argument gives vanishing of first cohomology on $F$, hence on $Y$ by multiplication by $t$ and Nakayama's lemma. The restriction sequences for $Z'$ and for $F$ give the two surjections.

The inequalities $Z'\le rF$ and equality along the core give
\[
f_*\mathcal O_Y(-Z')=\mathcal O_{Y_0}(-rF_0).
\]
Indeed, divisibility downstairs by $t^r$ suffices upstairs, and the orders on the strict core imply the converse by the codimension-one criterion. Let $A_0$ be relatively ample on $Y_0$. On a connected union in a tail the degree of $-Z'+af^*A_0$ is at least $-1$, since internal drops cancel and there is at most one incoming edge. On any union containing a core component the degree becomes positive for large $a$. The same support argument and Nakayama's lemma give vanishing of first cohomology on $Y$. By Leray, the projection formula and Serre vanishing on $Y_0$, all sufficiently high ample twists of $R^1f_*\mathcal O_Y(-Z')$ have no sections. Eventual global generation implies that this sheaf vanishes. Pushing forward the defining sequence of $Z'$ and using $f_*\mathcal O_Y=\mathcal O_{Y_0}$ by normality gives the claimed direct image.
\end{proof}

When the core has degree zero, the restriction to $rF_0$ determines whether a section can be nonzero on the core. In degrees where this is possible, one linear relation on the first coefficients at the attaching points determines which sections lift.

\begin{theorem}\label{marked:16}
Suppose the core has degree zero. Choose a horizontal sum $Q$ of sections meeting the positive components at smooth points, with as many sections on each component as its $D$-degree, counted with multiplicities. Then $D\simeq Q+f^*\Theta$ for a line bundle $\Theta$ of multidegree zero on $Y_0$.

If $n\Theta|_{rF_0}$ is nontrivial, $E_n$ consists exactly of the sections vanishing on $V$. If it is trivial, choose a lift $U\in H^0(Y,nD)$ of a trivializing section of $nD|_{Z'}$. For $s\in H^0(F,nD)$ subtract the unique scalar multiple of $U|_F$ for which the difference $s'$ vanishes on $V$. On $W$ divide $s'$ by the inclusion of $nD-Z'$ into $nD$ and denote the boundary values of the quotient by $b_x$. Then $s\in E_n$ if and only if
\begin{equation}\label{eq:marked:residue}
\sum_{x\in\partial}\operatorname{res}_x(\eta b_x)=0,\qquad
\eta=(t^{-r}f^*\eta_0)|_V,
\end{equation}
where $\eta_0$ generates the relative dualizing line on $Y_0$. The chosen trivialization identifies $\omega_{Y/R}(Z')|_V$ with $\omega_V(\partial)\otimes((nD-Z')|_V)^{-1}$. The coefficient at an attachment is nonzero precisely when its positive vertex has depth $r$.
\end{theorem}
\begin{proof}
Push a divisor representing $D-Q$ forward to $Y_0$ and denote the resulting line bundle by $\Theta$. The difference between the divisor and the pullback of its pushforward is exceptional and has zero intersection with every exceptional curve. Negative definiteness of the corresponding principal submatrix forces the difference to vanish. The degrees on the strict core then show that $\Theta$ has multidegree zero. Since $Q$ avoids $Z'$, we have $nD|_{Z'}\simeq f^*(n\Theta)|_{Z'}$. Triviality of $n\Theta|_{rF_0}$ implies triviality on $Z'$ by pullback. Conversely, push forward a trivialization on $Z'$ and use the projection formula and Lemma~\ref{marked:15}.

A section of a multidegree-zero line on the connected curve $V$ is either zero or a generator everywhere. Indeed, nonvanishing on one component implies nonvanishing at every point of it, and this property passes across each node. In the latter case any lift to $Z'$ generates by Nakayama's lemma. Thus if $n\Theta|_{rF_0}$ is nontrivial all sections in $E_n$ vanish on $V$. The space of sections vanishing on $V$ has dimension $n\deg D_K$. Starting with zero incoming value on each detached rational tree, a vertex of degree $a$ for $nD$ contributes $a$ free parameters after prescribing the value at its incoming node. Summing over the vertices gives the claimed dimension, so this space equals $E_n$.

In the trivial case Lemma~\ref{marked:15} gives the lift $U$. Its restriction spans the sections of $nD$ on $V$, so the scalar to subtract is unique. The coefficient of $Z'$ on the $V$ side of each attachment is one. Thus division on $W$ removes a simple zero at each attachment. Put
\[
M_V\coloneqq(nD-Z')|_V\simeq\mathcal O_Y(-Z')|_V,\qquad b\coloneqq\#\partial.
\]
By the drop calculation, $M_V$ has nonnegative component degrees and positive core degree. Its total degree is $b$, since the internal drops cancel and each boundary drop is one. Consequently $h^1(M_V)=0$ and $h^0(M_V)=b$.

The kernel of evaluation of $M_V$ at $\partial$ has dimension one. To see the upper bound, the degrees of $M_V(-\partial)$ count only internal outgoing drops minus the incoming drop. Work inwards from the leaves. At each vertex the children with incoming drop one force zeros at their nodes. After these zeros are subtracted, the degree is $-1$ for an incoming drop of one, forcing the section to vanish. For an incoming drop of zero the remaining degree is zero, so the incoming value determines the section. On the core the same subtraction leaves multidegree zero and hence at most one dimension. For the reverse bound, principality of $F$ gives
\[
M_V(-\partial)\simeq\mathcal O_Y(V-Z')|_V.
\]
The section $t^{r-1}$ of this line is nonzero on the core, since $z_v=r$ there. The boundary evaluation image therefore has codimension one.

We identify its defining equation by duality. The relative dualizing line on $Y_0$ admits a generator $\eta_0$. Its restrictions to both fibres are trivial, using logarithmic differentials with opposite residues on a cycle. Cohomology and base change for the constant value $h^0=1$ over the trait gives a rank-one direct image, and evaluation is an isomorphism by Nakayama's lemma. Each blowup at a smooth point adds the exceptional curve to the canonical divisor, as one sees by substituting $z=tu$ in a relative differential. Thus the order of $t^{-r}f^*\eta_0$ in $\omega_{Y/R}(Z')$ at a vertex of depth $j$ is $j+z_v-r$. This is nonnegative because each drop is at most one. It is zero on the core, and there are no horizontal zeros.

At an attaching node the twisted differential has nonzero fibre value exactly when both adjacent orders are zero, that is, when the positive root has depth $r$. By adjunction and the trivialization of $nD|_V$, this value gives the residue functional in~\eqref{eq:marked:residue}. For a section of $M_V$ the sum of the residues is zero by the residue theorem on the normalization, since the two residues at an internal node cancel. At least one positive root has depth $r$, so the functional is nonzero. The codimension calculation proves that this is exactly the equation of the evaluation image.

If~\eqref{eq:marked:residue} holds, choose a section of $M_V$ with the prescribed boundary values and glue it to the divided section on $W$. Lemma~\ref{marked:15} lifts the resulting section of $(nD-Z')|_F$ to $Y$. Applying the inclusion and adding back the chosen multiple of $U$ gives a lift of $s$. For necessity, the equation cuts one dimension from the space of sections vanishing on $V$. Indeed, at a positive root with nonzero coefficient we can prescribe an arbitrary first coefficient at the attachment, extend down its tree and use zero on the other trees. Adding the span of $U|_F$ restores the dimension $n\deg D_K$ of $E_n$. The subspace already proved to lift therefore equals $E_n$. This dimension argument does not require a section vanishing on $V$ to vanish on $Z'$.
\end{proof}

\begin{corollary}\label{marked:17}
For $D=\Lambda$, positive core degree implies that $2D$ is globally generated. If the core degree is zero, finite generation on the normalization is equivalent to torsion of $\Theta|_{rF_0}$. For finite order $h$, the line $2hD$ is globally generated. For infinite order the reduction of the $D$-Veronese needs an indecomposable in every positive degree. For $D=P_q$ the same restriction rules at $n=1$, together with Proposition~\ref{marked:14}, determine all weights and products.
\end{corollary}
\begin{proof}
On a smooth genus-one core, degree at least two gives global generation by Riemann--Roch. On a polygon, choose compatible node values across chains of degree-zero components. On each positive component the doubled degree is at least two, so we may interpolate at the two ends and one interior point. This gives generation on the core. Extend along the trees, choosing the incoming value along each constant branch so as to obtain a nonzero value at any prescribed point. Lemma~\ref{marked:15} gives the lifts when the core degree is positive.

If the core degree is zero and the order is $h$, take $n=2h$. The section $U$ generates on $V$. On each positive root the sections vanishing twice at the attachment generate away from it, since the degree there is at least two. They extend down the tree, and with zero on the other trees they satisfy~\eqref{eq:marked:residue}. Thus we have generation on $F$, which lifts to $Y$ by Nakayama's lemma and properness. At infinite order all positive-degree sections vanish on $V$, so products of two such sections vanish twice at every attachment. Arbitrary first coefficients occur in every positive degree by Theorem~\ref{marked:16}, giving the asserted indecomposables. A finitely generated graded algebra has finitely generated Veroneses by reduction of monomial exponents. Together with the generated multiple criterion of Lemma~\ref{marked:9}, this proves both implications.

For the restriction calculation in a degree with trivial restriction, it suffices to extend the unit to $Z'+F$. The kernel of restriction from $Z'+F$ to $Z'$ is $(nD-Z')|_F$, whose first cohomology vanishes. Differences of extensions on $F$ lift by Lemma~\ref{marked:15}. In a stabilized residue class of Proposition~\ref{marked:14} the positive set is fixed after one further increment by $N$, and hence so is the smaller cycle whenever the core has degree zero. Trivial restrictions then occur at the nonnegative integers in a fibre of the homomorphism $j\mapsto j\Lambda|_{Z'}$ on $\mathbb Z$. They form an empty set, a singleton or an arithmetic progression.
\end{proof}

\subsection{Jets of the polarization do not determine finite generation}\label{marked:sub9}

The thickness needed on the constructed models cannot be replaced by a uniform jet order on the original polarized curve. The following example varies only the line bundle on a fixed smoothing for each given order.

\begin{proposition}\label{marked:18}
For each $b\ge1$ there are two line bundles on one nodal smoothing over $\mathbb C[[t]]$ that are isomorphic modulo $t^b$ and give isomorphic generic polarized curves, but for which the answers to finite generation at $m=d=2$ are opposite.
\end{proposition}
\begin{proof}
On a constant elliptic curve choose three constant points $P_i$ with distinct unordered pair sums, including doubles. For example take $0,Q,3Q$ with $Q$ nontorsion. Set $r=b+1$ and blow up the disjoint ideals $(z_i,t^r)$ along the sections, where $z_i$ are local parameters. Tensor the pullback of a degree-four line $L_0$ by the three transformed ideals. The charts
\[
z_iw=t^r,\qquad z_i=t^ru
\]
give a flat family with an elliptic component and three rational tails. Each transformed ideal gives degree one on its tail and subtracts one point on the core. Thus the new line has degree one on every component and is relatively ample. The square is normal by Lemma~\ref{marked:2}.

Use addition and the comparison of Lemma~\ref{marked:1} with $T_0=L_0(-2[O])$. On the constant smooth family the line isomorphism before diagonal inclusion extends up to a power of $t$. Indeed, its rational divisor on the regular square is vertical, hence a multiple of the single fibre. Fix this scalar once. For a section in degree $q$, the order at a generic core--core pair is its core order. At a core--tip pair the order is the core order minus $qr$. The moving core variable translates dominantly, the transformed ideal has frame $t^r$ at the tip and the diagonal is a unit there.

At two distinct tips the sum has depth $r$ about $S_{ij}=P_i+P_j$. Modulo $t$, its parameter divided by $t^r$ is a nonzero linear combination of two independent variables, because translations have invertible differential. Substitution therefore cannot annihilate a nonzero leading polynomial. In tensor frames the order is the depth-$r$ order minus $2qr$. At a repeated tip the diagonal difference has order $r$, so the diagonal power contributes $2qr$ and cancels this loss. The order of the sum is already nonnegative by the core condition, since we are pulling back an effective section on the good model. These cases exhaust the codimension-one special tests.

On the model of $C$, blow up the three mixed sums to depth $r$, following their constant sections by one smooth blowup at each level. The upper bound is $-r$ at the core and $-2r$ at the tips. Relative to $f^*T_0$, the greatest coefficients are
\[
-4r/3\quad\text{on the core},\qquad -4r/3-2j/3\quad\text{at depth }j.
\]
Indeed, the resulting degrees are zero except for degree $2/3$ at each tip, where the bound is attained. A positive maximum of the difference of a competing feasible vector from this vector would propagate across each zero-degree row by the intersection inequalities until it reached a tip, which is impossible. From $D=3P$ subtract twice the sum of the three strict transforms of the mixed-sum sections. Each total transform has multiplicity $j$ at depth $j$ on its arm. What remains is, up to a principal fibre, the pullback of
\begin{equation}\label{eq:marked:jet}
\Theta=T_0^3(-2\textstyle\sum_{i<j}[S_{ij}]).
\end{equation}
By Corollary~\ref{marked:17} the test is precisely torsion of this line modulo $t^r$.

Choose constant $L_0$ making $\Theta$ trivial, using surjectivity of multiplication by three. Twist $L_0$ by the line of the graph minus the origin for the formal elliptic point with parameter $t^b$ at the origin, defined by the map from the completed local parameter ring to $\mathbb C[[t]]$. The twist is trivial modulo $t^b$, but on $rF_0$ the change in $\Theta$ has parameter $3t^b\bmod t^{b+1}$. By the formal addition law no positive integer kills this class. The degree-zero identification over the Artin base also follows from the degree-one Abel map after adding the origin. A degree-one line has free rank-one direct image by vanishing, and the unique zero of a generator is a section because the zero on the closed fibre is simple. Multiplication by four is invertible on the formal group by its linear coefficient, so translation identifies the generic degree-four polarized curves. This proves the assertion.

Taking $r=1$ and a constant nontorsion $\Theta$ also gives failure of finite generation for a reduced nodal fibre with regular total curve. In this case the ordinary blowup order requires a coefficient at level $l$ to satisfy $l\ge q$ and vanish to order at least $(2q-l)_+$ at the three mixed sums. The residual degree is $2q-3(2q-l)_+$, with boundary $l/q=4/3$.
\end{proof}

\subsection{Forgetting the marking on a split model}\label{marked:sub10}

We classify the abstract graded ring $\mathcal C=B/tB$ in a split case. The relevant conductor here is the conductor of $\mathcal C$ in its complete integral closure, distinct from the conductor used to descend tensors to $S$. The assertion concerns $\mathcal C$ rather than the possibly nonreduced descent algebra $A$.

\begin{proposition}\label{marked:19}
Suppose $F$ is split reduced nodal as in Section~\ref{marked:sub8}. Assume $\kappa_i$ is integral at every vertex of positive $P$-degree. This holds in particular when the component bounds there are integral, since they are attained by Lemma~\ref{marked:3}. Let $T_i$ be the pullback of $D_1|_{C_i}$ to the normalization $\widetilde C_i$. For $j\ne i$ let $D_{ij}$ be the divisor of branches on $\widetilde C_i$ over intersections with $C_j$. The complete integral closure of $\mathcal C$ in its total quotient ring is
\begin{equation}\label{eq:marked:closure}
\mathcal C^*=\prod_{i:\,P\cdot C_i>0}\bigoplus_{q\ge0}
H^0\left(\widetilde C_i,T_i^q\left(\sum_{j\ne i}\lfloor q\{\kappa_j\}\rfloor D_{ij}\right)\right).
\end{equation}
This ring is of finite type. Its conductor $I$ into $\mathcal C$ is homogeneous, and the dimensions of the graded pieces of $\mathcal C^*/I$ are uniformly bounded. The graded isomorphism class of the triple
\[
(\mathcal C^*,I,\mathcal C/I\subset\mathcal C^*/I)
\]
is a complete invariant of the abstract graded special ring $\mathcal C$ in this setting.
\end{proposition}
\begin{proof}
Restrict $D_q$ to each indicated normalization. The coefficient of $D_q-qD_1$ at $C_i$ is zero by integrality of $\kappa_i$, while the coefficient at $C_j$ is $\lfloor q\{\kappa_j\}\rfloor$. Restriction thus gives the displayed factors, compatibly with multiplication. If a lift vanishes on every positive component, its order there permits division by $t$ because all fibre multiplicities are one. The positive-component tests of Lemma~\ref{marked:3} alone then place the quotient in $B_q$. This proves that $\mathcal C$ embeds in the displayed product.

Each factor is of finite type by its ample $N$th Veronese and the finitely many coherent modules for the residue classes, as in the generated-multiple argument of Lemma~\ref{marked:9}. To prove complete integral closedness, represent $T_i$ by a divisor and add $\sum_{j\ne i}\{\kappa_j\}D_{ij}$ to obtain a rational divisor $G$. The corresponding factor is the intersection of $k(\widetilde C_i)[z]$ with the valuation rings defined at closed points $x$ by
\[
\sum_q a_qz^q\longmapsto\min_q\bigl(\operatorname{ord}_x(a_q)+qG_x\bigr),
\]
where $G_x$ is the coefficient at $x$. For multiplicativity, take in each polynomial the least exponent attaining the minimum. At the sum of these exponents the product of the chosen terms is the unique contribution of minimum value, so it cannot cancel. The value groups are discrete after clearing denominators. Both a polynomial ring over a field and these valuation rings are completely integrally closed, since a negative prime order has unbounded negative multiples. The intersection and then the finite product have the same property, coordinatewise.

Let $U_+$ be the reduced union of the positive components. Apply Lemma~\ref{marked:4} with the extra fixed twist $-U_+$, enlarging $Z$ before imposing the finitely many degree inequalities. Thus $H^1(Y,D_q-Z-U_+)=0$ for all sufficiently large $q$. On each positive normalization require vanishing along the pullback of $Z$ and, in addition, at every branch of a node. A tuple satisfying these fixed conditions can be divided by the equation of $Z$ on the positive components. The quotients have zero values at the branches of nodes of $U_+$ and hence glue, including at self-nodes. The resulting section on $U_+$ lifts to $Y$ in $D_q-Z$ by the vanishing just proved. Inclusion into $D_q$ recovers the original tuple.

Multiplication by arbitrary elements of the product preserves these vanishing conditions, since rounding only adds zeros. Thus all these subspaces in sufficiently high degrees belong to the conductor $I$. Their codimensions are bounded by the sum of the fixed jet lengths. Enlarging this bound to include the finitely many smaller degrees gives the asserted uniform bound.

In one sufficiently large common degree choose such a tuple $g$ nonzero on every component, possible by positive rational degrees and Riemann--Roch. Then $g$ is a nonzerodivisor and $g\mathcal C^*\subset\mathcal C$. Moreover a nonzerodivisor of $\mathcal C$ cannot vanish identically in a factor, since the same jet conditions give a nonzero tuple in $\mathcal C$ supported in that factor alone. Hence the two total quotient rings agree. Indeed, fractions downstairs are defined upstairs, and for a fraction upstairs we may multiply numerator and denominator by $g$ to obtain a fraction downstairs. The same $g$ clears every power of every element upstairs. Together with complete integral closedness this proves~\eqref{eq:marked:closure}.

Testing the conductor against homogeneous multipliers shows that it is homogeneous. A graded isomorphism extends to total fractions and preserves almost integrality. Its extension on the complete integral closures is graded, as one sees by clearing with the homogeneous nonzerodivisor $g$ and comparing homogeneous parts. Conversely, $\mathcal C$ is the inverse image of the indicated subalgebra under the quotient map $\mathcal C^*\to\mathcal C^*/I$. The triple therefore determines $\mathcal C$ up to graded isomorphism. It may involve infinitely many bounded-dimensional subspaces rather than a bounded list of generators.
\end{proof}

\subsection{Descent from equality on geometric pairs}\label{marked:sub11}

In positive residue characteristic we can test descent up to a uniform power by comparing values at geometric points. The exponent is independent of the degree of the section.

\begin{proposition}\label{marked:20}
Suppose $\operatorname{char}k=p>0$. Let $\nu:U\to S$ be the finite normalization of Lemma~\ref{marked:2} and $c\ge1$ a conductor exponent there. There exists $e\ge0$ such that, for every $q$ and $b\in B_q$, the values of $b$ agree on every pair of geometric points of $U_k$ over the same geometric point of $S_k$, compared in the common base line, if and only if $b^{p^{e+c-1}}$ descends. The exponent $e$ is computable given effective radical, kernel and membership operations on the finite affine data.

If $B$ is finitely generated, that is, if $\Lambda|_Z$ is torsion, equality on geometric pairs can replace exact descent in the common-zero test. On the split model of Section~\ref{marked:sub8} one obtains a test on reduced polarized curves at the expense of at most one further $p$th power.
\end{proposition}
\begin{proof}
Work on a special affine chart trivializing the base line. Let $E$ be the finite algebra upstairs and $D$ the image of the chart ring in $E$. Equality on geometric pairs is equivalent to membership in the finite $D$-subalgebra
\begin{equation}\label{eq:marked:pairs}
W\coloneqq\ker\bigl(E\longrightarrow(E\otimes_D E)_\mathrm{red},\quad x\longmapsto x\otimes1-1\otimes x\bigr),
\end{equation}
since a function vanishing at all geometric points vanishes on the reduction. Any two geometric points of $\operatorname{Spec}W$ over a fixed geometric point of $\operatorname{Spec}D$ coincide. Indeed, they lift to $\operatorname{Spec}E$ by integrality, and all elements of $W$ have equal values on these lifts.

For any such finite inclusion $D\subset W$ with uniqueness of geometric points over the base, a uniform Frobenius power sends $W$ into $D$. We prove this by induction on dimension. We may first pass to reductions, since a further uniform Frobenius power kills any discrepancy in the nilpotent nilradical. For the reduced inclusion, localization at each minimal prime of $D$ gives a single purely inseparable field extension. Distinct field factors or distinct embeddings would give distinct geometric points. Choose $a$ large enough for the $p^a$th powers in all these generic fields to lie in the respective base fields. Put
\[
D'\coloneqq D[W^{p^a}],\qquad I\coloneqq\operatorname{Ann}_D(D'/D).
\]
The conductor $I$ is also an ideal of $D'$, and its vanishing locus misses the generic points of $D$. In dimension zero we already have $D'=D$. If $I$ is proper, $D/I\subset D'/I$ has smaller dimension and still has uniqueness of geometric points, by lifting to $W$. Induction applies to this inclusion. Since $I\subset D$, a power landing in $D/I$ modulo $I$ already lands in $D$. Composing with the initial $p^a$th power proves the assertion. We can find an exponent by successively testing powers on module generators of $W$, then taking the maximum exponent $e$ over a finite set of charts.

It follows that $b^{p^e}$ agrees locally modulo $t$ with a function from downstairs in the corresponding frame. For $j\ge1$, if $x-y\in(t^j)$ then $x^p-y^p\in(t^{j+1})$ by the binomial theorem and $p\in(t)$, even in mixed characteristic. After $c-1$ steps the difference lies in $t^c\nu_*\mathcal O_U$ and therefore descends by the conductor inclusion. The local descents glue by injectivity. Conversely, Frobenius is injective on geometric residue fields, so equality of the powered values implies equality of the original values. Taking powers preserves nonvanishing and therefore the absence of common zeros.

For the description on curves, assume $\Lambda|_Z$ is torsion and choose $D=NP$ as in Section~\ref{marked:sub8}. In the case of a degree-zero core, multiply $N$ further by the order on the smaller cycle. Consider all sections of $jD$ on $F$, equivalently sections on the normalized components with values identified at the nodes. Along degree-zero trees the values are transported from the attaching points, and in the degree-zero core case the core line has been trivialized. The $p$th powers of all these sections lie in the actual reduction. This follows from Lemma~\ref{marked:15} for positive core degree. In the other case subtract the matching multiple of the $j$th power of the chosen unit lift in Theorem~\ref{marked:16}. Taking $p$th powers kills every first coefficient of the difference, so the residue equation holds.

To specify the comparisons at pairs, use the graph of Lemma~\ref{marked:5}. In degrees divisible by $N$ the comparison on the graph is a power of one map of lines. Lift the two geometric points of a pair to the graph by proper surjectivity. Evaluate the section at the images of the two lifts under $f\colon G\to Y$ of \eqref{eq:marked:diagram} and apply the corresponding powers of the fibre maps, which may be zero. For actual reductions equality of the resulting values is exactly the geometric pair condition. We may impose it either after the first $p$th power or before, by injectivity of Frobenius on fields.

Thus the conditions on sections of curves are indexed by a reduced finite-type diagram of pairs, not necessarily by a finite list of point pairs. Powers take a basepoint-free system satisfying these conditions to descended sections of weight $jN p^{e+c}$. Conversely, by Corollary~\ref{marked:12} a system witnessing finite generation gives such a system on the curves by taking powers into this Veronese. This reduces the existence question to one on reduced curves.
\end{proof}

\section{A scalar obstruction to descent and decidability}\label{sec:scalar}
We construct a fixed model on which the order of a single gluing scalar determines both the first witnessing degree and the optimal bound for generators. The special fibre is nonreduced, and the polarized normalization stays fixed. On its special fibre the relevant tensors take equal values at the two points to be identified, whereas descent in degree $q$ requires these values to differ by a factor of $\xi^q$. We compute the descended lattice before reduction, since its reduction can be nonzero even when its image on the normalization vanishes.

Let $k$ be any field, let $R\coloneqq k[[t]]$ and $K\coloneqq k((t))$, and fix an elliptic curve $(E,O)$ over $k$. Put
\[
T\coloneqq\mathcal O_E(3[O]),\qquad L_0\coloneqq T^2,\qquad
S_q\coloneqq H^0(E,T^q),\qquad S\coloneqq\bigoplus_{q\ge0}S_q.
\]
We use the same notation for constant pullbacks when the base is clear. For a flat projective model $(X,L)/R$ of $(E_K,L_{0,K})$ with $L$ relatively ample, write $Z\coloneqq X\times_R X$, $M\coloneqq L\boxtimes L$, and let $\nu:U\to Z$ be the normalization. For $m=2$ and $d=3$ the generic tensor space is
\[
J_{q,K}\coloneqq H^0\bigl(E_K^2,(L_{0,K}^q\boxtimes L_{0,K}^q)(-3q\Delta)\bigr)
\subset H^0(E_K^2,M_K^q).
\]
Here we use the ordinary power of the ideal of the diagonal $\Delta$ and impose no symmetry condition. For $q>0$ define
\[
\mathcal A_q\coloneqq J_{q,K}\cap H^0(Z,M^q),\qquad
B_q\coloneqq J_{q,K}\cap H^0(U,\nu^*M^q),\qquad
\mathcal A_0=B_0\coloneqq R.
\]
Multiplication in the two tensor factors gives graded algebras $\mathcal A\subseteq B$. Write $A\coloneqq\mathcal A/t\mathcal A$. We call $q>0$ a \emph{witness} if the image of $A_q$ in $(B/tB)_q$ has no common zero on $\operatorname{Proj}(B/tB)$.

\begin{theorem}\label{scalar:main}
There is a single model $X$ with polarizations $L_\xi$, indexed by $\xi\in k^\times$, and a common polarized normalization $(Y,L_Y)$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The special fibre of $X$ is connected and reducible, with an embedded nilpotent ideal of length one. The normalization of $Z$ is $U=Y\times_R Y$, and the least $c\ge0$ for which $t^c\nu_*\mathcal O_U\subseteq\mathcal O_Z$ is $2$.
\item Under a fixed multiplicative identification $J_{q,K}\simeq S_q\otimes_k K$, for every $q>0$ we have
\begin{equation}\label{scalar:eq1}
B_q=t^q(S_q\otimes_k R),\qquad
\mathcal A_q=\begin{cases}B_q&\xi^q=1,\\ tB_q&\xi^q\ne1.\end{cases}
\end{equation}
The algebra $B$ is the complete integral closure of $\mathcal A$ and is generated in degree one. Under $B/tB\simeq S$, the image of $A_q$ is $S_q$ if $\xi^q=1$ and zero otherwise. In both cases $\dim_k A_q=3q$.
\item The first witness is $h\coloneqq\operatorname{ord}(\xi)$, with $h=\infty$ denoting the absence of a witness. Each of $A$ over $k$ and $\mathcal A$ over $R$ is finitely generated if and only if $h<\infty$. In that case the least degree bound for homogeneous generators of either algebra is $h$.
\end{enumerate}
\end{theorem}

\subsection{Identifying two points on the exceptional curve}\label{scalar:sub1}
We first attach a rational component by blowing up the origin on the special fibre. Identifying two points on this component imposes one equality of residues on functions and leaves a choice of scalar in the corresponding condition on sections.

\begin{lemma}\label{scalar:1}
Let $f:Y\to E_R$ be the blowup at $(O,t=0)$, let $D$ be the exceptional line and $C$ the strict transform of $E_k$, and put $L_Y\coloneqq f^*L_0(-D)$. Identifying two points of $D$ away from $C$ gives a finite map $\pi:Y\to X$ to a flat projective model with relatively ample line bundles $L_\xi$ as in Theorem~\ref{scalar:main}. The map is an isomorphism away from the identification, and $t\pi_*\mathcal O_Y\subseteq\mathcal O_X$.
\end{lemma}
\begin{proof}
Choose an affine neighbourhood of $O$ on which a uniformizer $z$ cuts out just $O$ and $L_0$ has a frame $F$. The two blowup charts have equations $z=tu$ and $t=zv$, with $u=1/v$ on their overlap. Thus $Y_k=C\cup D$ is geometrically reduced, with $C\simeq E$ and $D\simeq\mathbb P^1$ meeting transversely at the point $P$ given by $z=v=0$ in the second chart. The ideal of $D$ has frames $t$ and $z$, related by $z=ut$. Consequently
\[
L_Y|_D\simeq\mathcal O_{\mathbb P^1}(1),\qquad
L_Y|_C\simeq\mathcal O_E(5[O]).
\]
On the first chart, denoted by $\operatorname{Spec}H$, the frame of $L_Y$ is $tF$. Take $a,b\in D$ with $u=0,1$, respectively. They are distinct in every characteristic.

The evaluations at $a,b$ give a surjection $H\to k^2$, since the images of $1,u$ span $k^2$. Put
\[
I\coloneqq\ker(H\to k^2),\qquad H'\coloneqq\{g\in H:g(a)=g(b)\}.
\]
Then $I$ is an ideal of both rings containing $tH$, and $H'/I=k$. Taking the difference of the two values identifies $H/H'$ with $k$, so $H$ is finite over $H'$.

To see that $H'$ is of finite type over $R$, choose a finite list of $H'$-module generators of $H$ containing $1$. Express their pairwise products and a finite set of $R$-algebra generators of $H$ in this list. Let $H_*$ be the $R$-subalgebra of $H'$ generated by all coefficients in these expressions. The $H_*$-span of the list is a ring containing the algebra generators, hence equals $H$. Since $H_*$ is Noetherian, the $H_*$-submodule $H'\subseteq H$ is finite over $H_*$ as well.

The two rings become equal upon inverting any element of $I$. We may therefore glue $\operatorname{Spec}H'$ to $Y\setminus\{a,b\}$ along the complement of $\mathfrak p\coloneqq V(I)$ in $\operatorname{Spec}H'$. The resulting scheme $X$ admits a finite surjection $\pi:Y\to X$ with $t\pi_*\mathcal O_Y\subseteq\mathcal O_X$. Its affine rings lie in the common function field, so $X$ is integral and flat over the DVR $R$.

We check separatedness on the square. The set-theoretic inverse image of the diagonal of $X/R$ under the finite surjection $Y^2_R\to X^2_R$ is the diagonal of $Y/R$ together with $(a,b)$ and $(b,a)$, since the fibre over $\mathfrak p$ consists of the two rational points. This union is closed because $Y$ is projective over $R$. Its image, the diagonal of $X/R$, is therefore closed. The diagonal morphism is a closed immersion over the square of each affine open in $X$. These squares and the complement of its image cover $X^2_R$, proving separatedness. After any base change, the image in the base of a closed subset of $X$ is the image of its closed inverse image in $Y$. Properness of $Y$ thus gives universal closedness of $X$, so $X$ is proper over $R$.

For the line bundle $L_\xi$, impose the condition $g(a)=\xi g(b)$ on coefficients in the frame $tF$ and retain $L_Y$ away from $a,b$. The resulting $H'$-submodule of $H$ agrees with $H$ off $\mathfrak p$. In $H\otimes_{H'}H'_{\mathfrak p}$ any lift of $(\xi,1)$ is a unit, since its residues at the two maximal ideals are nonzero. Division by this unit turns the condition on coefficients into equality of residues and hence identifies the localized submodule with $H'_{\mathfrak p}$. We obtain an invertible sheaf with $\pi^*L_\xi\simeq L_Y$. Taking the $q$th power of the local generator shows that the condition for $L_\xi^q$ is $g(a)=\xi^q g(b)$.

The same construction gives a family over $\mathbb G_{m,k}$. Tensor the rings over $k$ with $k[\Lambda^{\pm1}]$ and use the multiplier $\Lambda$. Near the image of the pair, a generator is $\Lambda+(1-\Lambda)u$ on the complement of the closed image of its zero locus under the finite map. The evaluation quotient is free over the parameter ring, so the matching condition specializes to the stated one at every $\xi$.

We recall the curve calculation needed for ampleness. On a smooth projective genus-one curve a line bundle of degree $n>0$ has $h^0=n$ and $h^1=0$, and is very ample for $n\ge3$. Over an algebraic closure these assertions follow from Riemann--Roch and the degree-zero canonical class. For very ampleness, the same vanishing after subtracting any length-two subscheme gives separation of that subscheme (Hartshorne~\cite{hart}, IV, Thm.~1.3 and Cor.~3.2). Cohomology commutes with field extension by the affine \v{C}ech calculation, and one can check that the complete linear system gives a closed immersion after extending the field.

Both restrictions of $L_Y$ to $C$ and $D$ are ample. For a proper scheme over a Noetherian base, relative ampleness of an invertible sheaf is equivalent to relative ampleness of its pullback by a finite surjection (EGA III$_1$~\cite{ega3}, Prop.~2.6.2, taking the whole scheme as the proper exceptional set). Applying this to $C\amalg D\to Y_k$ gives ampleness on $Y_k$. For a proper morphism to a locally Noetherian base, ampleness on a fibre implies relative ampleness over a neighbourhood of the base point (EGA III$_1$~\cite{ega3}, Thm.~4.7.1). Every neighbourhood of the closed point of $\operatorname{Spec}R$ is the whole base, so $L_Y$ is relatively ample. Finite surjective descent along $\pi$ now gives relative ampleness of $L_\xi$. Since $X$ is proper and quasi-projective over the Noetherian affine base, it is projective (EGA II~\cite{ega2}, Thm.~5.5.3). The generic polarization is $L_{0,K}$ of degree six.

It remains to describe the special fibre at $\mathfrak p$. We have
\[
\ker(H'/tH'\longrightarrow H/tH)=tH/tH'\simeq H/H'\simeq k.
\]
The kernel has square zero because $tH\subseteq H'$, and it is the entire nilradical because $H/tH$ is reduced. The image consists of the functions with equal residues at $a,b$. Thus the reduced curve is obtained from $C\cup D$ by identifying $a,b$ on its rational component, and the nilradical is an embedded ideal of length one at $\mathfrak p$. The special fibre is connected and has arithmetic genus one. Indeed, identifying the pair lowers $\chi(\mathcal O_{C\cup D})=0$ by one, and the nilpotent ideal adds one back. The underlying curve is fixed, but the gluing of the line fibres on its reduction still depends on $\xi$.
\end{proof}

\begin{lemma}\label{scalar:2}
For the model of Lemma~\ref{scalar:1}, the normalizations of $X$ and $Z$ are $Y$ and $Y^2_R$, respectively. The least $c\ge0$ with $t^c\nu_*\mathcal O_U\subseteq\mathcal O_Z$ is two.
\end{lemma}
\begin{proof}
All four schemes are flat over $R$ with integral generic fibre. Each nonempty affine coordinate ring embeds in its localization at $t$, so the generic fibre is dense and all four schemes are integral. We use the following elementary normality criterion. If $D_0$ is a flat domain over a DVR with uniformizer $t$, $D_0[1/t]$ is normal and $D_0/tD_0$ is reduced, then $D_0$ is normal. Indeed, an element of its fraction field integral over $D_0$ belongs to $D_0[1/t]$. Write it as $a/t^n$ with $n\ge0$ minimal. If $n>0$, clearing denominators in a monic equation of degree $r$ gives $a^r\in tD_0$, hence $a\in tD_0$ by reducedness, contrary to minimality.

For $Y$ and $Y^2_R$ the generic fibres are smooth and the special fibres are geometrically reduced. For the special square, tensor the injections into the products of the component rings over $k$ and use smoothness of the component products. Thus $Y$ and $Y^2_R$ are normal, and the finite maps to $X$ and $Z$ are isomorphisms on the generic fibres, as required.

On an affine rectangle in $Z$ the inclusions of the two factor rings into their normalizations remain injective on tensoring over $R$ by flatness. In each factor multiplication by $t$ carries the larger ring into the smaller one by Lemma~\ref{scalar:1}. Hence $t^2\nu_*\mathcal O_U\subseteq\mathcal O_Z$.

To prove minimality, lift $a,b$ to $R$-points $\alpha,\beta$ of the first chart by $(z,u)=(0,0),(t,1)$, respectively. Such substitutions are defined on the original affine neighbourhood since successive expansion in the uniformizer at the smooth rational point gives $\widehat{\mathcal O}_{E,O}=k[[z]]$. The $R$-linear map
\[
\rho\coloneqq\operatorname{ev}_\beta-\operatorname{ev}_\alpha:H\longrightarrow R
\]
satisfies $\rho(u)=1$ and $\rho(H')\subseteq tR$. Thus $\rho\otimes\rho$ maps $H'\otimes_R H'$ into $t^2R$ but takes $t(u\otimes u)$ to $t$. This proves minimality.
\end{proof}

\subsection{Sections on the models and the normalized lattice}\label{scalar:sub2}
We compute the sections on each model and then the orders of the generic diagonal tensors on the four components of the normalized special square. The two mixed components determine the lattice, while the order on $D\times D$ will be needed for descent.

\begin{lemma}\label{scalar:3}
In the notation of Lemma~\ref{scalar:1}, put $W_q\coloneqq H^0(Y,L_Y^q)$ and $V_q\coloneqq H^0(X,L_\xi^q)$ for $q>0$. Both modules are free of rank $6q$, and their formation commutes with reduction. Evaluation at $a,b$ in the chosen frames maps $W_q$ onto $k^2$, and
\begin{equation}\label{eq:scalar:input}
V_q=\ker(W_q\xrightarrow{\operatorname{ev}_a-\xi^q\operatorname{ev}_b} k).
\end{equation}
The integral tensor spaces on $U$ and $Z$ are $W_q^{\otimes 2}$ and $V_q^{\otimes 2}$, respectively, with tensor products over $R$.
\end{lemma}
\begin{proof}
On $Y_k$ a section is a pair of sections on $C,D$ with equal values at $P$. Indeed, the local equation $zv=0$ gives the exact sequence from the line bundle on the union to the direct sum of its two restrictions, with quotient the fibre at $P$ via the difference of values. Each restriction has vanishing first cohomology and surjects on the attaching fibre by the genus-one calculation in Lemma~\ref{scalar:1} and the polynomial description of $\mathcal O_{\mathbb P^1}(q)$ for $q\ge1$. Hence $H^1(Y_k,L_Y^q|_{Y_k})=0$. To prescribe both values at $a,b$, interpolate on $D$ and then extend the resulting value at $P$ to a section on $C$.

The cohomology of a coherent sheaf on a proper scheme over a Noetherian affine base is finite over the base ring (EGA III$_1$~\cite{ega3}, Thm.~3.2.1). In the cohomology sequence for multiplication by $t$, the vanishing on $Y_k$ gives $H^1(Y,L_Y^q)=tH^1(Y,L_Y^q)$. Nakayama's lemma gives $H^1(Y,L_Y^q)=0$, so reduction identifies $W_q/tW_q$ with the sections on $Y_k$. In particular the two evaluations on $W_q$ are jointly surjective.

By Lemma~\ref{scalar:1} the matching condition gives an exact sequence
\[
0\longrightarrow L_\xi^q\longrightarrow\pi_*L_Y^q
\xrightarrow{\operatorname{ev}_a-\xi^q\operatorname{ev}_b} k_{\mathfrak p}\longrightarrow0
\]
where $k_{\mathfrak p}$ is the skyscraper sheaf at $\mathfrak p$. Finite pushforward computes cohomology, as one sees on an affine cover. Surjectivity on sections therefore gives both \eqref{eq:scalar:input} and $H^1(X,L_\xi^q)=0$. The multiplication sequence for $t$ now gives the same base change on $X$. Both modules are finite and torsion-free over the DVR, and the common generic space of sections has dimension $6q$.

For either model, project the square to the first factor. Over an affine open in that factor, the sections of the pullback from the second factor are obtained by tensoring its global sections with the flat affine coordinate ring. Indeed, flat tensor product preserves the equalizer for a finite affine cover of the second factor. Trivializing the first line bundle locally and gluing, we obtain as pushforward the first line bundle tensored over $R$ with the free module of sections on the second factor. Taking global sections gives the two tensor identifications.
\end{proof}

\begin{lemma}\label{scalar:4}
There is a fixed multiplicative comparison identifying $J_{q,K}$ with $S_q\otimes_k K$ and $B_q$ with $t^q(S_q\otimes_k R)$ for every $q>0$. Let $w$ correspond to $t^qs$ for $s\in S_q\otimes_k R$. Modulo $t$, on the affine chart of $D$ in the first factor and the generic point of $C$ in the second, the coefficient of $w$ in the first frame is independent of $u$ and is nonzero if $\bar s\ne0$. The same holds with the factors reversed. In the lifted frames all four evaluations at $\{\alpha,\beta\}^2$ lie in $t^{2q}R$.
\end{lemma}
\begin{proof}
Write $\mu,\delta:E^2\to E$ for addition and subtraction. By the theorem of the cube, for any line bundle on an abelian variety the tensor product of its pullbacks by the sum of three variables and by the three projections is isomorphic to the product of its pullbacks by the three pairwise sums (Milne~\cite{av}, Cor.~6.4). Apply this identity to $T$ at $(x,y,-y)$. Since $[-1]^*T\simeq T$ and the constant pullback is trivial, we obtain
\begin{equation}\label{eq:scalar:comparison}
\mu^*T\otimes\delta^*T\simeq L_0\boxtimes L_0,
\qquad \delta^*T=\mathcal O(3\Delta).
\end{equation}
The second equality holds scheme-theoretically because $(x,y)\mapsto(x-y,y)$ is an isomorphism. Fix the isomorphism in \eqref{eq:scalar:comparison} over $k$ and use its tensor powers throughout. Let $P_q(s)$ denote the image of $\mu^*s$ multiplied by the canonical section cutting out $3q\Delta$. The change of coordinates $(x,y)\mapsto(x+y,y)$ makes $\mu$ a projection. Since $H^0(E,\mathcal O_E)=k$, pullback by this projection gives all sections of $\mu^*T^q$. Thus $P_q$ identifies $S_q\otimes_k K$ with $J_{q,K}$ compatibly with multiplication.

For $0\ne s_0\in S_q$, pull $P_q(s_0)$ back by $f\times f$ and compute its orders in the line bundle $L_Y^q\boxtimes L_Y^q$. They are
\begin{equation}\label{scalar:eq2}
\begin{array}{c|rrrr}
& C\times C & D\times C & C\times D & D\times D\\ \hline
\operatorname{ord} &0&-q&-q&\ge q .
\end{array}
\end{equation}
At the generic point of $C\times C$ the section is unchanged and nonzero modulo $t$. At the generic point of $D\times C$, changing the first frame from $F^q$ to $(tF)^q$ divides the coefficient by $t^q$. The numerator reduces to $P_q(s_0)(O,x)$, which is generically nonzero because $\mu(O,x)=x$ and $(O,x)$ is generically off the diagonal. On $C\times D$ the corresponding numerator is $P_q(s_0)(x,O)$.

Near $(O,O)$ the diagonal ideal is generated by $z_1-z_2$, since its class generates the conormal there by the choice of $z$. On the product of the first charts this generator pulls back to $t(u_1-u_2)$. Vanishing to order $3q$ along the diagonal therefore contributes at least $3q$ to the order along $D\times D$, while changing both frames subtracts $2q$. The same bounds hold for any $s\in S_q\otimes_k R$ with $\bar s\ne0$, with equality in the two mixed orders because their leading coefficients are computed from $\bar s$.

Write a nonzero generic section as $t^ns$ with $s$ integral and $\bar s\ne0$. The mixed orders force $n\ge q$, and \eqref{scalar:eq2} gives regularity for $n=q$ at all the generic points of the special fibre. These tests suffice for a section regular on the generic fibre. Indeed, on a trivializing affine write its coefficient as $a/t^r$ with $r\ge0$ minimal. If $r>0$, regularity at the generic points makes $a$ zero in the residue field of every minimal prime of the special fibre. Reducedness of that fibre gives $a\in(t)$, a contradiction. This proves the formula for $B_q$.

For $w=P_q(t^qs)$ the factor $t^q$ cancels the mixed denominator. The reduction over the generic point of $C$ is consequently constant in $u$ on the entire first chart of $D$, including $u=0,1$, and likewise after exchanging the factors. On the product of the two exceptional charts the coefficient near the inverse image of $(O,O)$ is a regular multiple of
\[
t^q\big(t(u_1-u_2)\big)^{3q}t^{-2q}=t^{2q}(u_1-u_2)^{3q}
\]
In particular $w$ vanishes modulo $t$ on $D\times D$, and its values at the four lifted pairs belong to $t^{2q}R$.
\end{proof}

\subsection{Descent before reduction}\label{scalar:sub3}
We compute $\mathcal A_q$ before reduction. Descent in each tensor factor separately modulo $t$ gives only part of the integral condition. The rest is a divisibility test modulo $t^2$, obtained by evaluating the matching condition in both factors at once.

\begin{lemma}\label{scalar:5}
For every $q>0$ the lattice $\mathcal A_q$ is given by \eqref{scalar:eq1}.
\end{lemma}
\begin{proof}
Using the frame $(tF)^q$ at the two lifted points, define
\[
\ell\coloneqq\operatorname{ev}_\alpha-\xi^q\operatorname{ev}_\beta:W_q\longrightarrow R.
\]
Its reduction is onto by Lemma~\ref{scalar:3}. Thus some value is a unit, and we can choose $e$ with $\ell(e)=1$. For $N\coloneqq\ker\ell$, formula \eqref{eq:scalar:input} gives
\[
W_q=N\oplus Re,\qquad V_q=N\oplus tRe.
\]
Comparison of the four summands of the tensor squares gives, for $w\in W_q^{\otimes 2}$,
\begin{equation}\label{scalar:eq3}
w\in V_q^{\otimes 2}\quad\Longleftrightarrow\quad
\begin{cases}
(\ell\otimes1)w,(1\otimes\ell)w\in tW_q,\\
(\ell\otimes\ell)w\in t^2R.
\end{cases}
\end{equation}
The coefficients in the two mixed summands must be divisible by $t$, whereas the coefficient of $e\otimes e$ must be divisible by $t^2$. For instance, $t(e\otimes e)$ satisfies the first line alone.

For $w=P_q(t^qs)$ with $t^qs\in B_q$, the second line holds automatically. Each of the four evaluations occurring in it lies in $t^{2q}R$ by Lemma~\ref{scalar:4}. By Lemma~\ref{scalar:3} we may test the first line by reducing the two contractions on $Y_k$. Both vanish on $D$ by the calculation on $D\times D$. At the generic point of $C$ their values in the chosen frames are
\[
(1-\xi^q)P_q(\bar s)(O,x),\qquad
(1-\xi^q)P_q(\bar s)(x,O)
\]
because the two evaluations on the exceptional chart agree modulo $t$. Both unscaled values are nonzero for every nonzero $\bar s$. Since $Y_k$ is reduced, a section vanishes if and only if it vanishes at both component generic points. Thus \eqref{scalar:eq3} holds exactly when $\xi^q=1$ or $s\in t(S_q\otimes_k R)$. This proves \eqref{scalar:eq1}.
\end{proof}

\subsection{The special algebra and the optimal generating degree}\label{scalar:sub4}
We compute the multiplication in $A$, the first witness and the optimal generating degree, beginning with the section ring of the elliptic curve. The homogeneous pieces of $A$ whose image on the normalization vanishes form a square-zero ideal.

\begin{lemma}\label{scalar:6}
The ring $S$ is a domain generated by $S_1$, and $\operatorname{Proj}S=E$ with tautological line $T$.
\end{lemma}
\begin{proof}
Writing sections as rational functions with poles bounded by $3q[O]$ and recording their degree with a variable $Z_1$ embeds $S$ into $k(E)[Z_1]$. In particular $S$ is a domain. By the dimension formula in Lemma~\ref{scalar:1}, there are functions $x,y$ with their only poles at $O$, of exact orders $2,3$, respectively. For $q>0$ products of $q$ members of $\{1,x,y\}$ realize all the orders $0,2,3,\ldots,3q$. Indeed, for order $3a$ take $y^a$, for $3a+2$ take $y^ax$, and for $3a+1\ge4$ take $y^{a-1}x^2$, filling the remaining places with ones in each case. The $3q$ sections so obtained have distinct pole orders, hence are linearly independent and form a basis of $S_q$.

Thus $\operatorname{Sym}^q S_1\to S_q$ is onto in every degree. Since $T$ is very ample by Lemma~\ref{scalar:1}, the kernel in each degree consists precisely of the forms vanishing on the embedded curve. Hence $S$ is its homogeneous coordinate ring, with tautological line bundle $T$.
\end{proof}

\begin{lemma}\label{scalar:7}
In the family of Lemma~\ref{scalar:1} there are graded isomorphisms
\[
B\simeq S\otimes_k R,\qquad A\simeq G\ltimes N',\qquad
G\coloneqq\bigoplus_{\xi^q=1} S_q,\qquad
N'\coloneqq\bigoplus_{\xi^q\ne1} S_q,
\]
where $q\ge0$, the action of $G$ on $N'$ is ordinary multiplication in $S$, and the product of any two elements of $N'$ is zero. The map $A\to B/tB$ is the projection onto $G$ followed by its inclusion in $S$. The first witness and the optimal generating degree of each of $A$ and $\mathcal A$ are $h=\operatorname{ord}(\xi)$, with infinity denoting nonexistence of a witness and failure of finite generation.
\end{lemma}
\begin{proof}
By \eqref{scalar:eq1}, division by $t^q$ in degree $q$ identifies $B$ multiplicatively with $S\otimes_k R$. In these coordinates put
\[
\epsilon_q\coloneqq
\begin{cases}0&\xi^q=1,\\1&\xi^q\ne1.\end{cases}
\qquad\text{Then}\qquad
\mathcal A_q=t^{\epsilon_q}(S_q\otimes_k R).
\]
To identify $A_q$ with $S_q$ as a vector space, divide by $t^{\epsilon_q}$ before reducing. In these identifications, the product in degrees $i,j$ is the reduction of ordinary multiplication times
\[
t^{\epsilon_i+\epsilon_j-\epsilon_{i+j}}.
\]
If $\xi^i=1$ then $\xi^{i+j}=\xi^j$, so the exponent is zero, and likewise if $\xi^j=1$. If neither power equals one, the exponent is positive. This proves the asserted multiplication. Reduction in $B$ omits the division by $t^{\epsilon_q}$, so the map to $S$ kills precisely $N'$.

In particular $\dim_k A_q=3q$ for every $q>0$, even when its image in $S_q$ is zero. There is also an injective map
\[
A_q\hookrightarrow (V_q/tV_q)^{\otimes 2}.
\]
Indeed, the intersection of $V_q^{\otimes 2}$ with the generic vector subspace $J_{q,K}$ is saturated in $V_q^{\otimes 2}$. This target is different from the reduction of the normalized lattice.

By Lemma~\ref{scalar:6}, the common zeros are tested on $E$. Since $T^q$ is basepoint-free for $q>0$, every degree with $\xi^q=1$ is a witness. No other positive degree is a witness, since $E$ is nonempty. If $h=\infty$, then $A_+^2=0$ and $A_+$ has nonzero pieces in every positive degree. Since products of two or more positive-degree elements vanish, any homogeneous generating set must span $A_+$ over $k$, so $A$ is not finitely generated. Neither is $\mathcal A$, since $A$ is its quotient.

For $h<\infty$ the degrees with $\xi^q=1$ are exactly the multiples of $h$. Write $q=ah+r$ with $0\le r<h$. By Lemma~\ref{scalar:6} we can group degree-one factors to span $S_q$ by products of $a$ sections of degree $h$ and one of degree $r$. Over $R$ the total extra exponent of $t$ in these products is $a\epsilon_h+\epsilon_r=\epsilon_q$. They therefore span $\mathcal A_q$ as well, and reduction gives generation of $A$ through degree $h$. The bound is optimal for both rings because their common image in $S$ has its first nonzero positive piece in degree $h$.
\end{proof}

\begin{lemma}\label{scalar:8}
We have $tB\subseteq\mathcal A$, and the conductor $\{b\in B:bB\subseteq\mathcal A\}$ is $tB$ if $\xi\ne1$ and $B$ if $\xi=1$. The complete integral closure of $\mathcal A$ in its fraction field is $B$. Its ordinary integral closure is $B$ for $h<\infty$ and $\mathcal A$ for $h=\infty$.
\end{lemma}
\begin{proof}
The inclusion $tB\subseteq\mathcal A$ follows from \eqref{scalar:eq1}, so $tB$ lies in the conductor. For $\xi\ne1$ the reduction of any conductor element lies in $G$, and its product with any nonzero element of $S_1$ must also lie in $G$. Yet increasing a degree $q$ with $\xi^q=1$ by one gives $\xi^{q+1}=\xi\ne1$. Thus the product lies in $G\cap N'=0$. Since $S$ is a domain, the conductor element has zero reduction. For $\xi=1$ the two rings coincide.

The inclusion $tB\subseteq\mathcal A$ gives equality of fraction fields and shows that each $b\in B$ is almost integral over $\mathcal A$, since $tb^n\in\mathcal A$ for all $n\ge0$. For the converse, we first prove that $B$ is integrally closed. By Lemma~\ref{scalar:7}, $B[1/t]$ is the section ring of $T_K$. In the rational function description of Lemma~\ref{scalar:6} we have, inside $K(E_K)(Z_1)$,
\[
B[1/t]=\bigcap_{P\in E_K\ \mathrm{closed}}\mathcal O_{E_K,P}[g_P^{-1}Z_1],
\]
where $g_P$ locally defines $3[O_K]$ at $P$. Membership in each ring is exactly the local pole bound on every coefficient. Each ring is polynomial over a DVR and hence integrally closed by Gauss's lemma. Their intersection is integrally closed as well. Since $B/tB\simeq S$ is reduced, the denominator argument of Lemma~\ref{scalar:2} proves normality of $B$.

By Lemmas~\ref{scalar:6} and~\ref{scalar:7}, $B$ is Noetherian. Suppose $x$ in the common fraction field satisfies $ax^n\in\mathcal A$ for some $0\ne a\in\mathcal A$ and every $n\ge0$. Then $B[x]$ is a $B$-submodule of $a^{-1}B$, hence finite over $B$. The determinant trick makes $x$ integral over $B$, so $x\in B$. This proves the assertion about complete integral closure.

If $h<\infty$, the $h$th power of every homogeneous generator of $B$ belongs to $\mathcal A$, so $B$ is integral over $\mathcal A$. If $h=\infty$, every element integral over $\mathcal A$ lies in $B$ and reduces to an element of $S$ algebraic over $k$, since the image of $\mathcal A$ is $k$ by Lemma~\ref{scalar:7}. An element of $S$ of positive highest degree cannot satisfy a monic equation over $k$. Its highest component contributes a nonzero term of strictly larger degree than all other terms, since $S$ is a domain. The preimage of $k$ in $B$ is $R+tB=\mathcal A$, as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{scalar:main}]
Lemmas~\ref{scalar:1} and~\ref{scalar:2} give the model, the two normalizations and the sharp exponent on the square. Lemmas~\ref{scalar:3}--\ref{scalar:5} give the two lattices in \eqref{scalar:eq1}. The descriptions of the rings, their generators and the first witness follow from Lemmas~\ref{scalar:6} and~\ref{scalar:7}, and Lemma~\ref{scalar:8} identifies the complete integral closure.
\end{proof}

Over any fixed algebraically closed field the finite first witnesses and optimal generating degrees are unbounded, even with $X$, the polarized normalization and the product conductor exponent fixed. Indeed, for arbitrarily large primes $\ell$ different from the characteristic, $X^\ell-1$ is separable and each of its nonidentity roots has order $\ell$.

\subsection{Finite charts for the family}\label{scalar:sub5}
We describe the models, the polarizations and the maps between them by finitely many charts in which the only varying coefficient is $\xi$. In particular the passage to the completed base requires no tests on arbitrary power series.

\begin{lemma}\label{scalar:9}
In characteristic zero take the smooth cubic $y^2=x^3-x$ over $\mathbb Q$ with origin $[0:1:0]$. A single finite collection of charts describes the preceding models and polarizations over the polynomial trait and, after completion, over $R$. The variable data are obtained by field arithmetic in $\xi$ alone.
\end{lemma}
\begin{proof}
Near infinity use $z=X/Y$ and $\eta=Z/Y$, so $\eta=z^3-z\eta^2$ and $z$ cuts out $O$. Before localization at $(t)$ and completion, the first blowup chart has ring
\[
H=k[t,u,\eta]/(\eta-t^3u^3+tu\eta^2).
\]
Substitution of $z=tu$ gives this presentation after inverting $t$, and $t$ is already a nonzerodivisor in the displayed quotient since it does not divide the defining polynomial.

To describe the identification of $a,b$ in finite coordinates, put $r\coloneqq1-u$ and take generators $h_j$ of the polynomial chart over $k$, including $t$. Define
\[
\widehat h_j\coloneqq h_j-h_j(b)-(h_j(a)-h_j(b))r,\qquad w\coloneqq r^2-r.
\]
Let $H_0$ be the $k$-algebra generated by $\widehat h_j,r\widehat h_j,w,rw$. All these generators vanish at both points, so $H_0\subseteq H'$. The sum $H_0+H_0r$ is a ring by $r^2=r+w$, and it contains all $h_j$, so it is $H$. If $f+gr\in H'$ with $f,g\in H_0$, the equal-residue condition gives $g(a)=0$, since $r(a)=1$ and $r(b)=0$. Thus $g$ belongs to the ideal of $H_0$ generated by the displayed generators. Their products with $r$ still lie in $H_0$ by the same quadratic relation. It follows that $gr\in H_0$, proving $H'=H_0$.

Over $R$ the argument is identical with generators over $R$, provided we include $t,rt$ to account for the maximal ideal of the base. Equivalently, the difference-of-values exact sequence shows that the equalizer commutes with the flat extension $k[t]\to R$. The relations for the fixed charts are the kernels of the polynomial substitutions, and both these relations and the overlap maps can be fixed over $\mathbb Q$ once and for all. Off $\mathfrak p$ we invert functions $h$ vanishing at both points and recover $r$ as $(rh)/h$.

For a nonzero scalar $\mu$ put $v_\mu\coloneqq1+(\mu-1)r$. The function
\[
v_\xi v_{\xi^{-1}}=1+(\xi-1)(\xi^{-1}-1)w
\]
belongs to $H'$ and equals one at $\mathfrak p$. On the principal open where it is invertible, $v_\xi$ is a unit upstairs with residues $(\xi,1)$. Hence it freely generates the module of matched coefficients, since division by it turns matching into equality of residues. Its inverse is $v_{\xi^{-1}}/(v_\xi v_{\xi^{-1}})$. Away from the pair we use $L_Y$ itself. This gives the transition functions and their inverses, and the $q$th power has multiplier $\xi^q$.
\end{proof}

\subsection{Uniform tests and computable presentations}\label{scalar:sub6}
We distinguish procedures that operate on field elements only by field operations and logical tests from procedures that can also inspect the codes for those elements. In either case the input consists of a finite description of the models, the line bundle and the maps, or just the scalar in the fixed charts of Lemma~\ref{scalar:9}. No presentation of the possibly non-finitely-generated output algebra is part of the input.

One may also supply the normalized algebra. It is the fixed plane cubic algebra with the comparison of Lemma~\ref{scalar:4}. On this cubic the cube of the difference of the two $x$-coordinates realizes the comparison explicitly. Indeed, the degree-two map given by $x$ is the quotient by inversion. Thus $x_1-x_2$ has simple zeros generically along the diagonal and the graph of inversion, and poles of order two along each origin axis. The graph of inversion is the pullback of the origin under addition, so cubing gives exactly the divisor identity in \eqref{eq:scalar:comparison}.

In the uniform model the coefficients are opaque field elements. The permitted operations are arithmetic, equality tests and Boolean queries for arbitrary first-order ring formulas with available parameters in an algebraically closed field. Discrete computation and adaptive queries are allowed, but neither inspection of field codes nor an oracle for quantification over integer exponents is available. In a computable presentation we allow arbitrary Turing computation on the codes.

For both models we recall the effective elimination of quantifiers over algebraically closed fields (compare \cite[\S3]{acf}). It suffices to eliminate one innermost existential quantifier in a variable $X$, since universal quantifiers can be treated by negation. In disjunctive normal form each conjunction asks for a common root of univariate equations $f_i(X)=0$ at which the product $g(X)$ of the polynomials in the inequations is nonzero. We split into finitely many cases according to the degrees after specialization, including the possibility of identically zero polynomials. If all equations vanish identically, such a root exists precisely when $g$ is not identically zero, since the field is infinite.

Otherwise let $h_*$ be the monic greatest common divisor of the nonzero equations. A constant $h_*$ has no roots. For $d_*=\deg h_*>0$ the condition is $h_*\nmid g^{d_*}$, because every linear factor of $h_*$ occurs with multiplicity at most $d_*$. The Euclidean algorithm and the final remainder test involve only finitely many degree drops. Branching on the vanishing of coefficients and clearing denominators where they are nonzero gives a Boolean combination of polynomial equations in the remaining parameters.

\begin{lemma}\label{scalar:10}
No uniform procedure that always terminates decides the existence of a witness or finite generation, even for the fixed rational charts in characteristic zero. There is also no numerical cutoff for the first witness or the optimal generating degree in terms of the fixed model, normalized polarization, numerical type and conductor bound.
\end{lemma}
\begin{proof}
Take an algebraically closed field of characteristic zero containing a scalar transcendental over the field generated by the fixed coefficients of the procedure and the charts. Run the procedure on this scalar. Along the resulting finite computation every field register is a rational function of the scalar. Record the nonvanishing of each denominator and the answer to every branch query, negating the formula when the answer is negative. After clearing denominators, the conjunction of these conditions defines a constructible subset of the affine line by quantifier elimination \cite[\S3]{acf}.

A Boolean combination of univariate polynomial equations over the coefficient field that holds at a transcendental element holds on a cofinite set. Indeed, each nonzero polynomial excludes at most finitely many points from the set on which it is nonzero. Some root of unity therefore satisfies the entire conjunction. Induction over the computation shows that this root of unity follows exactly the same branches and receives the same answer, whereas Lemma~\ref{scalar:7} requires opposite answers. Only termination on the one transcendental input was used, not a uniform running-time bound.

For the numerical assertion, in any characteristic choose arbitrarily large primes $\ell$ different from that characteristic. Over an algebraic closure the separable equation $X^\ell=1$ has a nonidentity solution of order $\ell$. Thus even the affirmative instances have unbounded first witnesses and generating degrees.
\end{proof}

To allow computation on codes, we construct a single presentation in which the torsion question is undecidable. The field construction has a precedent in Stoltenberg-Hansen and Tucker \cite[Theorem 3.4]{st}. Through the scalar gluing rule we transfer the question to diagonal section lattices.

\begin{lemma}\label{scalar:11}
For each computably enumerable set $D_0\subseteq\mathbb N$ there is a computable field $F_0$ of characteristic zero and a computable sequence $\xi_i\in F_0^\times$ such that $\xi_i$ is torsion exactly when $i\in D_0$. One may also realize such a sequence in a computably presented algebraically closed field with decidable elementary diagram.
\end{lemma}
\begin{proof}
We first recall why a primitive $m$th root of unity has degree $\varphi(m)$ over $\mathbb Q$. Its monic irreducible polynomial $f$ divides $X^m-1$ over $\mathbb Z$. Indeed, monic rational factors are integral by clearing denominators and using the fact that products of primitive polynomials are primitive, as one sees by reduction modulo each prime. Let $p\nmid m$ be prime. If the $p$th power of a root of $f$ had a different irreducible factor $g$ of $X^m-1$ as its minimal polynomial, then $f\mid g(X^p)$. Modulo $p$ we have $g(X^p)\equiv g(X)^p$, so the reductions of $f,g$ would have a common factor, contrary to squarefreeness of $X^m-1$ there. Iterating over prime factors of integers coprime to $m$ gives every primitive $m$th root as a root of $f$, and every conjugate has exact order $m$.

In particular, for primitive roots of distinct prime orders the degree of their joint field is the product of their individual degrees. Their product has order the product of the primes, and its powers recover the individual roots by the Chinese remainder theorem.

Fix an enumeration of $D_0$ in stages. Assign distinct primes $p(i,s)>s+2$ effectively to all pairs $(i,s)$ by listing the pairs and choosing unused primes successively. If $i$ first appears at stage $s$, take $\xi_i$ to be a primitive $p(i,s)$th root of unity. For $i\notin D_0$ take variables $\xi_i$ algebraically independent over $\overline{\mathbb Q}$. Include countably many additional variables $z_j$ independent of one another and of the preceding variables over $\overline{\mathbb Q}$, so that the transcendence degree is always infinite. Let $F_0$ be the field generated by the entire list over $\mathbb Q$. A formal name for each generator can be given without deciding membership in $D_0$.

The crucial point is that equality of polynomial values requires only a finite part of the enumeration. For a polynomial in finitely many generators let $d_*$ be the maximum of the degrees in the individual variables. Simulate the enumeration through stage $d_*$ inclusive and reduce each known torsion variable by its monic prime cyclotomic polynomial. For any later entrant the degree $p(i,s)-1$ of that polynomial exceeds $d_*$. Thus its powers already lie in the permitted range, and reductions in other variables do not increase those powers. This also covers a degree exactly equal to $p(i,s)-1$, since in that case the entry stage is already known.

The bounded-power monomials in all torsion variables occurring in the polynomial form a basis over $\mathbb Q$ of the field they generate. Separate reductions give spanning, and the product degree calculated above gives independence. The remaining variables are algebraically independent over this number field. Hence the original polynomial vanishes precisely when the computed formal remainder is zero.

We can now validate denominators and compare fractions by cross multiplication. Represent each fraction by the least equivalent valid code, found by a finite search up to its own code. The set of canonical codes is decidable, arithmetic is computable, and the sequence of generator codes is computable.

By Rabin's theorem \cite{rabin}, in the form stated in \cite[Theorem~2.2]{hm}, every computable field admits a computable embedding into a computably presented algebraically closed field algebraic over its image. Apply this to $F_0$. The embedding preserves and reflects each power equation, so there is no need to decide membership in the embedded subfield. Effective elimination \cite[\S3]{acf} decides all first-order ring queries with coded parameters using arithmetic and equality. One can even select a solution of a solvable finite polynomial system computably by deciding existence and then enumerating tuples until a solution is found.
\end{proof}

\begin{theorem}\label{scalar:12}
There is a fixed computably presented algebraically closed field of characteristic zero for which, with the model and normalized ring of Lemma~\ref{scalar:9} fixed, the set of scalar codes admitting a witness is computably enumerable (c.e.) and complete under many-one reductions among c.e. sets. The same holds for the indices of affirmative instances in a uniformly computable sequence of finite geometric inputs.

There is no total computable function returning the first witness with a distinguished value for infinity. Even a total computable finite upper bound on the first witness for affirmative instances is impossible, allowing dependence on the entire coded input. The same conclusions hold with existence of a witness replaced by finite generation and the first witness replaced by the optimal generating degree.
\end{theorem}
\begin{proof}
In Lemma~\ref{scalar:11} take $D_0$ to be the diagonal halting set, consisting of indices of programs that halt on their own indices. This set is c.e. by simulation. A decider would give a program that halts on input $i$ precisely when the decider predicts that program $i$ does not halt on input $i$. Applying the new program to its own index gives a contradiction. For many-one completeness, given a c.e. set and an integer $i$, construct a program that ignores its input and waits for $i$ to appear in the enumeration. Its index belongs to the diagonal halting set exactly when $i$ is enumerated.

The charts of Lemma~\ref{scalar:9} compute the geometric instance from $\xi_i$, and Lemma~\ref{scalar:7} identifies the affirmative indices with the diagonal halting set. All permitted first-order tests in this fixed field are computable by Lemma~\ref{scalar:11}. Conversely, on any nonzero scalar code, testing $\xi^q=1$ in successive positive degrees semidecides the affirmative set and computes the first witness whenever one exists.

A total finite bound would turn this search into a decision procedure, even if no condition at all were imposed on the finite values returned on negative instances. In particular there is no total computable bound in terms of input length. A total answer with a separate value for infinity would decide the problem directly. The conclusions about generators use the optimality assertion of Lemma~\ref{scalar:7}, not merely the description of the image on the normalization.
\end{proof}

\subsection{Arithmetic bounds and degrees of undecidability}\label{scalar:sub7}
We reduce the search through positive powers to a finite test under an algebraic degree bound, and use this test to determine exactly which Turing degrees occur as the computable presentation of the field varies.

\begin{lemma}\label{scalar:13}
For a nonzero algebraic number $\xi$ of degree at most $d_0$, the least $q$ with $1\le q\le 2d_0^2$ and $\xi^q=1$ is the first witness. If no such $q$ exists, the first witness is infinite.
\end{lemma}
\begin{proof}
If $\xi$ has finite order $n$, the cyclotomic calculation in Lemma~\ref{scalar:11} gives $\varphi(n)\le d_0$. Moreover,
\[
\frac{\varphi(n)^2}{n}=\prod_{p^a\parallel n}p^{a-2}(p-1)^2\ \ge\ \tfrac12,
\]
since the only factor below one occurs at $p^a=2$, where it is $1/2$. For $n=1$ the product is empty. Hence $n\le 2\varphi(n)^2\le2d_0^2$, proving the test.
\end{proof}

For a presented number field one may use its degree as $d_0$. Even a promise of algebraicity over $\mathbb Q$ suffices given arithmetic and equality. Enumerate nonzero rational polynomials until one vanishes at $\xi$, and use its degree as the bound. Thus the scalar problem is decidable over every computably presented algebraic extension of $\mathbb Q$. Over $\mathbb F_{p^f}$ the group order gives the bound $p^f-1$. Over $\overline{\mathbb F}_p$ the search always succeeds since every scalar belongs to a finite extension, although no constant bound suffices.

\begin{corollary}\label{scalar:14}
As the computable presentation of the countable algebraically closed field of characteristic zero and countably infinite transcendence degree varies, the Turing degrees of the scalar finite-generation sets are exactly the c.e. degrees.
\end{corollary}
\begin{proof}
Every such set is c.e. by the search through powers. Conversely, fix a c.e. set $D_0$ and take the computable algebraic closure constructed in Lemma~\ref{scalar:11}. The finite-generation set computes $D_0$ by testing the computable sequence $\xi_i$. We prove the reverse reduction using an oracle for $D_0$.

With this oracle we can list a transcendence basis, namely the additional variables $z_j$ and the $\xi_i$ with $i\notin D_0$, transported by the computable embedding. Given a nonzero coded scalar $a$, search over finite tuples $\mathbf z$ of distinct basis elements and nonzero polynomials $P(\mathbf Z,X)$ over $\mathbb Q$ for a relation $P(\mathbf z,a)=0$. The search terminates by algebraicity over the field generated by the basis, after clearing denominators.

If $a$ is torsion, then $a$ is algebraic over $\mathbb Q$ and $\mathbf z$ remains algebraically independent over $\mathbb Q(a)$. Indeed, an algebraic extension does not change transcendence degree, or one may multiply the conjugates of a putative polynomial relation to obtain a nonzero relation over $\mathbb Q$. Write
\[
P(\mathbf Z,X)=\sum_{\mathbf j}P_{\mathbf j}(X)\mathbf Z^{\mathbf j}.
\]
Independence implies that every $P_{\mathbf j}(a)$ is zero. At least one coefficient polynomial is nonzero and has degree at most $\deg_X P$. Thus $\deg_X P$ bounds the degree of $a$ \emph{if $a$ is torsion}. By Lemma~\ref{scalar:13} it suffices to test powers through $2(\deg_X P)^2$, and this decides the finite-generation set with oracle $D_0$.

All these closures are isomorphic, since they are algebraic closures of rational function fields over $\mathbb Q$ on countably many independent variables. One can identify the bases and extend the isomorphism by adjoining roots alternately on the two countable sides. In particular the same abstract field has presentations with decidable and with c.e.-complete scalar finite-generation sets.
\end{proof}

\section{Maxima of semidegrees on an elliptic cone}\label{sec:cone}

We construct two pairs of finitely generated, integrally closed algebras on the same elliptic cone, each with a non-finitely generated intersection. In both cases the vanishing conditions at the limiting slope give a line bundle of degree zero and infinite order. No positive power has a nonzero section, although sections exist at slopes arbitrarily close to the limit.

\subsection{Degree-like functions and the main result}\label{cone:sub1}

We express the intersection problem in terms of filtrations of an affine coordinate ring $C=k[X]$. A \emph{degree-like function} $\delta$ on $C$ takes values in $\mathbb Z\cup\{-\infty\}$, vanishes on $k^\times$, and satisfies
\[
 \delta(fg)\le \delta(f)+\delta(g),\qquad
 \delta(f+g)\le \max\{\delta(f),\delta(g)\}.
\]
We set $\delta(0)\coloneqq-\infty$. The sum inequality is an equality for unequal values. Indeed, $\delta(-g)=\delta(g)$ by the product inequality applied twice, so if $\delta(f)>\delta(g)$, applying the sum inequality to $f=(f+g)-g$ gives $\delta(f)\le\delta(f+g)$. A \emph{semidegree} satisfies equality in the product inequality on nonzero products. A \emph{subdegree} is a finite maximum of semidegrees. We call a function \emph{strictly positive} if it is positive on every nonconstant element.

Following Mondal \cite[\S2.1, (2), Question 2.1, pp. 3--4]{intersection}, we form the filtered algebra
\[
 C^\delta\coloneqq\bigoplus_{l\ge0}\{f\in C:\delta(f)\le l\}u^l\subset C[u].
\]
Testing the coefficient of each $u^l$ gives
\[
 C^{\max(\delta_1,\delta_2)}=C^{\delta_1}\cap C^{\delta_2}\quad\text{in } C[u].
\]
The question is whether finite generation over $k$ of both algebras on the right implies finite generation of the algebra on the left. Here we retain the filtration spaces themselves, rather than their successive quotients. The question does not require strict positivity.

For signed semidegrees we follow \cite{projective}, where the functions are defined on nonzero elements, and adjoin the value $-\infty$ at zero as above. In \cite{intersection} the condition on constants includes zero. Our strictly positive subdegrees also give degree-like functions under this convention if we assign the value zero to the zero element. Indeed, all values are then nonnegative, so the product inequality holds also for a zero factor. Changing only the minimum value preserves the sum inequality and equality for unequal values. No filtered algebra changes, and we require multiplicativity of the constituent semidegrees only on nonzero products.

Mondal gave counterexamples on $\mathbb C^2$ \cite[immediately after Question 2.1]{intersection}. To read those signed weighted examples with the convention of \cite{intersection}, one can replace each function $\delta$ by $\max\{0,\delta\}$ and give zero the value zero. The two inequalities are preserved, as is equality for summands with unequal new values. Every nonnegative filtration level is unchanged, both for the individual functions and for their maximum. We use this truncation only to compare conventions for degree-like functions, since equality on products need not survive it.

On a graded ring $C=\bigoplus_{q\ge0}C_q$ we call $q$ the \emph{section degree} and $l$ the \emph{filtration level} of an element of $C_qu^l$. The filtrations below respect section degree, so their algebras are bigraded, with pieces $(C^\delta)_{q,l}=C^\delta\cap C_qu^l$.

\begin{theorem}\label{cone:1}
Let $E$ be a smooth plane cubic over an algebraically closed field $k$, with origin $O$ and a point $Q\in E(k)$ of infinite order. Set
\[
\begin{aligned}
 T&\coloneqq\mathcal O_E(4[O]+4[Q]+2[3Q]+2[9Q]-6[O]),\\
 C&\coloneqq\bigoplus_{q\ge0}H^0(E,T^q),\qquad X\coloneqq\operatorname{Spec}C.
\end{aligned}
\]
Then $X$ is a normal affine surface. The following two constructions on $X$ have finitely generated individual filtered algebras but non-finitely generated intersections.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{item:split} Splitting the pair-sum pole bounds for $O,Q,3Q,9Q$ with respective weights $4,4,2,2$ gives two strictly positive subdegrees. For the algebra of their maximum, the slopes $l/q$ of nonzero pieces with $q>0$ have infimum $26/5$, which is not attained.
\item\label{item:signed} There are two semidegrees, each taking negative values, whose maximum is strictly positive. The algebra of the maximum requires generators in every positive section degree. Replacing each semidegree by its maximum with the top section degree gives two strictly positive subdegrees with the same maximum as before. Each replacement algebra is generated over $k[u]$ in section degree one.
\end{enumerate}
For each of the two original algebras in each part, section degrees at most two suffice for generation over $k[u]$. All these filtered algebras, including the replacements and both intersections, are integrally closed.

Such examples exist in every characteristic. In particular, for two semidegrees on general affine varieties, the answer to \cite[Question 1.10 and Remark-Question 1.13, p. 7]{projective} is negative in positive characteristic.
\end{theorem}

\subsection{Pole bounds and generation}\label{cone:sub2}

We first give a generation bound for filtrations imposing the same order of vanishing at a finite set of points. We use the genus-one Riemann--Roch formula on the smooth projective plane cubic $E$. For a line bundle $L$ of positive degree we have $h^0(L)=\deg L$. A nonzero section has an effective divisor of degree $\deg L$, so no such section exists in negative degree. In degree zero a nonzero section exists precisely when $L$ is trivial. All points are geometric. Under the isomorphism
\[
 E(k)\longrightarrow\operatorname{Pic}^0(E),\qquad
 P\longmapsto\mathcal O_E([P]-[O]),
\]
the class of a degree-zero divisor $\sum_P n_P[P]$ corresponds to $\sum_P n_PP$. We use \cite[Ch. I, \S4, Theorem 4.13 and (8), and \S6, Aside 6.5 for the plane genus formula]{ec}.

\begin{lemma}\label{cone:2}
Let $A,B$ be line bundles on $E$ as in Theorem~\ref{cone:1}. If $2\le\deg A<\deg B$ or $3\le\deg A=\deg B$, then multiplication induces a surjection
\[
 H^0(E,A)\otimes_k H^0(E,B)\longrightarrow H^0(E,A\otimes B).
\]
\end{lemma}
\begin{proof}
Every line bundle of degree at least two is generated by its sections, since subtracting any point decreases $h^0$ by one. We can therefore choose $a_0,a_1\in H^0(E,A)$ without a common zero. Indeed, for a fixed nonzero $a_0$, the sections vanishing at any one of its zeros form a proper hyperplane. Over the infinite field $k$ we can choose $a_1$ outside the union of these finitely many hyperplanes.

Suppose first that $\deg A<\deg B$. The kernel of
\[
 H^0(E,B)^2\longrightarrow H^0(E,A\otimes B),\qquad
 (s,t)\longmapsto a_0s+a_1t
\]
consists of the pairs $(-a_1v,a_0v)$ with $v\in H^0(E,B\otimes A^{-1})$. Indeed, for a pair in the kernel the local quotients $t/a_0$ and $-s/a_1$ agree on the overlap of their domains, which together cover $E$. They thus define a unique $v$. Since $B\otimes A^{-1}$ has positive degree, the rank is
\[
 2\deg B-(\deg B-\deg A)=\deg A+\deg B=h^0(A\otimes B).
\]
If $\deg A=\deg B\ge3$, choose any $R\in E(k)$. The strict inequality case applied to $A(-[R])$ and $B$ gives all sections of $A\otimes B$ vanishing at $R$. This subspace has codimension one, and we can choose a product of sections of $A$ and $B$ nonvanishing at $R$ to complete the span.
\end{proof}

\begin{lemma}\label{cone:3}
For $E,T,C$ as in Theorem~\ref{cone:1}, write $0\ne f=\sum_q s_q$ with $s_q\in C_q$. For $S\in E(k)$ and $b\in\mathbb Z$, the functions
\[
 h(f)\coloneqq\max_{s_q\ne0}q,\qquad
 \rho_{S,b}(f)\coloneqq\max_{s_q\ne0}\{bq-\operatorname{ord}_S(s_q)\}
\]
are semidegrees, where $\operatorname{ord}_S$ denotes the order of vanishing of a section. The ring $C$ is the coordinate ring of a normal affine surface. The filtered algebra of any finite maximum of functions $\rho_{S,b}$ and nonnegative integral multiples of $h$ is integrally closed.
\end{lemma}
\begin{proof}
Write $T=\mathcal O_E(D)$ for the divisor in Theorem~\ref{cone:1}, and let $d_S$ be the coefficient of $[S]$ in $D$. With $K\coloneqq k(E)$, we embed $C$ in $K[z]$ by representing $s_q$ as $a_qz^q$, where
\[
 \operatorname{ord}_S(s_q)=v_S(a_q)+qd_S
\]
for the point valuation $v_S$. In particular $C$ is a domain. As $\deg T=6$, repeated application of Lemma~\ref{cone:2} gives generation by $C_1$. The fraction field of $C$ lies in $K(z)$ and contains the ratio of two independent degree-one sections, a nonconstant element of $K$. It also contains a nonzero degree-one element $a_1z$, transcendental over $K$. Thus its transcendence degree over $k$ is two, so $\dim C=2$.

For a valuation $v$ on $K$, possibly trivial, and integers $r,t$, define on nonzero polynomials
\[
 w_{v,r,t}\Bigl(\sum_{q,l}a_{ql}z^qu^l\Bigr)
 \coloneqq\min_{a_{ql}\ne0}\{v(a_{ql})+rq+tl\}.
\]
The valuation inequality for sums holds coefficient by coefficient. To prove additivity on products, choose in each factor the lexicographically largest exponent pair among the terms of minimum weight. At the sum of the two chosen exponents, the product of the chosen terms is the unique contribution of minimum possible weight. Indeed, another pair of minimizing terms with the same sum would require a larger exponent in one factor. All contributions at that exponent have the same weight shift $rq+tl$, so the coefficient of least valuation cannot cancel. This proves additivity, and we extend the valuation to fractions by subtraction.

The same argument in one variable gives valuations $w_{v,r}$ on $K(z)$. Restricted to $C$, the negatives of $w_{v_S,d_S-b}$ and $w_{v_\mathrm{triv},-1}$ are respectively $\rho_{S,b}$ and $h$. Both vanish on $k^\times$, so they are semidegrees.

Inside $K[z]$ the ring $C$ consists precisely of the polynomials on which every $w_{v_S,d_S}$ is nonnegative. Inside $K[z,u]$ the corresponding conditions for $w_{v_S,d_S,0}$ define $C[u]$. To obtain the filtered algebra of a maximum, impose in addition nonnegativity for
\[
 w_{v_S,d_S-b,1}\quad\text{for each constituent }\rho_{S,b},\qquad
 w_{v_\mathrm{triv},-c,1}\quad\text{for each constituent }ch.
\]
Indeed, these conditions on $a_{ql}z^qu^l$ say respectively that $bq-\operatorname{ord}_S(s_q)\le l$ and $cq\le l$, where $s_q$ is represented by $a_{ql}z^q$ in the coefficient of $u^l$.

Each of the rings so described is integrally closed. An element of its fraction field integral over the ring belongs to the ambient polynomial ring, which is factorial and hence integrally closed. If any of the required valuations were negative on this element, the leading power in a monic equation of integrality would have strictly smaller valuation than every other term, an impossibility.
\end{proof}

\begin{lemma}\label{cone:4}
In the setting of Lemma~\ref{cone:3}, let $J\subset E(k)$ be a finite nonempty set of distinct points and put $D_J\coloneqq\sum_{S\in J}[S]$. For integers $0\le c\le b$, set
\[
 \eta\coloneqq\max\Bigl\{ch,\max_{S\in J}\rho_{S,b}\Bigr\}.
\]
When $c=0$ we may omit $ch$ without changing the filtered algebra. With $x_+\coloneqq\max\{x,0\}$, its pieces are
\begin{equation}\label{cone:eq1}
 (C^\eta)_{q,l}=
 \begin{cases}
 H^0(E,T^q(-(bq-l)_+D_J))u^l & l\ge cq,\\
 0 & l<cq.
 \end{cases}
\end{equation}
If $e\coloneqq6-(b-c)|J|\ge2$, then $C^\eta$ is generated by $u$ and bases of the pieces in \eqref{cone:eq1} with $1\le q\le2$ and $cq\le l\le bq$. If $e\ge3$, section degree one suffices over $k[u]$.
\end{lemma}
\begin{proof}
The bound $\eta(f)\le l$ holds precisely when it holds on each nonzero homogeneous component $s_q$ of $f$. It requires $l\ge cq$ and vanishing to order at least $bq-l$ at every point of $J$. This gives \eqref{cone:eq1}, since sections already have nonnegative orders. For $c=0$ the first condition is automatic at every level $l\ge0$ used in the algebra.

Section degree zero gives $k[u]$. For $q>0$, all levels above $bq$ are obtained from level $bq$ by multiplication by powers of $u$. For $cq\le l\le bq$, write
\[
 l=j_1+\cdots+j_q,\qquad c\le j_1\le\cdots\le j_q\le b,
\]
using $\lfloor l/q\rfloor$ and $\lceil l/q\rceil$ in the required multiplicities. The line bundle in \eqref{cone:eq1} is the tensor product of the bundles
\[
 A_i\coloneqq T(-(b-j_i)D_J),\qquad
 e\le\deg A_1\le\cdots\le\deg A_q.
\]
For $q\ge3$ the degree of $A_2\otimes\cdots\otimes A_q$ is strictly greater than that of $A_1$. The two imposed divisors add to $(bq-l)D_J$, since
\[
 (b-j_1)+\bigl(b(q-1)-(l-j_1)\bigr)=bq-l.
\]
Thus by Lemma~\ref{cone:2} multiplication from bidegrees $(1,j_1)$ and $(q-1,l-j_1)$ surjects onto the piece of bidegree $(q,l)$. Induction reduces generation to section degrees one and two. When $e\ge3$, either degree comparison in Lemma~\ref{cone:2} also gives surjectivity for $q=2$.
\end{proof}

\begin{lemma}\label{cone:5}
Let $R$ be an $\mathbb N^2$-graded $k$-algebra with $R_{q,l}\ne0$ for some $q>0$. If the infimum of $l/q$ over all such nonzero pieces is not attained, then $R$ is not finitely generated.
\end{lemma}
\begin{proof}
From any finite generating set we obtain a finite bihomogeneous generating set by taking all nonzero components. At least one generator has positive first degree. Let $a$ be the smallest slope of the generators of positive first degree. Every generator satisfies $l\ge aq$, including those with $q=0$ since $l\ge0$. Adding these inequalities gives the same bound for every monomial in the generators. Projecting an expression for a nonzero element of $R_{q,l}$ to its bidegree leaves at least one nonzero monomial there, so $l\ge aq$. A generator of slope $a$ would therefore attain the infimum.
\end{proof}

\subsection{Splitting a pair-sum pole filtration}\label{cone:sub3}

We separate the vanishing condition at the pair sum of largest weight from the conditions at the other pair sums. In the pole filtration of Theorem~\ref{pole:main}, take $m=2$, $d=6$ and
\[
 (P_1,P_2,P_3,P_4)\coloneqq(O,Q,3Q,9Q),\qquad
 (a_1,a_2,a_3,a_4)\coloneqq(4,4,2,2).
\]
Then $\sum_i a_i=2\cdot6$ and $T=\mathcal O_E(\sum_i a_i[P_i]-6[O])$. The one-point cutoff is $\max_i a_i=4$. For $i<j$ the sum $P_i+P_j$ has weight $a_i+a_j$, whereas $2P_i$ has weight $2a_i-6$. Writing each sum as $S=nQ$, we obtain
\[
\begin{array}{c|rrrrrrrrrr}
 n&0&1&2&3&4&6&9&10&12&18\\ \hline
 b_S&2&8&2&6&6&-2&6&6&4&-2
\end{array}
\]
These points are distinct because $Q$ has infinite order. By \eqref{pole:eq1}, the pole space $W_{q,l}$ vanishes for $l<4q$. For $l\ge4q$ we impose vanishing to order at least $(b_Sq-l)_+$ at each sum $S$. Thus only the point $B\coloneqq Q$ of weight eight and the four points of weight six in
\[
 J\coloneqq\{3Q,4Q,9Q,10Q\},\qquad D_J=\sum_{S\in J}[S],
\]
can impose nontrivial conditions.

\begin{proposition}\label{cone:6}
The subdegrees
\[
 \delta_1\coloneqq\max\{5h,\rho_{B,8}\},\qquad
 \delta_2\coloneqq\max\Bigl\{5h,\max_{S\in J}\rho_{S,6}\Bigr\}
\]
have the properties in Theorem~\ref{cone:1}, part~\ref{item:split}. In every bidegree $(q,l)$ the intersection $C^{\delta_1}\cap C^{\delta_2}$ has piece $W_{q,l}u^l$, with $W_{0,l}=k$ for $l\ge0$.
\end{proposition}
\begin{proof}
Both subdegrees dominate $5h$. They are therefore strictly positive on nonconstants, and at a fixed filtration level $l$ only the finitely many section degrees $q\le l/5$ occur. Each filtration space is consequently finite-dimensional. By Lemma~\ref{cone:4}, both pieces vanish for $l<5q$, while for $l\ge5q$ we have
\[
\begin{aligned}
 (C^{\delta_1})_{q,l}&=H^0(E,T^q(-(8q-l)_+[B]))u^l,\\
 (C^{\delta_2})_{q,l}&=H^0(E,T^q(-(6q-l)_+D_J))u^l.
\end{aligned}
\]
The respective values of $e$ in Lemma~\ref{cone:4} are $6-3=3$ and $6-4=2$. Thus the first algebra is generated over $k[u]$ in section degree one, and the second in section degrees at most two.

We now compare the common cutoff $5q$ with the original cutoff $4q$. Since $B\notin J$, the intersection for $l\ge5q$ is
\begin{equation}\label{cone:eq2}
 H^0\bigl(E,T^q(-(8q-l)_+[B]-(6q-l)_+D_J)\bigr)u^l.
\end{equation}
This expression also describes $W_{q,l}u^l$ throughout $l\ge4q$. For $4q\le l\le6q$ the line bundle in \eqref{cone:eq2} has degree
\begin{equation}\label{eq:cone:boundary}
 6q-(8q-l)-4(6q-l)=5l-26q.
\end{equation}
The degree is negative for $4q\le l<5q$, so raising the cutoff to $5q$ discards no nonzero pole space. This proves the claimed equality for the filtered algebra itself, before taking any successive quotients.

For $q>0$, the degree in \eqref{eq:cone:boundary} is negative at every allowed slope below $26/5$. At equality we have $(q,l)=(5r,26r)$ for some integer $r\ge1$. The line bundle in \eqref{cone:eq2} is then the $r$th power of $T^5(-14[B]-4D_J)$. The class of this degree-zero bundle before taking the $r$th power is
\[
 \bigl(5(4+2\cdot3+2\cdot9)-14-4(3+4+9+10)\bigr)Q=22Q.
\]
Since $22rQ\ne O$ for every $r\ge1$, none of these powers has a nonzero section. In contrast, at $l=\lfloor26q/5\rfloor+1\le6q$ the degree is positive, so the piece is nonzero. The corresponding slopes tend to $26/5$ as $q$ tends to infinity. The infimum is therefore not attained, and the intersection is not finitely generated by Lemma~\ref{cone:5}.
\end{proof}

\subsection{Two semidegrees and the positive-characteristic question}\label{cone:sub4}

On the same cone we impose a single vanishing condition for each of two semidegrees. The first nonzero level of their intersection lies exactly one unit above the degree-zero boundary in every positive section degree.

\begin{proposition}\label{cone:7}
For $S\in\{O,Q\}$ set $\sigma_S\coloneqq\rho_{S,4}$ and put $\sigma\coloneqq\max\{\sigma_O,\sigma_Q\}$. For all $q,l\ge0$ we have
\begin{equation}\label{cone:eq3}
\begin{aligned}
 (C^{\sigma_S})_{q,l}&=H^0(E,T^q(-(4q-l)_+[S]))u^l,\\
 (C^\sigma)_{q,l}&=H^0(E,T^q(-(4q-l)_+([O]+[Q])))u^l.
\end{aligned}
\end{equation}
These semidegrees and their replacements $\tau_S\coloneqq\max\{h,\sigma_S\}$ have the properties in Theorem~\ref{cone:1}, part~\ref{item:signed}. In particular, for every $q>0$ the first nonzero piece of $C^\sigma$ in section degree $q$ has bidegree $(q,q+1)$ and dimension two.
\end{proposition}
\begin{proof}
By Lemmas~\ref{cone:3} and~\ref{cone:4}, the functions $\sigma_S$ are semidegrees and their filtered algebras satisfy \eqref{cone:eq3}, using $c=0$ and the sets $\{S\}$ and $\{O,Q\}$ respectively. For a singleton we have $e=6-4=2$, so section degrees at most two suffice for generation over $k[u]$. Degree two is necessary. The piece of bidegree $(2,0)$ has dimension four, whereas the piece of bidegree $(1,0)$ has dimension two. Its products span a space of dimension at most $\dim\operatorname{Sym}^2(k^2)=3$, and no positive filtration level can contribute to level zero. Each $\sigma_S$ takes negative values, since the degree-one bundle $T(-5[S])$ has a nonzero section, which as an element of $C_1$ vanishes to order at least five at $S$.

Fix $q>0$. For $0\le l\le4q$ the second bundle in \eqref{cone:eq3} has degree $6q-2(4q-l)=2l-2q$. Hence there are no nonzero sections for $l<q$. At $l=q$ the bundle is $\bigl(T(-3[O]-3[Q])\bigr)^q$, whose class is
\[
 q(28-3)Q=25qQ\ne O.
\]
There are still no nonzero sections. At $l=q+1$ the degree is two, giving the asserted dimension. In particular $\sigma(s)>q$ for every nonzero $s\in C_q$. For a nonconstant $f$ the component of degree $h(f)>0$ therefore gives $\sigma(f)>h(f)$.

Any nonzero product of bihomogeneous elements with at least two factors of positive section degree has $l\ge q+2$, since each such factor contributes at least one to $l-q$. A product of bidegree $(q,q+1)$ must thus have just one factor of positive section degree, and every other factor must belong to $(C^\sigma)_{0,0}=k$. Consequently every bihomogeneous generating set must contain at least two elements of bidegree $(q,q+1)$ for every $q>0$. For an arbitrary generating set its components in that bidegree must span the whole piece. As each generator has only finitely many components, $C^\sigma$ is not finitely generated.

The replacements $\tau_S$ are strictly positive subdegrees. Their pieces agree with the first line of \eqref{cone:eq3} for $l\ge q$ and vanish below $q$. Lemma~\ref{cone:4} with $c=1$ and $e=3$ gives generation over $k[u]$ in section degree one. We have $\max\{\tau_O,\tau_Q\}=\max\{h,\sigma\}=\sigma$ by the inequality on nonconstants and equality on constants.

Neither $\tau_S$ is a semidegree. Choose nonzero $s,t\in C_1$ with $s$ vanishing to order at least five at $S$ and $t$ nonvanishing there. Such $s$ exists by the degree-one calculation above, and $T$ is generated by its sections. Then
\[
 \tau_S(s)+\tau_S(t)=1+4,\qquad
 \tau_S(st)\le\max\{2,8-5\}=3.
\]
Both original constituents of $\sigma$ are necessary. For either ordering $S,R$ of the two points, subtracting $[S]$ from $T(-[R])$ decreases $h^0$ from five to four. We may therefore choose a section of $T$ vanishing at $R$ but not at $S$. On this section $\sigma_S$ equals four and $\sigma_R$ is at most three.
\end{proof}

\begin{corollary}\label{cone:8}
For every prime $p$ there is an algebraically closed field of characteristic $p$ over which the implication in \cite[Question 1.10]{projective} fails for two semidegrees. Thus the answer to \cite[Remark-Question 1.13]{projective} is negative in general.
\end{corollary}
\begin{proof}
Over $k_0\coloneqq\mathbb F_p$ take the projective plane cubic $E_0$ with affine equation
\[
 \begin{cases}
 y^2=x^3-x & \text{if }p\ne2,\\
 y^2+y=x^3 & \text{if }p=2.
 \end{cases}
\]
In odd characteristic the polynomial $x^3-x$ has distinct roots, so no affine point with $y=0$ is singular. At all other affine points the $y$-derivative is nonzero. In characteristic two this derivative is identically one. In both cases the only point at infinity is $O=[0:1:0]$, where the derivative with respect to the homogenizing coordinate is one. Thus $E_0$ is smooth.

Take $k\coloneqq\overline{k_0(E_0)}$, let $E\coloneqq(E_0)_k$, and let $Q\in E(k)$ be induced by the generic point of $E_0$. For every positive integer $n$, multiplication by $n$ on $E_0$ has degree $n^2$ by \cite[Ch. II, Theorem 6.1]{ec}, taking the identity endomorphism with coefficient $n$ and the other coefficient zero. Even if $p\mid n$, this morphism is nonconstant and cannot send the generic point to $O$. Hence $Q$ has infinite order. The same construction over $\mathbb Q$ with $y^2=x^3-x$ works in characteristic zero. We can also embed the function field in $\mathbb C$ by choosing a transcendental $x$ and a corresponding $y$.

In \cite[Definition 2.1 and the text following it, Remarks 2.3--2.4, Definitions 3.1 and 3.3]{projective} the filtration is indexed by all integers, but its algebra uses only $l\ge0$. For each $S\in\{O,Q\}$ the spaces $\{f:\sigma_S(f)\le l\}$ form an increasing, exhaustive, multiplicative filtration with $\sigma_S(1)=0$. The algebras in the question are therefore precisely those in \eqref{cone:eq3}. Proposition~\ref{cone:7} gives finite generation for each of the two semidegrees and failure of finite generation for their maximum. Here we use the signed semidegrees themselves. Indeed, by \eqref{cone:eq3} the level-zero piece of each individual algebra in every section degree $q>0$ has dimension $6q-4q=2q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cone:1}]
By Lemma~\ref{cone:3}, $X$ is a normal affine surface. Propositions~\ref{cone:6} and~\ref{cone:7} give the two pairs of functions and the stated generation bounds. Each function, including each replacement and each maximum, is a finite maximum of the forms in Lemma~\ref{cone:3}, so all the filtered algebras are integrally closed. The construction in the proof of Corollary~\ref{cone:8} supplies $E$ and $Q$ in every characteristic, and the corollary gives the asserted negative answer.
\end{proof}

Mondal's surface theorem \cite[Corollary 6.9]{projective} assumes projective semidegrees. Each semidegree to which it is applied must therefore be strictly positive on nonconstant functions and additive on products. Our original semidegrees take negative values. Their strictly positive replacements give the same maximum but fail additivity on products.

The construction in Corollary~\ref{cone:8} uses a point $Q$ of infinite order. Over $\overline{\mathbb F}_p$ every point is torsion, since the curve, its origin and the point are defined over a common finite field. Our ambient variety is the elliptic cone $\operatorname{Spec} C$, and the two filtered algebras intersect inside $C[u]$. In contrast, Mondal's questions in \cite[Remark-Question 1.6]{intersection} concern subalgebras of the coordinate ring of affine space over an arbitrary field, both with and without the assumption that the subalgebras are integrally closed. For the specific weighted filtrations of the polynomial ring in two variables in \cite[Remark 4.3(c)]{intersection}, Mondal proves finite generation in positive characteristic under the stated weight conditions when the coefficients are algebraic over a finite field.

\end{document}